\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{116863}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\newcommand{\authorname}{Antoine-Auguste Le Blanc}
\title{Arithmetic differentials and Weil positivity}
\author{\authorname}
\date{December 21, 2026}
\newcommand{\paperkeywords}{global shtukas, arithmetic differentials, Weil form, eñe product, big Witt ring, arithmetic tensors, Riemann hypothesis}
\usepackage[unicode,hyperfootnotes=false,bookmarksdepth=2,linktoc=all,colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={SHTUKA III — Arithmetic differentials and Weil positivity},
 pdfauthor={\authorname},
 pdfkeywords={SHTUKA III, \paperkeywords, MSC 2020, 11M26, 11M36, 14G40, 13F35, 15A69, 47A10, Author Id \authorid},
 pdfsubject={Second edition. Cyclotomic descent, Frobenius and duality}]{hyperref}
\ifdefined
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathbb W}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathsf H}
\newcommand{\cL}{\mathsf L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\g}[1]{\operatorname{gh}_{#1}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Sp}{\operatorname{Spec}}

\newcommand{\cont}{\operatorname{cont}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\NN}{\mathbb N}

\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}

\allowdisplaybreaks[2]
\newcommand{\cM}{\mathcal M}

\newcommand{\cA}{\mathcal A}

\newcommand{\HB}{H_{\rm bin}}

\newtheorem{example}[theorem]{Example}

\newcommand{\secmark}[2]{\section{#1}\markboth{\thesection\quad #2}{}}

\newcommand{\tte}[1]{\langle #1\rangle}
\newcommand{\phase}{\mathrm e_{\varpi}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eunit}{\tte{1}}
\newcommand{\bigs}{\mathop{\vcenter{\hbox{\large$\star$}}}\displaylimits}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\conv}{conv}

\newcommand{\tocgroup}[1]{\par\addvspace{5pt}\noindent{\small\bfseries\color{ink}#1\par}\nobreak}
\renewenvironment{abstract}{%
  \begin{center}\small\bfseries\abstractname\end{center}%
  \begin{quote}\normalsize\linespread{1.06}\selectfont
  \setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\ignorespaces
}{\end{quote}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{SHTUKA III — Title and summary}{title}
\vspace*{7mm}
\begin{center}
 {\small\color{teal}\href{https://hexagonmath.org/2612.03712v1}{\textbf{SHTUKA~III}}%
  \enspace\textperiodcentered\enspace\textsc{Cyclotomic descent, Frobenius and duality}\par}
 \vspace{18pt}
 \makeatletter
 \parbox{.87\linewidth}{\centering\LARGE\bfseries\color{ink}\linespread{1.14}\selectfont\@title\par}\par
 \makeatother
 \vspace{14pt}
 {\large\textsc{\authorname}\par}
 \vspace{4pt}
 {\small Second edition\enspace\textperiodcentered\enspace December 21, 2026\par}
 \vspace{12pt}
 {\itshape In memory of André Weil\par}
\end{center}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{\par
  \textit{Author's email.}\enspace
  \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}\par
  \textit{Cryptographic Author ID}\quad\texttt{\authorid}\par
  \textit{Author's note.} This paper was prepared with ChatGPT under the guidance of the author.}
\endgroup
\makeatother

\vspace{4mm}
\begin{abstract}
We propose a proof of the Riemann hypothesis using rank-one shtukas over the integers and arithmetic tensors. Under the $n$th power map, the primitive modification of the ideal of the identity has intersection degree $\Lambda(n)$ for $n>1$. The corresponding prime-power correlations enter the Weil form with a negative sign.

We divide the transform of a theta kernel by the full factor of one zero and use the resulting variation to construct a positive test. A zero off the critical line would force a common excess in sums of $(\log p)/p$ over dilated sets of primes. We exclude this excess by comparing two estimates on one family of integral tensors. The eñe product on the big Witt ring organizes the local costs, and successive coefficients at the digit prime recover the carries.

We give a sum of squares for the Weil form and a Fredholm determinant for the completed zeta function. On bounded intervals we recover the spectrum from finite matrices of exponential moments and express its counting constant by closed walks with prime-power steps.
\end{abstract}
\clearpage

\pdfbookmark[1]{Contents}{contents}
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\vspace{1.8pt}\@dottedtocline{1}{0pt}{2.25em}}
\makeatother
\renewcommand{\contentsname}{\textcolor{ink}{Contents}}
\tableofcontents
\addtocontents{toc}{\protect\tocgroup{Arithmetic differentials and the sign of the Weil form}}
\endgroup
\par\vfill
\begingroup
\footnotesize
\pdfbookmark[1]{The SHTUKA series}{shtuka-series}
\noindent\begin{minipage}{\linewidth}
{\color{teal}\hrule height .35pt}
\vspace{5pt}
{\sffamily\bfseries\color{teal}The five papers\hfill\mdseries First public editions on Hexagon\par}
\vspace{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.25em}}l@{\extracolsep{\fill}}r@{}}
\textcolor{ink}{SHTUKA~I} & Arakelov geometry and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03516v1}{Hexagon~2612.03516v1}\\
\textcolor{ink}{SHTUKA~II} & Arithmetic differentials and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03639v1}{Hexagon~2612.03639v1}\\
\textcolor{ink}{\bfseries SHTUKA~III} & \textcolor{ink}{\bfseries Arithmetic differentials and Weil positivity} & \href{https://hexagonmath.org/2612.03712v1}{Hexagon~2612.03712v1}\\
\textcolor{ink}{SHTUKA~IV} & Absolute arithmetic geometry and the Frobenius flow & \href{https://hexagonmath.org/2612.03822v1}{Hexagon~2612.03822v1}\\
\textcolor{ink}{SHTUKA~V} & Cyclotomic divisors and a global trace formula & \href{https://hexagonmath.org/2612.04656v1}{Hexagon~2612.04656v1}
\end{tabular*}
\end{minipage}\par
\endgroup
\clearpage

\secmark{Introduction}{Introduction}\label{sec:intro}

\subsection{Where the sign enters}

The ideal of the identity on the multiplicative torus gives a
simple example of a global shtuka over the integers. In the frame
$U-1$, pullback by the $n$th power map changes the generator by
\[
 [n]_U=\frac{U^n-1}{U-1}=\prod_{\substack{d\mid n\\d>1}}\Phi_d(U).
\]
Its value at $1$ is $n$. Remove the factors belonging to proper
divisors before specializing. The degree that remains is
$a_n=\log|\Phi_n(1)|=\Lambda(n)$ for $n>1$, where $\Lambda$ is
the von Mangoldt function. For example $[12]_1=12$ while
$\Phi_{12}(1)=1$. At $n=4$ the full degree is $\log 4$ and the
primitive degree is $\log 2$.

In SHTUKA~I \cite{I} we constructed the cyclotomic comparisons
and studied heights of tensors. In SHTUKA~II \cite{II} the same
degrees arose as jumps of conductors in the Witt orders. We now
ask how much of the sign of the explicit formula can be recovered
from those data. There are two normalizations of the primitive
degree. It is useful to see both at the outset.
\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Contribution & At $n=4$\\
\midrule
Intersection at the identity & $a_n$ & $\log 2$\\
Prime-power measure & $a_n/n$ & $(\log 2)/4$\\
Hermitian correlation & $a_n/\sqrt n$ & $(\log 2)/2$\\
\bottomrule
\end{tabular}
\end{center}
For the last row put $\widehat f(t)=\int f(x)e^{-itx}\,dx$ and
$F(w)=\int f(x)e^{wx}\,dx=\widehat f(iw)$. We propose the
following assertion.

\begin{theorem}[Weil positivity and the Riemann hypothesis]\label{th:main}
For every nonzero
$f\in C_c^\infty(\R)$, with $\psi=\Gamma'/\Gamma$, the form
\begin{equation}\label{eq:main}
\begin{aligned}
 \mathcal W(f)
 &=2\Re\big(F(\tfrac12)\overline{F(-\tfrac12)}\big)\\
 &\quad+\int_\R\big(\Re\psi(\tfrac14+\tfrac{it}{2})
                    -\log\pi\big)|\widehat f(t)|^2\,\frac{dt}{2\pi}\\
 &\quad-2\Re\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
                   \int_\R f(x+\log n)\overline{f(x)}\,dx
\end{aligned}
\end{equation}
is strictly positive. All zeros of $\zeta(s)$ in the open
critical strip have real part $1/2$.
\end{theorem}

The prime term in \eqref{eq:main} is subtracted. Knowledge of
all the local intersection degrees therefore leaves a genuine
inequality to prove. Our argument uses the primitive degrees
twice. They determine the arithmetic measure against which we
test a zero. They also price the local divisibility conditions in
a comparison of tensors. The common normalization is essential
at the second step.

\subsection{The eñe product and the height of a tensor}

The two algebraic operations at the origin of the method are
direct sum and tensor product. For an endomorphism with
eigenvalues $\alpha_i$, record the list by
$F_\alpha(Z)=\prod_i(1-\alpha_i Z)$. With the convention of
SHTUKA~I, §2, the big Witt ring has ordinary multiplication
of series for addition, and the eñe product $\star$ for multiplication
\cite{Witt,PM,BPR}. Thus
\[
 F_{\alpha\sqcup\beta}=F_\alpha F_\beta,\qquad
 F_\alpha\star F_\beta=\prod_{i,j}(1-\alpha_i\beta_j Z),\qquad
 \g k F_\alpha=-[Z^k]\,\frac{ZF_\alpha'}{F_\alpha}
                       =\sum_i\alpha_i^k .
\]
For example the first ghost of the second expression is the
product of the two traces. In this paper the lists can also
record the costs of the summands in a tensor decomposition.
At positive width $w$, a list of logarithmic costs $u_i$ gives
the series $\prod_i(1-e^{u_i/w}Z)$. Its first ghost recovers
the total cost $w\log\sum_i e^{u_i/w}$ after taking the
logarithm and multiplying by $w$. Tensoring two lists adds
their costs by the same eñe identity.

This algebra organizes an optimization problem. It matters
whether one has a decomposition, an infimum over decompositions
or an evaluation additive on arbitrary tensor products.
SHTUKA~I, Theorem~15.6, bounds the total saving at the finite
primes for one geometric evaluation $\cH$. We recall the rules
in Section~\ref{sec:tensor}, and pass from regularized costs to
local evaluations by imposing additivity successively, beginning
with diagonals supported on every subset of sites. The result
is Theorem~\ref{in:adelic}. The height bound enters through
\eqref{eq:adelic}. The identities of Witt series by themselves
would leave the sum of the local savings uncontrolled.

There is an integral interpretation of that sum. For a nonzero
integer tensor $T$ at fixed sites write $T^n$ for its tensor power
and $\cont$ for the positive greatest common divisor of the entries.
With $b_p(T)$ the saving per unit price in \eqref{loc:rate},
Appendix~\ref{app:local} gives
\[
 \sum_p b_p(T)=\lim_{n\to\infty}\frac1n
       \log\sup_{\substack{Y\ {\rm integral}\\
         \cH(Y)\le n\cH(T)-\sqrt n}}\cont(T^n-Y).
\]
One congruence thus accounts for all primes, even when the primes
in the content vary with $n$. Proposition~\ref{loc:allprices}
and Corollary~\ref{loc:uniformghost} give simultaneous
approximations by integral lists.

\smallhead{Two uses of the framed graph}
Move the identity to the graph of a Witt series $F$. For the
power lift at $p$ its comparison is measured on the graph by
$R_p(F)=F(Z^p)/F(Z)^p$. At a test prime $p$ two logarithmic
degrees, $p$ and $p^2$, suffice for the correction
in \eqref{eq:Dphase}. A tag of order one then contributes
$(\log p)/p$ to the upper bound. The cost of adjoining a
linear observation is computed by an eñe quotient over bases
in Section~\ref{sec:upperchains}. At the digit prime $q$ we
need the whole tower of coefficients of degrees $q^j$.
The ghosts lose information on the special fibre. The first
coefficient where two series differ detects the next carry
in \eqref{eq:carryformula}. The two calculations appear together
in Section~\ref{sec:local}.

\smallhead{Sources and scope}
The comparison follows the arithmetic tensor method of OpenAI
\cite{OAI,ACH,ATG,Geom} and develops the author's treatments
\cite{LB,FS}. Parts of the proofs adapt material from \cite{FS}.
We give the arithmetic argument over $\Q$ using the tensor
foundations of SHTUKA~I. The links with SHTUKA~II include
the power complexes, the Witt centre and the interval forms.
References to the two earlier papers use the second edition.
The comparisons with topological Hochschild homology in
Section~\ref{sec:thh} and the smooth-base applications in
Appendix~\ref{sec:abs} lie outside the sign argument.

\subsection{From the modification to the real place}

At the identity the comparison complex becomes the weight $n$
de Rham complex of the power torus,
$D_n=[\Z\xrightarrow{n}\Z]$. The same complex occurs in
the cohomology of the band of the Witt centre and, for $n>0$,
in the integral Sen calculation of Bhatt and Lurie \cite{BL}.
Its first cohomology is the conormal group $M_n=\Z/n$
at the identity of $\mu_n$. The chosen frame supplies its
distinguished generator.

There is an Archimedean construction from these data. The
class of $d\log T$ determines the neighbours of every vertex
of $M_n$, independently of the choice of sign of the primitive
character. Let $\Delta_n$ be the resulting cycle Laplacian.
Theorems~\ref{th:cycle} and \ref{th:energy} and
Proposition~\ref{prop:diffusion} give
\begin{gather*}
 \tfrac12\log\det{}'\Delta_n=\log n,\qquad
 \tfrac12\log\det(\Delta_n|_{\rm prim})=\Lambda(n),\\
 \lim_{n\to\infty}\operatorname{Tr}
       \exp\big(-n^2 e^{2x}\Delta_n/(4\pi)\big)
      =\sum_{j\in\Z}e^{-\pi j^2e^{2x}}.
\end{gather*}
The scale $n^2$ is dictated by subdivision of the energy
and the factor $1/(4\pi)$ by reflection. The calculation
uses the real metric completion and the nearest-neighbour
energy. It gives a precise way of passing from the integral
character to the real place.

\subsection{The pointwise arithmetic test}

The operator $D(D+1)$ removes the two elementary terms of
the theta transformation law. With the normalization in
\eqref{eq:kernel} this gives a positive density $K$ whose
transform is $P(z)=2\xi(1+z)$ for the usual completed
Riemann function $\xi$. The arithmetic measure
$\nu=\sum_{n>1}n^{-1}\Lambda(n)\delta_{\log n}$ satisfies
\[
  \int_\R e^{-zt}\left(\int K(x-t)\,d\nu(x)-1\right)dt
            \equiv -P'(z)\pmod{P(z)}
               \qquad(-1<\Re z<0).
\]
The congruence is in holomorphic functions, including
multiplicities. It follows directly from the divisor identity
$\sum_{n\mid j}\Lambda(n)=\log j$. Thus the prime discrepancy
selects the very element that converts the perfect local
residue pairing into the trace of multiplication.

For a zero $\lambda$ of order $r$, division by
$(z-\lambda)^r$ can be performed on the kernel side by
a one-sided integral. The resulting complex variation is
bounded in modulus by a constant times $K$. Its real part,
with an arbitrary phase and sufficiently small amplitude,
therefore preserves positivity. The variation isolates one
oscillation of size $\exp(t\Re\lambda)$ in a prime sum,
with nonzero coefficient proportional to $r$. The entire
construction works on the finite cycle of order $m$ used
in the arithmetic comparison, with error $O(m^{-2})$.

If $\Re\lambda>-1/2$, the oscillation dominates the cost of
removing the higher prime powers. On each favourable interval
it gives an excess above $\log q$. One can choose a single set of
representatives for multiplication by $q^\Z$ that keeps this
excess simultaneously for all the dilations under consideration.
The key arithmetic assertion is Proposition~\ref{prop:exclusion}.
In abbreviated form it excludes
\[
  \inf_{u\in H_0}\sum_{up/X\in L^\circ}\frac{\log p}{p}
     \ \ge\ \log q+m^{-1+\eta},
   \qquad m\asymp_q X^{1/2-\delta},\qquad \eta=\delta/1000 .
\]
The sets $L^\circ,H_0$ and the quantifiers are specified in
Section~\ref{sec:bands}. Corollary~\ref{th:unitarity} applies the
exclusion directly to the chosen zero. We never need to choose
a zero with maximal real part. Reflection then gives the assertion
on the whole divisor. The linear explicit formula yields a sum of
squares, and a count of distinct ordinates gives strictness.

\smallhead{The two estimates on one tensor}
Fix $\cH$ and a reduction $\mathsf J$ at $q$ of one admissible
local evaluation. An integral array $T$ records the original
information. Its extension $T^+$ copies certain residues and
the \emph{exact} output integers to new sites. Although the
coefficients of $T^+$ lie in $\F_q$, distinct integer outputs
still give distinct basis vectors. If $n$ counts output
coordinates and $B_{\rm low}$ is the assigned cost of the
residue copies, the quantity to compare is
\[
      e(T)=\frac{\mathsf J(T^+)-\cH(T)-B_{\rm low}}{n}.
\]
An arithmetic surplus would force $\limsup e(T)\le0$ for every
admissible family. By assembling the successive digits we
construct one such family for which $e(T)$ tends to infinity.
Theorem~\ref{th:pair} states both estimates, and
Section~\ref{sec:end} checks their common parameters. A further
iteration gives an upper bound $\log q+O(1/m)$ for the infimum
above, even with a fixed number of suitably spaced intervals
of dilations (Theorem~\ref{th:boundedexcess}).

\subsection{Finite realizations and converses}

There is also a construction using rational equations at each
finite level. It gives a second way to see the effect of the
arithmetic estimate on the trace. The
inverse Laplacian $B_N^{\rm inv}$ of \eqref{eq:inversecycle}
is a normal matrix on the complex fibre of a finite divisor
modulo inversion. The argument rules out any persistent
difference between its trace norm and its trace. Replacing
it by its absolute value then costs $o(1)$ in trace norm.
Theorem~\ref{th:fredholm} gives a positive trace-class limit
$K^{(\infty)}$ of the ordered absolute values, with
\[
  \frac{\xi(1/2+w)}{\xi(1/2)}
      =\det(1+w^2K^{(\infty)}).
\]
Theorem~\ref{th:rate} gives a trace norm error of order at
most $\log\log N/\log N$. For the diagonal
matrix $\mathbf U_N$ of phases of all the polynomial roots,
Theorem~\ref{th:matrices} proves
\[
  \mathcal W(f)=\lim_{N\to\infty}
     \left\|N^{-1}\sum_j f(j/N)\mathbf U_N^j\right\|_{\rm HS}^2 .
\]
The polynomials come from return counts of a walk on a
cycle and its covering line. They have rational coefficients
and give finite flat divisors on $\mathbb P^1_{\Z}$ by
homogenization. This construction of the right side uses
no zeros of $\zeta$.

Proposition~\ref{pr:degrees} expresses the same determinant
by differences of finite intersection degrees of rational
sections. Theorem~\ref{th:gate} gives a test for the sign using
just one rational Hankel matrix at each level, computed directly
from the integer equations. Its order tends to infinity.
This criterion does not require the numerical evaluation of
any zeta zero.

Theorem~\ref{th:hankelindex} counts the negative directions
before imposing the sign condition. A second arithmetic
interpretation is given by Theorem~\ref{th:onegrid}.
With a prescribed sequence of finite grids for $q=2$, the
exponential rate of the maximal common excess recovers the
supremum of the real parts of the centred zeros. A supremum
suffices even if no zero attains it. At each finite stage the
corresponding comparison reduces to rational arithmetic.

\subsection{The norm and the interval spectrum}

Theorem~\ref{th:transport} expresses the sign through a
unitary convolution $V_h$ with forward multiplier
\[
      \frac{\xi(\tfrac12+w-h)}{\xi(\tfrac12+w+h)} .
\]
This is Suzuki's quotient \cite{Suzuki}. For a test supported
on $I=[u,v]$, we prove
\[
  \mathcal W(f)=\lim_{h\downarrow0}\frac{1}{2h}
                      \int_v^\infty|V_h f(x)|^2\,dx .
\]
The same quantity is the first variation of the loss of norm
on $I$. On that interval the formula for $V_h$ involves
only $n\le\exp(|I|)$. Its arithmetic coefficients at the
half-integers count generating tuples of $M_n$, up to
normalization. In the limit only the primitive degrees
survive. The two rational factors of the operator account
for the pole evaluations. The associated Hilbert space can
equally be described by evaluations on the reduced divisor,
as in Theorem~\ref{th:positive}. For the relation with
de Branges spaces see \cite{SuzukiHilbert}.

Theorem~\ref{th:coercive} strengthens strict positivity to a
quantitative estimate on bounded intervals. Two exponential
moments per cell suffice to approximate the entire interval
spectrum by the residual forms of \cite[\S49]{II}. In
Theorem~\ref{th:cell-spectrum} a shift of the form allows this
calculation even before its sign is known.
At high energy the constant in the counting law of
Theorem~\ref{th:weyl} comes from closed walks. The lengths
of their steps are logarithms of prime powers.

\smallhead{The scalar trace and multiplicity}
The trace on a primary local algebra weighs its scalar value
by the length $r$ of the algebra. If a separate coordinate
is kept for each occurrence of a point, the scalar evaluation
maps isometrically to the diagonal in these $r$ coordinates
when its squared norm has weight $r$. The orthogonal complement
has dimension $r-1$. Strict positivity of the scalar form thus
allows arbitrary lengths. This distinction is useful in passing
from the present paper to the trace formula of SHTUKA~V.

\subsection{Reading the argument}

The short route to the sign uses Sections~\ref{sec:thh}--\ref{sec:division},
the linear trace and the prime limit \eqref{eq:fixedscale} in
Section~\ref{sec:trace}, and the selection and direct deduction
in Section~\ref{sec:bands}. For the arithmetic input one can
then turn directly to Sections~\ref{sec:local}--\ref{sec:end}.
The interval consequences and the converses in
Sections~\ref{sec:transport}--\ref{sec:family} are independent
of that input in the sense that their proofs can be read with
the sign stated explicitly as a hypothesis wherever needed.
Theorem~\ref{th:equiv} gives equivalent formulations of the sign.
None of the converses is used in the arithmetic comparison.

The geometry is the cyclotomic model of SHTUKA~I. The power
maps, the arithmetic diagonal, the conormal directions and the
intersection degrees have specified integral presentations.
They realize several features of the arithmetic geometry envisaged
by Scholze \cite{SchS}. The argument uses a real metric on the
character lattice and explicit comparison maps. It requires no
identification of this model with a universal absolute base.
Section~\ref{sec:family} examines how the finite divisors compare
between levels. Appendix~\ref{sec:abs} treats the obstruction
to commuting Frobenius lifts on smooth bases.

\secmark{A rank-one shtuka and its primitive modifications}{The power maps and their modifications}\label{sec:thh}

For $n>1$ there are two useful degrees. In the kernel $\mu_n$
of the $n$th power map the conormal of the identity section has
order $n$, hence degree $\log n$.
If we first remove the images of all proper divisors, the order
is $\Phi_n(1)$ and the degree is $\Lambda(n)$. We carry out the
removal on a diagram of two-term complexes, retaining the transition
maps and the pairing. On a cycle of length $n$ it will amount to
keeping only the characters of exact order $n$.

The calculation on the power torus is elementary. We also identify
the diagram with the one from the Witt centre of SHTUKA~II.
The comparison with topological Hochschild homology gives a third
description of its individual terms. We use cohomological degrees.

\subsection{The ideal of the identity as a shtuka}\label{sec:powerline}

We use the relative convention of \cite{FS,I}. On a flat
integral scheme over $\Sp\Z$ with commuting dominant power maps
$\psi_s$, we require $\psi_1=1$, $\psi_s\psi_t=\psi_{st}$ and
$\psi_p$ to induce Frobenius on the fibre at $p$. In rank one
the framed shtuka data used here consist of a line $I$ with a
rational frame, marked Cartier divisors, and rational isomorphisms
$F_s:\psi_s^*I\dashrightarrow I$ satisfying
\[
 F_1=1,\qquad F_{st}=F_s\circ\psi_s^*F_t .
\]
They are isomorphisms off the marked divisors and their pullbacks.
For an integral injection, the divisor of the multiplier
records the modification. We retain the integral equations in our frames.

Take $A=\Z[U,U^{-1}]$, $\psi_s^*U=U^s$ and mark the identity
$e=V(U-1)$. The ideal $I=(U-1)$ has rational frame $1$. The
inclusions
\[
 F_s:\psi_s^*I=(U^s-1)\lhook\joinrel\longrightarrow I
\]
are integral. In the generator $U-1$ their multipliers satisfy
\begin{equation}\label{eq:shtukacocycle}
 [s]_U=\frac{U^s-1}{U-1},\qquad
 [st]_U=[s]_U[t]_{U^s},\qquad [p]_U=\Phi_p(U).
\end{equation}
This proves the cocycle and the support assertion. Completion
along $e$ gives the line of constant profile one in \cite[Theorem~3.1]{I},
with one modification at every prime. Indeed, writing $h=U-1$
gives $\psi_s^*h=h[s]_U$, and the conormal generator transforms
by $s$. This example has infinite prime support. Working on the
algebraic torus before completion retains the cyclotomic divisors
whose equations become units at the section.

The comparison defines a complex in degrees $0,1$,
\begin{equation}\label{eq:shtukanormal}
 D_n(U)=\bigl[A\xrightarrow{1\mapsto F_n}
        \operatorname{Hom}_A(\psi_n^*I,I)\bigr]
          \simeq [A\xrightarrow{[n]_U}A]\qquad(n>0).
\end{equation}
For $n=dk$ use the identity in degree zero and precomposition
by $\psi_d^*F_k$ in degree one. The cocycle gives a chain map
\begin{equation}\label{eq:shtukatransition}
 D_d(U)\longrightarrow D_n(U),\qquad (1,[k]_{U^d}),
\end{equation}
and these maps compose strictly. At $U=1$ the multiplier
$[n]_U$ becomes $n$. We next identify this specialization,
including the transition maps, with arithmetic differentials.

\subsection{The power maps before taking cohomology}

In the de Rham complex of $\mathbb G_m$ over $\mathbb Z$, take the
weight $n$ subcomplex
\[
 D_n=\bigl[\mathbb Z\,T^n\xrightarrow{d}
       \mathbb Z\,T^n\,d\log T\bigr]
     =\bigl[\mathbb Z\xrightarrow{n}\mathbb Z\bigr]
             \qquad(\text{degrees }0,1).
\]
For $d\mid n$ positive, pullback by $T\mapsto T^{n/d}$ gives
\begin{equation}\label{eq:thh-power}
   v_{d,n}:D_d\longrightarrow D_n,\qquad
                    (v^0_{d,n},v^1_{d,n})=(1,n/d).
\end{equation}
The maps compose strictly. Set $M_n=H^1(D_n)=\mathbb Z/n$.

For the comparison with the centre, let $\mathcal H$ have coordinate
algebra
\[
 \mathbb Z[x^a/a!:a\ge1][(1+x)^{-1}]\subset\mathbb Q(x),
 \qquad z=1+x,\qquad \Delta z=z\otimes z .
\]
This is the divided power group of the multiplicative formal group.
Use the neutral object of \cite[Theorem~10.1]{II} to write the
Witt centre as $\mathcal T=B\mathcal H$. Its conormal line
$\mathcal L$ has character $z$ in the pullback convention.
The map $[k]$ of the band given by $z\mapsto z^k$
is integral since $(z^k-1)/x$ is integral for $k\ge1$.

\begin{proposition}\label{prop:thh-sen}
For $n\ne0$, differentiation of group cochains gives a
quasi-isomorphism
\[
 R\Gamma(\mathcal T,\mathcal L^n)\longrightarrow D_n.
\]
It carries pullbacks by $[k]$ to \eqref{eq:thh-power} in positive
weights. In these weights there are also identifications
\[
 D_n\simeq \operatorname{gr}^n_{\mathrm M}
               \operatorname{THH}(\mathbb Z)[-2n],
 \qquad
 M_n\simeq\pi_{2n-1}\operatorname{THH}(\mathbb Z).
\]
\end{proposition}
\begin{proof}
Use the identity on degree zero, the derivative at $z=1$ in degree
one and zero in higher degrees. The differential on a vector $a$ is
$(z^n-1)a$, and the chain rule gives the asserted pullbacks.
By \cite[Theorem~13.1]{II}, the only possible nonzero cohomology
of this character is $H^1=\Z/|n|\Z$. The integral cocycle
\[
                        u_n=(z^n-1)/n
\]
is the boundary of $1/n$ for $\Z\subset\Q$. Its integrality
also follows by expanding in divided powers of $z-1$, since
$\binom{n}{j}j!/n$ is integral for $j>0$, and using $z^{-1}$
for negative powers. Its derivative is $1$. Thus the cochain map
induces an isomorphism with the indicated generator, including the
sign for negative $n$.

The last two identifications are the integral
Sen calculation of Bhatt and Lurie
\cite[Proposition~6.4.8, Example~6.4.17 and Remark~6.4.18]{BL}.
Indeed the conjugate filtration for $\mathbb Z$ is constant from
degree zero and the Sen operator vanishes, leaving the fibre of
multiplication by $n$ before the shift $[2n]$.
\end{proof}

The pullbacks change the weight. On the topological side we use
them on the desuspended graded pieces via the displayed comparison.
A degree-preserving Adams operation on the original spectrum would
have a different source and target. In positive weights the cochain
comparison also respects the ordinary cup product and wedge product
in the normalized bar model. A normalized one-cochain vanishes at
the identity, so differentiating its product with a vector gives
only the derivative of the cochain times the vector. Both products
of two one-cochains have zero image in the de Rham complex.

\subsection{The derived quotient over the power torus}\label{sec:thhpowerquot}

We identify the deformation in \eqref{eq:shtukanormal} with a
difference complex on $A[T,T^{-1}]$. Replace the logarithmic
derivative by the operator
\[
  \frac{\sigma_U-1}{U-1},\qquad \sigma_U F(T)=F(UT).
\]
On $T^n$ this has eigenvalue $[n]_U$. Pullback by the $k$th
power uses $F(T)\mapsto F(T^k)$ on functions and the sum
of the $k$ translates $F(U^aT^k)$, $0\le a<k$, on coefficients
of one-forms. Indeed the differences telescope. On weight $d$
the resulting map is exactly \eqref{eq:shtukatransition}.
Specializing at $U=1$ recovers \eqref{eq:thh-power}.

Let $n>1$ and let $S$ be a nonempty divisor-closed set of divisors
of $n$. Order it by divisibility and put
\[
 F_S=\prod_{\substack{d\in S\\d>1}}\Phi_d(U),\qquad
 G_{n,S}=[n]_U/F_S,\qquad
 \ell=\operatorname{lcm}_{d\in S}d,\qquad g=n/\ell .
\]

\begin{theorem}\label{th:thh-primitive}
There is an identification of arrows
\[
 \left(\underset{d\in S}{\mathbf L\operatorname{colim}}\,D_d(U)
                \longrightarrow D_n(U)\right)
 \simeq
 \left([A\xrightarrow{F_S} A]\xrightarrow{(1,G_{n,S})}
                             [A\xrightarrow{[n]_U} A]\right).
\]
The cofiber is $[A\xrightarrow{G_{n,S}} A]$. At $U=1$ these
three complexes become $D_\ell,D_n,D_g$, respectively.
In degree one the last group is the quotient
\begin{equation}\label{eq:thh-quotient}
                  M_n\Big/\sum_{d\in S}M_n[d]\ \simeq\ \mathbb Z/g .
\end{equation}
For $S$ the set of all proper divisors the cofiber has equation $\Phi_n(U)$.
The order of its group at $1$ is $b_n=\Phi_n(1)$ and the
logarithmic order is $\Lambda(n)$.
\end{theorem}
\begin{proof}
Use the maps $(1,F_S/[d]_U)$ to the proposed colimit. Check them
locally at a maximal ideal. The residue field has characteristic
$p>0$ and the image of $U$ has finite order $u$ prime to $p$, since
$A$ is of finite type over $\mathbb Z$. Write $\phi$ for Euler's function.
The only cyclotomic factors
vanishing there have index $up^a$, $a\ge0$. Indeed the reduction
of $\Phi_{vp^a}$ for $p\nmid v$ is $\Phi_v^{\phi(p^a)}$ by the
cyclotomic factorization, and $\Phi_v$ has roots of exact order $v$
in characteristic $p$.

Discard indices $d$ with $u\nmid d$. Their complexes vanish
locally, and the remaining indices form an upward closed set,
so this is extension by zero from the remaining diagram. If there
are no remaining indices both sides vanish. Otherwise retract
them by $d\mapsto up^{v_p(d)}$. The natural maps from this
retraction to the identity are quasi-isomorphisms since the
quotients of the two quantum integers are units locally.
Consequently the inclusion of the resulting chain and the
retraction induce mutually inverse maps on derived colimits.
At the largest member $d_*$ of the chain, every nonunit factor
of $F_S$ occurs in $[d_*]_U$. Hence $F_S/[d_*]_U$ is a unit.
This proves the asserted identification of arrows.

The map on degree-one groups is the injection from $A/(F_S)$
to $A/([n]_U)$ given by multiplication by $G_{n,S}$. Its cokernel
is $A/(G_{n,S})$, which proves the cofiber assertion. Derived
specialization commutes with the colimit and cofiber. From
$[d]_1=d$ and cyclotomic factorization one obtains by induction
$b_j=p$ for $j=p^r$, $r>0$, and $b_j=1$ otherwise for $j>1$.
Thus $F_S(1)=\ell$ by divisor closure. The image of $M_d$ in
$M_n$ is exactly its subgroup killed by $d$, giving
\eqref{eq:thh-quotient}. Removing all proper divisors leaves
just the factor $\Phi_n(U)$.
\end{proof}

\smallhead{Two normalizations of one intersection}
Write $P_r=V(\Phi_r(U))$ for the primitive modification at
$r>1$, and $Y_m=\psi_m^*e=V(U^m-1)$ for $m\ge1$. For example
$P_{p^j}=\psi_{p^{j-1}}^*P_p$ is the last modification in the
$p$-power tower. The cocycle places $\psi_m^*P_r$ in the
modification from level $m$ to level $mr$. It meets $Y_m$
properly. Put
\[
 L(m,r)=\log\# A/(U^m-1,\Phi_r(U^m)),\qquad a_r=L(1,r).
\]
On $Y_m$ the second equation is the integer $\Phi_r(1)$.
As $A/(U^m-1)$ is free of rank $m$ over $\Z$, the intersection
has degree $m\log\Phi_r(1)=m\Lambda(r)$. Dividing by the
degree of the later power map, or by the geometric mean of the
two degrees, gives respectively
\begin{equation}\label{eq:shtukaweights}
 \frac{L(m,r)}{mr}=\frac{a_r}{r}=\frac{\Lambda(r)}r,
 \qquad
 \frac{L(m,r)}{\sqrt{m\cdot mr}}=\frac{a_r}{\sqrt r}
     =\frac{\Lambda(r)}{\sqrt r}.
\end{equation}
Both are independent of $m$. The first enters the arithmetic
measure of Section~\ref{sec:heat}, the second the Hermitian
trace in Proposition~\ref{prop:trace} with the normalization of
\cite[(48.1)--(48.4)]{II}. For instance $a_4=\log 2$ gives the
weights $(\log 2)/4$ and $(\log 2)/2$. At $12$ the conormal still
has order $12$ but both primitive weights vanish.

The normalized degree $a_r$ agrees with the power intersection
on the cyclotomic cover in \cite[Theorem~19.1]{I}. On that cover
the conormal in the $d\log T$ coordinate is the fractional module
of \cite[Theorem~19.2]{I}. Here the comparison takes place on a
single torus, and the degree is computed before passing to the cover.

\smallhead{Truncated conductors}
Taking $S=\{d\mid n:d<n,\ d\le N\}$ gives
$g=g_{N,n}=\gcd_{d\in S}(n/d)$. To interpret $g$ directly, take
the integral ghost order in $\mathbb Z^n$ with additive basis
$V_d(i)=d\,\mathbf{1}_{d\mid i}$ for $1\le d\le n$. Project onto
$n$ and the indices $i\mid n$ with $n/i\notin S$. The latter set
is divisor-closed. Vanishing on it forces the corresponding
basis coefficients to be zero by triangularity. The possible
values on the last branch form exactly $(g)$. Thus the cofiber
at $U=1$ gives the quotient by the conductor at every truncation,
as in \cite[Theorem~44.1]{II}. Section~\ref{sec:cycle} identifies
the same $g_{N,n}$ by a determinant.

For all proper divisors, specialize the cofiber at $1$ and shift
by one. In degrees $-1,0$ we obtain
\[
       [\,\mathbb Z\xrightarrow{b_n}\mathbb Z\,]
       \simeq \mathbb Z\otimes^{\mathbf L}_{A}\bigl(A/\Phi_n(U)\bigr),
       \qquad U\longmapsto 1 .
\]
Here the shifted free presentation is oriented to give the positive
differential.

\subsection{Comparison with the Witt graph}

Here are the identifications needed for the Witt presentation.
Write $\mathbb W$ for the big Witt scheme,
$G=\mathbb W^\times$ and $\mathcal X=[\mathbb W/G]$ for
multiplication. In coordinates $d_a$ use the ghosts and divided
ghosts
\[
  w_n(d)=\sum_{a\mid n}a d_a^{\,n/a},\qquad
  c_n(d)=(w_n(d)-w_1(d)^n)/b_n\quad(n>1).
\]
The latter are integral since $b_n$ divides each $a>1$ dividing
$n$. The centre has $w_1=0$ and all $c_n$ invertible. This
condition is invariant, since for multiplication by $v\in G$
one has $c_n(dv)=c_n(d)w_n(v)+w_1(d)^n c_n(v)$.
The identity holds integrally by calculation on the universal
torsion-free polynomial ring.

The quotient of this locus by $G$ is the centre
$i:\mathcal T\to\mathcal X$ of \cite[Theorem~10.1]{II}. To see
which character occurs, work over $\Z_{(p)}$. The typical block
with ghosts $w_{p^j}$ has the form $V(v)$ with $v$ a unit.
The other blocks are units. The identity
$V(v)w=V(vF(w))$ reduces the stabilizer in the first block
to the kernel of Frobenius on the typical units. This is the
divided power group $\mathcal H$ above. The first ghost on this
kernel is $z$, and the equation $w_1=0$ gives the line
$\mathcal L$.

For the graph of $i$, transitivity identifies the relative
cotangent complex over $\mathcal T\times\mathcal X$ with
$i^*L_{\mathcal X/\mathbb Z}[1]$. In the positive orientation
of \cite[Theorem~24.1]{II} its $n$th summand is the restriction
of $C_n=[\mathcal E_n\xrightarrow{w_n}\mathcal O]$ in degrees
$-1,0$, where the pullback multiplier of $\mathcal E_n$ is
$w_n(v)$. The factors of $n$ in the ordinary ghost differentials
have already been removed. Indeed the integral forms
\[
     \frac{dw_n}{n}=\sum_{a\mid n}d_a^{\,n/a-1}\,\mathrm d d_a
\]
are a triangular basis with diagonal one. Differentiating the ghost
multiplication law at the unit gives the stated orbit differential.

For $n>1$ divide the local frame of $i^*\mathcal E_n$ by $c_n$.
The transformation law above makes this a global frame. The
differential becomes $b_n$, so $i^*C_n$ is the pullback to
$\mathcal T$ of the specialized primitive cofiber shifted by one.
For $n=p^a$ the frame on the special fibre is $c_n^{-1}t^n$,
where $t$ is the conormal generator. Its image in $(p)/(p^2)$
is $[p]$, as in \cite[Proposition~25.1 and (25.1)]{II}.
Lifting the differential and dividing by $p$ therefore gives
Bockstein $1$ in this frame.

The power torus itself can be recovered from $G$, the stabilizer
of the zero vector. Take the largest flat closed subgroup on
which $F_k$ acts by the $k$th power for every $k$. Rationally
the ghost equations are $w_{kj}=w_j^k$, so this is a single
torus. Its schematic closure
is the Teichm\"uller subgroup, cut out by $d_a=0$ for $a>1$.
Indeed this is flat and has that generic fibre. Any flat closed
subgroup satisfying the equations lies in it by torsion-freeness.
The primitive character is $w_1$.

\subsection{Opposite weights and primitive quotients}

We fix the signs of \cite[(42.2)--(42.3)]{II}. The cup product
in opposite nonzero weights, followed by the residue, gives the
linking form
\begin{equation}\label{eq:thh-link}
     M_n\times M_{-n}\longrightarrow\mathbb Q/\mathbb Z,\qquad
                   (a,b)\longmapsto ab/n\bmod\mathbb Z.
\end{equation}
Indeed, for the trivial character take the inverse boundary from
degree two to degree one with coefficients in $\mathbb Q/\mathbb Z$
and then differentiate at the identity. The boundary is invertible
since rational invariants are exact. A rational primitive for
$u_n\smile u_{-n}$ with trivial coefficients is $u_{-n}/n$,
whose derivative is $1/n$. Equivalently take a rational primitive
of $a T^n\,d\log T$, multiply by $b T^{-n}\,d\log T$ and take
the residue at zero modulo $\mathbb Z$.

In \eqref{eq:thh-quotient} the annihilator of the subgroup removed
from $M_n$ is $\ell M_{-n}$. Thus the quotient and this subgroup
pair by $(a,\ell b)\mapsto ab/g$. For $n=p^r$ and the primitive
quotient the subgroup corresponds, in positive weight after
exchanging the two roles, to the Bockstein of the special-fibre
frame. The class of this boundary is $(z^n-1)/p=p^{r-1}u_n$.
In particular the primitive group is a quotient with a dual
subgroup. For $r>1$ the corresponding extension is nonsplit.

\subsection{One residue for both finite pairings}

Let $f,g$ be monic integral polynomials with constant terms
$\pm1$, simple roots and no common root in characteristic zero.
Set $R_f=A/(f)$ and $C_{f,g}=A/(f,g)$. Define a pairing on
$C_{f,g}$ with values in $\mathbb Q/\mathbb Z$ by
\begin{equation}\label{eq:thh-res}
 \lambda_{f,g}(a,b)=
   \sum_{f(\alpha)=0}
      \frac{a(\alpha)b(\alpha)}
           {\alpha f'(\alpha)g(\alpha)}
                        \pmod{\mathbb Z}.
\end{equation}
This sums the residues at $f$ of $ab\,d\log U/(fg)$.

\begin{lemma}\label{lem:thh-res}
The pairing is well defined and perfect.
One has $\lambda_{g,f}=-\lambda_{f,g}$ under the natural
identification of the quotients. The pullback $U\mapsto U^k$
for $k\ge1$ preserves the pairing upon substituting this power
in both polynomials and both arguments.
\end{lemma}
\begin{proof}
The trace dual of $R_f$ is $f'(U)^{-1}R_f$. Indeed, by
Lagrange interpolation, the trace of $a(U)/f'(U)$
is the leading coordinate of $a$ modulo $f$, and the product
pairing so obtained on the power basis is unimodular by its unit
antidiagonal. Since $U$ is a unit, division by $Uf'(U)$
gives the same dual. Thus \eqref{eq:thh-res} descends to
$R_f/gR_f$ and has zero radical. The residues at zero and
infinity are integral by expansion of the denominator, so the
residue theorem gives the sign. Above a root $\alpha$ of $f$
there are $k$ roots with $U^k=\alpha$. Each contributes $1/k$
of the old term by the chain rule. In fact the adjoint
of pullback is the integral map $U^j\mapsto U^{j/k}$ for
$k\mid j$ and zero otherwise. This follows by averaging over
the $k$ roots. It descends to the quotient by linearity over
the pulled-back Laurent ring.
\end{proof}

For $f=U-1$, $g=[n]_U$ this is exactly \eqref{eq:thh-link}.
For $f=U-1$, $g=\Phi_n(U)$ it gives the primitive quotient
pairing. We compare it with integral Tate duality at every
primitive divisor. For $m\mid N$ put $B_m=\mathbb Z[\alpha]$,
$\alpha=\zeta_m$, and regard it as a lattice on $\mu_N$ via
multiplication by $\alpha$. For a pair of such lattices $R,S$ put
\[
 V=\operatorname{Hom}_{\mathbb Z}(R,S),\qquad
 \sigma v=g_S v g_R^{-1},\qquad
 D=\sigma-1,\qquad E=1+\sigma+\cdots+\sigma^{N-1},
\]
where $g_R,g_S$ are the respective multiplications. Write
$U_N^0(R,S)=\ker D/EV$ and $U_N^1(R,S)=\ker E/DV$.
The trace pairs $V$ with the reverse Hom space by
$\langle v,w\rangle=\operatorname{tr}(wv)$. In degree zero
the pairing on classes is $\langle v,w\rangle/N$ modulo
$\mathbb Z$. In degree one it is $\langle v',w\rangle$ modulo
$\mathbb Z$ where $Dv'=v$ over $\mathbb Q$. These are the even
and odd pairings of \cite[Theorem~43.1]{II}. In particular
interchanging the lattices reverses the sign in odd degree.

\begin{proposition}\label{prop:thh-pairings}
Let $R=B_m$ and $f=\Phi_m$.
\begin{enumerate}
\item The even pairing on $U_N^0(R,R)$ equals
$\lambda_{f,(U^N-1)/f}$. It is the pairing \eqref{eq:thh-link}
in weights $N,-N$ tensored with the trace form of $R$, modulo
the radical. In $R/NR$ the radical is
\[
       (N/f'(\alpha))R/NR \simeq R/f'(\alpha)R
                      \simeq \Omega^1_{R/\mathbb Z}.
\]
\item For distinct divisors $m,h$ of $N$, identify the two
odd groups $U_N^1(B_m,B_h)$ and $U_N^1(B_h,B_m)$ with
$C_{f,\Phi_h}$ using the logarithmic trace generators below.
Their pairing is $-\lambda_{f,\Phi_h}$. When $h=mj$ with
$j>1$, it is thus the primitive quotient pairing of weight $j$
tensored with the evaluation of $R$ against its dual, with a
specified choice of reverse frame.
\end{enumerate}
\end{proposition}
\begin{proof}
In the first case let $g=(U^N-1)/f$. Differentiation gives
$\alpha f'(\alpha)g(\alpha)=N$. Invariant endomorphisms are
multiplications by $R$, and their trace pairing divided by $N$
has precisely the stated radical in $R/NR$. The operator $E/N$
is the orthogonal projection onto rational invariants under the
matrix trace. The lattice of invariant endomorphisms is saturated,
so every integral functional on it extends to the endomorphism
lattice. The latter is self-dual. Projecting shows that the image
under $E/N$ is the full dual of the invariant lattice. Thus the
norm image is $(N/f'(\alpha))R=g(\alpha)R$, and the pairing on
the quotient agrees with \eqref{eq:thh-res}. The remaining
identifications follow by multiplying by $N/f'(\alpha)$ and
using the differential presentation with generator $d\alpha$.

In the second case write $S=B_h$, $\beta=\zeta_h$ and $g=\Phi_h$.
The rational supports are disjoint, so $E=0$ on $V$. Identify
$V=S\otimes R^\vee$ with $R\otimes S$ by using
$1/(\alpha f'(\alpha))$ as trace generator for $R^\vee$.
Use $1/(\beta g'(\beta))$ on the reverse Hom. Then $\sigma$
is multiplication by $\beta/\alpha$ on $V$ and by $\alpha/\beta$
on its dual. Thus both quotients are obtained by setting
$\alpha=\beta$, giving $C_{f,g}$. Choose representatives
$a,b$ depending only on $\alpha$. Solving $Dv'=v$ multiplies the
first representative by $\alpha/(\beta-\alpha)$. Composing
rank-one maps now gives the value
\[
  \sum_{f(\alpha)=g(\beta)=0}
     \frac{a(\alpha)b(\alpha)}
          {(\beta-\alpha)\beta f'(\alpha)g'(\beta)} .
\]
Partial fractions give
\[
 \sum_{g(\beta)=0}\frac{1}{\beta(\beta-\alpha)g'(\beta)}
       =\frac{1}{\alpha g(0)}-\frac{1}{\alpha g(\alpha)}.
\]
The first term contributes an integer by trace duality, proving
the sign in the assertion.

If $h=mj$, then $g(\alpha)=\epsilon b_j$ with
$\epsilon\in R^\times$. Indeed by the root calculation in
Theorem~\ref{th:thh-primitive} a common root modulo $p$ requires
$j=p^a$. In that case with $m=p^c u$, $p\nmid u$, one has
\[
 \Phi_{mj}(U)=\frac{\Phi_u(U^{p^{c+a}})}
                      {\Phi_u(U^{p^{c+a-1}})} .
\]
Evaluating by derivatives at $\alpha$ gives $p$ times a unit
at every prime over $p$, since $\Phi_u$ is separable modulo
$p$. Thus $C_{f,g}=R/b_j R$. Sending a reverse class $b$ to
the functional of trace multiplier
$-b/(\epsilon\alpha f'(\alpha))$ identifies the pairing with
evaluation divided by $b_j$ modulo $\mathbb Z$.
\end{proof}

The derivative has a second role. If $g(\alpha)=\epsilon b_j$
as above, then
\begin{equation}\label{eq:thh-jacobian}
 \lambda_{f,g}\bigl(\epsilon\alpha f'(\alpha)a,b\bigr)
       =\frac{\operatorname{Tr}_{R_{\mathbb Q}/\mathbb Q}(ab)}{b_j}
                                       \pmod{\mathbb Z}.
\end{equation}
Thus differentiation of the equation with respect to $\log U$
converts the perfect residue pairing into the trace
of multiplication on $R/b_j R$. For $b_j=p$ and $m=p^c u$ with
$p\nmid u$, this trace is $\phi(p^c)$ times the trace on the
reduction $\mathbb F_p[U]/\Phi_u$. Indeed the filtration by powers
of $\Phi_u$ has $\phi(p^c)$ such quotients. In particular for
$c\ge2$ the trace vanishes identically while the residue pairing
remains perfect.

In particular the arithmetic weights, with
$r_m=\operatorname{rank}_{\mathbb Z}B_m$, are
\[
\begin{aligned}
 \log |M_n|&=\log n,\\
 r_m^{-1}\log|U_N^1(B_m,B_{mj})|&=\log b_j=\Lambda(j),\\
 r_m^{-1}\log|U_m^0(B_m,B_m)|
       &=\log m-r_m^{-1}\log|\Omega^1_{B_m/\mathbb Z}|.
\end{aligned}
\]
The last term in the even formula is the ramification defect.
In \cite[Theorem~46.1]{II} the same correction is obtained
from the discriminant, computed using two infinitesimal levels
at each ramified prime.
Here the radical exhibits the module responsible for it. The
primitive weight $\Lambda(j)$ in odd degree records the length
of a finite group. The sign of a Hermitian correlation of test
functions requires a further argument.

\secmark{Conormals, cycle graphs and the real place}{Cycle graphs}\label{sec:cycle}

The finite residue groups determine a system of cyclic graphs.
We give both the integral presentation and the real scaling
limit. They use the same Laplacian.

\subsection{The torsion tower}

Let $\mu_n=\Sp R_n$ be the kernel of the $n$th power on the
power torus, with
$R_n=\Z[T,T^{-1}]/(T^n-1)$ and identity $e_n$.
For $d\mid n$ use the transition $[n/d]:\mu_n\to\mu_d$.

\begin{proposition}\label{prop:conormal}
In the orientation with positive differential there are
compatible identifications
\begin{align}
  e_n^* L_{\mu_n/\Z}&\simeq D_n[1],&
  e_n^*\Omega^1_{\mu_n/\Z}&\simeq M_n, \label{eq:mulcot}\\
  e^* L_{\mu_{\rm lim}/\Z}&\simeq\Q/\Z,&
  \mu_{\rm lim}&=\varprojlim_n\mu_n .
\end{align}
The last group is in degree zero and $e$ denotes the identity
of the limit. The limit of the dual finite groups under the
residue adjoints is $\widehat\Z$.
\end{proposition}
\begin{proof}
The equation $T^n-1$ and the frame $d\log T$ give at $1$
the complex $[\Z\xrightarrow{n}\Z]$ in degrees $-1,0$.
Under $T\mapsto T^{n/d}$ the relation at level $d$ pulls
back to the relation at $n$ and the differential acquires
the multiplier $n/d$. These are the maps of
\eqref{eq:thh-power}. Cotangents commute with the filtered
colimit of coordinate rings. The groups $M_n$ map to $\Q/\Z$
by $a\mapsto a/n$, and exhaust it. The adjoints under
\eqref{eq:thh-link} are the reduction maps.
\end{proof}

Identify $U$ with $T$ in the power torus of
Section~\ref{sec:powerline}. The cokernel of the comparison
is the augmentation ideal $I_n$ of $R_n$,
\[
 \operatorname{coker}F_n=(T-1)A/(T^n-1)A=I_n .
\]
In the frame $T-1$ this is $A/([n]_T)$. Specializing the
cokernel at the identity gives $I_n/(T-1)I_n=I_n/I_n^2$.
This is how the same modification that gives the arithmetic
degree determines the group of the graph.

On $R_n$ put
$S_n=T$ acting by multiplication. In the basis $1,T,\ldots,T^{n-1}$
it is a cyclic shift. Give this basis the Euclidean metric
and put
\[
  \Delta_n=(1-S_n)^*(1-S_n)=2-S_n-S_n^{-1}.
\]
Thus $\Delta_n$ is the Laplacian of the cycle with its two
oriented neighbours. At $n=2$ this counts both edges.

For any nonempty divisor-closed set $S$ of divisors of $n>1$
write $E_{n,S}$ for the sum in $R_n\otimes\C$ of the character
spaces of orders outside $S$. We keep $F_S,G_{n,S},\ell,g$ from
Theorem~\ref{th:thh-primitive}, now in the variable $T$. Let
$\Delta_n^+$ denote the inverse on the nonconstant subspace,
extended by zero on the constants.

\begin{theorem}[Truncated conductors and the cycle]\label{th:cycle}
The finite group $M_n$ is the critical group
$I_n/\Delta_n R_n$ of this graph. Its pairing
\eqref{eq:thh-link} is the negative of the inverse
Laplacian pairing in the generators $T-1$ on both copies.
The reduced determinant and the determinant on the exact
order $n$ characters satisfy, for $n>1$,
\begin{equation}\label{eq:two-det}
 \frac12\log\det{}'\Delta_n=\log n,\qquad
 \frac12\log\det(\Delta_n|_{\rm prim})=\Lambda(n).
\end{equation}
The prime on the determinant omits the constant eigenvector.
More generally, with the empty determinant equal to one,
\[
 \frac12\log\det(\Delta_n|_{E_{n,S}})=\log G_{n,S}(1)=\log g,
 \qquad
 R_n/(G_{n,S},T-1)=\Z/g .
\]
The dual of this quotient in the critical group is generated by
$(T-1)F_S(T)$, a vector supported on $E_{n,S}$. For $a,b\in\Z$
one has
\[
 -\big\langle \Delta_n^+ a(T-1),b(T-1)F_S(T)\big\rangle
                \equiv ab/g\pmod{\Z}.
\]
\end{theorem}
\begin{proof}
Since $\Delta_n R_n=(T-1)^2R_n$, the critical group is
$I_n/I_n^2$. The map
$\sum a_j T^j\mapsto\sum j a_j\bmod n$ identifies it with
$\Z/n$ and sends $T-1$ to $1$. This is precisely
\eqref{eq:mulcot}. The pairing on $I_n$ is given by inverting
$\Delta_n$ on the orthogonal complement of the constants,
then reducing the value modulo $\Z$. It factors through the
critical group. On the generator $T-1$ it takes the value
$(n-1)/n$, since each nonconstant unit Fourier vector
contributes $1/n$ after division by the eigenvalue.
The negative is $1/n$ modulo $\Z$.

The Fourier vectors have coefficients
$n^{-1/2}\exp(2\pi i jk/n)$, given by exponentiating
\eqref{eq:thh-link}. A root $\alpha$ of $T^n-1$ contributes
eigenvalue $|1-\alpha|^2$. The roots whose orders are outside $S$
are precisely those of $G_{n,S}$. Multiplying the eigenvalues
gives $G_{n,S}(1)^2=g^2$, which also proves \eqref{eq:two-det}
by taking $S=\{1\}$ or all proper divisors. Integrally, the
cokernel of $1-T$ on $\Z[T]/G_{n,S}$ is $\Z/g$. The map from
the critical group divides an augmentation element by $T-1$
before setting $T=1$ modulo $g$. A change of lift adds a multiple
of $[n]_T$, which vanishes in this quotient. The kernel consists
of the multiples of $g$ in $\Z/n$, exactly the subgroup removed
in \eqref{eq:thh-quotient}.

The vector $(T-1)F_S(T)$ vanishes on all modes of order in $S$,
and its class in $\Z/n$ is $F_S(1)=\ell$. It therefore generates
the annihilator of that kernel. To check the sign directly,
the inverse Laplacian cancels the two factors from $T-1$ on
every nonconstant mode. Before negation the pairing is
\[
  \frac{ab}{n}\sum_{\substack{\alpha^n=1\\\alpha\ne1}}F_S(\alpha)
   =\frac{ab}{n}\big(n-\ell\big).
\]
Here $\deg F_S<n$ and $F_S(0)=1$. This computation uses Fourier
coordinates over $\C$ and the indicated vector in the integral
lattice. It requires no integral splitting into character spaces.
\end{proof}

\smallhead{The successive drops}
Set $S_N=\{d\mid n:d<n,\ d\le N\}$ and
$\mathfrak f_{N,n}=(g_{N,n})$ as in \cite[(44.4)]{II}.
Half the logarithm of the determinant at $S_N$ is the eigenvalue
$\log g_{N,n}$ of the truncated operator of
\cite[Theorem~46.3]{II}. For $N>1$ its decrease from the
preceding level is
\[
 \frac12\log\frac{\det(\Delta_n|_{E_{n,S_{N-1}}})}
                      {\det(\Delta_n|_{E_{n,S_N}})}
 =\log|\mathfrak f_{N,n}/\mathfrak f_{N-1,n}|
 =\begin{cases}
     \Lambda(N)& N\mid n,\ N<n,\\
     0&\text{otherwise}.
   \end{cases}
\]
Indeed exactly the modes of order $N$ are removed when $N$ is
a proper divisor. This realizes the jumps of \cite[(44.5)]{II}
on one fixed cycle.

For $n=12$ and $N=1,2,3,4$ the respective generators are
$12,6,2,1$, and the determinants are $144,36,4,1$. Removing
the order-six modes makes no further change to the determinant,
although the space gets smaller. At length nine the reduced
determinant is $81$ and the primitive determinant is $9$.
The primitive quotient $\Z/3$ of $\Z/9$ pairs with the subgroup
$3\Z/9$.

\subsection{The metric and energy supplied by the tower}

The groups $M_n$ have more structure than abstract cyclic
groups. The chosen character of the power torus determines
the class of $d\log T$, hence $1\in M_n$. The only other
primitive character gives $-1$. Use either choice to put
edges between $j$ and $j+1$. We now recover the topology
of the real circle and its energy form from this data.

\begin{theorem}\label{th:energy}
Give each cycle circumference one. Its path metric is
compatible with the maps $M_d\to M_n$. The completion of the
metric direct limit is the circle group of circumference one.
Among positive translation-invariant nearest-neighbour
energies, the requirement that the trace from a finer cycle
to a coarser one be its energy determines, up to a common
factor, precisely
\begin{equation}\label{eq:dirichlet}
   \mathcal E_n(f)= n\sum_{j\bmod n}|f(j+1)-f(j)|^2 .
\end{equation}
Here trace means minimization among extensions. On the
completed circle the supremum of these energies on restrictions
of a continuous function is finite exactly on $H^1$, and is
equal there to $\int_0^1|f'(x)|^2\,dx$.
\end{theorem}

\begin{proof}
The graph distance divided by $n$ takes the value
$\min_{k\in\Z}|(i-j)/n+k|$. Between vertices at level $d$
every old edge has been subdivided into $n/d$ edges.
Thus the maps are isometries, and the map $j\mapsto j/n$
identifies the union with the rational angles in $\R/\Z$
with their ordinary metric. This proves the completion
assertion. The pushforwards of the counting probabilities
converge to Haar probability by Riemann sums.

For an edge at level $d$ with prescribed difference $v$,
the minimum of the finer sum of squared differences is
$|v|^2/(n/d)$ by Cauchy--Schwarz. Equality means affine
interpolation on the subdivided edge. Thus if $c_n$ is the
edge conductance then $c_d=c_n d/n$ for $d>1$. Common
multiples make $c_n/n$ independent of $n>1$. Taking that
constant equal to one gives \eqref{eq:dirichlet}.

For the last assertion pass through a cofinal chain, say
$n=k!$. The affine interpolants converge uniformly. Their
integrated squared derivatives are exactly the energies,
which increase along the chain by the trace identity.
A bounded supremum gives an $L^2$ weak limit of a subsequence
of the derivatives, necessarily the weak derivative of the
uniform limit. Conversely for $f\in H^1$, these derivatives
are the cell averages of $f'$ and converge in $L^2$ by
approximation by continuous functions. This proves equality.
\end{proof}

On the counting probability space the positive operator of
\eqref{eq:dirichlet} is $n^2\Delta_n$. On the circle the
corresponding operator is the periodic $-\partial_x^2$.
The character at the oriented generator gives the Fourier
coordinates, with opposite choice acting by inversion.
Thus a unit of length fixes the metric and energy on the
entire tower. One can equivalently specify the unit by
declaring the primitive loop to have length one. Arbitrary
automorphisms of the bare torsion group need not preserve
these edges. Here the generator comes from the integral
character lattice, before passage to torsion.

\subsection{The self-dual time scale}

\begin{proposition}\label{prop:diffusion}
For $\kappa>0$ the limit
\[
 Z_\kappa(x)=\lim_{n\to\infty}
      \operatorname{Tr}\exp(-\kappa e^{2x}n^2\Delta_n)
    =\sum_{j\in\Z}\exp(-4\pi^2\kappa e^{2x}j^2)
\]
holds with all derivatives, locally uniformly in $x$.
There is exactly one $\kappa$ for which
$Z_\kappa(x)=e^{-x}Z_\kappa(-x)$. It is $1/(4\pi)$.
\end{proposition}
\begin{proof}
Choose the representatives $-n/2<j\le n/2$. For them
\[
  16j^2\le4n^2\sin^2(\pi j/n)\le4\pi^2j^2 .
\]
This gives a summable Gaussian majorant on compact
$x$-intervals, also after any fixed number of derivatives.
The limit follows termwise. At $+\infty$ the trace tends
to one, whereas at $-\infty$ the limit of $e^x Z_\kappa(x)$
is $\int_\R e^{-4\pi^2\kappa u^2}du=(4\pi\kappa)^{-1/2}$
by Riemann sums. This forces the constant. Poisson summation
gives the reflection identity at that constant.
\end{proof}

The scaling limit of cycle Laplacians is classical
\cite{CJK,FK}. Here its input is the group paired by the
opposite Sen weights. Formula~\eqref{eq:two-det} gives the
finite term of the trace formula from the same operators.
The character at the oriented conormal generator is fixed
up to inversion, which leaves $\Delta_n$ unchanged.

\secmark{A positive kernel from the integral lattice}{The heat kernel}\label{sec:heat}

Write $H v_n=(\log n)v_n$ on the Hilbert space with one
orthonormal vector for each positive weight $n$. The exponential
of $H$ records the index, whereas the primitive quotient records
$\Lambda(n)$. Both enter the following calculation.

\subsection{Heat trace and dual lattice}

The character lattice of the power torus is free of rank one.
Give the circle Haar mass one. Its characters then have the form
$x\mapsto e^{2\pi i n x}$ in a primitive coordinate on $\R/\Z$.
Use the self-dual Gaussian for this Fourier convention. The
nonzero characters, identified in pairs under inversion, give
\begin{equation}\label{eq:theta}
 \vartheta(x)=\operatorname{Tr}\exp(-\pi e^{2x} e^{2H})
       =\sum_{n\ge1}\exp(-\pi n^2e^{2x}).
\end{equation}
The coordinate can equally well be replaced by its inverse.
Poisson summation on the lattice and its dual gives
\[
 1+2\vartheta(x)=e^{-x}\big(1+2\vartheta(-x)\big).
\]
To remove the two elementary terms use $D=d/dx$. The monic
operator of least order with constant coefficients killing
both $1$ and $e^{-x}$ is $D(D+1)$. Put
\begin{equation}\label{eq:kernel}
  K(x)=2e^xD(D+1)\vartheta(x),\qquad
  P(z)=\int_\R K(x)e^{zx}\,dx .
\end{equation}
We use two variables throughout. The variable $z$ is normalized
for the arithmetic weights $\Lambda(n)/n$. The centred variable
$w=z+\tfrac12$ is normalized for the Hermitian pairing.

\begin{lemma}\label{lem:positiveK}
The function $K$ is a strictly positive probability density.
It satisfies
\[
 K(-x)=e^{-x}K(x),\quad K(x)\sim 8\pi^2 e^{5x-\pi e^{2x}}
                                      \quad(x\to+\infty).
\]
It and each of its derivatives are $O_j(\exp(-c e^{2|x|}))$
for some $c>0$. Moreover
\begin{equation}\label{eq:completed}
 P(z)=s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad s=1+z .
\end{equation}
In particular $P$ is entire, $P(z)=P(-1-z)$, and $P$ is
positive on the entire real axis.
\end{lemma}

\begin{proof}
The reflection follows by applying $D(D+1)$ to the Poisson
identity. For $x\ge0$, put $u_n=\pi n^2e^{2x}$. Then
\[
  K(x)=2e^x\sum_{n\ge1}(4u_n^2-6u_n)e^{-u_n}.
\]
Each summand is positive since $u_n\ge\pi$. The first term
gives the asymptotic and differentiation gives the bounds.
Reflection treats the other half-line. For $\Re s>1$,
integrating twice by parts and then integrating the Gaussian
termwise proves \eqref{eq:completed}. The integral in
\eqref{eq:kernel} provides the entire continuation. At $s=1$
the residue of $\zeta$ is one, so $P(0)=1$. Positivity on
$\R$ follows directly from the integral.
\end{proof}

Set
\[
      A(w)=P(w-\tfrac12),\qquad
      \Phi(x)=e^{-x/2}K(x),\qquad A(w)=\int_\R\Phi(x)e^{wx}\,dx .
\]
Both functions are even. The factor $e^{-x/2}$ is forced by
reflection of the dual lattice. We will also encounter it as
the square root of the denominator in the finite-place degrees.

\subsection{The discrepancy of the heat trace}

Use the first normalization in \eqref{eq:shtukaweights}, with
$m=1$, and a rapidly decaying weight $g$ of the kind used below.
Put
\[
   \nu=\sum_{n\ge2}\frac{a_n}n\,\delta_{\log n},\qquad
   B_g(t)=\int_\R g(x-t)\,d\nu(x)-\int_\R g(x)\,dx .
\]
The following smooth discrepancy can be evaluated before
any information about a zero of a Dirichlet series is used.

\begin{proposition}\label{prop:response}
For $t\ge0$ one has $B_K(t)=O((1+t)e^{-t})$ and $B_K$ is
bounded on the whole line. Its bilateral transform on
$-1<\Re z<0$ is
\begin{equation}\label{eq:response}
 \int_\R e^{-zt}B_K(t)\,dt=-P'(z)+c(z)P(z),\qquad
 c(z)=\frac{1}{1+z}+\frac1z-\frac{\log\pi}{2}
                         +\frac12\psi\left(\frac{1+z}{2}\right),
\end{equation}
where $\psi=\Gamma'/\Gamma$. Thus on the zero scheme of $P$
in this strip the discrepancy represents $-P'$.
\end{proposition}

\begin{proof}
Write $y=e^t$ and
$F(u)=2(4\pi^2u^4-6\pi u^2)e^{-\pi u^2}$ for $u>0$.
The sum over all factorizations of a weight $j$ uses
$\sum_{n\mid j}\Lambda(n)=\log j$. Consequently
\begin{equation}\label{eq:radialderivative}
    1+B_K(t)=\frac1y\sum_{j\ge1}(\log j)F(j/y).
\end{equation}
The Mellin integral of $F$ is
$\int_0^\infty F(u)u^{s-1}du=s(s-1)\pi^{-s/2}\Gamma(s/2)$.
At $s=1$ the value is zero and the derivative is one.
Thus the integral of $F(u)\log(yu)$ is one. The error in
its right Riemann sum of mesh $1/y$ is bounded by the
mesh times the $L^1$ norm of the derivative, at most
$C(1+t)/y$ for $y\ge1$. At $y\downarrow0$ the sum in
\eqref{eq:radialderivative} tends to zero faster than any
power of $y$.

To keep the constant term explicit, put
$J(t)=1+B_K(t)-\ind_{[0,\infty)}(t)$. Its bilateral transform
is holomorphic for $\Re z>-1$. On $\Re z>0$, absolute
convergence and the divisor identity give
\[
 \int_\R e^{-zt}J(t)\,dt
    =P(z)\sum_{n\ge2}\frac{\Lambda(n)}{n^{1+z}}-\frac1z
    =-P'(z)+c(z)P(z)-\frac1z .
\]
The last expression is regular at zero. Continue it to the
left and use $B_K=J-\ind_{(-\infty,0)}$. The transform of the
last indicator there is $-1/z$, which proves the assertion.
\end{proof}

\begin{corollary}\label{cor:boundary}
All the zeros of $P$ lie in $-1<\Re z<0$ and none is real.
\end{corollary}
\begin{proof}
The Euler product gives the assertion in $\Re z>0$.
For completeness, write $Z(s)=\zeta(s)$ and let
$\sigma>1$ and $u\ne0$. Taking Euler logarithms and using
$3+4\cos v+\cos(2v)=2(1+\cos v)^2$ gives
\[
     Z(\sigma)^3|Z(\sigma+iu)|^4|Z(\sigma+2iu)|\ge1 .
\]
A zero at $1+iu$ would make the left side tend to zero.
Use \eqref{eq:completed} at $z=0$, then reflection and
Lemma~\ref{lem:positiveK}.
\end{proof}

\secmark{Positive variation at a single point}{Division at one point}\label{sec:division}

Write $\mathcal M g(z)=\int_\R g(x)e^{zx}\,dx$. Consider a
point $\lambda$ of the divisor of $P$, of multiplicity $r$.
Division at this one point will produce a test whose prime
sum has a specified oscillation. The result requires neither an
extremal real part nor any spacing condition on the other points.
In Section~\ref{sec:bands} the test will be used at
$t=\log X-\log u$, simultaneously for many dilations $u$.

\begin{theorem}[Division of the theta kernel]\label{th:division}
There is a smooth complex function $h$ such that
\begin{equation}\label{eq:fixedh}
   |h|\le C_\lambda K,\qquad
   \mathcal M h(z)=Q(z):=\frac{P(z)}{(z-\lambda)^r}.
\end{equation}
In particular $Q(\lambda)\ne0$. For $t\ge0$ one has
\begin{equation}\label{eq:detect}
     B_h(t)=-rQ(\lambda)e^{\lambda t}
                      +O_\lambda((1+t)e^{-t}).
\end{equation}
The same construction with an exponent $j<r$, $j\ge1$,
gives only the error term.
\end{theorem}

\begin{proof}
Use a one-sided integral,
\begin{equation}\label{eq:oneside}
 h(x)=\frac{1}{(r-1)!}\int_0^\infty
                    y^{r-1}e^{\lambda y}K(x+y)\,dy .
\end{equation}
The integral over the full real line is zero. Indeed the change
of variable $v=x+y$ leaves only the first $r$ moments
$P^{(j)}(\lambda)$ for $0\le j<r$. Thus at the left end one may
use the negative of the integral from $-\infty$ to zero.
At the right end, for $x$ sufficiently large and $y\ge0$,
\[
 \frac{K(x+y)}{K(x)}
  \le C\exp\!\big(5y-\pi e^{2x}(e^{2y}-1)\big).
\]
The bound at the other end follows by reflection and the
second formula. On the intervening compact interval $K$ has
a positive minimum. This proves domination. Applying either
tail formula to the derivatives gives smoothness and rapid
decay. For $\Re z>\Re\lambda$, Fubini gives the transform
in \eqref{eq:fixedh}. It holds everywhere by continuation.

The same integral applied to the discrepancy gives
\begin{equation}\label{eq:duhamel}
 B_h(t)=\frac{1}{(r-1)!}\int_{-\infty}^t
      (t-u)^{r-1}e^{\lambda(t-u)}B_K(u)\,du .
\end{equation}
For absolute convergence before subtraction, use boundedness
of $1+B_K$ and $\Re\lambda<0$. Replacing $t$ in the upper
limit by $+\infty$ costs $O_\lambda((1+t)e^{-t})$ by
Proposition~\ref{prop:response} and $\Re\lambda>-1$.
Write $M(z)=-P'(z)+c(z)P(z)$. Expanding the polynomial
in the full-line integral now gives
\[
 e^{\lambda t}\sum_{j=0}^{r-1}
         \frac{t^{r-1-j}}{(r-1-j)!}\frac{M^{(j)}(\lambda)}{j!}.
\]
Since $P(z)=(z-\lambda)^r Q(z)$, one has
\[
 M(z)\equiv-rQ(\lambda)(z-\lambda)^{r-1}
                                      \pmod{(z-\lambda)^r}.
\]
Only the last term survives. This also proves the assertion
for every lower exponent.
\end{proof}

The calculation has a local duality interpretation. The
class of $-P'$ belongs to the socle of
$\OO_{\C,\lambda}/(P)$, the subspace killed by the maximal
ideal. The top division detects
$-rQ(\lambda)$. Dividing this coefficient by $-Q(\lambda)$
recovers
\[
       -\operatorname{Res}_{\lambda}
                    \frac{M(z)}{P(z)}\,dz=r .
\]
Thus the multiplicity in the prime response is the length
of the local ring. Section~\ref{sec:trace} will recover it
as the trace of the identity on that ring.

\subsection{From a complex variation to a positive weight}

For a real phase $\theta$ put
\[
  K_\theta=K+\varepsilon\Re\big(e^{i\theta}(h-Q(0)K)\big).
\]
The function in parentheses has integral zero. By
\eqref{eq:fixedh} a fixed $\varepsilon>0$ works simultaneously
for all $\theta$ to give
$\tfrac12 K\le K_\theta\le\tfrac32 K$.
Fix $b>0$ and use ordinary additive convolution to put
\[
 W_\theta=\ind_{[0,b]}*K_\theta,\qquad
 E_b(z)=\int_0^b e^{zv}\,dv.
\]
Then $W_\theta$ is nonnegative, has integral $b$, and satisfies
\begin{equation}\label{eq:tile}
              \sum_{j\in\Z} W_\theta(v+jb)=1
                               \qquad(v\in\R).
\end{equation}
The endpoint convention on the interval is immaterial because
$K_\theta$ has a density. Since $\Re\lambda<0$,
$E_b(\lambda)\ne0$.

\begin{corollary}[A fixed positive test]\label{cor:fixed}
Take $w_p=(1-1/p)(\log p)/p$ or $w_p=(\log p)/p$.
Given any phase $\alpha$ there is a fixed choice of $\theta$
for which
\begin{equation}\label{eq:osc}
 \sum_p w_p W_\theta(\log p-t)
  = b+c_\lambda e^{t\Re\lambda}\cos(t\Im\lambda+\alpha)
                            +O_{\lambda,b}(e^{-t/2}),\qquad
 c_\lambda=\varepsilon r|Q(\lambda)E_b(\lambda)|>0 .
\end{equation}
The weight depends on the selected point and on $b,\alpha$,
and is independent of the scale $t$.
\end{corollary}

\begin{proof}
For the full measure $\nu$, integrate \eqref{eq:detect} at
$t+v$ over $0\le v\le b$ and use Proposition~\ref{prop:response}
for the terms in $K$. Choose $\theta$ to absorb the argument
of $-Q(\lambda)E_b(\lambda)$ and give phase $\alpha$.

To keep the error after removing higher powers, the elementary
Chebyshev estimate $\sum_{p\le y}\log p\ll y$ suffices. It
follows by bounding the product of primes in $(n,2n]$ by
$\binom{2n}n$ and summing over dyadic intervals. Thus
\[
       \sum_{p^j\le y,\ j\ge2}\log p\ll\sqrt y
\]
by separating $j=2$ and using $y^{1/3}\log y\ll\sqrt y$
for the rest. On each interval $k\le\log n<k+1$, $k\ge0$,
the deleted mass is $O(e^{-k/2})$ and the adjustment of
first-power denominators costs $O(e^{-k})$. Sum against the
supremum of $W_\theta(\cdot-t)$ on these intervals, using
its decay at both ends.
\end{proof}

\subsection{A finite representative}

For $X$ large truncate $K_\theta$ to $|x|\le R_X$ and
renormalize it to have integral one, with
\[
                 R_X=\tfrac12\log\log X+C .
\]
Convolve again with $\ind_{[0,b]}$, and denote the result by
$W_X$. For $C$ sufficiently large, $W_X$ still satisfies
\eqref{eq:tile}, has support in $[-R_X,R_X+b]$, and is
Lipschitz with a bound independent of $X$. Replacing
$W_\theta$ by $W_X$ in the sum of \eqref{eq:osc} costs
$O(X^{-3})$ uniformly in $t$. Indeed the change in density
has $L^1$ norm $O(X^{-3})$ by Lemma~\ref{lem:positiveK}.
Every interval of length $b$ has first-prime mass bounded
in terms of $b$, by the same Chebyshev estimate. Apply
Fubini to the interval convolution. This truncation concerns
only the choice of a finite set of representatives.

\secmark{Positive variation on a single finite cycle}{Finite cycles}\label{sec:finiteheat}

The test of Section~\ref{sec:division} suffices for the
arithmetic exclusion argument in Section~\ref{sec:bands}.
We now give a finite realization from the same cycles that
carry the primitive degrees. It also produces the divisors
used in the determinant formula. There is a difficulty
at a multiple point. A zero of the limiting transform
can split into several zeros of a finite transform. Dividing
by their product avoids choosing a preferred branch.

\subsection{The finite heat kernels}

For $N\ge3$ define, first on $x\ge0$,
\begin{align*}
 \vartheta_N(x)&=\tfrac12\left(
       \operatorname{Tr}\exp(-N^2e^{2x}\Delta_N/(4\pi))-1
                                                    \right),\\
 K_N^{\rm raw}(x)&=2e^xD(D+1)\vartheta_N(x).
\end{align*}
Extend by $K_N^{\rm raw}(-x)=e^{-x}K_N^{\rm raw}(x)$ and put
$P_N^{\rm raw}(z)=\mathcal M K_N^{\rm raw}(z)$. Reflection here is imposed on
the half-line kernel. The finite heat trace itself need
not satisfy Poisson reflection.

\begin{lemma}\label{lem:heatapprox}
The functions $K_N^{\rm raw}$ are strictly positive. For absolute
constants $C,c>0$,
\[
   |K_N^{\rm raw}(x)-K(x)|\le C N^{-2}\exp(-c e^{2|x|}).
\]
In particular $P_N^{\rm raw}-P$ and every fixed derivative are
$O(N^{-2})$ on any fixed closed vertical strip of finite width.
\end{lemma}
\begin{proof}
On $x\ge0$ use the representatives of
Proposition~\ref{prop:diffusion}. The summand has the form
$e^x(4u^2-6u)e^{-u}$, where
$u=N^2\sin^2(\pi j/N)e^{2x}/\pi$. For $j\ne0$ this is
positive, since $N\sin(\pi/N)$ is increasing and
$27/(4\pi)>3/2$. Compare with $u_0=\pi j^2e^{2x}$. Then
\[
 c_1j^2e^{2x}\le u\le u_0,\qquad
             0\le u_0-u\ll N^{-2}j^4 e^{2x}.
\]
The mean value bound for the polynomial times the exponential,
followed by summation of a Gaussian, gives the assertion.
For omitted indices $|j|\ge N/2$ insert the majorant
$4j^2/N^2\ge1$ before summing. Reflection and integration
give the rest.
\end{proof}

\subsection{Integer walks and a rational Laurent polynomial}

There is a construction of the finite polynomials using
only integer counts and rational arithmetic. In particular
the time scale at infinity need not be inserted as a real
coefficient. On a cycle use the walk with transition matrix
\[
           B_N=1-\Delta_N/4 .
\]
There are four equally likely moves, one in each direction
and two that stay at the vertex. On the covering line the
return probability at time $N^2$ is
\begin{equation}\label{eq:return}
 \rho_N=4^{-N^2}\binom{2N^2}{N^2}.
\end{equation}
Indeed this is the constant coefficient of
$4^{-N^2}(2+T+T^{-1})^{N^2}$. Let
\[
 J_N=N\min\{l\in\Z_{\ge0}:2^l\ge N\},\qquad
 r_N=\frac{4N+1}{4N-1},\qquad
 k_j=\left\lceil N^4\rho_N^2 r_N^{4j}\right\rceil
                  \quad(0\le j\le J_N).
\]
Put $V_j=k_j(1-B_N)$ and define
\begin{equation}\label{eq:walkcoeff}
 a_{N,j}=a_{N,-j}
    =r_N^j\operatorname{Tr}\big[(4V_j^2-6V_j)B_N^{k_j}\big],
                 \qquad 0\le j\le J_N .
\end{equation}
The right side only needs the return counts on the cycle
at three consecutive times, starting at $k_j$.

\begin{lemma}\label{lem:walkcoeff}
These numbers are strictly positive for $N\ge3$. With $x=j/N\ge0$ they satisfy
\[
      |a_{N,j}-e^{-x/2}K_N^{\rm raw}(x)|
             \ll N^{-2}\exp(-c e^{2x}).
\]
For $0\le j\le j'\le J_N$ and $y=(j'-j)/N$ one has
\begin{equation}\label{eq:outward}
      a_{N,j'}\le C\exp(6y-c e^{2y})a_{N,j}.
\end{equation}
For all sufficiently large $N$ they decrease for $j/N\ge2$.
\end{lemma}
\begin{proof}
First $4^{-n}\binom{2n}n\ge1/(2\sqrt n)$ for $n\ge1$
by induction, since $(2n+1)/(2n+2)\ge\sqrt{n/(n+1)}$.
Hence $k_0\sin^2(\pi/N)\ge 27/16>3/2$ by the monotonicity
of $N\sin(\pi/N)$. This proves strict positivity by using
the first Fourier mode and nonnegativity on the rest.
For the estimates, Stirling's formula and the expansion of the logarithm give
\[
  \rho_N=\frac{1+O(N^{-2})}{\sqrt\pi\,N},\qquad
  \log r_N=\frac1{2N}+O(N^{-3}).
\]
Thus $r_N^j=e^{x/2}(1+O((1+x)/N^2))$ and
$k_j=N^2e^{2x}\pi^{-1}(1+O((1+x)/N^2))$ throughout the
range, since $x=O(\log N)$. This is precisely the scale of
Proposition~\ref{prop:diffusion}. On a nonconstant Fourier
mode write $s=\sin^2(\pi l/N)$, $0<|l|\le N/2$, and
$u=k_js$. Its contribution before the factor $r_N^j$ is
$(4u^2-6u)(1-s)^{k_j}$. For large $N$ one has
$u\ge 2$ and $u\gg l^2 e^{2x}$. The summands are therefore
nonnegative, with a strictly positive one at $l=1$.

For $0\le s\le1$ and integers $k\ge1$,
\[
  0\le e^{-ks}-(1-s)^k\le C k s^2 e^{-ks}.
\]
Use the logarithm for $s\le1/2$ and $ks^2\ge1/4$ otherwise.
The resulting error at $k_j$ costs at most
$C u^2 e^{-u}/k_j$ before the polynomial factor. Replacing
$u$ by $N^2e^{2x}s/\pi$ next costs a relative change of
$O((1+x)/N^2)$ in the argument. Apply the mean value theorem
to the polynomial times the exponential and sum as in
Lemma~\ref{lem:heatapprox}.

For \eqref{eq:outward} put $v=k_{j'}/k_j\asymp e^{2y}$.
The ratio on a contributing mode is bounded by
$C e^{y}v^2 e^{-(v-1)u}$, which gives the estimate.
For adjacent indices at $x\ge2$,
$\log v=2/N+O(N^{-2})$. The logarithmic derivative of
$4u^2-6u$ with respect to $\log u$ is at most $5$ for $u\ge2$.
Hence the log ratio is bounded by
$\log r_N+5\log v-(v-1)u<0$ there, since $u\ge20$.
\end{proof}

Set the remaining coefficients to zero. Then the Laurent
polynomial
\begin{equation}\label{eq:finitepolynomial}
  \mathcal A_N(Y)=\frac1N\sum_{|j|\le J_N} a_{N,j}Y^j,
                  \qquad A_N(w)=\mathcal A_N(e^{w/N})
\end{equation}
is reciprocal and has rational coefficients. We take $N$
sufficiently large from here on. Set $\beta(x)=(1-|x|)_+$ and use affine interpolation
to make a density
\[
  K_N(x)=e^{x/2}\sum_j a_{N,j}\beta(Nx-j),
               \qquad P_N(z)=\mathcal M K_N(z).
\]
In particular $K_N$ has compact support.
With $w=z+1/2$, integration of a tent gives
\begin{equation}\label{eq:tents}
  P_N(z)=A_N(w)
       \left(\frac{\sinh(w/(2N))}{w/(2N)}\right)^2 .
\end{equation}
The last factor has no zeros in $|\Im w|\le\pi N$.

\begin{lemma}\label{lem:discrete}
For some absolute $C,c>0$ the interpolants satisfy
\begin{equation}\label{eq:affine}
  |K_N(x)-K(x)|\le C N^{-2}\exp(-c e^{2|x|}).
\end{equation}
The functions $A_N$ converge to $A$ with error $O_R(N^{-2})$
in every fixed disc of radius $R$, also for each fixed
derivative. For all $R\ge1$ the number of zeros of $A_N$ in
that disc, with multiplicity, is $O(R\log(2+R))$ uniformly
in $N$.
\end{lemma}
\begin{proof}
Compare the nodal values with $\Phi(j/N)$ by
Lemmas~\ref{lem:walkcoeff} and \ref{lem:heatapprox}. The discarded tail is smaller
than the bound in \eqref{eq:affine}, after decreasing $c$,
since the cutoff is at least $\log N$. The interpolation
error for $\Phi$ itself is bounded by $N^{-2}$ times the
supremum of $|\Phi''|$ on a cell. Moving the argument by
$1/N$ and multiplying by $e^{x/2}$ only require decreasing
the decay constant. This proves \eqref{eq:affine}. Integrate
and use \eqref{eq:tents} on compact sets. For the uniform
count, the nodal bound gives
\[
  |A_N(w)|\le \frac C N \sum_{j\in\Z}
     \exp(R|j|/N-c e^{2|j|/N}) \le \exp(C'R\log(2+R))
                     \qquad (|w|\le R).
\]
For the last inequality bound one half of the decay against
the growing exponential by its maximum and sum the remaining
decreasing tail. Since $A_N(0)\to A(0)>0$, Jensen's formula
on the double disc gives the stated uniformity.
\end{proof}

\subsection{Division of a cluster}

Choose a positively oriented circle $\Gamma$ with interior
containing just the selected zero $\lambda$ of $P$, no
boundary zero, and closed disc in $-1<\Re z<0$. For large
$N$ let $L_N$ be the monic polynomial of all the zeros of
$P_N$ inside, with multiplicities. Set
\[
 L(z)=(z-\lambda)^r,\quad
 H_N(y)=\frac{1}{2\pi i}\int_\Gamma\frac{e^{zy}}{L_N(z)}\,dz,
 \qquad h_N(x)=\int_0^\infty H_N(y)K_N(x+y)\,dy .
\]
Here $L$ is local notation for the limiting polynomial.

\begin{proposition}\label{prop:cluster}
One has $\deg L_N=r$ and $\mathcal M h_N=P_N/L_N$ for
large $N$. With constants independent of $N$,
\[
       |h_N(x)|\le C_\Gamma K_N(x),\qquad
       |h_N(x)-h(x)|\le C_\Gamma N^{-2}\exp(-c_\Gamma e^{2|x|}).
\]
\end{proposition}
\begin{proof}
The degree follows by Rouché's theorem. Integrating
$z^j P_N'/P_N$ on $\Gamma$ gives the power sums of the
enclosed zeros, up to the factor $2\pi i$. By
Lemma~\ref{lem:discrete} and \eqref{eq:affine} these differ from $r\lambda^j$
by $O_\Gamma(N^{-2})$ for $1\le j\le r$.
Newton's identities give coefficientwise convergence of
$L_N$ to $L$ with the same bound. In particular with
$H(y)=e^{\lambda y}y^{r-1}/(r-1)!$,
\[
 |H_N(y)|+N^2|H_N(y)-H(y)|
           \ll_\Gamma \max_{z\in\Gamma}|e^{zy}|.
\]
For $\Re z>0$ the forward Laplace transform on $y>0$ of
$H_N$ is $1/L_N(z)$ by partial fractions, giving the
transform assertion. Also
\[
 \int_\R H_N(y)K_N(x+y)\,dy
    =\frac1{2\pi i}\int_\Gamma e^{-zx}\frac{P_N(z)}{L_N(z)}\,dz=0 .
\]
Thus at $x<0$ one may integrate over $y<0$ with a minus
sign. In either outward direction the absolute error estimate
follows by integrating the difference of the two products,
using \eqref{eq:affine} and the preceding estimates
for $H_N$. Indeed $|x+y|=|x|+|y|$ there, so any fixed
exponential in $|y|$ is absorbed.

For relative domination, use \eqref{eq:outward} on the knots.
Since the centred coefficients decrease for $j/N\ge2$,
for $x\ge3$ and $0\le y\le 2/N$ the interpolated ratio is at most
$e^{y/2}$ wherever the denominator is nonzero. For $y>2/N$
compare the left knot of the numerator with the right knot
of the denominator. The latter is nonzero whenever the
numerator is nonzero, and the knot separation is at least
$y-2/N$. Consequently the ratio is bounded by
$C\exp(6y-c'(e^{2y}-1))$ after adjustment of constants.
Reflection gives the opposite tail. Outside the support
both outward integrals vanish. On $[-3,3]$ use the positive
minimum of $K$ and \eqref{eq:affine}. Integration now gives
the claimed uniform domination.
\end{proof}

\begin{corollary}\label{cor:finitetest}
In Corollary~\ref{cor:fixed} and its truncation one may use
the positive variations of $K_N$ formed with the whole cluster,
with additional error $O_{\Gamma,b}(N^{-2})$ uniformly in
$t$. The weights are uniformly Lipschitz after interval
convolution, also after truncation.
\end{corollary}
\begin{proof}
Normalize $\widetilde K_N=K_N/P_N(0)$. Replace $K_\theta$
by
\[
  \widetilde K_N+
   \varepsilon\Re\left(e^{i\theta}
    \left(h_N-\frac{P_N(0)}{L_N(0)}\widetilde K_N\right)\right).
\]
Its mass is one. Choose $\varepsilon$ small enough to give
the same upper and lower bounds relative to $\widetilde K_N$
as for $K_\theta$ relative to $K$. Its difference from
$K_\theta$ in $L^1$ is $O_\Gamma(N^{-2})$ by
Proposition~\ref{prop:cluster}. The same estimate holds after
the stated truncation and normalization. Apply the bounded
prime mass of every interval of length $b$ as in
Section~\ref{sec:division}. The uniform $L^\infty$ bound on
the densities gives the Lipschitz estimate.
\end{proof}

\secmark{Residues, duality and the Weil form}{Residues and traces}\label{sec:trace}

We use the complex line of characters of the additive real
group. A character is written $x\mapsto e^{wx}$, so reflection
of the dual lattice acts by $w\mapsto-w$ and Hermitian
duality by $w\mapsto w^\dagger=-\bar w$. We first compute the
pairing without a unitarity assumption.

\subsection{The local trace on the spectral divisor}

Let $Z_A$ be the analytic Cartier divisor of $A$ on this line.
For $w_0\in |Z_A|$ write
\[
  \mathcal R_{w_0}=\OO_{\C,w_0}/(A),\qquad
  r_{w_0}=\dim_\C\mathcal R_{w_0}.
\]
It is useful to retain the multiplicity. On each stalk we have
the perfect bilinear residue pairing
\[
  \langle a,b\rangle_{\rm res}
     =\operatorname{Res}_{w=w_0}\frac{a(w)b(w)}{A(w)}\,dw .
\]
Indeed, writing $A=(w-w_0)^r u$ with $u$ a unit, we pair
complementary powers of $w-w_0$ up to $r-1$, with the
invertible factor $1/u$. This is the duality of the two-term
resolution by multiplication by $A$. Define $b^*(w)=
\overline{b(-\bar w)}$. On finite sums of stalks stable under
$\dagger$, the form
\[
 \mathfrak b(a,b)=-i\sum_{w_0}
        \operatorname{Res}_{w=w_0}\frac{a(w)b^*(w)}{A(w)}\,dw
\]
is perfect Hermitian. In fact $A^*=A$, and the reflected
residue is minus the conjugate of the original residue. The
trace form is
\begin{equation}\label{eq:jacobian}
 \mathfrak b(iA'a,b)
     =\sum_{w_0}\operatorname{Tr}_{\mathcal R_{w_0}/\C}(a b^*)
     =\sum_{w_0}r_{w_0} a(w_0)\overline{b(w_0^\dagger)} .
\end{equation}
The first equality follows from the residues of $A'/A$,
the second from the triangular multiplication matrices.
In particular the derivative occurring in
\eqref{eq:response} converts residue duality into the ordinary
trace. The radical of the latter is the direct sum of the maximal
ideals of the local rings. At a multiple point the two forms differ even in rank.

For a complex test $f\in C_c^\infty(\R)$ put
\[
 f^*(x)=\overline{f(-x)},\qquad F(w)=\mathcal M f(w),\qquad
 \widehat f(t)=F(-it),\qquad R_f=f*f^* .
\]
Thus $R_f(x)=\int f(y+x)\overline{f(y)}\,dy$.
We have $\mathcal M(f^*)=F^*$. Translation
$\tau_u f(x)=f(x-u)$ acts by $e^{uw}$.
Write $r_w$ for the length at $w$.

\begin{proposition}[Trace formula]\label{prop:trace}
For $g\in C_c^\infty(\R)$ put
$\Theta(g)=\sum_{w\in|Z_A|} r_w\mathcal M g(w)$.
The sum converges absolutely. The trace form on $f$ is
\begin{equation}\label{eq:traceformula}
\begin{aligned}
 \mathcal W(f)=\Theta(R_f)
 &=\sum_{w\in|Z_A|}r_w F(w)\overline{F(-\bar w)}\\
 &=2\Re\big(F(\tfrac12)\overline{F(-\tfrac12)}\big)\\
 &\quad+\int_\R\big(\Re\psi(\tfrac14+\tfrac{it}{2})
                        -\log\pi\big)|\widehat f(t)|^2\,\frac{dt}{2\pi}\\
 &\quad-2\Re\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n} R_f(\log n).
\end{aligned}
\end{equation}
Only $n\le\exp(\operatorname{diam}\operatorname{supp}f)$ can
contribute to the finite-place term. Its coefficient
$\Lambda(n)/\sqrt n$ is the second normalization in
\eqref{eq:shtukaweights}.
\end{proposition}

\begin{proof}
For the quadratic pairing the normalization agrees with
\cite[\S48.1, (48.1)--(48.4)]{II}. Indeed $F(w)=\widehat f(iw)$
and the divisor is invariant under $w\mapsto-w$. We give the
linear calculation as well, since the prime limit below requires
tests which need not be correlations.

Here $A(w)=\Xi(\tfrac12+w)$ in the notation of \cite[\S48.1]{II}.
The growth estimate there, or direct integration of the tails in
Lemma~\ref{lem:positiveK}, gives
$\log\max_{|w|\le R}|A(w)|=O(R\log(2+R))$ for $R\ge1$.
Jensen's formula at $A(0)>0$ gives the same bound on the number
of zeros in this disc with multiplicity. Since $|\Re w|<1/2$
on the divisor, repeated integration by parts in $g$ proves
absolute convergence.

Let $G=\mathcal M g$ and take $c=3/2$. Integrate $G A'/A$
on the rectangle with vertical sides $\Re w=\pm c$. The
horizontal estimate of \cite[\S48.1]{II} applies after translation
by $1/2$. At suitable heights tending to infinity the logarithmic
derivative has at most polynomial growth on both horizontal sides,
where $G$ decreases faster than any power. Subtracting the left
vertical integral, oriented upwards, from the right and using the
evenness of $A$ gives
\begin{equation}\label{eq:contour}
 \Theta(g)=\frac{1}{2\pi i}\int_{c-i\infty}^{c+i\infty}
                \big(G(w)+G(-w)\big)\frac{A'(w)}{A(w)}\,dw .
\end{equation}
Identity \eqref{eq:contour} holds for any $c>1/2$. Moving the
right vertical line within this half-plane is justified by rapid
decay of $G$, Stirling's bound and the absolutely convergent
Dirichlet series. On this line the logarithmic derivative equals
\[
 \frac1{w-\tfrac12}+\frac1{w+\tfrac12}
    +\tfrac12\psi(\tfrac14+\tfrac w2)-\tfrac12\log\pi
    -\sum_{n\ge2}\frac{\Lambda(n)}{n^{1/2+w}} .
\]
The last series is absolutely convergent and gives
$-\sum_n\Lambda(n)n^{-1/2}(g(\log n)+g(-\log n))$ by
Fourier inversion. For the other terms move the line to
$\Re w=0$, crossing the pole at $1/2$. The two rational
terms cancel under integration there by oddness. The gamma
terms combine by conjugation of the multiplier, giving
\[
\begin{aligned}
 \Theta(g)
 &=G(\tfrac12)+G(-\tfrac12)\\
 &\quad+\int_\R\big(\Re\psi(\tfrac14+\tfrac{it}{2})-\log\pi\big)
                   G(-it)\,\frac{dt}{2\pi}\\
 &\quad-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
                    \big(g(\log n)+g(-\log n)\big).
\end{aligned}
\]
This is the linear form of Weil's explicit formula \cite{Weil}.
For $g=R_f$ one has $G=FF^*$ and $G(-it)=|\widehat f(t)|^2$.
This proves \eqref{eq:traceformula}, with the support assertion
following from the definition of the correlation.
\end{proof}

\subsection{The prime limit before positivity}
For a test $g\in C_c^\infty(0,\infty)$,
\begin{equation}\label{eq:half}
 \Theta(e^{-x/2}g(x))=
       \int g(x)\,dx-\nu(g)
          -\int\frac{e^{-3x}}{1-e^{-2x}}\,g(x)\,dx .
\end{equation}
Indeed, on $x>0$ the two poles give the density $1+e^{-x}$
after the twist. In the digamma integral
\[
  \psi(z)=-\gamma_{\rm E}+\int_0^\infty
                 \frac{e^{-y}-e^{-zy}}{1-e^{-y}}\,dy
                           \qquad(\Re z>0)
\]
the terms independent of frequency are supported at zero
in the inverse transform. Apply the integral first with a
positive lower cutoff and use Fourier inversion in
\eqref{eq:contour} after moving the gamma term to the axis.
The substitution $y=2x$ gives the density
$-e^{-x}/(1-e^{-2x})$ on the positive half-line after
the twist. The test is supported away from zero so the cutoff
can be removed. Combining with the poles and finite terms
gives \eqref{eq:half}.

Take $g(x)=\varphi(x-t)$ for $\varphi\in C_c^\infty(\R)$ and
$t$ sufficiently large. The spectral sum in \eqref{eq:half} is
\[
  \sum_w r_w e^{(w-1/2)t}\mathcal M\varphi(w-1/2).
\]
Every exponent has negative real part by Corollary~\ref{cor:boundary}.
The zero count used in \eqref{eq:contour} and rapid decay give
a summable majorant independent of $t$. Dominated convergence
therefore gives limit zero. The last integral of \eqref{eq:half}
tends to zero, and higher prime powers contribute
$O_\varphi(e^{-t/2})$ by the Chebyshev bound in the proof of
Corollary~\ref{cor:fixed}. Thus
\[
 \lim_{t\to\infty}\sum_p\frac{\log p}p\varphi(\log p-t)
             =\int_{\R}\varphi(x)\dd x .
\]
Squeeze the indicator of $[\log A,\log B]$ between smooth
functions with integrals arbitrarily close and set $s=e^{-t}$.
This proves
\begin{equation}\label{eq:fixedscale}
 \lim_{s\downarrow0}\sum_{A\le ps\le B}\frac{\log p}{p}=\log(B/A)
 \qquad(0<A<B).
\end{equation}
Either endpoint can be omitted. This is the fixed-scale prime
estimate used in Section~\ref{sec:upper}. More precisely, once $X$,
the bands and any earlier intervals are fixed, for any finite list
of finite unions $J$ of bounded positive intervals separated from zero,
\[
 \sum_{ps\in J}(\log p)/p=|J|_{\log}+o(1)\qquad(s\downarrow0)
\]
simultaneously for this list. One may discard every $p<X/m^{5\eta}$
since this is a fixed finite set. For fixed $r_0$ the error tends
uniformly to zero for $s\in[Se^{-r_0},Se^{r_0}]$ as $S\downarrow0$,
by the definition of the limit. The threshold may depend on the
entire list and on $X$.

\subsection{Separating the contribution of prime squares}

Deleting squares in Corollary~\ref{cor:fixed} introduces an error
of size $e^{-t/2}$. The prime limit just proved allows us to
separate this term from an oscillation of exactly the same order.

\begin{proposition}[Cancellation of the square term]\label{prop:primesquares}
Fix $b>0$, a zero $\lambda$ of $P$ of order $r$, and either
weight $w_p$ in Corollary~\ref{cor:fixed}. Put
\[
 S_\theta(t)=\sum_p w_p W_\theta(\log p-t),\qquad
 \alpha_\theta=\theta+\arg\big(-Q(\lambda)E_b(\lambda)\big).
\]
Then, with $c_\lambda$ as in \eqref{eq:osc},
\[
\begin{aligned}
 S_\theta(t)
 &= b+c_\lambda e^{t\Re\lambda}
                       \cos(t\Im\lambda+\alpha_\theta)\\
 &\quad-\tfrac12 e^{-t/2}\mathcal M W_\theta(-\tfrac12)
                      +o(e^{-t/2}).
\end{aligned}
\]
There is a phase $\theta$ for which the two nonnegative
weights $W_\theta,W_{\theta+\pi}$ have the same square term.
For this choice
\[
 S_\theta(t)-S_{\theta+\pi}(t)
   =2c_\lambda e^{t\Re\lambda}\cos(t\Im\lambda+\alpha_\theta)
                   +o(e^{-t/2}).
\]
\end{proposition}

\begin{proof}
Before deleting powers, \eqref{eq:detect} gives the first line
of the expansion up to $O_{\lambda,b}((1+t)e^{-t})$.
For $j\ge3$ the bound $\sum_{p^j\le y,\,j\ge3}\log p
\ll y^{1/3}\log(2y)$ gives a total
$O_{\lambda,b}((1+t)e^{-2t/3})$ by summation on unit logarithmic
intervals. Changing the first-power weight costs $O_{\lambda,b}(e^{-t})$.
For the squares set $y_p=\log p-t/2$. Then
\[
 e^{t/2}\sum_p\frac{\log p}{p^2}W_\theta(2\log p-t)
   =\sum_p\frac{\log p}{p}e^{-y_p}W_\theta(2y_p)
   \longrightarrow \frac12\int_\R e^{-x/2}W_\theta(x)\,dx .
\]
On compact sets this is \eqref{eq:fixedscale} by approximation.
The Chebyshev bound gives uniformly bounded mass on unit
intervals of $y_p$, and the supremum of the test on these
intervals is summable at both ends.

At the real point $z=-1/2$ one has
\[
 \mathcal M W_\theta(z)=E_b(z)\big[
  P(z)+\varepsilon\Re\{e^{i\theta}(Q(z)-Q(0)P(z))\}\big].
\]
Choose $\theta$ to make the real part zero. Replacing $\theta$
by $\theta+\pi$ preserves this equality and reverses the
oscillation.
\end{proof}

For example, if $\Re\lambda=-1/2$, the upper limit of
$e^{t/2}|S_\theta(t)-S_{\theta+\pi}(t)|$ is $2c_\lambda$,
since $\Im\lambda\ne0$. At each smaller positive order of
division the corresponding upper limit is zero, using the
phase chosen for that order. This follows from the last
assertion of Theorem~\ref{th:division}. The factor $r$ in
$c_\lambda$ records the length of the selected point.

\subsection{The sign and the translation action}

At a pair $w,w^\dagger$ of distinct points, the trace on
the two residue fields has eigenvalues $r_w,-r_w$ in
orthonormal coordinate frames. At a fixed point it gives
$r_w|F(w)|^2$. The arithmetic problem is therefore to rule
out the exchange of two distinct points by the involution.
The positive signs in the individual vertical degrees leave
this question undecided.

One may express the distinction using a single Hilbert space.
On $\ell^2(|Z_A|,r)$ let $J$ permute the two coordinates
related by $\dagger$ and put $(U_xa)_w=e^{wx}a_w$.
Then $U_x^* J U_x=J$ and $\|U_x\|\le e^{|x|/2}$.
The form \eqref{eq:traceformula} is
$\langle F,JF\rangle$ on the evaluations, with inner product
linear in the first variable.

\begin{lemma}\label{lem:density}
Evaluations of compact smooth tests are dense in this space,
even after imposing $F(\tfrac12)=F(-\tfrac12)=0$.
\end{lemma}
\begin{proof}
Fix $w_0$ and use the even kernel $\Phi$ in \eqref{eq:kernel}
with the centring specified after Lemma~\ref{lem:positiveK}.
Formula~\eqref{eq:oneside} with $\Phi,w_0,r_{w_0}$ in place
of $K,\lambda,r$ gives a function whose transform is
$A(w)/(w-w_0)^{r_{w_0}}$. The same two tail formulas apply
for any fixed real part of $w_0$, because of double exponential
decay. Apply $D^2-1/4$ and divide by the nonzero value of
the new transform at $w_0$. This gives the coordinate
function at $w_0$ and kills both pole evaluations.

Multiply by smooth cutoffs equal to one on $[-R,R]$ and
zero off $[-R-1,R+1]$ with uniformly bounded derivatives.
The transforms converge rapidly in $\Im w$, uniformly in the
strip, by the derivative bounds on the tails. In particular
there is convergence in the indicated Hilbert space. Correct
the two vanishingly small pole errors using fixed compact
smooth functions with independent evaluations there, for
instance a nonnegative bump and a nontrivial translate.
This proves the claim on each coordinate.
\end{proof}

\subsection{Finite traces and positive matrices}

The finite polynomial \eqref{eq:finitepolynomial} gives two
different pairings. Their difference is nonnegative, with
no sign assumption on the explicit formula. We will show that
this difference tends to zero by the arithmetic comparison.

Retain the roots $\alpha$ of $\mathcal A_N$ with
\[
           (1+1/N)^{-1}\le|\alpha|\le 1+1/N .
\]
Use multiplicities in all sums, and write $\mathcal Z_N$ for
their logarithms $w=N\log\alpha$, with
$-\pi N<\Im w\le\pi N$. This is a multiset stable under
$w\mapsto w^\dagger=-\bar w$ because $\mathcal A_N$ is real
and reciprocal. Use the test polynomial and its evaluation
\begin{equation}\label{eq:testpoly}
   p_{N,f}(Y)=\frac1N\sum_{j\in\Z} f(j/N)Y^j,\qquad
             F_N(w)=p_{N,f}(e^{w/N}).
\end{equation}
Only finitely many samples are involved. Let $D_N^{\rm root}$
be the diagonal matrix of retained roots and $U_N$ the
diagonal matrix of their phases $\alpha/|\alpha|$. Both matrices have
algebraic entries, determined up to a common permutation.
The cutoff is decidable by comparison of real algebraic numbers. Set
\[
 \Theta_N(f)=\sum_{w\in\mathcal Z_N}
              F_N(w)\overline{F_N(w^\dagger)},\qquad
 Z_N(f)=\|p_{N,f}(D_N^{\rm root})\|_{\rm HS}^2 .
\]
The first quantity is the trace of multiplication by
$p_{N,f}(Y)\overline{p_{N,f}}(Y^{-1})$ in the Laurent
algebra cut out by the retained factors, with conjugation
on coefficients. In the second one may equivalently use
the associated graded of that algebra by the local maximal
ideals, with orthogonal one-dimensional pieces.

\begin{proposition}\label{prop:fintrace}
Without the arithmetic exclusion, for every compact smooth
test $f$ one has
\begin{align}
  \lim_{N\to\infty}\Theta_N(f)&=\mathcal W(f),\label{eq:localtrace}\\
  Z_N(f)-\Theta_N(f)&=\tfrac12\sum_{w\in\mathcal Z_N}
                 |F_N(w)-F_N(w^\dagger)|^2.\label{eq:squareloss}
\end{align}
In both sums the total absolute contribution of $|\Im w|>R$
is $O_{f,k}((1+R)^{-k})$ for each fixed $k$, uniformly in $N$.
This also holds for $\|p_{N,f}(U_N)\|_{\rm HS}^2$.
\end{proposition}
\begin{proof}
The square identity follows by permuting the summands by
$\dagger$. On $|\Re w|\le1$, $|\Im w|\le\pi N$, finite
differences applied to $e^{x\Re w}f(x)$ give
\[
      |F_N(w)|\ll_{f,k}(1+|\Im w|)^{-k}.
\]
Indeed each difference costs $O_f(N^{-1})$ per order,
and $|1-e^{i\Im w/N}|\ge 2|\Im w|/(\pi N)$.
Together with Lemma~\ref{lem:discrete} this proves the tail
bounds, including on replacing $w$ by $i\Im w$ in the test.
In a fixed rectangle with vertical sides $\Re w=\pm 1$
and horizontal sides avoiding the zeros of $A$, the
multisets converge with multiplicity by Rouché's theorem,
Lemma~\ref{lem:discrete} and Corollary~\ref{cor:boundary}.
The moving cutoff $|\Re w|\le N\log(1+1/N)\to1$ retains
all points in these rectangles for large $N$, since the
limiting points have $|\Re w|<1/2$. The Riemann sums $F_N$ converge uniformly to $F$ there.
Let the height tend to infinity and use
Proposition~\ref{prop:trace}.
\end{proof}

\subsection{The complete finite divisor}

There is an integral scheme behind the matrices. Clear the
denominators of $Y^{J_N}\mathcal A_N(Y)$, remove the content
and homogenize in coordinates $[Y:Z]$. Write $\mathfrak D_N$
for the zero scheme in $\mathbb P^1_{\Z}$ of this primitive
binary form. It is finite flat of degree $2J_N$ over $\Z$.
Indeed every fibre is a divisor of that degree because the
coefficients are primitive. Properness and quasi-finiteness
give finiteness. The quotient by the equation on each affine
chart is torsion-free by Gauss's lemma, hence flat.
The involution interchanging $Y$ and $Z$ preserves the
divisor by reciprocity. Its two coordinate sections are avoided
on the generic fibre.

One may retain the entire divisor in the norm formula.
This requires a uniform bound on the number of roots in a
sector about the positive ray, even when their moduli are
very large or very small. We first confine a sector of bounded
angle in logarithmic coordinates. We then count by integrating
along horizontal lines. This second step gives a bound strong
enough for discontinuous interval tests.

\begin{lemma}\label{lem:sector}
Uniformly for $N\ge3$ and $R\ge1$ there are $O(R\log(2+R))$ roots
$\alpha$ of $\mathcal A_N$, counted with multiplicity, for
which $|N\arg\alpha|\le R$ in the principal range. For
each fixed $R$, all these roots satisfy
$|N\log|\alpha||<1/2$ for all sufficiently large $N$.
\end{lemma}
\begin{proof}
Put $T=J_N/N$, $a=N^4\rho_N^2$, $b=4N\log r_N$,
$\lambda=-a\log(1-\sin^2(\pi/N))$.
Both $b$ and $\lambda$ are bounded above and away from zero.
Uniformly for $x=j/N\in[0,T]$ one has
\begin{equation}\label{eq:profile}
        a_{N,j}\asymp
          \exp\big((9b/4)x-\lambda e^{bx}\big).
\end{equation}
In fact the first mode in \eqref{eq:walkcoeff} has this size,
since $k_j=\lceil a e^{bx}\rceil$ and
$k_j\sin^2(\pi/N)\asymp e^{bx}$. For the other modes with
$2\le |l|\le N/2$ put $s_l=\sin^2(\pi l/N)$. Then
$s_l-s_1\ge c l^2/N^2$ by $s_l\ge4l^2/N^2$ and
$s_1\le\pi^2/N^2$. The ratio of their contributions to
that of the first is $O(l^4 e^{-c l^2 e^{bx}})$, which is
summable uniformly.

Consider $A_N(s+it)$, with $s>0$ large and $|t|\le R$.
Its summands have phases $tx$ and weights $a_{N,j}e^{sx}$
up to the common factor $1/N$. On the positive half the
logarithms of the weights differ by bounded amounts from
\[
  V(x)=(s+9b/4)x-\lambda e^{bx}.
\]
Put $x_*=\min(T,b^{-1}\log((s+9b/4)/(b\lambda)))$.
At the unconstrained maximum the drop over a displacement
$u$ is $(s+9b/4)(e^{bu}-1-bu)/b$. If the maximum is clipped
at $T$, the drop to the left only increases relative to this
formula at $T$, by $\lambda e^{bT}\le(s+9b/4)/b$.
Consequently
\[
 V(x_*)-V(x)\ge c s\min\{|x-x_*|^2,|x-x_*|\}.
\]

The total positive weight is at least
$c(N/s)\exp(V(x_*)-C s/N^2)$. For $s\le N$ use the knots
within $1/s$ to the left of the maximum, where the drop is
bounded. For $s>N$ use one nearest knot, of loss at most
$Cs/N^2$ by Taylor's formula at an interior maximum and
zero loss at the endpoint $T$. For a large fixed $K$
the fraction of positive weight outside
\[
            |x-x_*|\le K(s^{-1/3}+N^{-1})
\]
is therefore $O(s\exp(-c's^{1/3}))$. Indeed half the
displayed drop absorbs $Cs/N^2+c's^{1/3}$ there, and the
sum of the exponentials of minus the other half is $O(N)$
by comparison with an integrable decreasing function on
each side. The negative half of the grid has weight $O(N)$,
negligible compared with the positive weight, which is at
least $cNe^s$ using the knots in $[1,2]$ for large $N$.

Choose $s\ge C_1(1+R)^3$ and $N\ge C_1(1+R)^3$ with a
sufficiently large absolute $C_1$. After rotation by
$-t x_*$ the real part from the selected knots exceeds half
their total weight. The other knots cannot cancel it.
Symmetry treats negative $s$. In particular for
$S=C_1(1+2R)^3$ and $N\ge S$ we have
\[
 |A_N(s+it)|\gg A_N(s)\qquad (|s|\ge S,\ |t|\le2R).
\]
For fixed $R$ any subsequential limit of principal logarithms
in the sector as $N\to\infty$ is now a zero of $A$ by local
uniform convergence. Corollary~\ref{cor:boundary} puts it in
the open strip, proving the last assertion by compactness.

\smallhead{Counting without the loss from the width of the strip}
Put $L(s)=\log A_N(s)$ and
$u(s,t)=L(s)-\log|A_N(s+it)|$. Positivity of the coefficients
gives $u\ge0$ and $u(s,0)=0$. With the usual planar derivatives,
in distributions,
\[
 (\partial_s^2+\partial_t^2)u
       =L''(s)-2\pi\sum_{A_N(w)=0}\delta_w ,
\]
where the sum includes all logarithmic translates and counts
multiplicity. Let $h(t)=(2R-|t|)_+$ and choose $S>0$ with
$A_N(\pm S+it)\ne0$ for $|t|\le2R$. Integrate in $-S<s<S$
against $h$. The term from $\partial_t^2u$ is nonnegative, since
it integrates $u(s,2R)+u(s,-2R)-2u(s,0)$. This calculation is
valid by smoothing $h$ and passing to the limit. Indeed
$\int_{-S}^S u(s,t)\,ds$ is continuous in $t$ near the three
heights, by local integrability in $s$ of each logarithmic
singularity and dominated convergence. Integration of
$\partial_s^2u$ gives just the boundary derivatives. Thus
\[
\begin{aligned}
 2\pi\sum_{|\Re w|<S} h(\Im w)
 &\le4R^2\bigg(L'(S)-L'(-S)\\
 &\qquad+\sup_{|t|\le2R}\big(
          |u_s(S,t)|+|u_s(-S,t)|\big)\bigg).
\end{aligned}
\]
For $N\ge C_1(1+2R)^3$ take $S=C_1(1+2R)^3$ as above. The
boundary derivatives are $O(1+L'(S))$. Indeed, with $x_j=j/N$,
\[
 \frac{|A_N'(S+it)|}{A_N(S)}
 \le\frac{\sum_j |x_j|a_{N,j}e^{Sx_j}}{\sum_j a_{N,j}e^{Sx_j}}
 = L'(S)+O(1).
\]
The terms with $x_j<0$ contribute a bounded amount to the
ratio by the nodal decay in Lemma~\ref{lem:discrete} and
$A_N(S)\ge A_N(0)\gg1$.
Use the boundary lower bound and evenness. Convexity of $L$
follows by differentiating twice, since $L''$ is a variance.
Consequently $L'(S)\le(L(2S)-L(S))/S\ll\log(2+S)$ by
the growth bound in Lemma~\ref{lem:discrete}.

For smaller $N$ let $S\to\infty$ at fixed $N,R$. The two
extreme monomials give $u_s(\pm S,t)\to0$ uniformly on the
given interval and $L'(S)\to J_N/N=O(\log(2+R))$. In both
cases every principal logarithm under consideration contributes
at least $R$ to the sum. This proves the claimed count.
\end{proof}

Let $\mathbf U_N$ be the diagonal matrix of phases of
\emph{all} the roots of $\mathcal A_N$, with multiplicity.
Intrinsically one can use the associated graded of the
complex fibre of $\mathfrak D_N$ for the nilpotent filtration,
with the summands for different points and degrees orthogonal.
The coordinate $Y/Z$ acts by scalars on each graded line.
Its unitary polar factor is $\mathbf U_N$ up to unitary
equivalence, independently of the norms chosen on the lines.
Lemma~\ref{lem:sector} and the finite difference estimate
give, without any restriction on zeros in the critical strip,
\begin{equation}\label{eq:allphases}
 \|p_{N,f}(\mathbf U_N)\|_{\rm HS}^2
       -\|p_{N,f}(U_N)\|_{\rm HS}^2\longrightarrow0.
\end{equation}
Indeed on a fixed sector the two lists eventually agree,
and the remaining tails tend to zero uniformly with the
sector parameter. The sector bound concerns phases only.
It need not control a test evaluated at the full, unprojected
roots outside the annulus.

\subsection{The inverse Laplacian and its trace norm}

There is a second use of the same Laplacian. On the cycle
its eigenvalue at $Y$ was $2-Y-Y^{-1}$. On the finite
divisor it need no longer be positive. Passing to reciprocal
pairs gives an exact determinant identity.

The quotient coordinate $Y+Y^{-1}$ expresses
$\mathcal A_N(Y)$ as a polynomial of degree $J_N$, since
$Y^j+Y^{-j}$ is a monic polynomial of degree $j$ in this
coordinate for $j>0$. Take its multiset of roots in this
coordinate, equivalently one $\alpha$ per pair
$\{\alpha,\alpha^{-1}\}$, counting pairs with multiplicity.
The root $1$ is absent and $-1$, if present, has even
multiplicity in the Laurent polynomial. Put
\begin{equation}\label{eq:inversecycle}
  B_N^{\rm inv}=\operatorname{diag}
       \left(\frac{1}{N^2(2-\alpha-\alpha^{-1})}\right)_
                                       {\text{reciprocal pairs}} .
\end{equation}
This is the inverse of the scaled Laplacian on the associated
graded of the complex fibre of the quotient divisor, with distinct graded lines
orthogonal. In particular it is normal. Write $\|\cdot\|_1$
for the trace norm and consider the nonnegative real algebraic
number
\begin{equation}\label{eq:defect}
 \mathfrak e_N=\|B_N^{\rm inv}\|_1-\operatorname{Tr} B_N^{\rm inv}.
\end{equation}
The trace is rational by the quotient polynomial, and
conjugation pairs all the nonreal entries.

\begin{proposition}\label{prop:defect}
Without an arithmetic hypothesis one has
\begin{align}
  \frac{A_N(w)}{A_N(0)}
   &=\det\big(1+4N^2\sinh^2(w/(2N)) B_N^{\rm inv}\big),
                                                 \label{eq:exactdet}\\
  \operatorname{Tr} B_N^{\rm inv}&=\frac{A_N''(0)}{2A_N(0)},\\
  \lim_{N\to\infty}\mathfrak e_N
   &=\sum_{w\in|Z_A|} r_w\frac{(\Re w)^2}{|w|^4}.
                                                 \label{eq:edef}
\end{align}
Moreover $\sup_N\|B_N^{\rm inv}\|_1<\infty$. If the defect
tends to zero, then for every compact smooth test
$\Theta_N(f)-Z_N(f)\to0$ and
$Z_N(f)-\|p_{N,f}(\mathbf U_N)\|_{\rm HS}^2\to0$.
\end{proposition}
\begin{proof}
Divide each linear factor in the quotient coordinate by its
value at $Y=1$, and substitute $Y=e^{w/N}$. This gives
\eqref{eq:exactdet}. Comparison of quadratic coefficients gives
the trace formula, including the factor two from differentiation.

For $\alpha=e^{w/N}$ with $w=s+it$ in the principal range,
the diagonal entry $b_N(w)$ satisfies
\[
 b_N(w)=\frac{-1}{4N^2\sinh^2(w/(2N))},\quad
 |b_N(w)|=\frac{1}{4N^2(\sinh^2(s/(2N))+\sin^2(t/(2N)))}
                         \ll |w|^{-2}.
\]
There are no points near $w=0$ uniformly for large $N$ since
$A(0)>0$. Lemma~\ref{lem:discrete} bounds the sum of absolute
entries for $|w|>R\ge2$ by $O(\log R/R)$ using dyadic shells.
This proves the trace norm bound. On a fixed disc avoiding
zeros on its boundary, $b_N(w)\to -1/w^2$ uniformly away
from zero and the roots converge with multiplicity. For the
defect, sum over all roots and divide by two. The limiting
contribution at each point is
\[
      \tfrac12\left(|w|^{-2}+\Re(w^{-2})\right)
                    =(\Re w)^2/|w|^4 .
\]
This proves \eqref{eq:edef}.

For the last assertion work first on the annulus and
$|t|\le R$ for fixed $R$. On that set
\[
 |b_N(w)|-\Re b_N(w)=
  \frac{\sinh^2(s/(2N))\cos^2(t/(2N))}
                {2N^2|\sinh(w/(2N))|^4}\gg_R s^2
\]
for large $N$. The derivative of $F_N$ is bounded on this
rectangle by the finite sum \eqref{eq:testpoly}. The sum of
$|F_N(w)-F_N(w^\dagger)|^2+|F_N(w)-F_N(it)|^2$ there is
therefore $O_{f,R}(\mathfrak e_N)$. Let $N$ and then $R$ tend
to infinity. The tail bounds of Proposition~\ref{prop:fintrace},
\eqref{eq:squareloss}, the triangle inequality and
\eqref{eq:allphases} give the two assertions.
\end{proof}

\secmark{Prime bands and a finite selection}{Prime bands}\label{sec:bands}

To determine which characters can occur, we apply the fixed
positive test of Section~\ref{sec:division} at many nearby
scales. The essential point is that one choice of a
fundamental domain can realize a surplus at all these scales.
We first deduce unitarity from the arithmetic estimate. The
finite traces and determinant then give two realizations of
the resulting positivity.

\subsection{The two tensor estimates}

Fix $0<\delta<10^{-3}$. Put $a=\tfrac12-\delta$,
$\eta=\delta/1000$. Choose a sufficiently large fixed prime
$q$, let $b=\log q$ and set
\begin{equation}\label{eq:m}
 m=q^{\lfloor a\log X/b\rfloor},\qquad d=m^{-1+\eta}.
\end{equation}
At each $X$ consider three compact sets
$L^\circ\subset L$ and $H_0$, all in $[m^{-\eta},m^\eta]$.
Here $H_0$ is a set of dilations and $H$ continues to denote
the operator in \eqref{eq:theta}. The regularity conditions
of \cite[Definition~3.2]{OAI} over $\Q$ are as follows.
\begin{enumerate}
\item $L$ is a fundamental domain for multiplication by
$q^\Z$, allowing overlaps at endpoints. The core $L^\circ$
has distance at least $m^{-B}$ from the complement of $L$,
and $|\log L\setminus\log L^\circ|\le m^{-3}$.
\item Each set is a union of at most $m^B$ closed intervals
with lengths and intervening gaps at least $m^{-B}$, for a
fixed $B$. Here lengths are ordinary lengths.
\item $\log H_0$ consists of $\asymp\log m$ intervals with
lengths and intervening gaps bounded above and below by
fixed positive constants.
\end{enumerate}
All constants are fixed as $X$ grows. Use the first
normalization of the prime modifications in \eqref{eq:shtukaweights},
\[
  w_p=\frac{a_p}{p}=\frac{\log p}{p},\qquad
  S(X,u)=\sum_{up/X\in L^\circ} w_p .
\]

\begin{proposition}[Exclusion of a common excess]\label{prop:exclusion}
For fixed $\delta$ and sufficiently large fixed $q$ there
is no sequence $X\to\infty$ of such data satisfying
\begin{equation}\label{eq:failure}
             \inf_{u\in H_0} S(X,u)\ \ge b+d.
\end{equation}
\end{proposition}
\begin{proof}
Use the rational comparison in Theorem~\ref{th:pair}, whose
proof starts in Section~\ref{sec:local}. Suppose \eqref{eq:failure}
holds along such a sequence. Its left side uses exactly the
weights of \eqref{eq:primeweight}. Multiplication by $m$ after
subtracting $b$ gives \eqref{eq:surplus}. The second assertion of
Theorem~\ref{th:pair} supplies a family of integral tensors
with normalized excess $e(T)\to+\infty$ as in
\eqref{eq:excess}. The first gives $\limsup e(T)\le0$ on this
same family. The
verification that both apply at the same parameters is in
Section~\ref{sec:end}.
\end{proof}

Since $(p-1)(\log p)/p^2\le w_p$, the conclusion also holds
for the weights of \cite{OAI}. For the deduction below the
threshold $m^{-1+\eta}$ suffices. Section~\ref{sec:end} also
treats unbounded excess after scaling by $m$, as in
\cite[Theorem~1.5]{FS}.

\subsection{A grid with rational endpoints}

We pass from \eqref{eq:tile} to a single fundamental domain.
The following form uses only endpoints in $\Z[1/q]$ before
trimming. The idea of choosing one lift per small cell for
all dilations comes from \cite[\S3.4]{OAI}. A fixed offset
controls the loss at the cuts without randomizing them.

\begin{lemma}\label{lem:select}
Let the nonnegative functions $W_X$ be uniformly Lipschitz, with
\[
  \operatorname{supp}W_X\subset
      [-\tfrac\eta2\log m,\tfrac\eta2\log m],
       \qquad \sum_{k\in\Z}W_X(v+kb)=1 .
\]
For any $H_0$ as above there
are $L,L^\circ$ satisfying all the regularity conditions and
\begin{equation}\label{eq:rounded}
   \inf_{u\in H_0} S(X,u)\ \ge\
   \inf_{u\in H_0}\sum_p w_p W_X(\log(up/X))-2d
\end{equation}
for large $X$. The assertion is valid with either choice of
$w_p$ in Corollary~\ref{cor:fixed}.
\end{lemma}

\begin{proof}
Put $D=m^5$ and cut $[1,q]$ at
\[
             c_j=\frac{jD+1}{D^2},\qquad D\le j<qD .
\]
These cuts belong to $\mathbb Z[1/q]$. Include $1,q$ as endpoints. For each cell $C$ choose
one translate $q^k C$ with weights $W_X(\log c+kb)$, where
$c$ is the geometric midpoint of $C$. They sum to one. The
union of closed translates forms $L$. Trim $\epsilon=m^{-20}$ off each
logarithmic end to form $L^\circ$. All positive-weight choices
are regular. The logarithmic cell lengths lie between
$q^{-1}D^{-2}$ and $D^{-1}$, the lost log measure is
$O_q(D\epsilon)$, and each untrimmed gap between components
contains a cell of the repeated grid. Exponentiating shrinks
distances by at most $m^\eta$ on the range in use.

For the comparison it is enough to consider
$Xm^{-2\eta}\le p\le Xm^{2\eta}$, since both the weighted
and selected sums vanish outside this range. Fix $u\in H_0$ and write
$up/X=q^k x$, $1\le x<q$, for each prime in the indicated
range. For a second distinct prime use $p',k',x'$ and put
\[
 k_0=\min(k,k'),\qquad A=p' q^{k-k_0},\quad
 B'=p q^{k'-k_0}.
\]
Then $Ax=B'x'$. Both integers are $<m^3$ for large $X$,
since $q^{|k-k'|}\le q m^{4\eta}$ and $1/a+6\eta<3$.
They are distinct as $p,p'>q$. Thus different primes
occupy different cells, since $|\log x-\log x'|\ge m^{-3}$.
If both representatives are within $2\epsilon$ in log distance
of interior cuts $c_j,c_{j'}$, then
\[
 \big|A(jD+1)-B'(j'D+1)\big|\ll_q m^3D^2\epsilon<1.
\]
Equality to zero would force $A=B'$ upon reduction modulo $D$,
a contradiction. The two endpoints together cost at most two
more primes by separation. Thus double trimming costs at most
three primes for any $u$, independently of the choices.

\medskip\noindent\textit{One choice for every dilation.}
Use temporarily the product of the cell weights. For any fixed
$u$ the sum $Z_u$ over the doubly trimmed cells consists of
independent weighted indicators, because the primes occupy
different cells. By the Lipschitz bound and the preceding
estimate, with constants allowed to depend on the uniform
Lipschitz bound,
\[
 \left|\mathbb E Z_u-\sum_p w_p W_X(\log(up/X))\right|
 \ll_q D^{-1}\log^2 X+X^{-1}m^{2\eta}\log X .
\]
The sum of squared weights is at most
$V=C X^{-1}m^{2\eta}\log^2 X$ by comparison with the integers.
For $\lambda>0$ the exponential moment of
$\lambda(\mathbb E Z_u-Z_u)$ is at most $e^{\lambda^2V/8}$.
Indeed the second derivative of the logarithmic moment of a
single term is a tilted variance bounded by $w_p^2/4$.
Set $d=m^{-1+\eta}$, $\lambda=4d/V$, and take an
$\epsilon/2$-net of $\log H_0$. The mean over the cell choices
of
\[
   \sum_{\log u\ {\rm in\ the\ net}}
       \exp\big(\lambda(\mathbb E Z_u-Z_u-d)\big)
\]
is bounded by $O_q(m^{20}\log m)\exp(-2d^2/V)=o(1)$,
since $X/m^2\gg X^{2\delta}$. One may fix the lifts successively,
each time choosing a lift of positive weight that does not
increase the conditional mean of this expression. Its final
value is below one and hence $Z_u\ge\mathbb E Z_u-d$ at every
net point. Under a change of $\log u$ by at most
$\epsilon/2$, the singly trimmed cells retain all primes
counted at the corresponding net point. The expectation
error is $o(d)$, so taking the infimum proves
\eqref{eq:rounded}.
\end{proof}

\subsection{From one zero to a common excess}

\begin{corollary}[Unitarity]\label{th:unitarity}
Under Proposition~\ref{prop:exclusion}, every character of the
spectral divisor is unitary. Thus each zero of $\zeta(s)$ in
$0<\Re s<1$ has real part $1/2$.
\end{corollary}
\begin{proof}
Suppose $A(w)=0$ with $\sigma=\Re w>0$. Put
$\lambda=w-\tfrac12$ and $\tau=\Im w$. Then
$-\tfrac12<\Re\lambda<0$ and $\tau\ne0$ by
Corollary~\ref{cor:boundary}. Choose
$0<\delta<\min(10^{-3},\sigma/10)$, then one fixed prime $q$
sufficiently large for Proposition~\ref{prop:exclusion}.
In Corollary~\ref{cor:fixed} take $b=\log q$ and $\alpha=0$.
Use the truncated weight $W_X$ of Section~\ref{sec:division}.
It satisfies the support restriction of Lemma~\ref{lem:select}
since $R_X+b=o(\log m)$. The truncation error $O(X^{-3})$
is uniform in the dilation.

Write $T=\log X$. For $\log H_0$ take the complete
components in $[-\eta\log m,\eta\log m]$ of
\[
             \{v:\cos(\tau(T-v))\ge\tfrac12\}.
\]
These intervals are translates of a fixed periodic family.
Their lengths are $2\pi/(3|\tau|)$ and their gaps twice
that length. They meet the required conditions. At
$t=T-\log u$, uniformly for $u\in H_0$,
\[
  e^{(\Re\lambda)t}
       \ge X^{-1/2+\sigma}m^{-\eta/2}
       \ge X^{-1/2+9\delta},\qquad
  e^{-t/2}\le X^{-1/2}m^{\eta/2}.
\]
The oscillation therefore dominates both the error in
\eqref{eq:osc} and $d\ll_q X^{-1/2+2\delta}$. The left side
of \eqref{eq:osc}, with the truncated weight, is at least
$b+4d$ throughout $H_0$ for large $X$. The point of
Lemma~\ref{lem:select} is that the loss of $2d$ buys a
\emph{single} pair $L,L^\circ$ valid for every $u\in H_0$.
Consequently
\[
  \inf_{u\in H_0} S(X,u)\ge b+2d
\]
for all sufficiently large $X$, contrary to
Proposition~\ref{prop:exclusion}.

The symmetry $A(-w)=A(w)$ excludes the other half-plane.
Hence $w=-\bar w$ at every zero and $t\mapsto e^{wt}$ is
unitary. Formula~\eqref{eq:completed} identifies these points
with the nontrivial zeros translated by $-1/2$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
With every point fixed by $\dagger$, the formula of
\cite[(48.4)]{II}, equivalently \eqref{eq:traceformula}, gives
\[
  \mathcal W(f)=\sum_{\gamma:\,A(i\gamma)=0}
                  r_{i\gamma}|\widehat f(\gamma)|^2\ge0 .
\]
We used reflection to change $\gamma$ to $-\gamma$. Strict
positivity requires sufficiently many \emph{distinct} ordinates.
We show this without any bound on the individual multiplicities.

Fix $a>0$
and dilate a nonzero compact smooth function until
$\|v'\|_2<a\|v\|_2$. Write $v_y(x)=e^{iyx}v(x)$.
For $u=v$ or $v'$ the local terms of
\eqref{eq:traceformula} give
\[
  \mathcal W(u_y)=\|u\|_2^2\log(2+|y|)+O_u(1).
\]
Indeed the prime sum has fixed finite support, the pole
evaluations are bounded and the change in the logarithmic
multiplier after translation is bounded in absolute value
by $C+\log(1+|t-y|)$ relative to its value $\log(2+|y|)$.
Integrate against the rapidly decreasing translated test.
Thus $a^2\mathcal W(v_y)-\mathcal W((v')_y)>0$ for large
$|y|$. By the trace, Corollary~\ref{th:unitarity} and symmetry under
$\gamma\mapsto-\gamma$, this difference equals
\[
 \sum_{\gamma:\,A(i\gamma)=0}r_{i\gamma}
       (a^2-(\gamma-y)^2)|\widehat v(\gamma-y)|^2 .
\]
There must be an ordinate in every sufficiently distant
interval of length $2a$. As $a>0$ is arbitrary, the count
of distinct ordinates in $[-T,T]$ divided by $T$ tends to
infinity. If $\mathcal W(f)=0$, then the entire Fourier
transform of $f$ vanishes at every one of them. A nonzero
entire function of exponential type has only $O_f(T)$
zeros in this disc by Jensen's formula, applied about any
point of nonvanishing. Hence $f=0$.
\end{proof}

\subsection{The sign in the finite traces}

\begin{theorem}\label{th:matrices}
Under Proposition~\ref{prop:exclusion} the sequence
$\mathfrak e_N$ tends to zero. Consequently for every
$f\in C_c^\infty(\R)$ one has
\begin{equation}\label{eq:positivephase}
 \mathcal W(f)=\lim_{N\to\infty}
    \left\|\frac1N\sum_{j\in\Z}f(j/N)\mathbf U_N^j\right\|_{\rm HS}^2
               =\lim_{N\to\infty} Z_N(f)\ \ge0 .
\end{equation}
Here $\mathbf U_N$ uses the entire divisor $\mathfrak D_N$,
whereas $Z_N$ uses only the roots in the annulus of
Section~\ref{sec:trace}.
\end{theorem}

\begin{proof}
By Corollary~\ref{th:unitarity} every term on the right of
\eqref{eq:edef} vanishes. Hence $\mathfrak e_N\to0$.
Proposition~\ref{prop:defect} now identifies both squared norms
in the limit with $\lim_N\Theta_N(f)$, which equals
$\mathcal W(f)$ by \eqref{eq:localtrace}.
\end{proof}

The argument imposes no unit-circle condition on the roots
of the finite Laurent polynomials. The full phase matrix uses
every root, including those outside the annulus. It also
allows one to sample tests with jumps.

\begin{corollary}[Tests of bounded variation]\label{cor:BVphase}
Under Proposition~\ref{prop:exclusion}, \eqref{eq:positivephase}
holds for compactly supported functions $f$ of bounded variation,
using a fixed compactly supported pointwise representative of bounded variation.
In particular for $a<b$ and $f=\ind_{[a,b]}$ the common limit is
\[
 \sum_{\gamma:\, A(i\gamma)=0}
      r_{i\gamma}\frac{4\sin^2((b-a)\gamma/2)}{\gamma^2}.
\]
\end{corollary}
\begin{proof}
For $|\Re w|\le1$ the functions $x\mapsto e^{x\Re w}f(x)$
have uniformly bounded variation and common compact support.
Summation by parts in \eqref{eq:testpoly} gives
\[
 |F_N(w)|\ll_f(1+|\Im w|)^{-1}
                    \qquad(|\Im w|\le\pi N).
\]
Indeed multiplication by $1-e^{i\Im w/N}$ bounds the resulting
sum by the variation divided by $N$. Near zero use the direct
bound. Lemma~\ref{lem:sector} and summation over dyadic shells
now give a tail $O_f(\log(2+R)/R)$ for $|\Im w|>R\ge1$ in
both squared norms, using $\Re w=0$ for the phases. At bounded
height all roots eventually lie in the annulus and their
logarithms converge with multiplicity on rectangles with
zero-free boundary. The Riemann sums converge uniformly on
these compact sets by bounded variation. Thus by unitarity
both limits equal the sum of $r_{i\gamma}|\widehat f(\gamma)|^2$.

To identify this sum with \eqref{eq:main}, convolve $f$ with
smooth nonnegative approximate identities of mass one and
shrinking compact support. The pole evaluations converge by
$L^1$ convergence and the finitely many local correlations by
$L^2$ convergence. The Fourier bound
$|\widehat f(t)|\ll_f(1+|t|)^{-1}$ dominates the transforms
after convolution as well. Its square is integrable against
the logarithmic multiplier in absolute value and summable on
the divisor by the zero count of Proposition~\ref{prop:trace}.
Apply dominated convergence in \eqref{eq:traceformula}.
The stated example follows by integration since $A(0)>0$.
\end{proof}

\subsection{A positive determinant limit}

A second construction uses only the finite matrices and the
first conclusion of Theorem~\ref{th:matrices}. It passes from
the trace norm to an operator with a Fredholm determinant.

\begin{theorem}\label{th:fredholm}
Order the singular values of $B_N^{\rm inv}$ decreasingly
on the diagonal of an operator $K^{(N)}$ on $\ell^2(\NN)$,
padding by zero. The sequence converges in trace norm
to a positive trace-class operator $K^{(\infty)}$.
If $\mathfrak e_N\to0$, then
\begin{equation}\label{eq:positivefredholm}
   \frac{A(w)}{A(0)}=
           \det(1+w^2K^{(\infty)})
   =\lim_{N\to\infty}\det(1+w^2K^{(N)})
\end{equation}
locally uniformly in $w$. Thus a sequence of positive
matrices with algebraic entries, specified without any
spectral data of $\zeta$, gives the completed determinant.
\end{theorem}
\begin{proof}
For trace norm convergence first work on a fixed disc
$|w|\le R$ with boundary free of limiting zeros. Use one
entry per reciprocal pair. The multiset of absolute entries
there tends to $1/|w|^2$ on the limiting pairs $\{w,-w\}$,
by Proposition~\ref{prop:defect}. The total mass of the
other entries is uniformly $O(\log R/R)$, also in the limit.
Decreasing rearrangement of nonnegative sequences does not
increase their $\ell^1$ distance. This follows by successively
uncrossing two matched pairs on the real line, then by
truncation. This proves convergence in trace norm and
describes the nonzero eigenvalues of the limit.

Assume now that $\mathfrak e_N\to0$. Put $B=B_N^{\rm inv}$. Entrywise Cauchy--Schwarz gives
\[
 \|B-|B|\|_1
 \le\big(2\|B\|_1(\|B\|_1-\Re\operatorname{Tr}B)\big)^{1/2}
 \longrightarrow0 ,
\]
using $|b-|b||^2=2|b|(|b|-\Re b)$ for complex $b$.
To compare the products use the elementary telescoping bound
\[
 \left|\prod(1+u_j)-\prod(1+v_j)\right|
 \le e^{\sum(|u_j|+|v_j|)}\sum|u_j-v_j|.
\]
Now $4N^2\sinh^2(w/(2N))\to w^2$ locally uniformly.
Apply the bound to \eqref{eq:exactdet}, replace $B$ by its
absolute value, and then use the trace norm convergence
just proved. Lemma~\ref{lem:discrete} identifies the left
side of \eqref{eq:positivefredholm}.
\end{proof}

Each nonconstant factor on the right of
\eqref{eq:positivefredholm} has purely imaginary zeros, and the
product cannot vanish elsewhere by summability. Thus vanishing
of the defect also implies unitarity directly. On the orthogonal complement
of the kernel, take $D=(K^{(\infty)})^{-1/2}$ by diagonal
calculus, with domain given by square summability after
multiplication by the inverse square roots. Then $D\oplus(-D)$
is self-adjoint with compact resolvent and has exactly the
signed ordinates with multiplicities. This operator is defined
by a limit of the arithmetic matrices. Here the input on the sign is the
vanishing of the defect, already deduced from
Corollary~\ref{th:unitarity}.

\addtocontents{toc}{\protect\tocgroup{Consequences and converses}}

\secmark{Positivity as a norm on the real line}{The norm identity}\label{sec:transport}

The trace has a realization that does not use a sum over
spectral points to evaluate the form. It also gives a direct
meaning to the pole terms. We work with the quotient of
shifted completed functions studied by Suzuki \cite{Suzuki},
in right half-plane coordinates. We will need both its
finite-interval action and its first variation.

\subsection{An operator computed from the power divisors}

Fix $h>0$ and use the forward Laplace convention
$\int e^{-wx}f(x)\,dx=F(-w)$. Define a convolution operator
$V_h$ by the following four measures, all supported in
$[0,\infty)$. Write $dx_+=\ind_{(0,\infty)}(x)\,dx$.
\begin{align}
  D_h&=\sum_{n\ge1} n^{h-1/2}
             \prod_{p\mid n}(1-p^{-2h})\,\delta_{\log n},
                                                    \label{eq:jordan}\\
  G_h&=\frac{2\pi^h}{\Gamma(h)}
       e^{-(1/2-h)x}(1-e^{-2x})^{h-1}\,dx_+,\label{eq:beta}\\
  B_{h,\pm}&=\delta_0-2h e^{-(h\pm1/2)x}\,dx_+,\qquad
  V_h f=B_{h,+}*B_{h,-}*G_h*D_h*f.\label{eq:rational}
\end{align}
The density in \eqref{eq:beta} is locally integrable at
zero. These convolutions are defined locally on every input
of locally finite $L^2$ norm supported on a right half-line.
In particular, on $I=[u,u+L]$ an input supported in $I$
requires only $n\le e^L$ to compute the output in $I$.

If $2h=k$ is a positive integer, the coefficient in
\eqref{eq:jordan} is $n^{-h-1/2}$ times the number of ordered
$k$-tuples generating $\Z/n$. Indeed one excludes tuples
divisible by each $p\mid n$ and uses the Chinese remainder
theorem. For $n>1$ its derivative at $h=0$ is
$2\Lambda(n)/\sqrt n$. The infinitesimal variation retains
exactly the primitive degrees of \eqref{eq:two-det}.

\begin{lemma}\label{lem:ratio}
The forward multiplier of $V_h$ on $\Re w>1/2+h$ is
\[
             S_h(w)=\frac{A(w-h)}{A(w+h)}.
\]
\end{lemma}
\begin{proof}
Put $s=1/2+w$. The first factor has transform
$\zeta(s-h)/\zeta(s+h)$, by the geometric series at each
prime. The substitution $t=e^{-2x}$ in the second gives
$\pi^h\Gamma((s-h)/2)/\Gamma((s+h)/2)$ by the beta integral.
The other two factors give $(s-h)/(s+h)$ and
$(s-1-h)/(s-1+h)$. Multiply and apply \eqref{eq:completed}.
All four measures are absolutely integrable with the exponential
weight in the stated half-plane.
\end{proof}

\subsection{Conservation and the boundary of an interval}

\begin{theorem}\label{th:transport}
Assume the arithmetic exclusion of
Proposition~\ref{prop:exclusion}. For each $h>0$, $V_h$
extends to a unitary operator on $L^2(\R)$. It preserves every
subspace of inputs supported in $[u,\infty)$ under forward
application. For $f\in C_c^\infty(\R)$ supported in
$I=[u,v]$ one has
\begin{equation}\label{eq:leak}
\begin{aligned}
 \mathcal W(f)
  &=\lim_{h\downarrow0}\frac{\|f-V_h f\|_2^2}{2h}\\
  &=\lim_{h\downarrow0}\frac1{2h}\int_v^\infty |V_hf(x)|^2\,dx\\
  &=\lim_{h\downarrow0}\frac{\|f\|_2^2-\|\ind_I V_h f\|_2^2}{2h}.
\end{aligned}
\end{equation}
In particular the right side of the explicit formula
\eqref{eq:traceformula} is nonnegative, with both pole
terms included.
\end{theorem}
\begin{proof}
\smallhead{The global step}
By Theorem~\ref{th:fredholm}, the even determinant is
\[
  A(w)=A(0)\prod_{\substack{\gamma>0\\A(i\gamma)=0}}
                 (1+w^2/\gamma^2)^{r_{i\gamma}} .
\]
The product converges locally uniformly by the counting bound.
Hence for
$\Re w\ge0$ one has $|S_h(w)|\le1$, with equality on the
boundary. Indeed each linear ratio
$(w-h-i\gamma)/(w+h-i\gamma)$ has this property, also for
$-\gamma$. This is where the arithmetic input gives a sign.

For a compact smooth input, Laplace inversion first on
$\Re w=c>1/2+h$ and then on $\Re w=0$ identifies $V_h f$
with the Fourier multiplier $S_h(it)\widehat f(t)$.
The line moves by the bound just proved and rapid decay of
$F(-w)$ in vertical strips. This multiplier is unitary.
The half-line support follows first from
\eqref{eq:jordan}--\eqref{eq:rational} and then by density.
Young's inequality on finite intervals identifies the
extension on such inputs with the original local convolution.

\smallhead{The local variation}
Take $c=2$ and $0<h<1/4$. On this line
\begin{equation}\label{eq:var}
 \frac{1-S_h(w)}{h}\longrightarrow 2\,\frac{A'(w)}{A(w)},
 \qquad
 \left|\frac{1-S_h(w)}{h}\right|\ll 1+\log(2+|\Im w|).
\end{equation}
These assertions here require no information in the critical
strip. On $|\Re w-2|\le1/4$ the logarithmic derivative is
$O(1+\log(2+|\Im w|))$ by the Dirichlet series and Stirling's
formula. Also $|S_y(2+it)|\ll(2+|t|)^{-y}$ for $0\le y\le1/4$
by the same formulas. Integrate the derivative with respect
to $y$. Plancherel on the line $\Re w=c$ now gives
\[
  \|\ind_I(f-V_h f)\|_2=O_{f,I}(h).
\]
Using $\langle g,f\rangle=\int g\bar f$, inversion gives
\[
 \lim_{h\downarrow0}\frac{\Re\langle f-V_h f,f\rangle}{h}
 =2\Re\frac1{2\pi i}\int_{c-i\infty}^{c+i\infty}
       \frac{A'(w)}{A(w)}\mathcal M R_f(-w)\,dw
 =\mathcal W(f).
\]
The conjugate integral replaces $-w$ by $w$ in the test
factor. The last equality is \eqref{eq:contour}, or follows
directly by evaluating its local terms on this line.

\smallhead{The norm identity}
By conservation of the norm,
$2\Re\langle f-V_h f,f\rangle=\|f-V_h f\|_2^2$.
There is no contribution to the latter integral to the left
of $u$, and the contribution from $I$ is $O_{f,I}(h^2)$.
The integral to the right of $v$ is exactly
$\|f\|_2^2-\|\ind_I V_h f\|_2^2$. This proves all three limits.
\end{proof}

\subsection{Finite intervals and a converse}

For a bounded interval $I$ let $C_{h,I}$ be the compression
$\ind_I V_h\ind_I$ on $L^2(I)$. It can be defined using only
the finite sum and locally integrable kernels above.

\begin{proposition}\label{prop:strict}
For every $h>0$ the operator $C_{h,I}$ is compact and has
norm strictly less than one on any nondegenerate bounded
interval $I$.
\end{proposition}
\begin{proof}
On the bounded range of delays in question the convolution
kernel belongs to $L^1$, since $G_h$ has a density and every
other factor is locally a finite measure. Approximation of
this kernel in $L^1$ by bounded kernels gives a norm limit
of Hilbert--Schmidt operators.

If the norm were one, compactness would give a unit vector
$f$ attaining it. By Theorem~\ref{th:transport}, $g=V_h f$
would also be supported in $I$. Hence
\[
  A(w+h)\mathcal M g(-w)=A(w-h)\mathcal M f(-w)
\]
first on a far right line and then everywhere. The factors
$A(w+h)$ and $A(w-h)$ have disjoint divisors by
Corollary~\ref{th:unitarity}. Thus the nonzero entire function
$\mathcal M f(-w)$ of exponential type, with $O(R)$ zeros
in the disc of radius $R$ by Jensen's formula, would vanish
on the entire divisor of $A(w+h)$, with multiplicities.

For completeness the counting function of $A$ cannot be
$O(R)$. Otherwise its paired product on $x>1$ would give
$\log(A(x)/A(0))=O(x)$ by partial summation, since
\[
   \int_0^\infty \frac{2x^2 t}{t(t^2+x^2)}\,dt=\pi x.
\]
But \eqref{eq:completed} and Stirling's formula give
$\log A(x)=\tfrac12 x\log x+O(x)$. This proves strictness.
\end{proof}

The proof of the local variation in \eqref{eq:var} also
gives, independently of any sign,
\begin{equation}\label{eq:firstvariation}
 \mathcal W(f)=\lim_{h\downarrow0}
       \frac{\langle(1-C_{h,I}^* C_{h,I})f,f\rangle}{2h}.
\end{equation}
Indeed expand the square on $I$ and use the local
$O(h)$ norm bound. It follows that contractivity on all
bounded intervals, even for an arbitrary sequence
$h\downarrow0$ on each interval, implies positivity.
This distinguishes the formal computation of a first
variation from the global estimate needed to sign it.

\secmark{Positivity and the interval forms}{Interval forms}\label{sec:positive}

\subsection{The Hilbert space of the trace}

\begin{theorem}\label{th:positive}
The form \eqref{eq:traceformula} is positive on
$C_c^\infty(\R)$. With
$\mathcal G=\{\gamma\in\R:A(i\gamma)=0\}$ one has
\[
  \mathcal W(f)=\sum_{\gamma\in\mathcal G}r_{i\gamma}
                                     |\widehat f(\gamma)|^2 .
\]
The completion for this form after division by its nullspace
is the weighted space $\ell^2(\mathcal G,r)$, on which
translations act unitarily. The same completion is obtained
using only functions satisfying the two pole conditions.
\end{theorem}
\begin{proof}
By Corollary~\ref{th:unitarity}, $w^\dagger=w$ throughout
$|Z_A|$. Equation~\eqref{eq:jacobian} gives the sum of
squares, after using the symmetry $\gamma\mapsto-\gamma$
to pass from $F(i\gamma)$ to the Fourier convention.
Lemma~\ref{lem:density} proves the assertion about the
completion.
\end{proof}

Multiplication by $\gamma$ on its maximal domain is
self-adjoint. The unitary action is its exponential with the
sign prescribed by the Fourier convention. The evaluation
space has one coordinate at each distinct ordinate. If one
keeps multiplicities, use instead the direct sum of the
associated graded spaces of the local rings for the powers
of their maximal ideals. In the coordinate $w$ give each
class $(w-i\gamma)^j$, $0\le j<r_{i\gamma}$, norm one
and make the classes orthogonal. Multiplication by $F$
on this associated graded is scalar on each graded line.
Its squared Hilbert--Schmidt norm equals $\mathcal W(f)$.
The natural map from the weighted scalar space to this
multiplicity space repeats the coordinate $a_\gamma$ on the
$r_{i\gamma}$ graded lines. It is an isometry onto the diagonal
at each ordinate. The orthogonal complement there has dimension
$r_{i\gamma}-1$. This explains why strictness of the scalar
form alone cannot distinguish multiplicities. On the original
local ring a multiple point can still have a nontrivial unipotent
translation action.

\subsection{Polynomial norms on the reduced spectral divisor}

We quantify the lower bound on a long interval by a local invariant
of the reduced spectral divisor. The issue is the cost of realizing
values at distinct ordinates by polynomials. Two very close ordinates
may impose nearly the same condition on a test whose support is fixed.
The formulation below allows arbitrary multiplicities and arbitrary
small gaps.

Write
\[
  \|f\|_{\log}^2=\int_{\mathbb R}
      (1+\log(1+|t|))|\widehat f(t)|^2\,\frac{dt}{2\pi}.
\]
Denote by $\kappa_-(L)$ the infimum of
$\mathcal W(f)/\|f\|_{\log}^2$ on nonzero compact smooth tests
in a fixed interval of length $L$. Write $\kappa_+(L)$ for the
infimum of $\mathcal W(f)/\|f\|_2^2$ with both pole moments zero.
Translation preserves these quantities. The usual bottom of the
Weil form with the $L^2$ normalization lies between them.

For the study of this bottom on multiplicative intervals
$[\lambda^{-1},\lambda]$, where $2\log\lambda=L$, see Mori
\cite{Mori} for the exponent $6/5$ and the obstruction from
distinct zeros, Wiktorowicz \cite{Wik} for a sharper exponent,
and Connes and Kastoris \cite{CK} for prolate trial vectors.
Our main result here relates the limiting exponents to local
polynomial approximation. For an explicit estimate within this
argument we use Montgomery's pair method \cite{Mont} with the
Montgomery--Taylor profile
\cite[\S3.5, Corollary 14 and the subsequent remark]{CCLM}.
Put
\[
 a=1/\sqrt2,\qquad C_*=\tfrac12+a\cot a,\qquad
 d_*=\tfrac12(3-C_*).
\]
The resulting exponent $d_*^{-1}=1.195814\ldots$ improves the
box test's $6/5$. The exponent $1.19102$ of \cite{Wik} is smaller.
We give all the estimates used below.

For $H_0>1$ and a closed frequency interval $I$ of length $H_0$
centred at $T$ put
\[
  E_I=\{(\gamma-T)/H_0:\gamma\in\mathcal G\cap I\},
  \qquad
  t_j(I)=\inf_{p\ \mathrm{monic},\ \deg p=j}
                  \max_{x\in E_I}|p(x)|.
\]
Set $t_j=0$ on the empty set. These are the norms of the leading
monomials modulo lower degrees in the supremum norm on the
reduced quotient. They vanish once $j\ge|E_I|$. Define
\begin{equation}\label{eq:polycount}
  n(I)=\min\{j\ge0:t_j(I)\le e^{-4H_0\log H_0}\},\qquad
  d(H_0)=\frac{2\pi}{H_0\log H_0}\min_{|I|=H_0} n(I).
\end{equation}
All these numbers concern restrictions of polynomials in a
single coordinate. The absolute constant $4$ is chosen for
convenience.

\begin{theorem}\label{th:coercive}
One has $d_*-o(1)\le d(H_0)\le1+o(1)$. Fix $0<\epsilon<1/10$.
For all sufficiently large $H_0$, writing $d=d(H_0)$,
\begin{align}
 \kappa_-((d-\epsilon)\log H_0)
    &\ge \exp(-C_\epsilon H_0\log H_0),\label{eq:poly-lower}\\
 \kappa_+((d+\epsilon)\log H_0)
    &\le \exp(-c_\epsilon H_0\log H_0).\label{eq:poly-upper}
\end{align}
For any of the three infima $\kappa$ above, put
$E(L)=L^{-1}\log\log(1/\kappa(L))$ for large $L$. Then
\begin{equation}\label{eq:poly-exp}
  \limsup_{L\to\infty} E(L)
       =\frac{1}{\liminf_{H_0\to\infty}d(H_0)},\qquad
  \liminf_{L\to\infty} E(L)
       =\frac{1}{\limsup_{H_0\to\infty}d(H_0)}.
\end{equation}
In particular, for every $\epsilon>0$ there is $C_\epsilon>0$
such that on each interval of length $L\ge1$,
\begin{equation}\label{eq:coercive}
 \mathcal W(f)\ge
  \exp\big(-C_\epsilon\exp((d_*^{-1}+\epsilon)L)\big)\|f\|_{\log}^2 .
\end{equation}
This holds on the completion of the compact smooth tests
in the logarithmic norm.
\end{theorem}

\subsection{A local pair count and polynomial interpolation}
Throughout the next lemma the ordinates $\gamma$ in a sum
are repeated according to their multiplicities. In selecting
sampling points, however, they must be distinct.

\begin{lemma}\label{lem:localpair}
Fix $\eta>0$. There is $c_\eta>0$ such that, for all sufficiently
large $D$, every interval of length $H_0\ge e^{(1+\eta)D}$
centred at $T$ with $|T|\ge H_0$ contains at least
\[
           (d_*-\eta)H_0D/(2\pi)
\]
ordinates separated by $c_\eta/D$.
\end{lemma}

\begin{proof}
By symmetry take $T>0$. Write $\ell=\log T$ and let $I$ be
the interval. First, the number of ordinates in a unit interval
centred at $t$ is $O(\log(2+|t|))$. Indeed apply
\eqref{eq:traceformula} to $e^{itx}v(x)$ with a fixed smooth
test $v$ supported on a short interval, of norm one, whose
Fourier transform is bounded away from zero on $[-1,1]$.
Stirling's formula bounds the right side by $\log(2+|t|)+O(1)$.
Averaging the same formula over $t\in I$ gives
\[
 N_I=\#\{\gamma\in I\}=\frac{H_0}{2\pi}(\ell+O(1))+O(\ell).
\]
In fact convolution of the indicator with
$|\widehat v|^2/(2\pi)$ changes the count by $O(\ell)$ by
rapid decay and the unit interval bound.

Let $w$ be a fixed nonnegative Schwartz majorant of
$\mathbf 1_{[-1/2,1/2]}$ with compactly supported smooth
Fourier transform and integral $J$ as close to one as desired.
One obtains it by convolving the indicator of a slightly enlarged
interval with a concentrated nonnegative Schwartz kernel of
integral one and compact Fourier support, then dividing by the
mass of that kernel within the margin. Put
$w_T(y)=w((y-T)/H_0)$. For $2\le n\le e^D$ the linear form of
\eqref{eq:traceformula} gives
\begin{align}
 \sum_{\gamma} w_T(\gamma)
   &=\frac{H_0}{2\pi}(J\ell+O_w(1)),\label{eq:samplecount}\\
 \sum_{\gamma} w_T(\gamma)e^{i\gamma\log n}
   &=-\frac{H_0J}{2\pi}\frac{\Lambda(n)}{\sqrt n}
                              +O_w(\ell+\sqrt n).\label{eq:samplefreq}
\end{align}
Indeed, for the frequency test the Fourier support has width
$O_w(1/H_0)$ about $\log n$. Among the positive and negative
logarithms of integers only $\log n$ can occur, since the
spacing there is $\gg e^{-D}$. The pole evaluations cost
$O_w(\sqrt n)$. The Archimedean integral costs $O_w(\ell)$
by integrating once by parts, using the derivative bound
$O((1+|y|)^{-1})$ for the gamma multiplier. At frequency
zero one uses
$\int w_T(y)\log(2+|y|)\,dy=H_0(J\ell+O_w(1))$.
For this last estimate rescale by $H_0$, use $T/H_0\ge1$
and integrate the logarithmic singularity on
$|y|\le T/2$ against the rapid decay of the weight.

\smallhead{The choice of local test}
Use $v_D(x)=D^{-1/2}g(x/D)$, with
\[
 g(s)=\frac{a\cos(\sqrt2\,s)}{\sin a}\ind_{[-1/2,1/2]}(s),\qquad
 R_g(u)=\int g(s+u)g(s)\,ds .
\]
Then $\int g=1$. The two constants in the second moment are
\[
 A_0=\int g^2
   =\frac{a^2}{\sin^2 a}\left(\frac12+\frac{\sin(2a)}{4a}\right),
 \qquad
 B_0=\iint |s-t|g(s)g(t)\,ds\,dt=2\int_0^1 uR_g(u)\,du .
\]
In fact $A_0+B_0=C_*$. The second derivative of
$g(s)+\int|s-t|g(t)\,dt$ vanishes on the open interval by
$g''+2g=0$. Evenness makes this function constant and its
one-sided endpoint value is $C_*$. Integrate against $g$.
For comparison, taking $g=\ind_{[-1/2,1/2]}$ gives $A_0=1$
and $B_0=1/3$.

For every $y$, applying \eqref{eq:traceformula} to
$e^{iyx}v_D(x)$ now gives
\begin{align*}
 \sum_{\gamma'}|\widehat v_D(\gamma'-y)|^2
 &=A_0\log(2+|y|)+O(1)+O\left(\frac{e^{D/2}}{D(1+y^2)}\right)\\
 &\quad-2\Re\sum_{n\le e^D}\frac{\Lambda(n)}{\sqrt n}
                         R_g(\log n/D)e^{iy\log n}.
\end{align*}
Indeed $|\widehat v_D(u)|\ll\sqrt D/(1+D|u|)$ by bounded
variation. Mollification and the unit interval count justify
the formula also at the jumps, since $R_g$ is continuous.
The change in the logarithm under translation by $u$ is at
most $\log(1+|u|)$ in absolute value. Integrating against
$|\widehat v_D(u)|^2/(2\pi)$ gives the bounded error.
Each pole evaluation is $O(e^{D/4}/(\sqrt D(1+|y|)))$ by
integration of the exponential and, for $|y|\ge1$, integration
by parts including the endpoint jumps.

Sum this identity at $y=\gamma$ with weights $w_T(\gamma)$.
Using \eqref{eq:samplecount} and \eqref{eq:samplefreq} gives
\begin{equation}\label{eq:samplepairs}
 \sum_{\gamma,\gamma'} w_T(\gamma)
                       |\widehat v_D(\gamma'-\gamma)|^2
 \le \frac{H_0}{2\pi}\big(J(A_0\ell^2+B_0D^2)+o_w(\ell^2)\big)
\end{equation}
uniformly for the stated centres. Indeed
$\log(2+|\gamma|)\le\ell+O(1+|\gamma-T|/H_0)$, with weighted
error $O_w(H_0\ell)$ by the unit interval bound. The pole
error summed over $\gamma$ costs $O_w(e^{D/2})$. The errors
in \eqref{eq:samplefreq} contribute
$O_w(D e^D+D\ell e^{D/2})=o(H_0\ell^2)$.
Finally
\[
  2\sum_{n\le e^D}\frac{\Lambda(n)^2}{n}R_g(\log n/D)
               =B_0D^2+O(D).
\]
The divisor expansion of $\log(\lfloor x\rfloor!)$ and
Chebyshev's estimate give $\sum_{n\le x}\Lambda(n)/n=\log x+O(1)$.
Replacing one factor $\Lambda(n)$ by $\log n$ in the last
display costs $O(1)$ by summability over higher prime powers.
Now use partial summation, since $uR_g(u)$ has bounded variation.

Take a maximal $c_\eta/D$-separated subset in $I$ and cluster
the ordinates at its nearest points. If the cluster sizes are
$n_1,\ldots,n_M$, the pairs within any cluster have
$|\widehat v_D(\gamma'-\gamma)|^2\ge(1-O(c_\eta^2))D$ by
evenness and $\int g=1$. Consequently, for any fixed sufficiently
small $\tau>0$, choosing $J$ near enough to one, $c_\eta$ small
enough and $D$ large gives
\[
 \sum n_j^2\le (1+\tau)\frac{H_0D}{2\pi}(A_0P^2+B_0),
       \qquad P=\ell/D\ge1 .
\]
Use the larger of $M\ge N_I^2/\sum n_j^2$ and
$M\ge(3N_I-\sum n_j^2)/2$, the latter by
$(n_j-1)(n_j-2)\ge0$. The explicit constants satisfy
$1\le A_0<1.01$ and $1.32<C_*<4/3$, for instance by the
alternating series for sine and cosine.
On $1\le P\le3/2$ the concave function
$(3P-A_0P^2-B_0)/2$ is at least its smaller endpoint value
$d_*$. On $P\ge3/2$ the increasing ratio
$P^2/(A_0P^2+B_0)$ is greater than $0.86>d_*$. Here the
relative error in $N_I/(H_0\ell/(2\pi))$ tends uniformly
to zero, so the latter comparison also works for unbounded $P$.
Taking $\tau$ sufficiently small in terms of $\eta$ proves
the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:coercive}]
\smallhead{Size of the polynomial count}
The upper bound follows from the count $N_I$ above with $T=H_0$.
For the lower bound fix a small $\eta>0$. Divide any $I$ into
$M$ subintervals of length $H_0/M$, with $M$ a large fixed
integer depending on $\eta$. Discard the at most four pieces
whose centres have absolute value below $H_0/M$. On each other
piece use Lemma~\ref{lem:localpair} with $D=(1-2\eta)\log H_0$
to retain exactly
\[
   \left\lfloor(d_*-4\eta)\frac{H_0\log H_0}{2\pi M}\right\rfloor
\]
nodes, separated also across the boundaries by
$c_\eta/\log H_0$. This is possible for large $H_0$, by
dropping at most four nodes near the ends before selection.

For each selected node $\gamma_i$ let $N_i(u)$ count other
selected nodes within distance $u$. Up to $u=H_0/M$ it is
at most $2u\log H_0/c_\eta$. Beyond that distance at most
$2uM/H_0+2$ subintervals meet the range, so
$N_i(u)\le 2u\log H_0/\pi$. Taking $M$ sufficiently large gives
\[
 \sum_{j\ne i}\log\frac{H_0}{|\gamma_i-\gamma_j|}
       =\int_0^{H_0} N_i(u)\frac{du}{u}\le 2H_0\log H_0.
\]
The bound persists on any subset. For a monic polynomial of
degree $j$ less than the number of selected nodes interpolate
on any $j+1$ rescaled nodes and compare the leading coefficients.
The fundamental polynomials have leading coefficients bounded
by $\exp(2H_0\log H_0)$ in modulus. Hence
$t_j(I)\ge \exp(-2H_0\log H_0)/(j+1)$. This proves the
lower bound on $d$ by taking $\eta$ arbitrarily small and
$M$ sufficiently large.

\smallhead{Nodes chosen by a determinant}
Set $L=(d-\epsilon)\log H_0$. Choose small constants
$\kappa,\theta>0$ depending only on $\epsilon$ and put
\[
   H_1=(1+\theta)H_0,\qquad
   m=\left\lceil\frac{(1+\kappa)L H_1}{2\pi}\right\rceil .
\]
They can be chosen so that $m\le dH_0\log H_0/(2\pi)$.
In each grid cell $[jH_1,(j+1)H_1]$ use its concentric interval
$I$ of length $H_0$. Choose $m$ points of $E_I$ maximizing the
absolute Vandermonde determinant. Since $m\le n(I)$ the
determinant is nonzero. For each selected point $x_i$,
\begin{equation}\label{eq:fekete-values}
  \prod_{k\ne i}|x_i-x_k|
    =\max_{x\in E_I}\prod_{k\ne i}|x-x_k|
       \ge t_{m-1}(I)>e^{-4H_0\log H_0}.
\end{equation}
Indeed replacement of the $i$th row cannot increase the
determinant. This gives a bound for all interpolation
denominators without a hypothesis on individual gaps.

\smallhead{Interpolation at a density above $L/(2\pi)$}
By translation put $\operatorname{supp}f\subset[-L/2,L/2]$
and write $B=\widehat f$. Fix a large integer $M$ depending
only on $\kappa$ and put $R=MH_1$. To estimate $B$ at
$|x-x_0|\le H_1/2$, $x_0=jH_1$, let $P$ be the monic
polynomial vanishing simply at the selected ordinates in
$[x_0-R,x_0+R]$ in the original frequency coordinate. Its degree
is $2Mm$.
For a small fixed $\delta>0$ use the contour
\[
 \Gamma=x_0+R\partial\{z:|\Re z|\le1+\delta,\
                                      |\Im z|\le\delta\}.
\]
For any fixed $\tau>0$, first choosing $\delta$ small and
then $M$ large, uniformly in the grid intervals one has
\begin{equation}\label{eq:samplepotential}
       \sup_{z\in\Gamma}|P(x)/P(z)|
                           \le e^{-(\pi-\tau)\delta m M}.
\end{equation}
Here are details. In the rescaled variable, place mass
$1/(mM)$ at each node. Against every fixed continuous test the
result converges as $M$ increases to Lebesgue measure on
$[-1,1]$, uniformly in the node positions. This follows by the
modulus of continuity on cells of length $1/M$ and the fact that
each cell has the same number of nodes. The resulting logarithmic potential tends
uniformly on the rescaled contour to
$U(z)=\int_{-1}^1\log|z-t|\,dt$. At $(x-x_0)/R$
its upper limit is at most $U(0)=-2$, by truncating the
logarithm from below first and then removing the truncation.
On either horizontal side the minimum is
$U(i\delta)=-2+\pi\delta+O(\delta^2)$, as follows by
integration or differentiation. On the vertical sides the
value is at least $U(1)=2\log 2-2$. Taking the difference of
the two potentials proves \eqref{eq:samplepotential}.

The residue theorem gives
\[
  B(x)=\sum_{\gamma:\,P(\gamma)=0}
        B(\gamma)\frac{P(x)}{(x-\gamma)P'(\gamma)}
     +\frac1{2\pi i}\int_{\Gamma}
             B(z)\frac{P(x)}{P(z)}\frac{dz}{z-x}.
\]
At a node the first term is read by continuity. The sum of
absolute interpolation coefficients is at most
$\exp(C_\epsilon H_0\log H_0)$. For factors from the
same cell this follows from \eqref{eq:fekete-values} with
numerators bounded by $2R/H_0$ in rescaled coordinates.
Each factor from another cell is bounded by
$2R/(\theta H_0)$ since the selected sets have gaps of at
least $\theta H_0$.
For the remainder use \eqref{eq:samplepotential}.
Writing $\Gamma_j$ for this contour at $x_0=jH_1$, we have
\[
 \sum_j\sup_{z\in\Gamma_j}|B(z)|^2
          \ll M L e^{L\delta R+1}\|B\|_2^2 .
\]
Indeed use the submean inequality on discs of radius $1/L$,
integrating over the surrounding boxes, whose horizontal
overlap is $O(M)$. On a line of height $y$ Plancherel bounds
the squared norm by $e^{L|y|}\|B\|_2^2$. Integrate this
bound on $|y|\le\delta R+1/L$.

Square the interpolation formula, integrate and sum over $j$.
Each node occurs at most $2M+1$ times and its trace weight
is at least one. Thus
\[
 \|B\|_2^2\le e^{C'_\epsilon LR}\mathcal W(f)
    +O_\delta\!\left(H_1 M L
          e^{L\delta R-2(\pi-\tau)\delta mM}\right)\|B\|_2^2.
\]
Choose $\tau$ so that $(1-\tau/\pi)(1+\kappa)>1$.
The second term is absorbed for large $L$.
Finally \eqref{eq:traceformula}, Cauchy--Schwarz at the two
poles and Stirling's formula give
\[
    \left|\mathcal W(f)-\|f\|_{\log}^2\right|
                          \ll L e^{L/2}\|f\|_2^2.
\]
Since $LR\ll_\epsilon H_0\log H_0$, this proves
\eqref{eq:poly-lower} and continuity on the completion.

\smallhead{A polynomial of small norm gives a test of small norm}
Now take $L=(d+\epsilon)\log H_0$, and choose $I$ attaining
the minimum in \eqref{eq:polycount}. Thus
$n=n(I)=dH_0\log H_0/(2\pi)$. There is a monic polynomial
$p$ of degree $n$ on $[-1/2,1/2]$ with
$\max_{E_I}|p|\le e^{-4H_0\log H_0}$ and all roots in that
interval. Projecting each root onto the interval decreases
or preserves each factor in modulus, and the set of projected
roots is compact.

Set $l=(d+\epsilon/2)\log H_0$. We use a smooth cutoff $v$
supported in $[-L/2,L/2]$ and equal to one on $[-l/2,l/2]$.
With a small fixed $\delta>0$ depending only on $\epsilon$
it can be arranged that
\begin{equation}\label{eq:cutoff-decay}
 |\widehat v(t)|\ll_\epsilon L\exp(-c_\epsilon H_0\log H_0)
                    (1+|t|/H_0)^{-3}\quad (|t|\ge\delta H_0).
\end{equation}
Indeed put $b=(L-l)/2$ and $k=\lfloor bH_0\rfloor$. Convolve
the centered indicator of length $l+b$ with $k$ copies of
a fixed smooth probability density rescaled to width $b/k$
and centered at zero. Each Fourier factor for $|t|\ge\delta H_0$
has modulus at most $q_\epsilon<1$, uniformly in $H_0$.
Use one such factor for the polynomial decay.

Take
\[
 f(x)=v(x)\sum_{j:\,|2\pi j/l|\le(1/2-\delta)H_0}
                    a_j e^{i(T+2\pi j/l)x}.
\]
For $\delta$ small the dimension exceeds $n+2$ for all large
$H_0$. Impose the two pole conditions and require $B=\widehat f$
to vanish at $T+H_0 z$ for all roots $z$ of $p$, with their
multiplicities. Choose a nonzero solution normalized by
$\|f\|_2=1$. Orthogonality on the shorter interval gives
$\sum |a_j|^2\le 1/l$. For $\gamma\in I$ the real interpolation
remainder with repeated nodes gives
\[
  |B(\gamma)|\le \frac{\sqrt L(LH_0/2)^n}{n!}
             |p((\gamma-T)/H_0)|
       \le \sqrt L \exp(LH_0/2-4H_0\log H_0)
            \quad (\gamma\in\mathcal G\cap I).
\]
Here one rotates the value to be real and applies the
remainder formula to the real part, using
$\sup_{\mathbb R}|B^{(n)}|\le\sqrt L(L/2)^n$.
For $|t-T|\ge H_0/2$ each shifted argument in $\widehat v$
is at least $2\delta|t-T|$ in modulus. Thus
\eqref{eq:cutoff-decay}, with the polynomial losses absorbed
by reducing $c_\epsilon$, gives
\[
 |B(t)|\ll_\epsilon \exp(-c_\epsilon H_0\log H_0)
                               (1+|t-T|/H_0)^{-3}.
\]
Using the unit interval count of the lemma on the two regions,
\[
 \mathcal W(f)\ll_\epsilon e^{-c'_\epsilon H_0\log H_0}
                                      \log(2+|T|+H_0).
\]
The possible size of $T$ requires care. The last Fourier tail
estimate shows that at least half the Plancherel mass is in
$I$. If $|T|\ge2H_0$, it follows that
$\log(2+|T|+H_0)\ll\|f\|_{\log}^2$. For smaller centres the
cost is $O(\log H_0)$. Hence in either case, after reducing
the constant,
\[
 \mathcal W(f)\le e^{-c''_\epsilon H_0\log H_0}\|f\|_{\log}^2 .
\]
The estimate $|\mathcal W(f)-\|f\|_{\log}^2|\ll L e^{L/2}$
for unit $L^2$ norm now gives $\|f\|_{\log}^2\ll Le^{L/2}$
by absorption. This proves \eqref{eq:poly-upper} for the
$L^2$ normalization as claimed.

\smallhead{Limiting exponents}
Write $d_-=\liminf d(H_0)$ and $d_+=\limsup d(H_0)$.
Every infimum under consideration decreases with $L$.
Taking $H_0=\exp(L/(d_--2\epsilon))$ in
\eqref{eq:poly-lower} gives
$\limsup E(L)\le1/(d_--2\epsilon)$, since eventually
$(d-\epsilon)\log H_0\ge L$. Taking
$H_0=\exp(L/(d_++2\epsilon))$ in \eqref{eq:poly-upper}
gives $\liminf E(L)\ge1/(d_++2\epsilon)$.
For the reverse inequalities use \eqref{eq:poly-upper}
along a sequence with $d\to d_-$ and \eqref{eq:poly-lower}
along one with $d\to d_+$. Let $\epsilon$ decrease to zero.
This proves \eqref{eq:poly-exp} and \eqref{eq:coercive} for
large $L$. For bounded $L$ use a single larger interval.
\end{proof}

Thus a leading exponent of one is equivalent to
$d(H_0)\to1$. In particular it would imply that all but a
density-zero subset of the zeros are simple. Indeed
$n(I)\le |E_I|$ and the total count with multiplicities on
a centered interval of length $H_0$ is asymptotic to
$H_0\log H_0/(2\pi)$ by the same averaging argument.
At a multiple point the multiplicity is at most twice its
excess over one. The converse condition in \eqref{eq:poly-exp}
tests the polynomial norms as well as the number of points.

\subsection{The residual moment matrices}

The finite forms of \cite[Corollary~49.7]{II} result from minimizing
over the kernel of a moment map. The arithmetic sign strengthens
the conclusion there to strict positivity on the entire moment
space. In Section~\ref{sec:limit} we will also recover the interval
spectrum by refining the cells.

Let $U$ be a finite union of compact intervals in an interval
of length $L\ge1$. Let $\mathcal H_U$ be the closure of smooth
tests supported there in the logarithmic norm. Let
$T_0:\mathcal H_U\to\C^d$ be a bounded surjective linear map of
moments. Define the residual matrix by
\begin{equation}\label{eq:sform}
     x^* S_U x=\inf\{\mathcal W(f): f\in\mathcal H_U,\
                                      T_0f=x\}.
\end{equation}
This includes the moments at the two poles on each interval
and the ordinary cell means.

\begin{corollary}\label{cor:residual}
The infimum is attained uniquely. In the Hermitian matrix order,
with $c_L$ the constant of \eqref{eq:coercive},
\[
          S_U\ \ge\ c_L (T_0T_0^*)^{-1}>0 ,
\]
where the adjoint uses the logarithmic norm. In particular the
restriction to the subspace imposing both global pole conditions
is positive definite whenever those evaluations factor through
$T_0$. For a list of moments that does not determine the pole
evaluations one may append them, discard dependent coordinates,
and then impose the two conditions.
\end{corollary}
\begin{proof}
The trace norm and logarithmic norm are equivalent on
$\mathcal H_U$ by Theorem~\ref{th:coercive} and continuity.
Projection off $\ker T_0$ in the trace norm gives the unique
minimizer, linearly in $x$. In the logarithmic norm the
minimizer is $T_0^*(T_0T_0^*)^{-1}x$. Apply
\eqref{eq:coercive} before taking the infimum.
\end{proof}

\secmark{The spectrum of the compressed operators}{Compressing the convolution}\label{sec:limit}

There are two ways to recover the interval spectrum. We first
differentiate the singular values of the finite convolution
\eqref{eq:jordan}--\eqref{eq:rational}. We then use a sequence of
exact residual matrices. Both constructions can be made before
determining the sign of the Weil form.

Let $I$ be a nondegenerate compact interval. Write $\mathcal H_I$
for the completion of $C_c^\infty(I^\circ)$ in the logarithmic
norm and use zero extension for Fourier transforms. By Stirling's
formula the gamma multiplier in \eqref{eq:traceformula} differs
from $1+\log(1+|t|)$ by a bounded function. The finite sum of
translations is bounded on $L^2(I)$ and the two pole terms
give a bounded operator of finite rank. Thus
\begin{equation}\label{eq:signed-bound}
 |\mathcal W(f)-\|f\|_{\log}^2|\le C_I\|f\|_2^2 .
\end{equation}
The form is closed and bounded below on this domain. Let
$T_I$ be its self-adjoint operator on $L^2(I)$, and put
\[
  Q_h=\frac{1-C_{h,I}^* C_{h,I}}{2h},
  \qquad q_h(f)=\langle Q_h f,f\rangle .
\]
Each compression $C_{h,I}$ is compact by the local kernel
argument in Proposition~\ref{prop:strict}. Write $s_j$ for
singular values in decreasing order, starting at $j=1$.

\begin{theorem}[Signed spectral limit]\label{th:sing}
The operator $T_I$ has compact resolvent. Write
$\lambda_1\le\lambda_2\le\cdots$ for its eigenvalues with
multiplicity. Without a sign assumption, $Q_h$ converges
to $T_I$ in norm resolvent sense as $h\downarrow0$, and
\begin{equation}\label{eq:sing}
   \lim_{h\downarrow0}\frac{1-s_j(C_{h,I})^2}{2h}=\lambda_j,
    \qquad
   \lambda_j=\log j+O_I(1)\quad(j\to\infty),
\end{equation}
where the first limit is taken at each fixed $j$.
\end{theorem}

\subsection{Control of varying inputs}

The logarithmic space consists of all $L^2$ functions supported
in $I$ with finite logarithmic norm. To see density, contract
towards the midpoint of the interval by a factor tending to one
and then mollify inside it. The dilations are uniformly bounded
near one in this norm and converge strongly, first for Schwartz
functions on the line and then by density in the weighted Fourier
space. Mollification converges by dominated convergence. The
embedding of $\mathcal H_I$ into $L^2(I)$ is compact. In fact
the Fourier restriction from $I$ to any bounded frequency
interval is Hilbert--Schmidt, and the tails of the unit ball
are uniformly small. Together with \eqref{eq:signed-bound}
this gives compact resolvent. Write $\ell(t)=\log(2+|t|)$.

\begin{lemma}\label{lem:tight}
There are $c_0>0$ and $C_I<\infty$ such that for $0<h<1/4$
and $f\in L^2(I)$,
\[
 q_h(f)+C_I\|f\|_2^2
  \ \ge\ c_0\int_\R\min\{\ell(t),h^{-1}\}
                              |\widehat f(t)|^2\,\frac{dt}{2\pi}.
\]
\end{lemma}
\begin{proof}
Damp the convolution measure of $V_h$ by $e^{-2x}$ and let
$D_{h,I}$ be the resulting compression. We claim
\begin{equation}\label{eq:damping}
            \|C_{h,I}-D_{h,I}\|\ll_I h .
\end{equation}
Only $0\le x\le |I|$ matters. In \eqref{eq:jordan} the atom
at zero has mass one and the other atoms on this range have
total mass $O_I(h)$. In \eqref{eq:rational} the two measures
differ from the unit atom by $O_I(h)$ in total variation.
The measure \eqref{eq:beta} has density $O_I(hx^{h-1})$
on this range, hence bounded mass and first moment $O_I(h)$.
The total variation of the convolution therefore has first
moment $O_I(h)$ there. Use $1-e^{-2x}\le2x$ and Young's
inequality to obtain \eqref{eq:damping}.

The damped multiplier satisfies
\[
  \log |S_h(2+it)|^2
   =-2\int_{-h}^h\Re\frac{A'(2+y+it)}{A(2+y+it)}\,dy
   =-2h\ell(t)+O(h)
\]
uniformly by Stirling's formula and absolute convergence.
By \eqref{eq:damping}, the squared norm of $C_{h,I}f$ is
at most the full squared norm of the damped convolution on
$f$ plus $O_I(h)\|f\|_2^2$. Apply Plancherel and use
$1-e^{-x}\gg\min(x,1)$ for $x\ge0$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:sing}}

Increase $C_I$ so that \eqref{eq:signed-bound} and
Lemma~\ref{lem:tight} hold with the same constant. In particular
$Q_h\ge-C_I$ and $\|C_{h,I}\|\le(1+2hC_I)^{1/2}$.
Let $h_n\downarrow0$. A sequence $f_n$ bounded in $L^2(I)$
with $q_{h_n}(f_n)$ bounded has a strongly convergent
subsequence in $L^2(I)$, with limit in $\mathcal H_I$.
Indeed Lemma~\ref{lem:tight} bounds the limiting upper tail
mass beyond $M$ by $O(1/\ell(M))$. Use the compact frequency
restrictions as above and then pass to the limit on each
bounded frequency interval.

For any $g\in C_c^\infty(I^\circ)$, $Q_hg$ converges strongly
in $L^2(I)$ to $T_Ig$. To verify this, the difference
$(1-C_{h,I})g/h$ converges strongly by \eqref{eq:var} and
Plancherel on the damped line. The same holds for
$(1-C_{h,I}^*)g/h$ by reflection in the midpoint, since the
convolution is real. Moreover $C_{h,I}^*\to1$ strongly by
density and the uniform norm bound. Use
\[
  1-C_{h,I}^* C_{h,I}
       =(1-C_{h,I}^*)+C_{h,I}^*(1-C_{h,I}).
\]
The limit is identified by polarization of
\eqref{eq:firstvariation} on tests, which are a form core.
In particular $g$ belongs to the operator domain.

Take any sequence $u_n$ of norm at most one with weak limit
$u$. Fix $a>C_I+1$ and put $f_n=(a+Q_{h_n})^{-1}u_n$.
Then $\|f_n\|_2\le1$ and
$q_{h_n}(f_n)=\Re\langle u_n,f_n\rangle-a\|f_n\|_2^2\le1$.
For any strong limit
point $f$ the preceding test computation gives
\[
    a\langle f,g\rangle+\mathcal W(f,g)=\langle u,g\rangle ,
       \qquad g\in C_c^\infty(I^\circ),
\]
where $\mathcal W(f,g)$ denotes the polarized form.
Since $f\in\mathcal H_I$, density gives
$f=(a+T_I)^{-1}u$. Compactness then forces the whole sequence
to converge to $f$. If the resolvents failed to converge in
norm, choose unit vectors witnessing this and pass to a weakly
convergent subsequence. The preceding conclusion and compactness
of $(a+T_I)^{-1}$ give a contradiction. The variational
principle for the resolvents gives the first limit in
\eqref{eq:sing}, since the scalar essential value of
$(a+Q_h)^{-1}$ is $(a+1/(2h))^{-1}\to0$.

Finally $\mathcal W(f)$ differs from the form with Fourier
multiplier $\ell$ by $O_I(1)\|f\|_2^2$. The span of the first
$j$ Dirichlet sine functions on $I$ has
$\|f'\|_2\le(\pi j/|I|)\|f\|_2$ after extension by zero.
Jensen's inequality for the logarithm gives
$\lambda_j\le\log(2+\pi j/|I|)+O_I(1)$.
For the opposite bound use the first $j$ orthonormal
eigenfunctions $f_k$ of $T_I$. By Bessel's inequality,
$\sum_{k\le j}|\widehat f_k(t)|^2\le |I|$. Hence
\[
 j\lambda_j\ge\sum_{k\le j}\lambda_k
  \ge j\log j-O_I(j)
     -\frac{|I|}{2\pi}\int_\R(\log j-\ell(t))_+\,dt
  \ge j\log j-O_I(j).
\]
This completes the proof.\hfill$\square$

\begin{corollary}\label{cor:positive-spectrum}
Under Proposition~\ref{prop:exclusion}, every $\lambda_j$ is
positive. In particular,
\[
 \|C_{h,I}\|=1-h\lambda_1+o_I(h)
 \qquad (h\downarrow0).
\]
\end{corollary}
\begin{proof}
Use \eqref{eq:coercive}, enlarging the interval to length one
if necessary, and apply \eqref{eq:sing} at $j=1$.
\end{proof}

\subsection{Spectral recovery by refining the moments}

Write $L=|I|$ and fix a real $a$ for which
\[
 \mathcal W_a(f)=\mathcal W(f)+a\|f\|_2^2
       \ \ge\ c\,\|f\|_{\log}^2,\qquad c>0 .
\]
We may take $a>C_I$ and $c=1$ by \eqref{eq:signed-bound}.
When \eqref{eq:coercive} applies, take $a=0$ and $c=c_{\max(1,L)}$
as in Corollary~\ref{cor:residual}.

Partition $I$ into $m=2^r$ equal cells of length $h=L/m$.
On each cell $J$, take the moments
$\int_J f(x)e^{x/2}\,dx$ and $\int_J f(x)e^{-x/2}\,dx$.
Write $T_m$ for the resulting map and $S_m(a)$ for the
matrix of \eqref{eq:sform} with $\mathcal W_a$ in place of
$\mathcal W$. Tests inside each cell realize arbitrary pairs
of moments by linear independence. In particular these matrices
are positive definite. The inner product for the matrix
$G_m=T_mT_m^*$ below is the ordinary $L^2$ inner product.
For a cell of centre $z$ its block is
\[
 \begin{pmatrix}
  2e^z\sinh(h/2)&h\\ h&2e^{-z}\sinh(h/2)
 \end{pmatrix}.
\]
Thus $G_m^{-1}$ describes the cost of the same moments for
the $L^2$ norm. This differs from the logarithmic norm
comparison in Corollary~\ref{cor:residual}.

Use either all moment vectors or the subspace given by the
two constraints
\[
                   \sum_J x_J^+=\sum_J x_J^-=0
\]
of \cite[(49.14)]{II}. Accordingly let $\mathcal D$ be the
full form domain or its subspace satisfying the two global
pole conditions. Denote by $\lambda_j^{\mathcal D}$ the eigenvalues
of $\mathcal W$ there, in the $L^2$ closure of $\mathcal D$.
In the second case $\lambda_1^{\mathcal D}=\kappa_+(L)$,
since smooth approximation preserves the constraints after
subtracting a linear combination of two fixed smooth lifts.
Write $\theta_{m,j}$ for the increasing generalized eigenvalues
of the quotient
\[
                \frac{x^* S_m(a)x}{x^* G_m^{-1}x}
\]
on the chosen moment space.

\begin{theorem}[Refinement of the residual forms]\label{th:cell-spectrum}
On full moment vectors let $R$ sum adjacent pairs of cells
separately for each moment. Then
\[
             S_m(a)^{-1}=R S_{2m}(a)^{-1}R^* .
\]
For either choice of $\mathcal D$, at every fixed index $j$
once the moment space has dimension at least $j$,
$\theta_{m,j}\downarrow a+\lambda_j^{\mathcal D}$.
For $h\le1$ one has
\begin{equation}\label{eq:cell-accuracy}
 0\le \frac1{a+\lambda_j^{\mathcal D}}-\frac1{\theta_{m,j}}
 \le \frac1c\left(2e^h h^2(h^{-1}+1/4)
                    +\frac{2}{1+\log(1+h^{-1/2})}\right).
\end{equation}
\end{theorem}
\begin{proof}
Since $T_m=RT_{2m}$, minimize first on the fine fibres and
then over $Ry=x$. The second minimum of $y^*S_{2m}(a)y$
is $x^*(RS_{2m}(a)^{-1}R^*)^{-1}x$, proving the identity.
In $L^2(I)$ let $P_m=T_m^*G_m^{-1}T_m$. These orthogonal
projections increase under refinement. Their ranges contain
$e^{x/2}$ times all step functions on the respective grids,
so the union is dense.

Give $\mathcal D$ the $\mathcal W_a$ inner product and write
$J_0:\mathcal D\to L^2(I)$ for inclusion. The eigenvalues of
$J_0^*J_0$ are $(a+\lambda_j^{\mathcal D})^{-1}$. On the other
hand $\|P_m f\|_2^2=x^*G_m^{-1}x$ for $T_m f=x$. The orthogonal
complement in $\mathcal D$ of $\ker T_m$ consists of the
minimal lifts of the allowed vectors. On this complement
$\mathcal W_a(f)=x^*S_m(a)x$. Hence the nonzero eigenvalues
of $J_0^*P_mJ_0$ are exactly $1/\theta_{m,j}$.

To bound the difference, split the zero extension into a part
$g$ with $|t|\le h^{-1/2}$ and a remainder. The squared norm
of the remainder is at most
$\|f\|_{\log}^2/(1+\log(1+h^{-1/2}))$. On a cell of centre
$z$, approximate $g(x)$ by $e^{(x-z)/2}g(z)$. Integrating
the derivative of $e^{-x/2}g(x)$ from $z$ to $x$ and using
Cauchy--Schwarz bounds the sum of the squared errors by
\[
 e^hh^2\|g'-g/2\|_{L^2(\R)}^2
 \le e^hh^2(h^{-1}+1/4)\|f\|_2^2 .
\]
Twice the sum of the two bounds controls $\|(1-P_m)f\|_2^2$.
Thus the right side of \eqref{eq:cell-accuracy} bounds
$\|J_0^*(1-P_m)J_0\|$. Monotonicity and the min--max principle
give the claim.
\end{proof}

For $a=0$ this gives a use for the exact residual forms of
\cite[Corollary~49.7 and the subsequent interval construction]{II}
at every sufficiently fine subdivision. The trial matrices in
\cite[(49.13)]{II} bound those forms. Replacing the exact minima
by trial values would require a separate control of the error.

\secmark{A counting law from closed prime walks}{Closed prime walks}\label{sec:walks}

The bounded term in the large-index estimate
\eqref{eq:sing} has a limit. It depends on all the primitive
degrees whose logarithmic delays fit inside the interval.
This part of the argument works with the local expression
in \eqref{eq:traceformula} alone.

Let $I=[0,L]$, $L>0$. Use the finite symmetric set of steps
\[
  \mathcal D_L=\{\pm\log n:1<n<e^L,\ \Lambda(n)>0\},\qquad
  a_{\pm\log n}=\Lambda(n)/\sqrt n .
\]
For a word $d=(d_1,\ldots,d_k)$ in these steps put
$x_0=0$, $x_j=d_1+\cdots+d_j$ and
$\omega(d)=\max_j x_j-\min_j x_j$. Call the word closed if
$x_k=0$. Define
\begin{equation}\label{eq:walkconstant}
  C(L)=2\sum_{k\ge0}\frac1{k!}
          \sum_{\substack{d\in\mathcal D_L^k\\ x_k=0}}
                  (L-\omega(d))_+\prod_{j=1}^k a_{d_j}.
\end{equation}
The empty word contributes $2L$. A word contributes its weight
times twice the length available for the starting point.
The sum converges since $C(L)\le 2L\exp(\sum_d a_d)$,
where the last sum is over single steps.

\begin{theorem}\label{th:weyl}
With $N_I(E)=\#\{j:\lambda_j\le E\}$ one has
\[
 N_I(E)= C(L)e^E+O_L(e^E/E),\qquad
 \lambda_j=\log j-\log C(L)+O_L(1/\log j).
\]
In particular $C(L)=2L$ for $L\le\log 2$. For
$\log 2\le L\le\log 3$,
\[
 C(L)=2L+4(L-\log2)
                  \big(\cosh((\log 2)/\sqrt2)-1\big).
\]
\end{theorem}
The second example follows because a contributing nonempty
closed word must alternate the two steps of size $\log 2$.
There are two such words of every positive even length.

\subsection{Separation of the large frequencies}

Write $e_j(x)=L^{-1/2}e^{2\pi ijx/L}$ on $I$ and set
$t_j=2\pi j/L$. Let $B$ be the sum of the truncated translations
\[
 B=\sum_{d\in\mathcal D_L}a_d\,\ind_I\tau_d\ind_I,\qquad
 b=\sum_{d\in\mathcal D_L}a_d .
\]
It is self-adjoint with norm at most $b$.
In the local expression for $T_I$ its sign is negative.
The two pole terms have finite rank. Write
$p_j=\log(\max(1,|j|)/L)$.

\begin{lemma}\label{lem:column}
Each $e_j$ belongs to the domain of $T_I$ and
\[
      \|(T_I+B-p_j)e_j\|_2^2\ll_L |j|^{-1}\qquad (j\ne0).
\]
For all large $K$, the compression of the form to
$\{e_j: |j|\le K\}^\perp$ is bounded below by
$(\log K-O_L(1))\|f\|_2^2$.
\end{lemma}
\begin{proof}
The gamma multiplier $a(t)=\Re\psi(1/4+it/2)-\log\pi$
satisfies $a(t)=\log(|t|/(2\pi))+o(1)$ as $|t|\to\infty$.
The Fourier transform of the zero extension satisfies
$|\widehat e_j(t)|\ll_L(1+|t-t_j|)^{-1}$.
Thus $e_j$ has finite logarithmic norm and
$a\widehat e_j\in L^2$, which places it in the operator
domain by the local form formula. Take $J_0=|t_j|$ large.
For $|u|\le J_0/2$ Stirling's formula gives
$|a(t_j+u)-p_j|\ll_L(1+|u|)/J_0$. Multiplying its square
by $|\widehat e_j(t_j+u)|^2$ and integrating costs $O_L(J_0^{-1})$.
On $|t-t_j|>J_0/2$ put $t=J_0v$. For $v\ne0$ we have
$|a(J_0v)-p_j|\ll 1+|\log|v||$, using boundedness of $a$
when $|J_0v|\le1$. The same squared error on this region is
bounded by a constant depending on $L$ times
\[
  \frac1{J_0}\int_{|v-\operatorname{sgn} j|>1/2}
           \frac{(1+|\log|v||)^2}{(v-\operatorname{sgn} j)^2}\,dv
       \ll \frac1{J_0}.
\]
Each inner product of $e_j$ with a pole exponential is
$O_L(1/|j|)$ by integration by parts. This proves the
column bound.

For a unit vector orthogonal to the indicated low frequencies,
Cauchy--Schwarz gives
\[
  |\widehat f(t)|^2\le\sum_{|j|>K}|\widehat e_j(t)|^2
              \ll_L K^{-1}\qquad(|t|\le\pi K/L).
\]
Use $a(t)\ge\log|t|-O(1)$ and integrate the deficit
$\log((\pi K/L)/|t|)$ on this range. Its integral against
$|\widehat f|^2$ is bounded independently of $K$. Outside this
range the claimed bound is immediate. The other terms are
bounded operators.
\end{proof}

For a consecutive block $J$ of $m$ integer indices let $P_J$
be the corresponding Fourier projection. The entries of $B$
satisfy $|B_{ij}|\ll_L(1+|i-j|)^{-1}$ by integration on the
intersection of two intervals. It follows by summing squares
that
\begin{equation}\label{eq:edge}
      \|(1-P_J)BP_J\|_{\rm HS}^2\ll_L \log(2+m).
\end{equation}
This holds uniformly in the position of the block.

\subsection{The distribution in a block}

The empirical eigenvalue measures of $P_JBP_J$ on its range
converge as $m\to\infty$ to a probability measure $\mu_L$
on $[-b,b]$, independently of the starting index. Its moments
are
\begin{equation}\label{eq:walkmom}
 \int y^k\,d\mu_L(y)=\frac1L
          \sum_{\substack{d\in\mathcal D_L^k\\ x_k=0}}
                 (L-\omega(d))_+\prod_{j=1}^k a_{d_j}.
\end{equation}
Indeed, for each fixed $k$ one may replace the normalized
trace of $(P_JBP_J)^k$ by that of $P_JB^kP_J$ with error
$o(1)$. Expand at the first missing projection and apply
\eqref{eq:edge} and the Hilbert--Schmidt bound $O_{k,L}(\sqrt m)$
on the other factor. For the latter trace, a word of translations
acting in their temporal order produces a translate by $x_k$
restricted to the paths staying inside $I$. Its diagonal entry
on $e_j$, before inserting its weight, is
\[
     L^{-1}(L-\omega(d))_+ e^{-2\pi i j x_k/L}.
\]
The mean of the phase over $J$ tends to zero unless $x_k$
is a multiple of $L$. A nonzero multiple has no available
length. This proves \eqref{eq:walkmom}. Compact support of
the measures and polynomial approximation give weak
convergence.

\smallhead{A uniform bound for moments}
Suppose $b>0$. Write $\nu_J$ for the empirical eigenvalue
measure of $P_JBP_J/b$ on the $m$-dimensional block and $\nu$
for the image of $\mu_L$ by $y\mapsto y/b$. For all $r\ge1$,
\begin{equation}\label{eq:walk-quantitative}
 \left|\int y^r\,d(\nu_J-\nu)(y)\right|
 \ll_L r\sqrt{\frac{\log(2m)}m}+\frac{e^{Lr}}m .
\end{equation}
Inserting the $r-1$ projections in the power of $B/b$ costs
the first term. Indeed all intervening powers are contractions.
Each trace difference contains a crossing of the boundary of
the block, of Hilbert--Schmidt norm $O_L(\sqrt{\log(2m)})$
by \eqref{eq:edge}, paired with a factor of Hilbert--Schmidt
norm at most $\sqrt m$. For the other term observe that every
nonclosed word has displacement $x=\log(A/B')$ for distinct
positive integers $A,B'\le e^{Lr}$. Hence $|x|\ge e^{-Lr}$ by
the mean value theorem. Only $0<|x|<L$ can contribute. Its
phase average is bounded by
$O_L(1/(m\min(|x|,L-|x|)))$ by geometric summation.
The available length is at most $L-|x|$, so the bound after
including this length and dividing by $L$ is $O_L(e^{Lr}/m)$.
The normalized word weights sum to one.

Put $R=e^E$, $m=\lfloor\sqrt R\rfloor$ and $k=\lfloor c_0 E\rfloor$
for a sufficiently small $c_0>0$ depending only on $L$. Uniformly
for polynomials $p$ of degree at most $k$,
\begin{equation}\label{eq:walk-poly}
 \left|\int p\,d(\nu_J-\nu)\right|
       \ll_L R^{-1/8}\max_{[-1,1]}|p| .
\end{equation}
Indeed expand $p(\cos\theta)$ in cosines. Each coefficient
is bounded by twice this maximum. By the three-term recurrence,
the sum of absolute monomial coefficients of the $r$th
Chebyshev polynomial is at most $3^r$. Use
\eqref{eq:walk-quantitative} with $c_0(L+\log 3)<1/16$.

\smallhead{A threshold without any regularity of the limit measure}
For $t\in[-1,1]$ there are polynomials $p_t^\pm$ of degree at
most $k$, uniformly bounded on $[-1,1]$, such that there
\[
 p_t^-(y)\le\ind_{\{y\ge t\}}\le p_t^+(y),\qquad
 p_t^+(y)-p_t^-(y)\ll(1+k|y-t|)^{-2}.
\]
Here is a construction for $k\ge4$. Write $y=\cos\theta$,
$t=\cos\phi$ with $0\le\phi\le\pi$, and let $n=\lfloor k/2\rfloor$.
Use circular distance $\|z\|_{2\pi}$ and normalized Lebesgue
measure on the circle. Put
\[
 F_n(z)=\frac{\sin^2(nz/2)}{n\sin^2(z/2)},\qquad
 K_n=\frac{F_n^2}{\int F_n^2},\qquad
 H_n(z)=\frac{F_n(z)+F_n(z+\pi/n)+F_n(z-\pi/n)}{n}.
\]
Values at removable singularities are understood by continuity.
The sine formula gives $\int F_n^2\asymp n$ by integration near
zero and the bound $F_n(z)\ll n(1+n\|z\|_{2\pi})^{-2}$.
Thus $K_n(z)\ll n(1+n\|z\|_{2\pi})^{-4}$. Moreover
$H_n(z)\asymp(1+n\|z\|_{2\pi})^{-2}$. For the lower bound,
the first two numerators before division by the denominators
are complementary squared sines, and both squared sine
denominators are at most a constant times
$(\|z\|_{2\pi}+1/n)^2$.

Convolving $\ind_{\{\cos\theta\ge\cos\phi\}}$ with $K_n$
makes an error at most $O((1+n d)^{-3})$, by integrating
the tail beyond the distance $d$ to $\{\phi,-\phi\}$. This
includes the endpoints by the trivial bound one. Add and
subtract a sufficiently large constant times
$H_n(\theta-\phi)+H_n(\theta+\phi)$. The resulting even
trigonometric polynomials have degree at most $2n-2$, and
$d\ge|\cos\theta-\cos\phi|$ gives the asserted gap as
polynomials in $y$. For $t$ outside $[-1,1]$ take identical
constant bounds. By \eqref{eq:walk-poly} we obtain
\begin{equation}\label{eq:walk-threshold}
 \left|\nu_J([t,\infty))-\nu([t,\infty))\right|
 \ll_L R^{-1/8}+\int (1+k|y-t|)^{-2}\,d\nu(y).
\end{equation}
The integral need not tend to zero uniformly in $t$.
We will sum it over the moving thresholds of the blocks.

\subsection{Proof of Theorem~\ref{th:weyl}}

Choose $M>L e^{b+2}$ so large that Lemma~\ref{lem:column}
bounds the form on $|j|>MR$ below by $E+2$ on unit vectors.
Discard $|j|<R/E$. On each side of zero divide the remaining
indices up to $MR$ in absolute value into consecutive blocks
of length $m=\lfloor\sqrt R\rfloor$, discarding the two
remainders of size less than $m$. By interlacing the change
in count is $O_L(R/E)$.

Compare this compression with the direct sum of the unchanged
high compression and the finite blocks
\[
        \operatorname{diag}(p_j)_{j\in J}-P_J B P_J .
\]
The squared Hilbert--Schmidt norm of the difference is
$O_L(\sqrt R\log R)$. Indeed the column errors of
Lemma~\ref{lem:column} have squared sum $O_L(\log R)$ on
the retained finite blocks, and \eqref{eq:edge} costs
$O_L(\log R)$ per block. The couplings to the high compression
are included, counting both directions. The high compression
is taken in the sense of forms. The finitely many columns
being split off lie in the operator domain, so these changes
are bounded finite-rank perturbations for each $R$.
The part of the perturbation with absolute eigenvalue above
$1/E$ has rank $O_L(\sqrt R\,E^3)=o(R/E)$.

On each retained block choose $x_J=\min_{j\in J}|j|/R$ and
freeze $p_j-E$ at $\log(x_J/L)$. This changes the norm by at
most $Em/R<1/E$ for large $E$. Hence, up to $O_L(R/E)$ in
count, the min--max principle bounds $N_I(E)$ from above
and below by the counts on the frozen blocks at $E\pm2/E$.
The high compression has no eigenvalues there.

For $b>0$ the two counts are
\[
 \sum_J m\,\nu_J([t_\pm(x_J),\infty)),\qquad
 t_\pm(x)=\frac{\log(x/L)\mp2/E}{b}.
\]
Replacing $\nu_J$ by $\nu$ costs $O_L(R/E)$ in each sum.
Indeed for every $y$ the function $(1+k|y-t_\pm(x)|)^{-2}$
of $x\in(0,M]$ has total variation at most two, and
\[
 \int_0^M (1+k|y-t_\pm(x)|)^{-2}dx
     \le bM\int_\R(1+k|y-t|)^{-2}\,dt\ll_L k^{-1}.
\]
In each sign of $j$, the Riemann sum with spacing $m/R$
is at most this integral plus $O_L(m/R)$. Apply
\eqref{eq:walk-threshold}, then integrate in $y$.
The limiting tail probabilities are monotone in $x$ and
have Riemann error $O_L(m/R)$ as well. Restoring the omitted
ranges now gives, for either bounding count,
\[
 2R\int\!\int_0^M\ind_{\{x\le L e^{by\pm 2/E}\}}
                        \,dx\,d\nu(y)+O_L(R/E)
   =2LR\int e^y\,d\mu_L(y)+O_L(R/E).
\]
When $b=0$ the frozen diagonal gives $2LR+O_L(R/E)$ directly.
Equation~\eqref{eq:walkmom} identifies the leading coefficient
with $C(L)$. Evaluating the two-sided count at
$\log(j/C(L))\pm A/\log j$ with $A$ sufficiently large in
terms of $L$ brackets the $j$th eigenvalue. This proves the
second assertion including possible multiplicities.\hfill$\square$

\subsection{Recovering the prime weights from the counting law}
\label{sec:walkinverse}

The counting law determines the critical heat trace. In fact
Theorem~\ref{th:weyl} gives
\[
 \lim_{n\to\infty}\frac{1}{\log n}
                 \sum_{j\le n} e^{-\lambda_j}
   =\lim_{s\downarrow1}(s-1)\operatorname{Tr}e^{-sT_I}
   =C(L).
\]
Indeed $je^{-\lambda_j}=C(L)+O_L(1/\log j)$ for $j\ge2$,
so the partial sum is $C(L)\log n+O_L(\log\log(3n))$.
For $1<s<3/2$, comparison with $\sum j^{-s}$ gives an
error $O_L(1+\sum_{j\ge2}j^{-s}/\log j)=O_L(\log(2/(s-1)))$
in the unnormalized heat trace. The last estimate follows by
splitting the comparison integral at $\log x=1/(s-1)$.

There is also an inverse statement. Allow arbitrary nonnegative
weights $a_{\pm\log n}=b_n$ for every integer $n\ge2$ in
\eqref{eq:walkconstant}. The same block proof applies, since
only finitely many steps occur at each fixed $L$.

\begin{proposition}\label{pr:walkinverse}
Knowing $C(L)$ for all $L>0$ determines every $b_n$. The
function is convex and its distributional second derivative
on $(0,\infty)$ is the locally finite pure point measure
\begin{equation}\label{eq:walkatoms}
 C''=2\sum_{k\ge2}\frac1{k!}
       \sum_{\substack{d\ \mathrm{closed}\\ |d|=k}}
              \left(\prod_{j=1}^k a_{d_j}\right)
              \delta_{\omega(d)} ,
\end{equation}
where the sum uses all finite steps $\pm\log n$ and $|d|$
denotes the length of the word. If $b_2 b_3>0$ the atoms are
dense in $[\log6,\infty)$.
\end{proposition}

\begin{proof}
A word of width at most $A$ uses only steps of magnitude
at most $A$. The exponential series in these finitely many
weights bounds the mass on $(0,A]$. Thus one can use the
full alphabet in \eqref{eq:walkconstant} and differentiate
twice in distributions, which gives \eqref{eq:walkatoms}.
The mass at $\log n$ depends only on $b_2,\ldots,b_n$.
Holding the earlier weights fixed, it is strictly increasing
in $b_n\ge0$. Indeed all coefficients are nonnegative and
the two closed words of length two using $\pm\log n$
already contribute $2b_n^2$. This gives recursive recovery,
even when smaller steps also reach width $\log n$.

Write $u=\log2$, $v=\log3$. The numbers $t=mu-nv\ge u+v$
with $m,n$ nonnegative integers are dense on that ray by
irrationality of $u/v$. Order $m$ steps $+u$ and $n$ steps
$-v$ from $0$ to $t$ as follows. While both signs remain,
take $+u$ when the current position is at most $t-u$ and
$-v$ otherwise. This keeps the position in $[0,t]$, since
$t-u\ge v$. The final segment is monotone and ends at $t$.
Return by the reverse path. The resulting closed word has
width $t$ and positive weight.
\end{proof}

\secmark{How much arithmetic does positivity require?}{The converse}\label{sec:converse}

We first ask how far one may restrict the dilations and
still detect every character off the unitary axis. We then
measure the negative index using rational intersection data.
Finally, a fixed sequence of grids will recover the supremum
of the real parts of the centred zeros. These implications
are independent of the proof of the prime bound.
Fix the notation of \eqref{eq:m}.

\begin{definition}\label{def:restricted}
The restricted exclusion asks, for each $\delta$, for one
prime $q$ such that \eqref{eq:failure} is impossible along
any sequence $X\to\infty$ satisfying \emph{all} regularity
conditions of Section~\ref{sec:bands} and the following additional
conditions. The prime $q$ is fixed before $\tau,\varphi$ and
must work for every fixed choice of them.
\begin{enumerate}
\item $X=q^{j/a}$ for positive integers $j$, so $m=q^j$.
\item The sets $L,L^\circ$ use the precise cuts and trimming
of Lemma~\ref{lem:select}. The lift chosen for a cell may
vary with $j$.
\item For fixed $\tau\ne0$ and $\varphi\in\R$,
$\log H_0$ consists of the complete components of
$\{\cos(\varphi-\tau v)\ge 3/4\}$ in
$[-\eta\log m,\eta\log m]$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{th:equiv}
The following statements imply each other, without assuming
the tensor estimates.
\begin{enumerate}
\item The restricted exclusion holds.
\item Every character on the spectral divisor is unitary.
\item For every bounded interval $I$ the compressions
$C_{h,I}$ are contractive along some sequence $h\downarrow0$.
\item The trace form is nonnegative on compact smooth tests.
\item For any fixed $\delta,q$, any measurable
$E\subset[-\eta\log m,\eta\log m]$ of measure at most $b$,
and any interval $J$ in the same range of length bounded
below by a fixed positive number,
\begin{equation}\label{eq:small}
 \inf_{v\in J}\ \sum_{\log p+v-\log X\in E} w_p
       \ \le\ |E|+O\big(X^{-1/2}m^\eta\big).
\end{equation}
\end{enumerate}
Equivalently, one can require $\lim_N\mathfrak e_N=0$
for the single sequence of algebraic numbers
\eqref{eq:defect}. This follows directly from \eqref{eq:edef}
and the second assertion. Either of the two weights in Corollary~\ref{cor:fixed} may
be used, consistently throughout.
\end{theorem}

\begin{proof}
Suppose the first assertion holds. If a character is
nonunitary, reflection gives a zero $w$ with $\Re w>0$.
Choose $\delta$ as in the proof of Corollary~\ref{th:unitarity}
and take $q$ from the restricted exclusion. Put $\tau=\Im w\ne0$
and pass to an infinite subsequence of $X=q^{j/a}$ on which
$\tau\log X$ converges modulo $2\pi$ to $\varphi$.
The complete components in Definition~\ref{def:restricted}
are contained in the favourable set
$\cos(\tau(\log X-v))\ge1/2$ for all large indices.
Their lengths and gaps are fixed, and their number is
comparable to $\log m$. The positive test of
Corollary~\ref{cor:fixed} and the exponent estimates in the
proof of Corollary~\ref{th:unitarity} now give a margin of
$4d$ throughout this family. Lemma~\ref{lem:select} loses at
most $2d$ on the prescribed grid. This contradicts the first
assertion and proves the second.
The second assertion implies the third by the product proof
of Theorem~\ref{th:transport}. The third implies the fourth
by \eqref{eq:firstvariation}.

For the next implication use the positive half of the linear
trace. We use \eqref{eq:half}.
Take a nonzero nonnegative real bump $\rho$ of sufficiently
small support, put $\psi_0=\rho*\rho^*$ and normalize
$\chi(v)=c e^{-v/2}\psi_0(v)$ to have mass one. By
Cauchy--Schwarz for the positive trace form and translation
invariance,
$|\Theta(\tau_t\psi_0)|\le\Theta(\psi_0)$.
Apply \eqref{eq:half} to $g(x)=\chi(t-x)$ for large $t$.
Since $\psi_0$ is even, $e^{-x/2}g(x)=c e^{-t/2}\tau_t\psi_0(x)$.
The last integral has the favourable sign. Thus
\[
  \sum_{n\ge2}\frac{\Lambda(n)}n\chi(t-\log n)
                 \le 1+c e^{-t/2}\Theta(\psi_0).
\]
Choose $v_0$ with $v_0+\operatorname{supp}\chi\subset J$.
Average the sum in \eqref{eq:small} at $v_0+v$ against
$\chi(v)\,dv$. Enlarge it to all prime powers with weights
$\Lambda(n)/n$. Fubini gives an integral over $\ell\in E$
of the preceding expression with $t=\log X-v_0+\ell$.
Here $e^{-t/2}\le X^{-1/2}m^\eta$ and $|E|\le b$, proving
\eqref{eq:small}.

Finally take $E=\log L^\circ$ and a single component of
$\log H_0$ for $J$. Then $|E|\le b$ and
$X^{-1/2}m^\eta=o(d)$ since $m/\sqrt X\to0$.
This contradicts \eqref{eq:failure} and proves the last
implication.
\end{proof}

Thus even the restricted exclusion has the full strength of
the Riemann hypothesis. The direction used to prove the sign starts with
Proposition~\ref{prop:exclusion}, whose tensor proof is given
in Sections~\ref{sec:local}--\ref{sec:end}. The estimate
\eqref{eq:small} in the reverse direction already uses the sign.

\subsection{A sign test using only finite intersection degrees}

The trace norm in \eqref{eq:defect} uses the complex place.
A related formulation uses only rational sections, finite
intersection degrees and an order of limits. It also recovers
the positive determinant under the arithmetic comparison.

Write $G_N(U,V)$ for the primitive integral binary form of degree
$J_N$ obtained from the quotient polynomial in the variable
$Y+Y^{-1}$ in \eqref{eq:inversecycle}. Choose its sign so
that $G_N(2,1)>0$. For a primitive integral pair $(u,v)$
at which the value is nonzero, define
\[
  I_N(u,v)=\sum_p
     \operatorname{length}_{\Z_p}
        \big(\Z_p/G_N(u,v)\Z_p\big)\log p .
\]
This is the finite intersection of the quotient divisor with
the section $[u:v]$, and equals $\log|G_N(u,v)|$.

For a nonnegative rational number $t=a/b$ in lowest terms with
$b>0$, set $g=\gcd(a,N^2)$ and put
\[
 v=N^2 b/g,\qquad u=2v+a/g,\qquad
 D_N(t)= I_N(u,v)-J_N\log v-I_N(2,1).
\]
Here $D_N(t)$ denotes a real-valued difference of degrees, with
argument $t$ distinguishing it from the integral complex $D_N$.
The middle term is $J_N$ times the section's finite intersection
degree with infinity. The pair is primitive since $\gcd(a,b)=1$.
There is no zero on these sections, since $2+t/N^2$ is the
image of a positive real point of the torus under the quotient
map and the Laurent coefficients are positive.

\begin{proposition}\label{pr:degrees}
The following limits and equalities hold independently of
the arithmetic exclusion.
\begin{equation}\label{eq:degrees}
 D_N(t)=\log\det(1+t B_N^{\rm inv}),\qquad
 D(t):=\lim_{N\to\infty}D_N(t)
                 =\log\frac{A(\sqrt t)}{A(0)} .
\end{equation}
For $j\ge0$ define
\begin{equation}\label{eq:moments}
  m_j=\frac{(-1)^j}{j!}\lim_{l\to\infty} l^{j+1}
      \sum_{i=0}^{j+1}(-1)^{j+1-i}\binom{j+1}{i} D(i/l).
\end{equation}
Then $m_j=\lim_N\operatorname{Tr}((B_N^{\rm inv})^{j+1})$.
The following assertions are equivalent.
\begin{enumerate}
\item Every matrix $(m_{i+j})_{0\le i,j\le d}$ is positive
semidefinite.
\item $\lim_N\mathfrak e_N=0$.
\end{enumerate}
When they hold, the matrices are positive definite. In
particular Proposition~\ref{prop:exclusion} implies this
strict positivity.
\end{proposition}
\begin{proof}
Homogeneity expresses $\exp D_N(t)$ as
$G_N(2+t/N^2,1)/G_N(2,1)$. Factoring in the first
coordinate gives the determinant. In \eqref{eq:exactdet}
substitute $w=2N\operatorname{arsinh}(\sqrt t/(2N))$.
This tends to $\sqrt t$. The expression for the determinant
before taking logarithms converges locally uniformly also
near $t=0$ in the complex plane, since the functions of
$\sqrt t$ are even and analytic there. Their value at zero
is one, so their logarithms normalized there converge on
a smaller neighbourhood. Take derivatives at zero and use
the forward difference formula to obtain \eqref{eq:moments}
and the trace assertion.

By the summability in Proposition~\ref{prop:defect},
\[
    m_j=\sum_\lambda n_\lambda\,\lambda^{j+1},\qquad
    \lambda=-1/w^2,\quad w\in |Z_A|/\{\pm1\},
\]
where $n_\lambda=r_w$. If the defect tends to zero then
every $\lambda$ is positive by \eqref{eq:edef}. A nonzero
real polynomial cannot vanish on all these points. Indeed
there are infinitely many, since otherwise the determinant
in \eqref{eq:positivefredholm} would be a polynomial,
contrary to Stirling's formula on the positive ray.
The matrix pairing is $\sum_\lambda n_\lambda\lambda
p(\lambda)^2$ for the polynomial $p$ of the coefficient
vector, proving strict positivity.

Conversely, no $\lambda$ is a negative real number, because
$A$ has no real zeros. Suppose some $\lambda_0$ is nonreal.
Among the finite conjugation-stable set of points of modulus
at least $|\lambda_0|$ choose a complex interpolation polynomial
$P$ which is one at $\lambda_0$ and zero at all other points.
Let $c$ satisfy $\lambda_0 c^2=-1$ and put
\[
  p_k(z)=c(z/\lambda_0)^k P(z)
             +\bar c(z/\bar\lambda_0)^k\overline{P(\bar z)} .
\]
These are real polynomials. On the smaller points they are
uniformly bounded and tend to zero. Since
$\sum n_\lambda|\lambda|<\infty$, dominated convergence
gives
\[
       \sum_\lambda n_\lambda\lambda p_k(\lambda)^2
                  \longrightarrow -2n_{\lambda_0}<0 .
\]
This violates positivity of the real Hankel matrices.
The remaining points are positive and \eqref{eq:edef}
gives the vanishing of the defect.
\end{proof}

All inputs to \eqref{eq:moments} can therefore be taken on
$\mathbb P^1_{\Z}$ at finite places. The formula requires
the limit in $N$ before the limit in $l$. The sign at all
orders is equivalent to the original spectral problem.
One should distinguish the positivity of each local intersection
length from the sign of a higher difference of their sums.

\subsection{One rational matrix of increasing order}

The rational equations themselves allow us to replace the two
successive limits in \eqref{eq:moments} by one. For $d\ge0$ write
\[
  H_d=(m_{i+j})_{0\le i,j\le d},\qquad
  H_{N,d}=
     \left(\operatorname{Tr}\big((B_N^{\rm inv})^{i+j+1}\big)
                                        \right)_{0\le i,j\le d}.
\]
The latter matrix can be computed without extracting any roots,
by the logarithmic derivative at zero of
$G_N(2+t/N^2,1)/G_N(2,1)$. It is a symmetric matrix over $\Q$.

\begin{theorem}\label{th:gate}
For $N$ sufficiently large put
\[
             d_N=\left\lfloor\frac{\log N}{2\log\log N}\right\rfloor .
\]
Then eventual positive definiteness of $H_{N,d_N}$ is
equivalent to the Riemann hypothesis. Positive semidefiniteness
along an unbounded subsequence already suffices. Under
Proposition~\ref{prop:exclusion}, eventual positive definiteness
holds. In that case the smallest eigenvalue of $H_d$ in the
ordinary coefficient norm satisfies
\begin{equation}\label{eq:momentrate}
 \log\lambda_{\min}(H_d)
      =-4d\log d+4d\log\log d+O(d)\quad(d\to\infty).
\end{equation}
Moreover, under the same sign condition one has
\[
 \left\|H_d^{-1/2} H_{N,d}H_d^{-1/2}-\mathrm{Id}\right\|_{\rm op}
       =o(1/d),\qquad
 \frac{\det H_{N,d}}{\det H_d}\longrightarrow1 ,
\]
for every sequence $d=d(N)\to\infty$ satisfying
\[
 \frac{2\log N}{d}-4\log d+4\log\log d\longrightarrow+\infty .
\]
In particular $\lambda_{\min}(H_{N,d})/\lambda_{\min}(H_d)\to1$
in this range, which includes $d_N$.
\end{theorem}

\begin{proof}
First, without any sign hypothesis, for some constant $C>1$
one has
\begin{equation}\label{eq:finitehankel}
       \|H_{N,d}-H_d\|_{\rm op}\le C^{d+1} N^{-2}.
\end{equation}
On a small fixed complex disc about $t=0$ the determinant
in \eqref{eq:degrees} differs from $A(\sqrt t)/A(0)$ by
$O(N^{-2})$ by Lemma~\ref{lem:discrete} and the substitution
in the proof of Proposition~\ref{pr:degrees}. Shrink the disc
so that all values are within $1/2$ of one. The logarithms
have the same approximation order and Cauchy's estimate for
their Taylor coefficients gives \eqref{eq:finitehankel},
absorbing the polynomial factors into $C^{d+1}$.
Positive semidefiniteness along the stated subsequence passes
to each fixed principal block in the limit. Proposition
\ref{pr:degrees} and \eqref{eq:edef} now give the required
conclusion about zeros.

Conversely, suppose the zeros are on the critical line.
Then \eqref{eq:traceformula} has the positive spectral
expression used in Lemma~\ref{lem:localpair}. We first
prove \eqref{eq:momentrate}. Write $\gamma_j>0$ for the
distinct positive ordinates in increasing order and
$x_j=1/\gamma_j^2$. The measure of the Hankel form has
mass $r_{i\gamma_j}x_j$ at $x_j$, with finite total mass.
The counting bound in Proposition~\ref{prop:trace} gives
$x_j\ll (\log(2+j)/j)^2$. Use the monic polynomial
$\prod_{j=1}^d(x-x_j)$, whose coefficient norm is at least
one. Its modulus at any remaining point is at most
$\prod_{j=1}^d x_j\le(C\log(2+d))^{2d}/(d!)^2$.
Squaring and integrating gives the upper bound.

For the lower bound choose $T=C_0d/\log d$ with $C_0$ a
sufficiently large fixed constant. By Lemma~\ref{lem:localpair}
on $[T,2T]$ with $D=(\log T)/2$ and $\eta=1/10$, we can
select $d+1$ ordinates separated by $c/\log d$.
Sort their inverse squares $y_0<\cdots<y_d$. The derivative
of $t^{-2}$ on this interval gives
\[
        |y_i-y_j|\ge c'\frac{(\log d)^2}{d^3}|i-j|.
\]
For the $i$th Lagrange polynomial the sum of absolute
coefficients of the numerator is at most
$(1+T^{-2})^d=O(1)$. The denominator has modulus at least
\[
      \left(c'\frac{(\log d)^2}{d^3}\right)^d i!(d-i)!
       \ \ge\ \left(c''\frac{(\log d)^2}{d^2}\right)^d .
\]
Hence a polynomial of degree at most $d$ with coefficient
norm one must at some $y_i$ have modulus at least
$(c'''(\log d)^2/d^2)^d$, by interpolation. The measure
there has mass at least $1/(4T^2)$. This gives the lower
bound in \eqref{eq:momentrate}.

For the relative estimates put
$u=2(\log N)/d-4\log d+4\log\log d$. By
\eqref{eq:momentrate} and \eqref{eq:finitehankel} we have
\[
 \frac{\|H_{N,d}-H_d\|_{\rm op}}{\lambda_{\min}(H_d)}
          \le\exp\{-d(u-O(1))\}=o(1/d)
\]
whenever $u\to+\infty$. This bounds the operator error after
congruence by $H_d^{-1/2}$. Multiplying its $d+1$ relative
eigenvalue bounds yields the determinant assertion. The
variational principle gives the ratio of the least eigenvalues.

Writing $\ell=\log\log N$, both $d_N$ and the larger dimension
\[
 d=\left\lfloor
       \frac{\log N}{2(\ell-2\log\ell+\sqrt{\log\ell})}
    \right\rfloor
\]
satisfy this condition. Indeed for either choice
$\log d-\log\log d=\ell-2\log\ell-\log2+o(1)$.
Thus the unshifted rational matrices are eventually positive
definite under unitarity, which in turn follows from
Proposition~\ref{prop:exclusion} by Corollary~\ref{th:unitarity}.
\end{proof}

\subsection{Counting negative directions by rational matrices}

The Hankel test gives more than a criterion for the sign. We now
work without the arithmetic exclusion. For a real symmetric matrix
$H$, write $\nu_-(H)$ for the number of strictly negative eigenvalues,
counted with multiplicity.

\begin{theorem}\label{th:hankelindex}
Let $k$ count the distinct nonreal conjugate pairs in
$\{-1/w^2:w\in |Z_A|\}$, allowing $k=\infty$. For any integers
$d_N\to\infty$ with $d_N=o(\log N)$,
\[
  \sup_d\nu_-(H_d)
  =\lim_{N\to\infty}\nu_-\big(H_{N,d_N}+N^{-1}\mathrm{Id}\big)
  =k .
\]
Each pair corresponds to one orbit of four distinct points on
the centred divisor under negation and conjugation.
\end{theorem}
\begin{proof}
On the real polynomial space of degree at most $d$ the limiting
form is $\sum_\lambda n_\lambda\lambda P(\lambda)^2$.
Real points are positive. Each nonreal pair gives the pullback
by evaluation of $2n_\lambda\Re(\lambda z^2)$ on the real plane
$\C$. The latter plane form has one negative direction.
When $k$ is finite, imposing the vanishing of the negative coordinate
for each pair leaves a nonnegative form in codimension at most $k$.

For the other inequality select finitely many distinct pairs, and
choose one member $\lambda_i$ of each. Interpolate on the finite
set of all points of modulus at least $\min_i|\lambda_i|$,
using $P_i$ equal to one at $\lambda_i$ and zero at all the other
points of that set. Take $\lambda_i c_i^2=-1$ and put
\[
  p_{i,r}(z)=c_i(z/\lambda_i)^r P_i(z)
      +\bar c_i(z/\bar\lambda_i)^r\overline{P_i(\bar z)}.
\]
These real polynomials take the values $c_i,\bar c_i$ on the
chosen pair. On all smaller points they are uniformly bounded
and tend pointwise to zero. Since $\sum_\lambda n_\lambda
|\lambda|<\infty$, their Gram matrices converge as $r\to\infty$
to the diagonal with entries $-2n_{\lambda_i}$. Fixing a
sufficiently large $r$ gives a negative subspace of the required
dimension in a fixed degree.

By \eqref{eq:finitehankel} the perturbation in passing from
$H_{d_N}$ to $H_{N,d_N}$ has norm $o(N^{-1})$. Thus the shifted
matrix dominates $H_{d_N}$ for all large $N$. Conversely, any
fixed negative subspace persists in its leading block, since the
shift tends to zero. This also proves divergence of the indices
when $k$ is infinite.
\end{proof}

The shift is rational and serves only to count negative directions.
The relative estimates of Theorem~\ref{th:gate} concern the
unshifted matrices. The quotient $w\sim-w$ explains why a quartet
contributes one negative direction here and two to the trace form
on the four residue fields of Section~\ref{sec:trace}. Increasing
a local length multiplies the corresponding form by a positive
integer and leaves these indices unchanged.

\subsection{A single sequence of prime tests}

We give a quantitative converse in which the frequency and phase
are absent from the data and the prime defining the grid is fixed at $2$.
The test recovers the supremum of the real parts of the centred
zeros even if no point attains it.

For a positive integer $n$ put
\[
 m_n=2^{n^2},\qquad X_n=m_n^2\,2^{4n},\qquad D=m_n^5,
 \qquad h_n=1+m_n^{-20}.
\]
Cut $[1,2]$ at $(jD+1)/D^2$ for $D\le j<2D$.
For each cell $[a,b]$ take one integer $k\in[-n,n]$ and retain
the interval
\[
                  [2^k a h_n,\,2^k b/h_n].
\]
Let $L^\circ$ be the union of the retained intervals. Define
\begin{equation}\label{eq:onegrid}
 U_n=\max_{L^\circ}\ \min_{1\le u\le1+1/n}
              \sum_{up/X_n\in L^\circ}\frac{\log p}{p}.
\end{equation}
The lifts must be fixed simultaneously for all dilations.
Only finitely many primes can contribute, so the sum takes
finitely many values as $u$ varies.

\begin{theorem}[The exponent of the prime excess]\label{th:onegrid}
Put $\sigma_*=\sup(\{0\}\cup\{\Re w:A(w)=0\})$. Without any
hypothesis on the sign of the trace form one has
\begin{equation}\label{eq:gridexponent}
  \lim_{n\to\infty}
    \frac{\log\big(1+m_n(U_n-\log 2)_+\big)}{\log X_n}=\sigma_* .
\end{equation}
If $\sigma_*=0$ then $m_n(U_n-\log 2)_+\to0$.
In particular the Riemann hypothesis is equivalent to
\[
           U_n<\log\big(2(1+m_n^{-1})\big)
           \qquad\text{for all sufficiently large }n.
\]
Each comparison at finite $n$ can be made using rational arithmetic.
\end{theorem}

\begin{proof}
Abbreviate $X=X_n$, $m=m_n$. Write $v=\log u$ and
$E=\log L^\circ$. We have
$E\subset[-n\log2,(n+1)\log2]$ and $|E|\le\log 2$ by summing
the original logarithmic cell lengths.

\smallhead{A short average}
Fix a nonnegative smooth function $\chi$ of integral one supported
in $(0,1/2)$. The function $\chi_n(v)=n\chi(nv)$ is supported
in $[0,\log(1+1/n)]$. Bound the minimum by the average with
this density. Including all prime powers and changing variables
to $y=x+v-\log X$ gives
\[
 \int\chi_n(v)\sum_{\log p+v-\log X\in E}
               \frac{\log p}p\dd v
 \le \int_E \nu\big(\chi_n(\log X+y-\cdot)\big)\dd y .
\]
Put $t=\log X+y$ and apply \eqref{eq:half}
to $g(x)=\chi_n(t-x)$. Its support lies in the positive half-line.
The last integral there is subtracted, so that
\[
 \nu(g)\le 1+\left|\sum_w r_w e^{(w-1/2)t}
                   \mathcal M\chi\big((1/2-w)/n\big)\right|
 \le 1+C n\log(2n)e^{(\sigma_*-1/2)t}.
\]
Indeed the transform is $O((1+|\Im w|/n)^{-3})$ by integration
by parts, uniformly in the strip. Use the zero count of
Proposition~\ref{prop:trace} first up to height $n$, then on
dyadic shells. Since $0\le\sigma_*\le1/2$, the resulting bound
holds uniformly even at the upper endpoint. Taking the maximum gives
\[
          m(U_n-\log 2)_+
          \ll n\log(2n)\,2^{-3n/2} X^{\sigma_*}.
\]
This proves the upper bound in \eqref{eq:gridexponent} and the
stronger conclusion when $\sigma_*=0$.

\smallhead{The cost of choosing the lifts}
The short interval and the prescribed prime require a fresh
check of the rounding estimate.
Let $W_X$ be any of the truncated weights at the end of
Section~\ref{sec:division} with $b=\log2$. Its phase may depend
on $n$. The domination by $3K/2$ before truncation and the fixed
convolution interval give uniform bounds for the Lipschitz
constant and truncation error. Its support is in
$[-R_X,R_X+\log 2]$ with $R_X=O(\log n)$. The midpoint weights
$W_X(\log c+k\log2)$ of Lemma~\ref{lem:select} therefore sum
to one over the permitted lifts $|k|\le n$ for large $n$.
We claim that
\begin{equation}\label{eq:gridround}
 U_n\ge \inf_{1\le u\le1+1/n}
       \sum_p\frac{\log p}{p}W_X(\log(up/X))-2/m .
\end{equation}

It suffices to use primes in $[2^{-n-1}X,2^{n+1}X]$.
For each fixed $u$ write $up/X=2^k x$, $1\le x<2$.
For distinct primes $p,p'$ in this range, the relation $Ax=B'x'$
of Lemma~\ref{lem:select} has distinct positive integer
coefficients since both primes are odd. One coefficient is a
prime in the displayed range, and their ratio lies in $[1/2,2]$.
Thus both are $O(2^n X)=o(m^3)$. Consequently the logarithmic positions are separated
by at least $m^{-3}$ for large $n$ and they use distinct cells.
Put $\epsilon=\log h_n$. At most one position can be within
$2\epsilon$ of any interior cut in logarithmic distance, counting
all interior cuts together. Otherwise for two cut indices $j,j'$
we would have
\[
 |A(jD+1)-B'(j'D+1)|\ll m^3 D^2\epsilon<1.
\]
Reduction modulo $D$ gives $A=B'$, an impossibility. Each
endpoint costs at most one more prime.

Choose the lifts independently with the indicated weights. For
the sum $Z_u$ with twice the logarithmic trimming the error of
its mean relative to the weighted sum in \eqref{eq:gridround}
is $O(D^{-1}\log^2 X+2^n X^{-1}\log X)=o(m^{-1})$.
The two terms bound the midpoint error by summation over integers
and the three possible discarded positions, respectively.
The sum of squared weights is at most
$V=C2^n X^{-1}\log^2 X$ by the same integer comparison.
On an $\epsilon/2$-net of the logarithmic dilation interval the
probability of any downward deviation greater than $1/m$ is
therefore at most
\[
 O(m^{20})\exp\big(-2/(m^2V)\big)=o(1)
\]
by the exponential moment estimate in Lemma~\ref{lem:select},
since $1/(m^2V)\gg 2^{3n}/n^4$. For arbitrary $\log u$ take a net point within $\epsilon/2$.
Every prime counted there with double trimming remains counted
at $u$ with single trimming. This proves \eqref{eq:gridround}.

\smallhead{Detection of one point}
Fix a zero $w$ with $\sigma=\Re w>0$ and let $\lambda=w-1/2$,
$\tau=\Im w$. Choose the phase $\alpha=-\tau\log X$ in
Corollary~\ref{cor:fixed}. The construction and the error in
\eqref{eq:osc} are uniform in this phase. At $t=\log X-\log u$
the cosine is $\cos(\tau\log u)\ge1/2$ for large $n$.
The signal has order $X^{\sigma-1/2}$ uniformly in $u$ and
dominates $X^{-1/2}+X^{-3}+m^{-1}$, since
$m X^{\sigma-1/2}=2^{-2n}X^\sigma\to\infty$.
Consequently \eqref{eq:gridround} gives
$U_n-\log2\gg_w X^{\sigma-1/2}$. The lower limit in
\eqref{eq:gridexponent} is at least $\sigma$ since
$n=o(\log X)$. Take the supremum over all such points, using
the trivial lower bound zero if there are none.

By reflection $\sigma_*=0$ is equivalent to unitarity.
Since $m\log(1+1/m)\to1$, the bounds just proved give the
asserted criterion. Finally the dilation interval breaks at
rational endpoints $X a'/p$ with $a'$ a retained endpoint.
Test these breakpoints, the two ends of the interval and a
rational interior point of every intervening interval.
For any prime set $\mathcal P$ obtained this way let
$M=\prod_{p\in\mathcal P}p$. Comparison with the stated
threshold amounts to comparing
\[
            \prod_{p\in\mathcal P}p^{M/p}
       \quad\text{and}\quad
            \big(2(1+1/m)\big)^M .
\]
This uses just rational numbers and covers the empty set as well.
\end{proof}

The grid theorem is an analytic converse. Its shrinking interval
and fixed prime $2$ lie outside the hypotheses used in
Proposition~\ref{prop:exclusion}. The proof of the sign in
Section~\ref{sec:bands} uses that proposition at fixed $\delta$
and a sufficiently large $q$. It has no need of a uniform
estimate for the changing parameters of \eqref{eq:onegrid}.

\secmark{Comparison between the finite divisors}{Comparing levels}\label{sec:family}

We describe what passes from one level to another. The
conormal groups in Section~\ref{sec:cycle} have actual
transition maps. For the divisors $\mathfrak D_N$ the
corresponding assertion at all points is false.

\begin{proposition}\label{prop:degreefail}
For $k\ge2$ and sufficiently large $N$ the power map
$[Y:Z]\mapsto[Y^k:Z^k]$ does not restrict to a morphism
$\mathfrak D_{kN}\to\mathfrak D_N$.
\end{proposition}
\begin{proof}
Already on the generic fibre this would give an inclusion
of effective divisors
$\mathfrak D_{kN}\subset [k]^{-1}\mathfrak D_N$. The two
degrees are $2J_{kN}$ and $2kJ_N$, in that order. The first
is strictly larger by the definition of $J_N$.
\end{proof}

There is instead a finite free family in each bounded logarithmic
chart. We record the assertion on local rings, including the
nilpotents of a multiple point. For a sufficiently large
starting index $N_0$ let
\[
  \mathcal B=\{(c_\infty,c_{N_0},c_{N_0+1},\ldots):
      c_i\in\C,\quad
      \sup_{N\ge N_0}N^2|c_N-c_\infty|<\infty\}.
\]
It is a ring under coordinatewise operations. An element
nonzero at every index including infinity is a unit.
Increasing $N_0$ corresponds to restriction to a tail.

\begin{theorem}\label{th:family}
Let $\Omega$ be a bounded disc whose boundary avoids $Z_A$.
After discarding a finite initial segment there is a finite
free $\mathcal B$-algebra $\mathcal R_\Omega$ of rank
$\deg(Z_A|_\Omega)$ with the following fibres.
\begin{enumerate}
\item At a finite index $N$ it is the product of the complex
local algebras of $\mathfrak D_N$ selected by
$w=N\log(Y/Z)\in\Omega$ in the principal range.
\item At infinity it is the product of the local algebras of
$Z_A$ in $\Omega$.
\end{enumerate}
These algebras have compatible projections for nested discs.
The analytic residue forms for $A_N$ and $A$ give one perfect
$\mathcal B$-bilinear form. Multiplication by the respective
derivatives converts it to the algebra trace. All comparisons
respect $e^{tw}$ for each real $t$ and the involution between
$\Omega$ and $\Omega^\dagger$.
\end{theorem}

\begin{proof}
Write $A_\infty=A$. For each index take $Q_i$ to be the
monic polynomial of all the zeros of $A_i$ in the disc.
Their degrees agree for large $N$. The contour computation
of Proposition~\ref{prop:cluster}, now with all the zeros in
$\Omega$, gives the coefficients of a monic polynomial
$Q\in\mathcal B[w]$. Take
$\mathcal R_\Omega=\mathcal B[w]/(Q)$. In the bounded chart
$w\mapsto e^{w/N}$ is injective for large $N$ and has
nonzero derivative. This gives the fibre identifications.
For any finite collection of nested discs take a common tail.
Polynomial division by the smaller monic
factor has zero remainder at every index, so the projections
exist and compose.

For representatives $f,g$ of degree less than the rank, put
\[
       B_i(f,g)=\frac{1}{2\pi i}
              \int_{\partial\Omega}\frac{f_i(w)g_i(w)}{A_i(w)}\,dw .
\]
These values form an element of $\mathcal B$ by
Lemma~\ref{lem:discrete}. The pairing is well defined and
its determinant in the monomial basis is a unit, by local
residue duality at every fibre, including infinity.

For a holomorphic function $h_i$ on a neighbourhood of the
closed disc, the representative of its class is
\[
  \frac1{2\pi i}\int_{\partial\Omega}
       \frac{h_i(z)}{Q_i(z)}\frac{Q_i(z)-Q_i(w)}{z-w}\,dz .
\]
This follows from Cauchy's formula, since the difference from
$h_i(w)$ is divisible by $Q_i(w)$. Apply this to $A_i'$,
using convergence of derivatives, or to $e^{tw}$. Thus both
define elements over $\mathcal B$ and the residue computation
of \eqref{eq:jacobian} gives the trace identity fibre by fibre.
The power relation of the exponentials holds identically in
$\mathcal R_\Omega$. Reflection and conjugation act on the
polynomial representatives. This is a conjugate-semilinear
involution taking $e^{tw}$ to $e^{-tw}$ and
$B_{\Omega^\dagger}(f^\dagger,g^\dagger)
=-\overline{B_\Omega(f,g)}$ for the residue forms.
\end{proof}

In particular the associated relative cotangent complex has the
free presentation
\[
 L_{\mathcal R_\Omega/\mathcal B}
   \simeq[\mathcal R_\Omega\xrightarrow{Q'}
                                 \mathcal R_\Omega]
                  \qquad(\text{degrees }-1,0).
\]
This formula uses only that $Q$ is monic, hence regular.
The section $A_i'$ differs from $Q_i'$ by a unit in the
quotient, namely the class of $A_i/Q_i$. The latter belongs
to the family by the same contour formula and is invertible
by its multiplication determinant. Thus the map from the
residue form to the trace detects the relative different even
in a family where points coalesce.

For $M=kN$, identification of the monomial frames on a
fixed chart makes the multiplication tables, residue forms
and fixed real translation operators differ by $O_\Omega(N^{-2})$,
with dependence on the translation parameter. This statement
is uniform in $k$. The coordinate change behind it is
$(e^{w/M})^k=e^{w/N}$. The comparison is analytic in the
character coordinate. Proposition~\ref{prop:degreefail}
explains why it does not define power pullbacks on the
entire integral divisors.

\subsection{Comparison on expanding discs}

We give a quantitative form of the comparison. The error
estimates in this subsection require neither simplicity nor
separation of the limiting points.

\begin{theorem}\label{th:rate}
Let $\mathfrak e_\infty$ denote the right side of
\eqref{eq:edef}. Without assuming any sign, one has
\begin{equation}\label{eq:rate}
  \|K^{(N)}-K^{(\infty)}\|_1+
          |\mathfrak e_N-\mathfrak e_\infty|
           \ll \frac{\log\log N}{\log N}\qquad(N\to\infty).
\end{equation}
For $f\in C_c^\infty(\R)$ and each $a>0$,
\begin{equation}\label{eq:phaserate}
 \|p_{N,f}(\mathbf U_N)\|_{\rm HS}^2
   =\sum_{w\in |Z_A|} r_w |F(i\Im w)|^2
                  +O_{f,a}((\log N)^{-a}).
\end{equation}
Under Proposition~\ref{prop:exclusion}, $\mathfrak e_\infty=0$
and the sum in \eqref{eq:phaserate} is $\mathcal W(f)$.
\end{theorem}

\begin{proof}
\smallhead{Comparison away from the zero set}
Write $w=s+it$. We show that when $R=c_0\log N$ with
$c_0>0$ small enough, one has
\begin{equation}\label{eq:roucherate}
 |A_N(w)-A(w)|<|A(w)|
 \quad\text{for } |w|\le 3R,\quad
           \operatorname{dist}(w,Z_A)\ge \rho,\qquad
                   \rho=\exp(-\sqrt{\log N}).
\end{equation}
In view of \eqref{eq:tents} it suffices to compare
$P_N(w-1/2)$ and $A(w)$ with relative error less than $1/2$,
since the tent factor differs from one by $O(R^2/N^2)$
on this disc.

On $|s|\ge2$, symmetry permits $s\ge2$.
From \eqref{eq:affine} and the gamma integral we have
\[
 |P_N(w-1/2)-A(w)|
     \ll N^{-2} e^{C s}\Gamma((s+1/2)/2).
\]
Indeed on either half-line bound the real exponential by
$e^{(s+1/2)|x|}$ and substitute $u=c e^{2|x|}$.
On the other hand
\[
 |A(w)|\gg e^{-C(s+|t|)}\Gamma((s+1/2)/2).
\]
Use \eqref{eq:completed}, the lower Euler product bound,
and $|\Gamma(v+iy)|/\Gamma(v)\ge e^{-C|y|}$ for $v\ge1$.
For the latter use Euler's product for the squared ratio
$\prod_{j\ge0}(1+y^2/(v+j)^2)^{-1}$ and compare the log
sum with $\int_0^\infty\log(1+y^2/u^2)\,du=O(|y|)$.
Choosing $c_0$ small gives the comparison.

On $|s|\le2$ the error in \eqref{eq:affine} after
transformation is $O(N^{-2})$. Put $z_0=3+it$ and
$H(z)=e^{\pi|t|/4} A(z_0+z)$. On $|z|\le10$ one has
\[
  \log |H(z)|\le C\log(2+|t|),\qquad
  \log |H(0)|\ge -C\log(2+|t|).
\]
For large $|t|$ this is Stirling's formula, using the Euler
product at the centre, reflection and the elementary polynomial
bound on $\Re v\ge1/2$ for $\zeta(v)$ away from the pole.
The latter follows by partial summation from
$\zeta(v)=v/(v-1)-v\int_1^\infty\{x\}x^{-v-1}dx$.
Bounded heights follow by compactness.

Jensen's formula gives $O(\log(2+|t|))$ zeros in $|z|\le8$.
Choose a radius $7<r<8$ with no zero on the circumference.
Divide $H$ by the disc Blaschke factors
$r(z-\xi)/(r^2-\bar\xi z)$ for its zeros inside. The
quotient is zero-free with unchanged boundary modulus and
no smaller modulus at the centre. Apply Harnack's inequality
to the difference of the upper log bound and the log modulus
of the quotient. On $|z|\le5$ its log modulus is bounded
below by $-C'\log(2+|t|)$. At $z=w-z_0$ each removed
factor has modulus at least $\rho/16$. It follows that
\[
     \log|A(w)|\ge-\pi|t|/4-
                 C''(1+|\log\rho|)\log(2+|t|).
\]
The second term in absolute value is $o(\log N)$.
This proves \eqref{eq:roucherate}.

\smallhead{Matching without a spacing hypothesis}
Take the union of discs of common radius in $(\rho,2\rho)$
about the zeros of $A$ in $|w|\le 3R$, choosing the radius
to avoid tangencies and triple boundary intersections.
Each component meeting $|w|\le R$ has diameter
$O(\rho R\log R)$ by the counting estimate. On its boundary
\eqref{eq:roucherate} applies. Thus it contains the same
number of zeros of $A$ and $A_N$ by the argument principle.
Outside these components and within $|w|\le R$ there are
no further zeros of either function. Match the zeros inside
each component, allowing multiplicities. One can choose
the matching to respect negation, since opposite components
are distinct for large $N$ and the zero sets are symmetric.

For matched entries of the inverse Laplacians the error is
$O(\rho R\log R+N^{-2})$ by Taylor's formula for $\sinh$ and
the uniform distance from zero. The unmatched tails cost
$O(\log R/R)$ as in Proposition~\ref{prop:defect}. This
proves \eqref{eq:rate} by rearrangement and the triangle
inequality. For \eqref{eq:phaserate}, on the matched points
the error per value from ordinary Riemann summation and
matching is $O_f((1+R)/N+\rho R\log R)$. All remaining
principal logarithms have $|\Im w|\ge R^{1/4}$ for large
$N$. Indeed the proof of Lemma~\ref{lem:sector} confines
$|\Im w|\le R^{1/4}$ to a disc of radius $O(R^{3/4})$.
The limiting zeros are in a fixed strip. The uniform tail
estimates prove \eqref{eq:phaserate}.
\end{proof}

\clearpage
\addtocontents{toc}{\protect\tocgroup{The rational tensor comparison}}
\secmark{Framed shtukas and eñe products at the two primes}{Framed shtukas and eñe products}\label{sec:local}
We now prove Proposition~\ref{prop:exclusion}. This part uses
only the regularity conditions of Section~\ref{sec:bands} and
the elementary prime limit \eqref{eq:fixedscale} from the first
part. Write $H=H_0$ for the dilation set, $\xi=\eta$
for the small exponent, and put
\begin{equation}\label{eq:primeweight}
  \lambda_p=\deg\Delta_p=\frac{a_p}{p}=\frac{\log p}{p},\qquad
  \Delta_p=\frac1p[p],\qquad
  S(X,u;J)=\sum_{up/X\in J}\lambda_p .
\end{equation}
Here $a_p$ is the intersection degree in \eqref{eq:shtukaweights}.
Section~\ref{sec:graphline} gives the same divisor from a framed
Witt graph and computes the two local quantities used in the proof.
Throughout the upper estimate suppose
that along a sequence of regular bands
\begin{equation}\label{eq:surplus}
 \begin{gathered}
  m\big(\inf_{u\in H}S(X,u;L^\circ)-\log q\big)\ge\mathfrak b,\qquad
  \mathfrak b=m^\xi,\\
  b_{\rm init}=\lfloor(\log m)^{3/4}\rfloor,\qquad
  A=\lfloor\sqrt{\log m}\rfloor .
 \end{gathered}
\end{equation}
The geometric construction of the lower estimate uses only
the regularity conditions and the choice of $A$.

\smallhead{The two estimates}
An integral tensor $T$ will carry $n$ output labels. Copy the
outputs and certain residues to prescribed sites to obtain
$T^+$, as detailed in Section~\ref{sec:test}. With the allowance
$B_{\rm low}$ for these residues, compare the two evaluations
\begin{equation}\label{eq:excess}
 e(T)=\frac{\mathsf J(T^+)-\cH(T)-B_{\rm low}}n .
\end{equation}
First choose the geometric evaluation $\cH$ of
Theorem~\ref{in:adelic}. For this $\cH$ choose one admissible
local evaluation $\cL_q$ at price one and write
$\mathsf J=\mathsf J_q(\cL_q)$ for its reduction by
Lemma~\ref{lem:reduction}. Both $\cH$ and $\mathsf J$ are fixed
before $X$ varies. Independence of the integral lift in that
lemma is all that we need. We make no uniqueness assertion for
the choice of $\cL_q$.

\begin{theorem}[Rational tensor estimates]\label{th:pair}
Fix $\delta$ and take $q$ sufficiently large. Use the pair
of evaluations supplied by Theorem~\ref{in:adelic} and
Lemma~\ref{lem:reduction}.
\begin{enumerate}
\item Subject to \eqref{eq:surplus}, every admissible family of
Section~\ref{sec:test} satisfies $\limsup e(T)\le0$.
\item For regular data there is an admissible family with
\[
 e(T)\ge\frac{\Delta\log q}{100}A-O_q(1),\qquad
 \Delta=\frac12\int_2^3\frac{\dd t}{(1+t^2)^{3/2}}>0 .
\]
\end{enumerate}
\end{theorem}
The first assertion is proved in Sections~\ref{sec:test}--\ref{sec:upper},
ending with \eqref{eq:upper}. The second is proved in
Sections~\ref{sec:finite}--\ref{sec:assemble}, ending with
\eqref{eq:lower}. Section~\ref{sec:end} checks the common
parameters.

The proofs use two different features of the big Witt ring.
At a test prime $p$, a congruence between polynomials permits
a correction of an exponential at just two logarithmic degrees.
This pays for a local displacement of a tensor evaluation.
To sum the displacements we will use the labelled height theorem
of \cite[Theorem~15.6]{I}, with the passage to local evaluations
in Section~\ref{sec:tensor}. At the digit prime $q$, ordinary
coefficients of the entire typical summand distinguish successive
lifts of a residue. We first recall the conventions that let us
use both calculations on the same integral data.

\subsection{The eñe product}\label{sec:wittintro}

Let $R$ be a commutative ring with unit. Write
$\W(R)=1+ZR[[Z]]$ and $\tte a=1-aZ$. In the convention of
Pérez-Marco \cite{PM}, addition is ordinary multiplication of series
and multiplication is the eñe product $\star$. For finite lists,
\[
 \left(\prod_i\tte{a_i}\right)\star\left(\prod_j\tte{b_j}\right)
                 =\prod_{i,j}\tte{a_i b_j}.
\]
Thus addition concatenates lists and multiplication forms the list
of all pairwise products.
The additive zero is $1$ and the multiplicative unit is $1-Z$.

This realizes the big Witt ring \cite{BPR}, in the determinant
convention of \cite[Section~2.1]{I}. In the convention
where the Teichmüller representative of $a$ is $(1-aZ)^{-1}$,
the isomorphism is the ordinary reciprocal $F\mapsto F^{-1}$. Thus
\[
             (F\star G)^{-1}=F^{-1}\cdot_{\rm Witt}G^{-1}.
\]
We denote by $\g n$ the ghost written $\chi_n$ in \cite{I}.
It occurs in the positive logarithmic derivative of $F^{-1}$.
\[
 \g n F=[Z^n]\frac{-ZF'(Z)}{F(Z)},\qquad
 \g n(FG)=\g n F+\g n G,\qquad
 \g n(F\star G)=\g n F\,\g n G .
\]
For a finite list $\g n(\prod_i\tte{a_i})=\sum_i a_i^n$.
The factor formula below proves the ring laws over arbitrary $R$.

For a square matrix $M$ put $F_M=\det(I-ZM)$. The middle identity
below is Pérez-Marco's tensor product formula~\cite[Theorem 7.1]{PM}.
\[
 F_{M\oplus N}=F_M F_N,\qquad
 F_{M\otimes N}=F_M\star F_N,\qquad
 \g n F_M=\operatorname{tr}(M^n).
\]
These identities follow by triangularizing over $\C$ and then
specializing the resulting integer polynomial identities in the entries.
For general tensors we apply the same two operations to lists of
weights. In this way a single ghost records all independent choices
in a tensor product. For example, tensoring two lists of lengths
$r$ and $s$ gives $rs$ entries, yet the sum of those entries is
just the product of their two first ghosts.

Over any commutative ring with unit, Witt's multiplication law
\cite{Witt} for elementary factors takes the following form in the
convention above.
\begin{align}
 \tte a\star\tte b&=\tte{ab},&
 (1-aZ^i)\star(1-bZ^j)
  &=\big(1-a^{j/g}b^{i/g}Z^{ij/g}\big)^g,\quad g=\gcd(i,j).
 \label{eq:ene}
\end{align}
Every series in $\W(R)$ has a unique factorization
$\prod_{i\ge1}(1-a_iZ^i)$. After division by the first
$i-1$ factors, the negative coefficient of degree $i$ is $a_i$, so
the successive factorization exists and is unique without division
by integers. In \eqref{eq:ene} the first nonconstant degree is the
least common multiple, hence every truncation uses only finitely many
pairs. The ghost of $1-aZ^i$ at $r$ is zero unless $i\mid r$,
when it is $ia^{r/i}$. This proves both ghost laws directly, using
$g\operatorname{lcm}(i,j)=ij$. Every output coefficient is an
integer polynomial in the input coefficients. Over the rationals
the ghost map is injective, so commutativity, associativity,
distributivity and the unit law hold for indeterminate inputs.
The resulting integer polynomial identities hold over every $R$.
Over a $\Q$-algebra the inverse ghost map is
$(u_r)\mapsto\exp(-\sum_{r\ge1}u_r Z^r/r)$. This gives the exponential
form of the eñe product \cite[Theorem 4.1]{PM}. In particular
$\epsilon_j=\exp(-Z^j/j)$ selects the $j$th ghost by eñe multiplication.
We use ordinary reciprocals $F^{-1}$ for additive negatives and
$F^{\star(-1)}$ for eñe inverses when they exist.

For a prime $p$ put
\begin{equation}\label{eq:AH}
 \cP_p(Z)=\exp\left(-\sum_{a\ge0}\frac{Z^{p^a}}{p^a}\right)
   =\prod_{p\nmid j}(1-Z^j)^{\mu_{\rm ar}(j)/j}.
\end{equation}
Here $\mu_{\rm ar}$ is the Möbius function. The product follows by
logarithms, since $\sum_{j\mid n,\,p\nmid j}\mu_{\rm ar}(j)$ detects
powers of $p$. Each binomial coefficient of an exponent in $\Z_p$
is integral by approximating the exponent by nonnegative integers
in the fixed binomial polynomial.
This is the reciprocal of the usual Artin--Hasse exponential. Its ghosts
are $\ind_{\{1,p,p^2,\ldots\}}$, so $\cP_p\star\cP_p=\cP_p$. The equality
holds integrally and survives reduction. It is the rotation
projector $E_{1,0}$ of \cite[Section~2.1]{I}. In the notation
of that paper $V_n$ below stands for the substitution operator
$\mathsf V_n$, so $V_n F=F(Z^n)$.

\subsection{The framed shtuka of a Witt graph}\label{sec:graphline}

To use the modification of Section~\ref{sec:powerline} at a
prime we must keep its equation. We give the graph calculation
of \cite{FS} in the coordinates needed below. Work on
$\Sp B[[Z,Y]]$ with $B=\Z$ or $\Z_p$ and continuous pullbacks
\[
 \psi_s^*Z=Z^s,\qquad \psi_s^*(1-Y)=(1-Y)^s .
\]
They commute and at a prime of the base the corresponding
map reduces to absolute Frobenius. For $F\in\W(B)$ set
\[
 U_F=\frac{F(Z)}{1-Y},\qquad d_F=U_F-1,\qquad
 \Gamma_F=V(d_F).
\]
Thus $\Gamma_F$ is the graph $Y=1-F(Z)$. Pulling the line
of Section~\ref{sec:powerline} back by $U=U_F$ gives the ideal
$(d_F)$. Mark the graph and use the rational frame $1$.
The rational identification of the pulled-back ideal with
the original ideal has multiplier $\psi_s^*d_F/d_F$ in these
generators. Cancellation proves the cocycle. The graph label
is part of the data. Eñe multiplication acts on these labels.

The coordinate $U_F$ does not in general commute with the
power maps. The exact discrepancy is
\begin{equation}\label{eq:graphdifference}
 R_s(F)=\frac{F(Z^s)}{F(Z)^s},\qquad
 \psi_s^*d_F=R_s(F)[s]_{U_F}\,d_F+R_s(F)-1 .
\end{equation}
For $F=1$ the multiplier is just $[s]_{U_F}$. For a moving
graph, restrict the integral equation $\psi_s^*d_F$ to
$\Gamma_F$. This gives $R_s(F)-1$. The rational multiplier
itself can have a pole there. Thus for the intersection we
use the restricted integral equation. Keeping the rational frame
does not impose the effectivity condition of \cite[Section~2.2]{I}.
Even for the original line the exponent at the first cyclotomic
branch is one at every prime, so there is no restriction to a
finite support.

\begin{proposition}[Vertical intersection and contact]\label{prop:graphcontact}
For $F=1-Z+O(Z^2)$ over $\Z$ and $n>1$, the ideal of coefficients
of $R_n(F)-1$ is $(\Phi_n(1))$. Its vertical divisor on
$\Sp\Z$ has degree $a_n$ of \eqref{eq:shtukaweights}.

Over $\Z_p$ take $F=\cP_p^a$ for an integer $a\ne0$, with
$a=p^j u$ and $p\nmid u$. Then
\begin{align}
 R_p(F)&=\exp(paZ),\qquad (R_p(F)-1)=(p^{j+1}Z)
           \ \text{in }\Z_p[[Z]],\label{eq:graphvertical}\\
 1-\bar F&=\bar u Z^{p^j}+O(Z^{2p^j})
           \ \text{in }\F_p[[Z]].\label{eq:graphcontact}
\end{align}
Thus the vertical multiplicity is $j+1$, while the order of
contact of the reduced graph with $Y=0$ is $p^j$.
\end{proposition}
\begin{proof}
The first assertion is the stable value of the truncated
displacement in \cite[(11.1), Theorem~11.4]{I}. For a direct
verification, fix $p$ and write $n=p^r m$ with $p\nmid m$. Modulo $p$,
$R_n(F)=R_m(F)(Z^{p^r})$. For $m>1$ the coefficient of
$Z^{p^r}$ in the difference from $1$ is $m$ modulo $p$.
For $m=1$ the difference vanishes modulo $p$. In that case
\[
 R_{p^r}(F)=R_{p^{r-1}}(F)^p R_p(F)(Z^{p^{r-1}})
        \equiv R_p(F)(Z^{p^{r-1}})\pmod {p^2}.
\]
The coefficient of $Z$ in $R_p(F)$ is $p$, proving exact
multiplicity one. This proves the first assertion by
Theorem~\ref{th:thh-primitive}.

The requirement $\log R_p(F)=paZ$ determines $F$ uniquely
in $1+Z\Q_p[[Z]]$. Indeed for $H=\log F$ the equation is
$H(Z)=p^{-1}H(Z^p)-aZ$. Iterating in the $Z$-adic topology
gives
\[
  H(Z)=-a\sum_{i\ge0}p^{-i}Z^{p^i},
  \qquad F=\cP_p^a
\]
by \eqref{eq:AH}, which also gives integrality. In the exponential
minus one, division by $paZ$ leaves an integral series with constant
term one, since $v_p(k!)\le k-1$ for $k\ge1$. This proves
\eqref{eq:graphvertical}. Reduction of the original graph gives
$\overline{\cP_p}(Z^{p^j})^u$, whose linear term in $Z^{p^j}$
is $-\bar u$. This proves \eqref{eq:graphcontact}, including
negative $u$ by ordinary inversion.
\end{proof}

\smallhead{The two coefficients}
For any $a\in p^e\Z$, $e\ge0$, let $F=\cP_p^a$. The preceding
calculation gives the identity
\begin{equation}\label{eq:coefficientcomparison}
 \frac{[Z]R_p(F)}{p^{e+1}}=\frac a{p^e}\in\Z,\qquad
 \overline{\frac{[Z]R_p(F)}{p^{e+1}}}
        =[Z^{p^e}](1-\bar F).
\end{equation}
For $v_p(a)>e$ both sides of the second equality vanish, as
they do for $a=0$. Thus the linear coefficient of the pulled-back
equation on the graph before reduction and a higher coefficient
of the graph after reduction carry the same residue.

For $a=1$ the vertical divisor divided by the degree $p$ is
exactly $\Delta_p$ in \eqref{eq:primeweight}. We need more than
its degree. Put $A_p=\cP_p^{-1}$. Taking the unique $p$th root
with constant term one over $\Q_p$ in \eqref{eq:graphvertical}
gives the identity over $\Q$
\begin{equation}\label{eq:local-root}
          \exp(X)\,A_p(X^p)^{1/p}=A_p(X).
\end{equation}
\subsection{How many ghosts does the phase need?}
At a test prime $p$ use the same projector, now over $\Q$.
Introduce an indeterminate $\varpi$ and write $\phase(X)=\exp(\varpi X)$.
For a rational polynomial in $\varpi$ and row variables $Y$ put
\[
 v_*(f)=\min_{l,\alpha}\left(v_p([\varpi^lY^\alpha]f)+\frac l{p-1}\right).
\]
We take $v_p(p)=1$, $v_p(0)=+\infty$ and a further minimum over
a finite label set if present. The weight of $\varpi$ accounts for
the factorials. Counting multiples of $p^i$ in $n!$ gives
\[
 v_p(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor=\frac{n-s_p(n)}{p-1},
 \qquad v_*(\varpi^n/n!)=\frac{s_p(n)}{p-1},
\]
where $s_p(n)$ is the base-$p$ digit sum. All coefficients obtained
by extracting powers of $\varpi$ are rational.

\smallhead{The slope filtration}
For a series $F$ in $S$ with constant term one, set
$\operatorname{sl}(F)=\inf_{n\ge1} v_*([S^n]F)/n$ and
$\mathcal F_b=\{F:\operatorname{sl}(F)\ge b\}$. Products and ordinary
reciprocals preserve $\mathcal F_b$. Successive division by Euler
factors shows that $\prod_j(1-a_j S^j)\in\mathcal F_b$ exactly when
$v_*(a_j)\ge jb$ for all $j$. Thus \eqref{eq:ene} gives
\begin{equation}\label{eq:slope}
 \mathcal F_b\star\mathcal F_c\subseteq\mathcal F_{b+c},\qquad
 V_n\mathcal F_b\subseteq\mathcal F_{b/n},\qquad V_n F=F(S^n).
\end{equation}
In particular $\mathcal F_{1/p}$ is an ideal of $\mathcal F_0$ in
the eñe ring. Equality modulo this ideal means that the ordinary
quotient has slope at least $1/p$. The factorial formula gives
\begin{equation}\label{eq:monoslope}
 \operatorname{sl}(\exp(bS^d))\ge
       \frac{v_*(b)-1/(p-1)}d .
\end{equation}
For a nonzero polynomial $b$ at a single label, equality follows
along the exponents $d p^i$. Indeed $v_*$ is multiplicative in the
valuation sense on these polynomials. In each factor choose the
lexicographically least exponent vector attaining its minimum. At
the sum of those vectors the minimizing product is unique, so it
cannot cancel. With several labels use one attaining the minimum.

\smallhead{Projecting to two correction terms}
Put $X=\varpi S$ in \eqref{eq:local-root}. To correct the
exponential we keep the first two logarithmic terms of the root.
Equivalently apply the projector $\epsilon_p\epsilon_{p^2}$ to
the eñe dilation of the Artin--Hasse series $A_p$.
The result is a series in $S^p$,
\begin{equation}\label{correction}
 \begin{aligned}
 C_p(S^p)&=(\epsilon_p\epsilon_{p^2})\star\tte{\varpi}\star A_p,\\
 C_p(T)&=\exp\left(\frac{\varpi^p}p T+
                        \frac{\varpi^{p^2}}{p^2}T^p\right).
 \end{aligned}
\end{equation}
Here the series on the first line use the variable $S$. In both
$C_p$ and $C_p^{-1}$ the coefficient at $T^j$ is a rational multiple
of $\varpi^{pj}$ of nonnegative $v_*$, by \eqref{eq:monoslope}.

\begin{theorem}[Two correction ghosts]\label{th:local}
Let $U,u_1,\ldots,u_h$ be polynomials in the row variables
over $\Z_{(p)}$, possibly depending on a finite label, and put
\[
            W(S)=\phase(SU)\prod_a C_p(S^p u_a).
\]
Then
\begin{equation}\label{onestep}
 U^p\equiv\sum_a u_a\pmod p
       \quad\Longleftrightarrow\quad W(S)\in\mathcal F_{1/p}.
\end{equation}
The right side says that each $[S^k\varpi^\ell]W$ has coefficient
valuations at least $k/p-\ell/(p-1)$. If the congruence fails at
even one label, the slope is zero.
\end{theorem}
\begin{proof}
Compare the proposed multiplier with the integral frame
$A_p(\varpi SU)$ in \eqref{eq:local-root}.
Put $d_j=\ind_{j\le2}\sum_a u_a^{p^{j-1}}-U^{p^j}$ for $j\ge1$.
Comparing logarithms gives
\[
 W(S)= A_p(\varpi SU)\prod_{j\ge1}
       \exp\left(\frac{\varpi^{p^j}d_j}{p^j}S^{p^j}\right).
\]
The first factor has slope at least $1/(p-1)$ by \eqref{eq:AH}.
Suppose first that the congruence holds. For the $j$th exponential,
\eqref{eq:monoslope} bounds $p^j$ times its slope from below by
\[
 1+p+\cdots+p^{j-1}-j+v_*(d_j)\ \ge\ p^{j-1}.
\]
Indeed $p$ divides $d_1,d_2$ by the given congruence and Frobenius.
For $j\ge3$ use $1+p+\cdots+p^{j-2}\ge j$. Each coefficient
uses only finitely many factors.

Conversely, if the congruence fails, then $v_*(d_1)=0$. The first
exponential in the product has exact slope zero by the equality
in \eqref{eq:monoslope}. With no divisibility assumption the
second has slope at least $(p-1)/p^2$, and the terms with $j\ge3$
still have slope at least $1/p$. The product of all factors other
than the first exponential, and its reciprocal, therefore have
slope at least $(p-1)/p^2>0$. If $W$ had positive slope, division
would give the first exponential positive slope as well. Hence
$\operatorname{sl}(W)=0$, including at $p=2$.
\end{proof}

\smallhead{Universal corrections}
In fact one test characterizes all corrections achieving this
slope. Write $\operatorname{sl}_T$ for the same filtration measured
in the variable $T$. For $F\in1+T\Q[\varpi][[T]]$ the following
conditions are equivalent.
\begin{enumerate}
\item For every list satisfying the congruence in \eqref{onestep},
$\phase(SU)\prod_a F(S^p u_a)$ has slope at least $1/p$.
\item $\phase(S)F(S^p)$ has slope at least $1/p$.
\item $F=C_pG$ with $\operatorname{sl}_T(G)\ge1$.
\end{enumerate}
Indeed, take $U=u_1=1$ and $h=1$ for the second condition. Divide
by $\phase(S)C_p(S^p)$ to see that $G(S^p)$ has slope at least
$1/p$, which gives the third. Conversely, multiplication of
the coefficient of $T^j$ by $u_a^j$ never decreases its valuation.
Thus each $G(S^p u_a)$ has slope at least $1/p$, and
Theorem~\ref{th:local} gives the first condition.

\smallhead{The cost of a displacement}
Under the congruence in \eqref{onestep}, the same bound for the reciprocal follows by coefficient
recursion. Multiplying by $\lambda\log p$ and using
$\lambda=c/t$ gives the exact charge needed for the
two formal indices,
\begin{equation}\label{eq:local-prime-cost}
  \lambda\log p\cdot v_p([S^k\varpi^\ell]W)
       \ge k c\lambda_p/t-\lambda\ell\log p/(p-1).
\end{equation}
This holds coefficient by coefficient in the row variables.
\begin{proposition}[Optimal slope and least logarithmic degree]\label{th:sharp}
For a universal series $F\in 1+T\Q[\varpi][[T]]$ put
$W_x=\phase(xS)F(xS^p)$. Then
\[
  \min(\operatorname{sl}(W_1),\operatorname{sl}(W_p))\le1/p,
\]
with equality for $F=C_p$. If $\log F$ is a polynomial of degree
less than $p$ in $T$, then already
\[
              \operatorname{sl}(W_1)\le (p-1)/p^2 .
\]
This second bound is attained by keeping just the linear term in
$\log C_p$. Thus $p$ is the least logarithmic degree attaining
the universal slope in this coefficient ring.
\end{proposition}
\begin{proof}
If both slopes exceed $1/p$, then $F(pS^p)=W_p\phase(-pS)$ has
slope above $1/p$, since $\phase(-pS)$ has slope one. Hence
$(1+\operatorname{sl}(F))/p>1/p$. Now $\phase(S)=W_1/F(S^p)$
would have positive slope, contrary to \eqref{eq:monoslope} with
equality. Theorem~\ref{th:local} applies to $x^p\equiv x\bmod p$.

For the degree bound suppose $\deg_T\log F<p$ and set $b=[T]\log F$.
Project $W_1$ by $\cP_p$. Of the possible degrees $p,2p,\ldots,(p-1)p$
in $\log F(S^p)$ only $p$ survives. By \eqref{eq:slope} the projection
cannot decrease slope, so
\[
 \operatorname{sl}(W_1)\le
 \operatorname{sl}(\cP_p\star W_1)=
 \operatorname{sl}\big(\phase(S)\exp(bS^p)\big).
\]
Put $\delta=b-\varpi^p/p$. Relative to the two-term correction the
projected series has quotient
\[
 \frac{\phase(S)\exp(bS^p)}{\phase(S)C_p(S^p)}
   =\exp(\delta S^p)\,
      \exp\left(-\frac{\varpi^{p^2}}{p^2}S^{p^2}\right).
\]
The rightmost factor has exact slope $(p-1)/p^2$. The other slope
is infinite or belongs to $\frac1{p(p-1)}\Z$ by
\eqref{eq:monoslope}, so the two are distinct. A product of unequal
slopes has the smaller slope, since division by the factor of
larger slope preserves every lower bound up to that slope.
The denominator on the left has slope at least $1/p$.
This proves the bound, with equality for $F=\exp(\varpi^p T/p)$
because $W_1$ is then fixed by the projector and $\delta=0$.
\end{proof}

\subsection{The full idempotent at the digit prime}
Let $E=\overline{\cP_q}\in\W(\F_q)$. In this subsection congruences of
power series are for ordinary coefficients.
\begin{proposition}[The full typical summand]\label{prop:digits}
For every $\F_q$-algebra $R$ and $N\ge1$ put
\[
 H_N(R)=\{U\in\W(R)\bmod Z^{q^N}:E\star U=U\}.
\]
This summand has unit $E$. Each element has unique coordinates
$x_0,\ldots,x_{N-1}\in R$ given by
\[
    U=\prod_{i=0}^{N-1} E(x_i Z^{q^i})\pmod{Z^{q^N}}.
\]
Both the parametrization and its inverse are polynomial. Hence
$|H_N(k)|=|k|^N$ for every finite extension $k$ of $\F_q$.
Over the prime field there is a ring isomorphism
\[
     \Phi_N:\Z/q^N\Z\xrightarrow{\ \sim\ }H_N(\F_q),
                           \qquad a\longmapsto E^a .
\]
If $a=q^j u$ and $0\le j<N$, then
\begin{equation}\label{eq:lead}
 \Phi_N(q^j u)=V_{q^j}\Phi_{N-j}(u)=E(Z^{q^j})^u,\qquad
 [Z^{q^j}]\Phi_N(q^j u)=-\bar u .
\end{equation}
\end{proposition}
\begin{proof}
This is the first typical block of \cite[Section~2.1]{I}.
To see the coordinates directly, lift an indeterminate $x$ to
the torsion-free ring $\Z_{(q)}[x]$. The ghosts of
$\cP_q(xZ^{q^i})$ vanish away from powers of $q$, so eñe
multiplication by $\cP_q$ fixes it. Specialization gives the
same identity over $R$. Conversely, if a fixed series $V$ starts
with $1+aZ^n$ and $a\ne0$, then \eqref{eq:ene} gives
\[
            a=[Z^n](E\star V)=a\,\g n E .
\]
Indeed only factors of $E$ at indices dividing $n$ contribute at
this degree. As $\g n E$ is zero or one, $n$ must be a power of
$q$, even when $a$ is nilpotent. Divide by $E(-aZ^n)$ to increase
the order of the first difference from $1$. The quotient stays
fixed. Iterating gives the displayed parametrization. The coefficient
$c_i(U)=[Z^{q^i}]U$ is $-x_i$ plus a polynomial in the preceding
coordinates, which gives the inverse and the count.

Use an integer representative for $a$. The formula
$E^{q^j}=E(Z^{q^j})$ gives \eqref{eq:lead}, including $q\mid u$.
By \eqref{eq:graphcontact} the ordinary multiplicative order of
$E$ in this truncation is exactly $q^N$. Distributivity and
$E\star E=E$ give $E^a\star E^b=E^{ab}$. The count over $\F_q$
now proves surjectivity.
\end{proof}
In particular the carry is visible at a coefficient where reduction
has erased the corresponding ghost. At $q=2$ already $E^2=1-Z^2+O(Z^4)$
has vanishing ghosts in characteristic two. For example, adding the two
digits $1+1$ multiplies $E$ by itself. The coefficient at degree one
vanishes, while the coefficient at degree two gives the carry $1$.

\subsection{Vertical multiplicity and contact on all typical blocks}
For a single power of $\cP_p$ the two measurements in
Proposition~\ref{prop:graphcontact} determine one another.
For a general graph they record different information. At the
prime $p$ put $\phi(F)(Z)=F(Z^p)$, fixing coefficients. With the
sign convention for the Dwork logarithm in
\cite[Theorem~A.1]{II}, the series on this chart is
\[
  -\ell_\phi(F)=\frac{1}{p}\log\frac{\phi(F)}{F^p}
              =\frac1p\log R_p(F).
\]
Here we use the formula for the logarithm on formal units.
No cohomological comparison is required.

\begin{proposition}[Contact on the typical blocks]\label{prop:allgraphcontact}
For $F\in\W(\Z_p)$ define $b_i(F)$ by
\[
          -\ell_\phi(F)=\sum_{i\ge1} b_i(F) Z^i.
\]
Then $b_i(F)\in\Z_p$. If $F\ne1$, the ideal in $\Z_p$ generated
by all coefficients of $R_p(F)-1$ is
$(p^{1+\min_i v_p(b_i(F))})$.
For each positive integer $u$ prime to $p$, put
\[
          A_u(F)=\sum_{j\ge0}p^j b_{up^j}(F).
\]
The contact on the special fibre and the eñe product satisfy
\begin{align}
  \ord_Z(1-\bar F)&=\min_{p\nmid u}\, u\,p^{v_p(A_u(F))},
      \label{eq:towercontact}\\
  A_u(F\star G)&=u A_u(F)A_u(G).\label{eq:towereproduct}
\end{align}
An index with $A_u(F)=0$ contributes $+\infty$ in the minimum,
and the order of zero is $+\infty$.
\end{proposition}
\begin{proof}
Successive coefficient matching gives a unique expansion
\[
            F=\prod_{i\ge1}\cP_p(Z^i)^{b_i},\qquad b_i\in\Z_p .
\]
Indeed $\cP_p(Z^i)$ starts with $1-Z^i$. Ordinary powers use the
binomial series, whose coefficients at each fixed degree are
$p$-adically continuous in the exponent. Apply
\eqref{eq:graphvertical} to each factor with $Z$ replaced by
$Z^i$, first for integer exponents and then by continuity.
This gives $R_p(F)=\exp(pH)$ with $H=\sum_i b_i Z^i$, so
$b_i=b_i(F)$. In
\[
 R_p(F)-1=pH\left(\sum_{k\ge1}\frac{(pH)^{k-1}}{k!}\right)
\]
the series in parentheses is an integral unit since
$v_p(k!)\le k-1$. This gives the coefficient ideal, including
at $2$. The same calculation through degree $N$ uses only
$b_1,\ldots,b_N$. In Euler coordinates it is the triangular
calculation of \cite[Theorem~11.5]{I}.

Now put $E_p=\overline{\cP_p}$. Frobenius in $\F_p[[Z]]$ gives
$E_p(Z^u)^{p^j}=E_p(Z^{up^j})$. Thus
\[
 \bar F=\prod_{p\nmid u} E_p(Z^u)^{A_u(F)} .
\]
This equality holds through every finite degree, since changing
an exponent by a multiple of $p^j$ changes no term below degree
$up^j$. A nonzero $A_u(F)=p^jv$ with $v$ a unit gives first
nonconstant term $-\bar v Z^{up^j}$. These degrees are distinct
for different $u$, proving \eqref{eq:towercontact}. Finally,
logarithmic differentiation over $\Z_p$ gives
\[
       \g{up^k} F=u\sum_{j=0}^k p^j b_{up^j}(F).
\]
Multiply the ghosts for $F,G$ and take $k\to\infty$ in $\Z_p$
to obtain \eqref{eq:towereproduct}.
\end{proof}

In particular the coordinates $uA_u(F)$ depend only on $\bar F$.
Indeed two lifts give the same reduced series precisely when their
ordinary quotient has infinite contact, and $A_u$ is additive
for ordinary products. The map
\[
  \W(\F_p)\longrightarrow\prod_{p\nmid u}\Z_p,\qquad
       \bar F\longmapsto (u A_u(F))_u
\]
is a ring isomorphism. The preceding formulas prove injectivity
and the ring laws. To prescribe any tuple $(d_u)_u$, use
$F=\prod_{p\nmid u}\cP_p(Z^u)^{d_u/u}$. This recovers the
typical decomposition of \cite[Section~2.1]{I} directly from
the graph equation. In particular a block of the product is
nonzero exactly when that block is nonzero in both factors.

For example, the graph of
$F=\cP_p(Z)^p/\cP_p(Z^p)$ has $-\ell_\phi(F)=pZ-Z^p$.
The vertical multiplicity is one, but $A_1(F)=p-p=0$ and all
other blocks vanish. Its reduction has infinite contact. This
explains why the coefficient identity
\eqref{eq:coefficientcomparison} will be used with specified
integral powers of the projector.

\section{The eñe product of tensor evaluations}\label{sec:tensor}

We shall compare two costs of the same integer array. First we
decompose its powers into rational summands, allowing a price for
divisibility at each prime. The eñe product of the lists accounts
for tensor products of decompositions. To pass to a tensor evaluation
we must also secure equality under products of unrelated tensors and
the correct value for every shared diagonal. We give that argument
here, starting from the labelled height theorem of \cite{I}.

Put $O=(0,0)$, $D=(1,0)$ and $P=(s,r)$.
For a finite set or polytope $S$ in the plane write
\[
 h_S(P)=\max_{x\in S}x\cdot P,\qquad W(S)=\int_{\mathbb S^1}h_S\,d\mu,
 \qquad d\mu=\tfrac12\,d\theta.
\]
Thus $W(\{x,y\})=|x-y|$. A placed tensor has a point for each leg, with
legs at a common point grouped by tensor product. A local map acts at one
point. A direct sum on $S$ requires all legs in $S$ and uses disjoint
blocks at every point of $S$, adjoining trivial legs first. A shared diagonal of size $r$ on $S$
is the direct sum of $r$ scalar units there.

\subsection{Evaluations and their normalization}\label{sec:found}
We give the precise form of the tensor results used here. Norms at finite
places extend $|p|_p=p^{-1}$ and are maximum norms on arrays. At infinity
we use the Euclidean norm $\|\cdot\|_{\rm E}$. We use natural logarithms.
The word integral at $p$ means that the norm is at most one.
On a maximum-norm space a matrix is a contraction precisely when
its entries are integral, by testing basis vectors and using the
ultrametric inequality.
The Gaussian normalization of width in \cite[Section A1]{ACH} is
$\sqrt{2\pi}\,\mathbb E h_S(g)=W(S)$, since the mean radius of a standard
two-dimensional Gaussian $g$ is $\sqrt{\pi/2}$.

An \emph{evaluation}, or \emph{tensor functional}, is defined on
all finite placements in the plane over a fixed coefficient field.
A geometric evaluation $Q$ adds under tensor products, is nonincreasing
under local linear maps, and scales linearly under positive dilations
of the placement. A local evaluation of parameter $\lambda>0$ at $v$
also adds under tensor products, is nonincreasing under integral
local maps, and has the scalar rule
$Q(cT)=Q(T)+\lambda\log |c|_v$ for $c\ne0$ in place of the dilation rule.
Both take $-\infty$ at zero, zero at the scalar unit, are finite on
nonzero tensors, and obey, for $w=W(S)>0$,
\begin{equation}\label{eq:soft}
  e^{Q(T\oplus_S U)/w}=e^{Q(T)/w}+e^{Q(U)/w}.
\end{equation}
For $w=0$ take the maximum. These rules allow grouping legs at a
point, adding trivial legs and relabeling indices.

\subsection{Finite spectral points and widths}\label{sp:finite}\label{sp:widths}\label{sec:select}
We recall the results of \cite[Appendix C]{I} in the notation
used for the reflection argument in Section~\ref{sec:mirror}.
For a finite set $J$ of at least two parties over a field $k$, write
$U\ge V$ if a product of linear maps, one per party, takes $U$ to
$V$. A spectral point $F$ preserves this order, $0,1$, full direct
sums and tensor products, with values in $\R_{\ge0}$. Its logarithm
is finite on nonzero tensors since any nonzero entry gives a
restriction to $1$, and every tensor is a restriction of a sufficiently
large diagonal. This also supplies compact coordinate intervals for
the spectrum in the topology of pointwise convergence.
Let $\Delta_B(r)$ be the $r$-term diagonal on a nonempty
$B\subseteq J$, with trivial legs elsewhere. Write $E_{xy}(r)$ for a
two-party diagonal and put $L_F=\log F$ on nonzero tensors.

\begin{lemma}[Direct sums on a subset]\label{sp:binomial}
Let $Q$ be finite on nonzero tensors, additive on tensor products
and monotone under coordinate inclusions, projections and permutations.
Suppose ordinary sums of $r$ terms cost at most the largest log value
plus $W\log r$, and $Q(\Delta_B(r))=\sigma\log r$ for $\sigma\ge0$.
Then $Q(X\oplus_B Y)$ for nonzero $X,Y$ supported on $B$ is given by
\eqref{eq:soft} at width $\sigma$, with the maximum at zero width.
\end{lemma}
\begin{proof}
This is \cite[Lemma C.3]{I}. In the $n$th power collect the words with
$j$ occurrences of $X$. Their block has value
$jQ(X)+(n-j)Q(Y)+\sigma\log\binom nj$. Projection and folding bound
the total value between the largest of these numbers and that number
plus $W\log(n+1)$. The binomial theorem and division by $n$ give
the assertion, with the largest endpoint value at $\sigma=0$.
\end{proof}

By \cite[Lemma C.4]{I} the induced width
$w_F(B)=L_F(\Delta_B(2))/\log2$ prices all diagonals on $B$.
Pair widths give a pseudometric, and at width zero all log values of
nonzero tensors supported on $B$ vanish. At positive width
$\sigma=w_F(B)$ use the subset rule with $x=e^{L_F(X)/\sigma}$,
$y=e^{L_F(Y)/\sigma}$ and $R=\tte{\sqrt{x/y}}$. Put
\[
 A_F(X,Y)=L_F(X\oplus_B Y)-L_F(\Delta_B(2))
                     -\tfrac12(L_F(X)+L_F(Y)).
\]
The subset rule and the ghost laws give
\begin{equation}\label{eq:mtest}
 A_F(X^n,Y^n)=\sigma\log\frac{\g n(R\,R^{\star(-1)})}{2}
 =\sigma\log\frac{(x/y)^{n/2}+(y/x)^{n/2}}2 .
\end{equation}
Juxtaposition inside the ghost means ordinary multiplication of series.
At $n=1$ the arithmetic-geometric mean inequality gives $A_F\ge0$,
with equality precisely when $F(X)=F(Y)$. At large $n$, bounding
the mean by the larger term and half that term gives
\[
 0\le |L_F(X)-L_F(Y)|-\frac2n A_F(X^n,Y^n)
                    \le \frac{2\sigma\log2}{n}.
\]
Thus one series tests equality at its first ghost and measures
the absolute difference in the limit. These are the tests used in
\cite[Lemma C.5]{I}, which we recall together with the field
comparison of \cite[Lemma C.6]{I}.

\begin{lemma}[Selection]\label{lem:mselect}
Take a nonempty compact family $\mathcal K$ of spectral points on $J$.
Prescribe upper and lower bounds on log values of nonzero tensors,
using both for an exact value. Suppose some lower bound is positive.
For products $U,L$ of upper and lower entries respectively, assume
\[
  F(U)>F(L)\quad(F\in\mathcal K)
  \quad\Longrightarrow\quad
  \text{upper sum}\ \ge\ \text{lower sum}.
\]
Allow repetitions and empty products. For the entire spectrum,
\cite[Lemma C.2]{I} shows it suffices to check this conclusion
whenever $L^j\le C U^j$ for all $j\ge1$ with $C$ fixed.

A test is a finite linear combination of $L_F(X)$ with nonnegative
coefficients on upper entries, nonpositive on lower entries, and
prescribed sum zero. Given any family of tests nonnegative on
$\mathcal K$ and one test $D$ of arbitrary sign, some $F\in\mathcal K$
annuls the family and has $D(F)\le0$.

Moreover, on each subset $B$ with all values $H$ prescribed exactly and
positive width $w=H(\Delta_B(2))/\log2$, we may simultaneously require
\begin{equation}\label{eq:mscale}
                L_F(X)=w_F(B)H(X)/w .
\end{equation}
Here we assume $H/w$ is a log spectral point on $B$. The tensors of $B$ may
also be taken over a subfield.
\end{lemma}

\begin{lemma}[Field change and closure]\label{sp:field}
For any extension $K/k$, each spectral point over $k$ extends to
one over $K$ on the same party set. Over an algebraically closed
field, a bound $F(U)\le B$ on a set of tensors of fixed format
persists on its Zariski closure.
\end{lemma}

A \emph{spectral space} carries compatible log values $H$ on all
finite placements over the same field. On each finite set $B$ of
positive diameter they are a positive multiple of a log spectral
point. Compatibility means that adjoining trivial legs changes
nothing. Its width $w(B)=H(\Delta_B(2))/\log2$ is the multiplier,
and pair widths give its metric. Nonzero tensors at one site have
value zero. When $H=c L_F$ all distances and widths above are
multiplied by $c$. Completions and pointed metric ultralimits carry
the limiting values, by \cite[Lemma C.7]{I}.

\subsection{Joint motion and folding}
A diagonal of size $r$ costs $W(S)\log r$ by \eqref{eq:soft}. A wire
is the diagonal for two points. Contracting a wire with a leg moves
that leg. Applying this in both directions, and folding a direct sum
by integral maps, gives respectively
\begin{align}
 |Q(T;x)-Q(T;y)|&\le\sum_i |x_i-y_i|\log\dim T_i ,\label{eq:move}\\
 Q(\textstyle\sum_i T_i)&\le w\log\sum_i\exp(Q(T_i)/w)
                     \le\max_i Q(T_i)+w\log\#\{i\}.\label{eq:fold}
\end{align}
Here $T_i$ in the first line denotes the $i$th leg space and the
second line uses the union of the placements, with the maximum
at zero width. At coincidence on a nonzero tensor
a geometric evaluation vanishes, and a local one equals
$\lambda\log\|T\|_v$. Extract an entry of largest norm and use
the array divided by it as an integral column for the converse.

\begin{lemma}\label{lem:motion}
Both evaluations are jointly convex in all positions and invariant
under common translation.
\end{lemma}
\begin{proof}
Apply \cite[Lemma C.8]{I}. The exterior power argument there uses
integral maps and therefore applies at each finite place as well as
over a field. See also \cite[Section 3]{Geom} and
\cite[Sections 4.3--4.5]{OAI}.
\end{proof}

\subsection{From decompositions to a finite degree}
Choose once and for all the homogeneous geometric evaluation $\cH$
of \cite[Theorem 15.6]{I}. We recall how the hypotheses enter.
The modular spectral space isometric to the Euclidean plane
in \cite[Theorem E.3]{I} supplies, by \cite[Lemmas F.1 and F.4]{I},
a homogeneous evaluation minimal for comparison on bounded blocks.
For this choice \cite[Lemma F.5]{I} bounds a single varying
modulus. Independent binary diagonals can be adjoined without
charging their norms, by \cite[Theorem G.3 and Corollary G.5]{I}.
The price calculation below uses this same $\cH$ on every placement.
The geometric evaluation $\mathsf J$ over the residue field will be
constructed by a separate limit.

Fix a finite set $S$ of sites, $w=W(S)$, a prime $p$ and $\lambda>0$.
Put $s_w(a_i)=w\log\sum_i e^{a_i/w}$ for $w>0$ and use the maximum
for $w=0$. Terms of value $-\infty$ can be deleted.
In \cite[Section A7]{ACH} the preliminary width includes
an additional $\lambda$ to cover ordinary addition at infinity.
Here the valuation of a sum at $p$ is bounded below by the least
valuation of a term. Thus width $w$ already suffices.
On rational arrays use \cite[(15.5)]{I} and set
\[
 d(X)=\cH(X)+\lambda\log\|X\|_p,\quad
 r(X)=\inf_{X=\sum_i Y_i}s_w(d(Y_i)),\quad
 P(X)=\lim_{n\to\infty}\frac{r(X^{\otimes n})}{n}.
\]
The decompositions are ordinary sums in the given format. Set all
three values at zero to $-\infty$. Powers and juxtaposition in this
discussion are tensor products unless specified otherwise.

\begin{lemma}[Regularized cost]\label{loc:envelope}
The limit exists. For $X\ne0$ it satisfies
\[
 \lambda\log\|X\|_p\le P(X)\le d(X).
\]
The functional
$P$ is subadditive on products, has $P(X^j)=jP(X)$ for positive
integers $j$, respects integral point maps and satisfies the scalar
law. Ordinary sums are bounded above by $s_w$ of the values.
\end{lemma}
\begin{proof}
The ultrametric inequality and $\cH(Y)\ge0$ for nonzero $Y$ give
the first lower bound already for $r$. The one-term representation
gives the upper bound. For $w>0$ encode a decomposition $\mathcal D=(Y_i)$ by
\[
 K_p(\mathcal D)=\prod_i\tte{\exp(d(Y_i)/w)},\qquad
 s_w(d(Y_i))=w\log\g1 K_p(\mathcal D).
\]
Concatenation multiplies series, and tensoring lists takes their
eñe product by \eqref{eq:ene}. Thus costs combine by $s_w$ and
by addition, respectively. For $w=0$ the maxima have the same
two properties. In particular $r$ is subadditive on products.
For $r(X^n)/n$ the limit is its infimum
by division into blocks of any fixed length and a bounded remainder.
Taking powers now gives product subadditivity and exact powers
for $P$. Apply an integral map to each term, or scale each term and
then scale back, to obtain the asserted map and scalar properties.
The same reasoning applies to regrouping indices and padding.

For every $\epsilon>0$ one has
$r(X^j)\le j(P(X)+\epsilon)+O_{\epsilon,X}(1)$ for all $j\ge0$,
and similarly for $Y$. Expand $(X+Y)^n$, use product subadditivity
on each word, and concatenate the decompositions. The binomial sum
at width $w$ gives
\[
 r((X+Y)^n)\le n s_w(P(X),P(Y))+n\epsilon+O(1).
\]
At width zero this is the maximum over words. Divide by $n$ and
let $\epsilon$ decrease.
\end{proof}

Write $P_{p,t}^S$ for $P$ at price $t>0$, suppressing $S$ on a
fixed placement. For a nonzero integral tensor $T$ put $h=\cH(T)$
and measure the saving per unit price by
\begin{equation}\label{loc:rate}
 b_p^S(T)=b_p(T)=\sup_{t>0}\frac{h-P_{p,t}^S(T)}t .
\end{equation}
The one-term decomposition gives $P_{p,t}^S(T)\le h$. The following
form of \cite[Theorem 15.6, (15.12)--(15.14)]{I} allows a separate
price at every prime.

\begin{theorem}[Labelled finite degree]\label{ac:product}
On any finite placement take $T=T_0D'$ with $T_0\ne0$ integral and
$D'$ a product of independent binary diagonals on nonempty subsets.
Allow the empty product. Then
\begin{equation}\label{loc:total}
 b_p(T)=\lim_{t\downarrow0}\frac{h-P_{p,t}(T)}t,\qquad
 \sum_p b_p(T)\le\log\|T_0\|_{\rm E}.
\end{equation}
In particular for any finite set $\mathcal P$ of primes and prices
$t_p>0$,
\[
 0\le\sum_{p\in\mathcal P}\frac{\cH(T)-P_{p,t_p}(T)}{t_p}
                                     \le\log\|T_0\|_{\rm E}.
\]
\end{theorem}

Taking scalar base $1$ gives $P_{p,t}(D')=\cH(D')$. This equality
on diagonals will enforce the direct sum rule on every subset.
Appendix~\ref{app:local} gives a description of the degree by one
modulus for each tensor power and constructs a common sequence of
integral lists for all primes and prices.

\subsection{Local evaluations by eñe division}
Tensoring two lists gives an upper bound on the cost of the
best list for their product. An evaluation on $S$ must add on every
tensor product. The following selection argument, in
the setting of \cite[Lemma A.10]{ACH}, makes the product law exact.
Fix prices $t_p>0$ and write $P_p=P_{p,t_p}^S$.

\begin{lemma}[Simultaneous selection]\label{loc:tilt}
Fix a finite nonempty set $S$ of sites, a finite set $\mathcal P$
of primes and a tensor $T=T_0D'$ on $S$ as in
Theorem~\ref{ac:product}. Put
\[
 D_S=\bigotimes_{\varnothing\ne B\subseteq S}\Delta_B(2),
 \qquad D=D_S .
\]
There are functionals $L_p\le P_p$ on $S$ with the properties of
Lemma~\ref{loc:envelope} at price $t_p$, additive on products, such that
\[
 L_p(D)=\cH(D),\qquad
 L_p(T)=\lim_{j\to\infty}\big(P_p(D^jT)-j\cH(D)\big),
\]
and
\[
 \sum_{p\in\mathcal P}\frac{\cH(T)-L_p(T)}{t_p}
                       \le\log\|T_0\|_{\rm E}.
\]
\end{lemma}
\begin{proof}
Fix $p$ and abbreviate $\lambda=t_p$.
For a functional $Q$ as in Lemma~\ref{loc:envelope} and a nonzero
factor $A$ put
\[
 Q^A(X)=\lim_{j\to\infty}\big(Q(A^j X)-jQ(A)\big)
                        \quad(X\ne0),\qquad Q^A(0)=-\infty.
\]
The terms decrease by product subadditivity. They are bounded
below by $\lambda\log\|X\|_p$, since projecting $X$ to a largest
entry uses integral maps and $Q(A^j)=jQ(A)$. Thus $Q^A\le Q$
and the limit is finite off zero. The scalar, map and sum rules
pass to the limit by applying them after multiplication by $A^j$.
For products use
$Q(A^{2j}XY)\le Q(A^jX)+Q(A^jY)$, and for exact powers use
$Q(A^{mj}X^m)=mQ(A^jX)$. Hence the operation can be repeated.

Shifting $j$ by one gives $Q^A(AX)=Q(A)+Q^A(X)$ and
$Q^A(A)=Q(A)$. If $Q(BX)=Q(B)+Q(X)$ for all $X$, this identity
persists for $Q^A$, with $Q^A(B)=Q(B)$. Thus each step imposes
additivity in one more factor while preserving the previous ones.

First use $A=D$. Theorem~\ref{ac:product} applied to $D$ with
scalar base $1$ gives $P_p(D)=\cH(D)$. Applied to $D^jT$ with
base $T_0$ and all the labels $D^jD'$, the same theorem gives
\[
 \sum_{p\in\mathcal P}\frac{\cH(T)+j\cH(D)-P_p(D^jT)}{t_p}
                    \le\log\|T_0\|_{\rm E}.
\]
Take the limit. Next use $A=T$, then enumerate the nonzero rational
arrays in all finite formats on $S$ and perform the same operation
at each in turn. The values at $D,T$ are unchanged. At each
$X\ne0$ the value stabilizes as soon as $X$ has occurred. The
pointwise limit therefore has all the required properties and
is additive on multiplication by every nonzero factor.
\end{proof}

\subsection{Finite-prime comparison}\label{sec:finiteprime}
We can now release the restriction to a fixed finite set of sites.
The following theorem also specifies the order of the choices in
Theorem~\ref{th:pair}.

\begin{theorem}[Finite-prime comparison]\label{in:adelic}
For the fixed $\cH$ above, let $T=T_0D'$ be as in
Theorem~\ref{ac:product}. For each finite set $\mathcal P$ of primes
and any prices $t_p>0$, there exist local evaluations $\cL_p$ at
prices $t_p$ on rational arrays at arbitrary sites in the plane,
satisfying for all nonzero rational arrays $X$
\begin{equation}\label{loc:dom}
 \cL_p(X)\le \cH(X)+t_p\log\|X\|_p,
\end{equation}
and
\[
 0\le\sum_{p\in\mathcal P}\frac{\cH(T)-\cL_p(T)}{t_p}
                         \le\log\|T_0\|_{\rm E}.
\]
The evaluation $\cH$ is fixed before $T,\mathcal P$ and the prices.
The local evaluations may depend on these data.
\end{theorem}
\begin{proof}
\smallhead{Calibrating all subset widths}
On $S$ containing the original sites, take $D=D_S$ and apply
Lemma~\ref{loc:tilt}. Each binary factor of $D$ has $L_p$ at most
its geometric value. Since these values sum to $\cH(D)$, equality
holds on every factor. Bounding $r^n$ between consecutive powers
of two, dividing by $n$ and passing to the limit gives
$L_p(\Delta_B(r))=W(B)\log r$ for every $r$. For nonzero $U,V$ on
$B\subseteq S$, Lemma~\ref{sp:binomial} now gives \eqref{eq:soft}
at width $\sigma=W(B)$. Its ordinary sum bound holds with
$W=W(S)$ and the coordinate maps are integral.

\smallhead{Extending the placement}
For each prime in the list and each nonzero rational array $X$ on
any finite placement take the compact interval
\[
 [t_p\log\|X\|_p,\ \cH(X)+t_p\log\|X\|_p].
\]
In their product impose the evaluation rules, compatibility under
adjoining trivial legs and the displayed bound for the fixed $T$.
All are closed conditions, with zero tensors assigned $-\infty$
separately. Each finite list is realized on the union of its sites
and those of $T$, by the preceding construction. Product compactness
gives the simultaneous evaluations. The summands for $T$ are
nonnegative by integrality and \eqref{loc:dom}.
\end{proof}

Call a local evaluation at price $\lambda>0$ \emph{admissible} for
$\cH$ if it satisfies \eqref{loc:dom} with $t_p=\lambda$.
Write $B_{p,\lambda}(T)=\sup_{\cL}\cL(T)$ over these evaluations.

\begin{proposition}[Optimal local values]\label{loc:optimal}
For every nonzero rational tensor $T$ on a finite nonempty
placement $S_0$,
\begin{equation}\label{loc:globalquot}
 B_{p,\lambda}(T)=\max_{\cL}\cL(T)
 =\inf_{S\supseteq S_0}\ \inf_{j\ge0}
       \big(P^S_{p,\lambda}(D_S^jT)-j\cH(D_S)\big).
\end{equation}
For $T=T_0D'$ as in Theorem~\ref{ac:product} one has
\[
 \sum_p\sup_{t>0}\frac{\cH(T)-B_{p,t}(T)}t
 =\sum_p\sup_{S\supseteq S_0}\sup_{j\ge0} b_p^S(D_S^jT)
 \le\log\|T_0\|_{\rm E}.
\]
\end{proposition}
\begin{proof}
On a fixed $S$, folding any decomposition of a power shows that
each admissible evaluation is bounded above by $P^S_{p,\lambda}$.
It takes the value $\cH(D_S)$ on $D_S$. Applying this to $D_S^jT$
bounds its value at $T$ by the inner infimum in \eqref{loc:globalquot}.
Lemma~\ref{loc:tilt} and the calibration attain this infimum on $S$
for integral $T$. Clearing denominators and applying the scalar law
gives the rational case, including width zero.

The maxima decrease as $S$ grows, by restriction. Impose their infimum
as a lower bound at $T$ in the compactness argument above. Each finite
list of demands is satisfied by a maximizer on the union of its sites
and $S_0$. Thus the global maximum in \eqref{loc:globalquot} is attained.

For the second assertion subtract \eqref{loc:globalquot} from $\cH(T)$,
divide by $\lambda$ and commute the three suprema over price,
placement and $j$. For any finite set of primes, the preceding
theorem bounds the sum at independently chosen prices. Approximate
each supremum on this finite set and then exhaust the primes.
The proof also shows that the suprema in $S,j$ can be approached
with a common $S,j$ for any finite list of primes. Indeed for
fixed prices the inner savings increase with $j$ by the decreasing
quotients. After taking the supremum in $j$, the savings increase
with $S$ by restriction.
\end{proof}

\smallhead{The quotient in every ghost}
For $w=W(S)>0$ let $\mathcal E_p^S(U)$ have $a$th ghost
$\exp(P^S_{p,a\lambda}(U)/w)$, as in \eqref{loc:limitseries}.
The series of fixed-placement maxima is
\[
 \lim_{j\to\infty}\left(
 \mathcal E^S_p(D_S^jT)\star
      \big(\mathcal E^S_p(D_S)\big)^{\star(-j)}\right).
\]
Here a real eñe power of a series with positive ghosts raises
each ghost to that power. At each $a$ the logarithm of the limiting
ghost times $w$ is the maximum on $S$ at price $a\lambda$.
The limit is coefficientwise, since each coefficient over $\R$ is a
polynomial in finitely many ghosts. A maximizer may vary with $a$.

\subsection{Reduction as a limit of ghosts}
For a placement $S$ of width $w>0$ let $T/a$ mean contraction
of its coordinates by $a$, with coefficients unchanged. Define
$\mathcal W_Q(T)\in\W(\R)$ by
\begin{equation}\label{eq:Wlift}
 \g a\mathcal W_Q(T)=\exp\big(aQ(T/a)/w\big)\qquad (a\ge1).
\end{equation}
For $Q(0)=-\infty$ the ghosts are zero.
\begin{proposition}\label{prop:lift}
On this fixed set,
\[
 \mathcal W_Q(T\oplus_S U)=\mathcal W_Q(T)\mathcal W_Q(U),\qquad
 \mathcal W_Q(T\otimes U)=\mathcal W_Q(T)\star\mathcal W_Q(U).
\]
For a geometric functional $\mathcal W_Q(T)=(1-Z)^{\exp(Q(T)/w)}$.
\end{proposition}
\begin{proof}
The direct sum after contraction has width $w/a$, so
\eqref{eq:soft} adds the $a$th ghosts. Tensor additivity multiplies
them, and homogeneity gives constant ghosts in the geometric case.
\end{proof}

\begin{lemma}[Reduction]\label{lem:reduction}
A local evaluation on $\Q$ satisfying \eqref{loc:dom} induces a
geometric evaluation $\mathsf J_p$ on $\F_p$. For every $p$-integral lift $T$,
\[
 \mathsf J_p(\bar T)\le\cL(T)\le\cH(T),\qquad
 \g a\mathcal W_{\cL}(T)\ \downarrow\ \exp(\mathsf J_p(\bar T)/w)
 \quad(w>0).
\]
\end{lemma}
\begin{proof}
Write $g_a(T)=\g a\mathcal W_{\cL}(T)$. Convexity on the ray
of dilations, with value $\lambda\log\|T\|_p\le0$ at the origin,
makes $g_a(T)$ nonincreasing. For a unit entry
projection gives $g_a(T)\ge1$. By folding and \eqref{loc:dom},
two lifts of the same residue satisfy
\[
 |g_a(T)-g_a(T')|\le g_a(T-T')\le
           e^{\cH(T-T')/w}p^{-a\lambda/w}.
\]
Thus the limit depends only on the residue, and is zero for zero
residue. Define $\mathsf J_p$ as $w$ times its logarithm. The two ghost
identities pass to the limit, as do the map inequalities by lifting
each matrix entry. For a nonzero residue the logarithmic limit multiplied by $w$
is the right derivative of $\cL$ on the dilation ray at zero,
since the initial value is zero. This proves homogeneity and
independence of the ambient set. At coincidence assign zero to
nonzero residues, as also follows by adjoining a trivial leg.
The first ghost and \eqref{loc:dom} give the two bounds.
\end{proof}

\begin{lemma}\label{lem:integer}
Admissible evaluations exist for every $p,\lambda$ and, for every
nonzero integer tensor $T$ and finite set of primes $\mathcal P$,
\begin{equation}\label{eq:adelic}
 0\le \sum_{p\in\mathcal P}\big(\cH(T)-B_{p,\lambda}(T)\big)
        \le\lambda\log\|T\|_{\rm E}.
\end{equation}
\end{lemma}
\begin{proof}
Apply Theorem~\ref{in:adelic}. Taking suprema only decreases the sum,
and each summand stays nonnegative by \eqref{loc:dom}.
\end{proof}

\begin{example}[Two points]
For a rank-$r$ matrix with local Smith entries $c_1,\ldots,c_r$ at two
points a distance $w>0$ apart, integral invertible maps and the direct-sum
rule give
\[
 \mathcal W_{\cL}(M)=\prod_{i=1}^r(1-|c_i|_p^{\lambda/w}Z).
\]
Its ghosts tend to the number of unit elementary divisors for an integral matrix.
For $\left(\begin{smallmatrix}1&1\\1&1+p\end{smallmatrix}\right)$ at $p$
the two factors are $1-Z$ and $1-p^{-\lambda/w}Z$. The saving is
$w\log(2/(1+p^{-\lambda/w}))$ despite the unit entries. Tensor products
multiply these polynomials by $\star$.

For an integral matrix of rank $r$, \cite[Proposition 15.7]{I}
identifies the sum $\sum_l b_l(M)$ over primes $l$ at this placement with
$\log D_r(M)/r$, where $D_r(M)$ is the gcd of the maximal minors
of order $r$. Here $\exp(P_{p,\lambda}(M)/w)$ is already the
first ghost of the displayed Smith polynomial. The example has total degree $(\log p)/2$.
\end{example}

For $w>0$ use $\preceq$ for coordinatewise comparison
of ghosts. Let $\mathcal B_{p,\lambda}(T)$ have ghosts
$\sup_{\cL}\g a\mathcal W_{\cL}(T)$ for the admissible local evaluations.
The transformation $\cL^{(a)}(U)=a\cL(U/a)$ bijects the admissible
functionals for $\lambda$ and $a\lambda$, by homogeneity of $\cH$
and the rescaled direct-sum rule. Its inverse expands the placement by
$a$ and divides the value by $a$. Hence
$\g a\mathcal B_{p,\lambda}(T)=\exp(B_{p,a\lambda}(T)/w)$.
For a nonzero integer tensor set
\[
 \mathcal S_p(T)=\mathcal W_{\cH}(T)\star
                          \mathcal B_{p,\lambda}(T)^{\star(-1)}.
\]
The adelic comparison over $\Q$ now has the following eñe form,
\begin{equation}\label{eq:wittadelic}
 \boxed{\qquad \eunit\ \preceq\
      \bigs_{p\in\mathcal P}\mathcal S_p(T)
       \ \preceq\ \tte{\|T\|_{\rm E}^{\lambda/w}} .\qquad}
\end{equation}
Indeed, take the $a$th ghost, multiply its logarithm by $w$ and use
\eqref{eq:adelic} at $a\lambda$. A positive lower bound for the saving
at $p$ must work for every admissible local functional. This uses no
multiplicativity of the supremum. Formula~\eqref{loc:globalquot} recovers
$B_{p,\lambda}(T)$ by eñe division with binary diagonals.
If $T=T_0D'$ as in Theorem~\ref{ac:product}, the right hand side
of \eqref{eq:wittadelic} may be replaced by
$\tte{\|T_0\|_{\rm E}^{\lambda/w}}$, using Proposition~\ref{loc:optimal}
at each ghost.

Fix one admissible $\cL_q$ at price one and its reduction
$\mathsf J=\mathsf J_q$ before choosing $X$. Independence of the
lift in Lemma~\ref{lem:reduction} holds for this choice. We will
also use reductions at auxiliary primes in the pressure bounds.
Only this fixed $\mathsf J_q$ enters the excess \eqref{eq:excess}.

\subsection{Revealing values by interpolation}\label{sec:reveal}
A classical index is a basis label on each summand of a tensor.
A signal is available where the index determines it. A redundant
copy at that point is reversible by local maps, using the map sending
all new basis elements to $1$ to forget the copy.

\begin{lemma}[Reveal]\label{lem:reveal}
If a label with $d$ values is available on a nonempty finite set $B$,
adjoining it at all points of $C\supset B$ increases a geometric
evaluation by at most
\[
                        (W(C)-W(B))\log d .
\]
This holds also for the logarithm of a spectral point on a fixed
finite set, with $W$ the induced width.
\end{lemma}
\begin{proof}
Use \cite[Lemma C.9]{I}, which applies interpolation after the field
change of Lemma~\ref{sp:field} and then specializes in the Zariski
closure.
\end{proof}
Consequently holding on a polytope permits copies anywhere in it,
since the width is unchanged. For intersecting sets one also obtains
submodularity by applying the lemma to a diagonal already on the
other set. These are the reveal estimates of
\cite[Appendix A]{ATG} and \cite[Proposition 5.2]{Geom} in the form
used in \cite[Lemma 6.1]{OAI}.

\addtocontents{toc}{\protect\tocgroup{The arithmetic upper bound}}

\section{Admissible tensors and the multiplicity test}\label{sec:test}
The upper bound will compare the weight of a basis of linear
forms with the degree of a vertical divisor on $\Sp\Z$.
A tag counts copies of the local contribution in
\eqref{eq:primeweight}. We first specify the geometric test for
these multiplicities, then prove that it controls the integer
coefficient arrays.
A centered tensor has the form
$T=\sum_{i\in I} e_i\otimes\bigotimes_j e_{f_j(i)}$, with the full label
$i$ at $O$. A signal is a function of $i$. A lane is one coordinate
of a vector of signals. It is held on a polytope if its
value can be decoded at every vertex. Choose low signals $x_i$ in
$\Z$, held on $K_i\ni O$, and destinations $V_i=v_iD$, $v_i>0$.
The low indices are arranged in $n$ lanes, one for each of $n\ge1$
integer-valued outputs $y$. Lanes may share labels and need not be
probabilistically independent. In $T^+$ append
$x_i\bmod q$ at $V_i$ and \emph{exact} $y$ at $D/100$.
The coefficient field of the latter tensor is $\F_q$, but two distinct
output values still have different basis vectors. Set
\[
 B_{\rm low}=(\log q)\sum_i\int(V_i\cdot P-h_{K_i}(P))_+\,d\mu(P).
\]
This is the sum of the width increases for independent diagonals of size
$q$. Lemma~\ref{lem:reveal} bounds the actual cost of
the low copies by this amount.

Our target is the excess \eqref{eq:excess}. The three geometric
quantities in it have constant ghosts by Proposition~\ref{prop:lift},
so it suffices to compare the log values themselves.

\subsection{Heights and directions}
A log width $h$ of an integer signal $x$ means $|x|\le e^h$ at every label.
Take any sequence
$X\to\infty$ of regular bands as in Section~\ref{sec:bands}
and use the parameters $b_{\rm init}$ and $A$ in \eqref{eq:surplus}.
A family of tensors is indexed by this sequence. The prime
inequality of \eqref{eq:surplus} is a separate hypothesis for
Section~\ref{sec:upper}. Admissibility uses only the following
size conditions and the multiplicity test. With a common bound $h_y$
for the outputs, the admissibility conditions adapted from \cite[Section 5]{OAI} require
\begin{align}
 h_y&\le m\log q+o(b_{\rm init}),\label{eq:heights}\\
 \sum_i\frac{1+h_i}{s_i}
 \int_{\{s>0,\ 2v_i s\ge h_{K_i}(P)\}}s\,d\mu(P)
 &\le n m^{2+50\xi}.\label{eq:angular}
\end{align}
Here $h_i\ge0$ is a log width of $x_i$. Its frequency band $S_i$ is a compact
finite union of nondegenerate intervals in $(0,\infty)$ covering modulo
$q^\Z$ with logarithmic length $\log q$ and $\inf S_i\ge s_i>0$.
The number of low signals per lane, $1+h_i$, the radii and vertex counts
of $K_i$, the interval counts and maxima of $S_i$, and $s_i,v_i$ and their
reciprocals are bounded by $\exp((\log m)^C)$ for a fixed $C$. All
estimates are uniform in the lane. There is no bound on $n$.

\subsection{The multiplicity test in the eñe ring}
Fix any prime $p\ge X/m^{5\xi}$ and $l\in L^\circ$. Here $m<p$ for
large $X$. For any commutative $\F_p$-algebra $\cA$ the truncated ghost map through
degree $m$ is an isomorphism since $1,\ldots,m$ are units. In particular
\begin{equation}\label{eq:iota}
 \iota(x)=\sum_{j=0}^m\frac{(-xZ)^j}{j!}\pmod{Z^{m+1}},\quad
 \iota(x+y)=\iota(x)\iota(y),\quad
 \iota(xy)=\iota(x)\star\iota(y).
\end{equation}
Its ghosts are $(x,0,\ldots,0)$ and its image is the factor with unit
$\iota(1)$. Indeed $\cP_p$ is idempotent by \eqref{eq:AH}, and in degrees $\le m<p$ only its first
ghost survives. Hence $\iota(x)$ is the truncation of
$\cP_p\star\tte x$. Thus the entire algebra of the test can be placed in one
summand of the eñe ring. In particular $\iota(x)^{\star p}=\iota(x^p)$,
whereas its ordinary $p$th power is the constant series $1$.
For example, the exponential formula for $\iota$ follows from the
ghost equations by coefficient recursion up to degree $m$. No division
by $p$ occurs. The tag number below measures a valuation saving and
is independent of the ghost index.

We specify the test to make the quantifiers explicit. Compactify the
momentum plane by taking the closure $\cM$ of its image under all real
linear coordinates in the product of extended lines. Addition of points
is the closed graph relation obtained from ordinary addition. In detail,
use the coordinate map
\[
 P\longmapsto(\lambda(P))_{\lambda\in(\R^2)^*}
       \in[-\infty,+\infty]^{(\R^2)^*}
\]
and take the closure of the triples $(P_1,P_2,P_1+P_2)$ in $\cM^3$.
For any linear coordinate the three entries obey ordinary extended
addition whenever it is defined. The relation also remembers finite
differences of diverging coordinates. For instance, on $(t,t+b)$ as
$t\to+\infty$ the second coordinate minus the first still records $b$.
Positive dilations act by homeomorphisms of $\cM$ preserving the
relation. The support function of a polytope extends continuously as a
finite maximum of these coordinates. An affine cut is the pair of closed
sides of a nonconstant affine function on this space.

\smallhead{Closed fibres of addition}
A boundary point has a unique oriented direction $\theta$ and a
transverse parameter $b\in[-\infty,\infty]$. With $n_\theta$ the
positive right-angle rotation of $\theta$, a nonzero coordinate
$\ell$ has value
\[
  \ell(\theta,b)=
  \begin{cases}
    \operatorname{sign}(\ell(\theta))\cdot\infty&\ell(\theta)\ne0,\\
    \ell(n_\theta)b&\ell(\theta)=0,\ \ell\ne0 .
  \end{cases}
\]
Indeed along a net approaching the boundary the norm tends to infinity.
Distinct limiting directions would be separated by opposite signs of
one linear form. The remaining coordinate is transverse. Conversely
use $R\theta+b_R n_\theta$ with $R\to\infty$, $b_R=o(R)$ and
$b_R\to b$. This describes points, without imposing a product topology
on the boundary.

\smallhead{The test algebra}
Work in every commutative unital $\F_p$-algebra $\cA$ supplied with
a unital algebra map $\F_p^I\to\cA$ from the algebra of functions on the
labels and the following data, transported by \eqref{eq:iota} if desired.
\begin{itemize}
\item Each $x$ has nested closed sets $\spec_1(x)\subset\cdots\subset
\spec_m(x)\subset\cM$. The last is empty exactly for zero, and for the
unit it is contained in $\{0\}$. At any level the spectrum of a sum lies
in the union, and nonzero scalar multiples have the same spectrum.
\item A signal passes tag $j$ at $P$ when $P\notin\spec_j(x)$.
Write $\tau(x,P)$ for the largest passed tag, with default zero.
For the eñe product $\iota(x)\star\iota(y)=\iota(xy)$ we require,
for $1\le r\le m$, with $+$ denoting the closed addition relation,
\[
 \spec_r(xy)\subseteq
 \bigl(\{O\}\cap\spec_r(x)\cap\spec_r(y)\bigr)
 \ \cup\ \bigcup_{i=1}^{r}
     \bigl(\spec_i(x)+\spec_{r+1-i}(y)\bigr).
\]
In other words, the tags $a,b$ at a contributing splitting add,
except that the pair $(O,O)$ guarantees only their maximum.
Indeed $a+b<r$ precisely when $a<i$ and $b<r+1-i$ for some
$i\in\{1,\ldots,r\}$. The first term covers the exceptional pair.
\item For every affine cut there are two linear maps summing to the
identity, each cutting every spectrum down to a subset of its original
intersection with the corresponding closed side. In the summand these
maps are $\iota\circ\pi_\pm\circ\g1$.
\end{itemize}
Let $G_0=3/4$. Every residue function held on $U$ in $T$ must pass tag
$m$ where $h_U>G_0$. Each $x_i$ must pass tag one where
$ls\in\operatorname{int}S_i$ and $v_i s>G_0$. We interpret every
integer signal by reduction modulo $p$ followed by the map to $\cA$.
The required implication, for every such $p,l$ and $\cA$, is
\begin{equation}\label{eq:target}
       \tau(y,P)=m\quad\text{for all }s(P)=1
       \quad\text{and every output }y.
\end{equation}
A family meeting these requirements is called admissible. All possible
splittings must be covered, including those allowed by the closed relation.
The geometric construction below supplies exactly this implication.
Only the holdings in $T$ count for the initial condition. In particular
one cannot use the copy of the output in $T^+$ to pass the test.

\subsection{Counting multiplicities along a product}
The two uses of a cut will be kept separate. In a test algebra a cut
is a linear map allowed by the axioms. In the integer tensor a split
is an exact sum of new signals with specified holding polytopes.
Section~\ref{sec:high} compares the two calculations on the region
where the tag is needed.

\begin{lemma}[Counting tags along a path]\label{lem:tagpath}
Write $d(X)=\min_{P\in\cM}\tau(x,P)$ for $X=\iota(x)$.
Starting with any signal, alternate linear cuts, scalar multiples
and eñe multiplication by factors $X_i$. The final value of $d$
is at least
\[
  \min\left(m,\sum_{i:\,O\notin\spec_m(x_i)}d(X_i)\right).
\]
The bound persists for an ordinary product of results from several
paths if one takes the minimum of their bounds.
\end{lemma}
\begin{proof}
A cut or scalar multiplication can only shrink spectra. At any
contributing splitting, multiplication preserves the accumulated
tag because both possible operations, addition and maximum, do so.
When the new factor misses the origin only addition is available,
and it adds at least $d(X_i)$. A point with no splitting already
has tag $m$. The sum rule gives the assertion for ordinary products.
\end{proof}
The origin exception matters even for idempotents. Take
$\cA=\F_p^2$, with the label map given by evaluation at two labels,
and $m\ge2$. Give each nonzero signal last spectrum $\{O\}$.
At tag one make the spectrum empty on the ideal $\F_p\times0$,
and use $\{O\}$ for the other signals. At every higher tag use the
last spectrum. The ideal property gives the product rule, and
cuts can put the whole algebra on a side containing $O$.
This example uses only the spectral axioms. Thus $X=\iota((1,0))$ satisfies $d(X)=1$ and $X\star X=X$.
Using ordinary addition at $O$ would incorrectly give $d(X)\ge2$.

\section{Powers, phases and local savings}\label{sec:press}
\subsection{Finite sectors and generating series}
A finite read records the value of a signal. To count the powers used
by a read we need separate indices for a power and for a coefficient.
We develop the pressure method of \cite[Section 7]{OAI}, with the symmetric
algebra series and an eñe product over bases. The pressure is a limit of integrals of log ghosts.
For a list of linear forms, a basis exchange determines how
the largest weight changes upon insertion. For the systems used
below, reduction at the test prime preserves all bases. This allows
one calculation over fields for both pressures. An eñe quotient
then computes the cost of adjoining a mask.

Put $H(u;Z)=\tte u^{-1}=1/(1-uZ)$, with the ordinary reciprocal.
At a fixed label of a centered tensor use variables $Y_i$ (rows) and
polynomial signals $u_j$ in those variables (taps), with coefficients
depending on the label. For compatible classical indices the array is
\begin{equation}\label{eq:taps}
 [Y^{\mathbf d} Z^{\mathbf n}]\,M(Y,S)\prod_j H(u_j;Z_j)
   =[Y^{\mathbf d}]\,M(Y,S)\prod_j u_j^{n_j}.
\end{equation}
All other entries vanish. Here one takes the coefficient separately for each label, and a
zeroth power always equals one. The weight $M$ is a formal series with
constant term one in the rows and an optional marker $S$. We also
allow $S$ in taps when specified. Usually $M=1$. At a finite place maps
are integral unless a loss is explicitly charged. In
Section~\ref{sec:phase} the weight may have rational denominators.
We allow a fixed tuple of markers, with exponents and charges
interpreted componentwise and their pairing written $\chi k$.

An affine function $A(P)=x\cdot P+b$ specifies a leg at $x$. At
scale $t>0$ its score per degree is $b/t$ for a tap and $-b/t$ for
a row. Each copy has its own variables except for the common marker.
In $N$ copies restrict each degree leg to one total across the copies,
retaining the individual degrees as indices. For a marked array take
$[S^k]$ of the product. This finite tensor $A$ is a \emph{sector}.
Its score $u$ sums the leg scores times their totals and any charge
times $k$. Explicitly, with row intercepts $\sigma_i$, tap intercepts
$b_j$, individual degrees $d_{ih},n_{jh}$ in copy $h$ and charge $\chi$,
\[
 D_i=\sum_{h=1}^N d_{ih},\quad F_j=\sum_{h=1}^N n_{jh},\qquad
 u=\frac{\sum_j b_j F_j-\sum_i \sigma_i D_i}{t}+\chi k .
\]
The labels of distinct copies vary independently. Only the marker
is common, so a marked sector uses a \emph{single} coefficient
extraction after multiplication over the copies. Each fixed tuple
of totals gives a finite array. For either functional $Q$, let
\[
 R_Q=\sup\limsup_{N\to\infty}\frac{Q(A)+u}{N}.
\]
Allow subsequences with all totals and $k$ bounded by $O(N)$,
the constant depending on the sequence. We work with nonzero
arrays. Repeating an entry at its lexicographically least marker degree gives a
finite lower bound. Convexity in placements and scores passes to
$R_Q$, as does positive homogeneity for geometric functionals.

With neither marker nor degree legs, additivity of $Q$ gives
$R_Q=Q(T)$. Without a marker the supremum of single sector rates suffices.
Repeat a sector on successive blocks of $N$ copies. One can impose
the block totals by local projections from the overall totals,
padding leftover copies with a nonzero entry. This attains the rate
up to $o(1)$ at every sufficiently large length. Thus for an ambient
set of width $w>0$,
\[
 \exp(R_Q/w)=
 \sup_{A\ne0}\g1\left[\left(
  \mathcal W_Q(A)\star(1-Z)^{\exp(u/w)}
  \right)^{\star(1/N)}\right].
\]
With markers, cancellation can prevent repetition. If at fixed
totals the tensor before extraction is a monomial in the markers
with exponents linear in the totals, incorporate the charges in
the leg scores and use the same argument. Pressures on separate
legs add whenever at least one factor has this property, including
an unmarked factor. Indeed the marker exponents contributed by
that factor are fixed, so the sectors factor, and padding on this
side aligns the lengths even along a subsequence.

\begin{lemma}[Sector comparison]\label{lem:tensorsector}
Suppose every target sector is a sum of $\exp(o(N))$ local images
of source sectors of the same length. Along each admissible target
sequence assume the source totals are uniformly $O(N)$ and the
source scores at least the target score minus $N\eta+o(N)$.
Then $R_{\rm target}\le R_{\rm source}+\eta$.
\end{lemma}
\begin{proof}
On the fixed set of points of width $w$, a sum of $b$ tensors
costs at most the largest value plus $w\log b$, by folding a direct
sum. Take the source with largest value, restore its score and
divide by $N$. The folding matrices are integral. For rational
point maps $M_i$ at a finite place, require additionally that
the source score cover $\lambda\sum_i\log\|M_i\|_p$ for each
nonzero image. Indeed one can factor out a largest entry from
each map to leave integral matrices.
\end{proof}

\subsection{The calculus of taps}
A profile is continuous and piecewise affine on finitely many
polyhedra. A signal is \emph{read by taps} on a convex profile
$F=\max A_j$ if it has taps at the indicated pairs, including
the ones available by the following rules.

\begin{lemma}[Taps and profiles]\label{lem:taps}
A tap can be deleted without increasing pressure. The following
additions are free in any context preserving the stated data.
\begin{enumerate}
\item Duplicate a tap, or add a tap at a pair below a convex read
by taps. Tap a row at its own pair. Tap a locally held function at
intercept zero.
\item At a common pair take a linear combination. At a common point
multiply signals and add their intercepts.
\end{enumerate}
Thus reads by taps on $F,G$ give a product read by taps on
$(F\square G)(P)=\inf_{P_1+P_2=P}(F(P_1)+G(P_2))$ when finite.
For general profiles the same convolution, if finite at one point,
is a profile. Every profile is a finite minimum of convex profiles,
and also a finite maximum of minima of affine functions.
\end{lemma}
\begin{proof}
Deletion projects to degree zero. Duplication uses
$e_n\mapsto\sum_{i+j=n}e_i\otimes e_j$ at the combined total,
followed by projection. An affine minorant of $\max A_j$ belongs,
as a pair, to the convex hull of the pairs plus the downward
vertical ray. A strict separating normal would have nonnegative
last coordinate, which could be made positive and normalized to
one, contradicting the minorant inequality. Convexity moves the
duplicate into the hull, then its score can decrease. For a tap of
$Y_i$ at degree $n$ take the old row index $d_i-n$ (zero contribution
if negative). The scores match. A known basis index supplies powers
of its functions locally.

The other maps follow from
\[
 H(u+v;Z)=H(u;Z)H(v;ZH(u;Z)),\qquad
 H(uv;Z)=(\tte u\star\tte v)^{-1}.
\]
The first series gives the matrix $\binom{n}{j}$ on input indices
$n-j,j$. For target total $d$ only $d+1$ pairs of input totals
occur, so Lemma~\ref{lem:tensorsector} applies. Scalars act diagonally.
The second identity pairs equal powers on two duplicate taps.
The zero tap can be placed at any pair since its only nonzero
power has degree zero. These operations are local on degree indices.
They commute with coefficient extraction on the remaining variables
and with the final marker extraction. Thus any finite set of taps
obtained by these rules can be supplied simultaneously. The same
rules still supply them after adding other rows and taps or changing
the weight, provided the indicated data remain available.

For lists of pairs $\mathcal U,\mathcal V$ representing $F,G$,
linear programming duality gives
\begin{equation}\label{eq:matching}
 (F\square G)(P)=
 \max_{\substack{(x,b)\in\conv\mathcal U\\(x,c)\in\conv\mathcal V}}
           (x\cdot P+b+c).
\end{equation}
Indeed, minimize the sum of two upper bounds for the affine pieces
at $P_1,P-P_1$. The two lists of multipliers each sum to one and
their barycenters in $x$ agree. The vertices of this fixed feasible
polytope suffice. In particular at $P=0$ the lower bound is realized
by matched taps.

For a general profile with affine pieces $A_i$, add
$\sum_{i<j}|A_i-A_j|$. Along every generic line this compensates
all negative slope jumps, and continuity handles all other lines.
Subtracting the added convex maximum gives the asserted minimum
representation. Apply it also to the negative profile. Convolution
distributes over finite minima and the Lipschitz bound in the
second argument transfers any finite lower bound to all $P$.
\end{proof}

\begin{lemma}[Translation of independent variables]\label{lem:shear}
In a system $T$ choose signals $z_i$. Make a model $M$ of independent
rows $X_i$ at pairs where $z_i$ have taps. Give it old taps of linear
forms $L(X)$ wherever $L(z)$ have taps. Use trivial classical data
and weight. Add independent rows $U$ and polynomial taps $Q_j(X,U)$
to form $M^+$, and make the same addition with $X=z$ to form $T^+$.
For finite model pressures,
\[
                     R(T^+)+R(M)\le R(T)+R(M^+).
\]
\end{lemma}
\begin{proof}
Compare the exterior power translation in \cite[Section B.2]{ATG}.
In $T\otimes M^+$ translate $X$ by $z$. For the product $G$ of the
model powers, each variable uses
\[
 [X_i^d]G(X_i+z_i)=\sum_{j\ge0}\binom{d+j}{j}
                            z_i^j[X_i^{d+j}]G(X_i).
\]
The increased row total cancels the extra tap score at that point.
The sum of all extra degrees is bounded by the tap totals weighted
by the polynomial degrees. Thus there are polynomially many tuples
of extra totals. For each of these the local map at the $i$th row
takes input indices $\mathbf r,\mathbf j$ of its row and the extra
tap to the output $\mathbf d$ with coefficient
\[
 \ind_{\{\mathbf r=\mathbf d+\mathbf j\}}
           \prod_{h=1}^N\binom{r_h}{j_h}.
\]
The model and actual system have separate legs, and the added
taps on $z_i$ can be supplied in the actual system. These maps
and Lemma~\ref{lem:tensorsector} show that translation cannot increase
pressure. At a finite place the maps in this translation are integral.
The model may even use rational linear forms provided all the
corresponding actual taps are available with their scores. Indeed
the displayed translation matrix consists of binomial coefficients,
and the next subtraction uses the whole form at its available tap,
without extracting its individual coefficients.

Restore $L(X)$ by subtracting $L(z)$ at its tap and drop $L(X+z)$.
Keep sectors where total $X$-degree equals total old model tap
degree. The homogeneous old forms use that entire degree. Hence
every new tap contributes its constant part in $X$, even in each
individual copy. This recovers every nonzero sector of $T^+\otimes M$
at the same score. Both products have an unmarked model factor, so
additivity of pressure gives the claimed inequality.
\end{proof}

\subsection{The measure from one wire}
Work first at $t=1$. Take one row and one tap of it with tap pair
minus row pair $A=(x,-a)$, $a>0$. At total degree $j$ on both legs
we have a diagonal of size $[Z^j](1-Z)^{-N}$. Write $L=|x|$.
For $L>0$ its optimized pressure is
\begin{equation}\label{eq:bosewire}
 F(A)=-L\log(1-e^{-a/L})
     =L\sum_{n\ge1}\frac{\g n(\tte{e^{-a/L}})}n .
\end{equation}
Indeed, summing the dimensions with weights $e^{-aj/L}$ gives
$\exp(NF(A)/L)$. After normalization the mean degree is $O(N)$
by differentiation. At least half the sum therefore lies in $O(N)$
terms and one term gives the same exponential rate. For $L=0$
the pressure is zero.

We seek a measure $\nu$ on the punctured plane integrating $A_+$
to $F(A)$. The unit projection density on either half-line at
distance $s>0$ is forced by the second derivative in $a$,
\[
 g(s)=\sum_{n\ge1}ne^{-ns}=\frac1{4\sinh^2(s/2)}.
\]
We construct all scales at once by Abel inversion. Set
$g_t(s)=t^{-2}g(s/t)$ and take the planar density
\[
 \rho_t(r)=\frac1\pi\int_r^\infty
                 \frac{-g_t'(s)}{\sqrt{s^2-r^2}}\,\dd s ,
 \qquad r>0 .
\]
Its projection is $g_t$ because, for $0<u<s$,
\[
 \int_u^s\frac{2r\,\dd r}{\sqrt{r^2-u^2}\sqrt{s^2-r^2}}=\pi.
\]
Thus $\nu=\rho_1\,dP$ has the required integrals, by integrating
the projection twice from infinity. These integrals determine
$\nu$ uniquely. In fact the two coordinate projections give finite
second moment and exponential tails at infinity. All projections
away from zero determine $\int(e^{i\xi\cdot P}-1-i\xi\cdot P)\dd\nu$.
Its negative Laplacian in $\xi$ is the Fourier transform of the
finite measure $|P|^2\nu$, by the second moment bound.

For $P=r\theta$ in polar coordinates the scaled measure
$\nu_t=\rho_t\,dP$ satisfies
\begin{equation}\label{eq:measure}
 \nu_t(E)=t^{-1}\nu(E/t),\qquad d\nu_t\uparrow d\Lambda
       =d\mu(\theta)\frac{dr}{r^2},\qquad
 \nu_t\{s>s_0\}\le1/s_0\quad(s_0>0)
\end{equation}
with $s$ any unit projection in the last formula. Indeed
\[
 -g_t'(s)=\frac{2}{s^3}\frac{y^3\cosh y}{\sinh^3 y},
 \qquad y=\frac{s}{2t}.
\]
The ratio decreases from one as $y$ increases. Its logarithmic
derivative has sign opposite to that of
$y(3+2\sinh^2 y)-3\sinh y\cosh y$, zero at zero with derivative
$4\sinh y(y\cosh y-\sinh y)\ge0$. Monotone convergence in the Abel
integral now gives $\rho_t(r)\uparrow1/(2r^3)$. The projection
bound follows by integrating $g_t(s)\le s^{-2}$. The density for a
projection along $u\ne0$ is similarly bounded by $|u|/s^2$.
A profile vanishing near zero has absolute integral $O(\log(2+t))$
for $t\ge1$, by using $\Lambda$ out to radius $t$ and rescaling
the exponential tail beyond. The change of scale turns integration
of $f(tP)/t$ against $\nu$ into integration of $f$ against $\nu_t$.

\subsection{Pressure from an eñe product over bases}\label{sec:upperchains}
Here $\Lambda$ denotes the planar measure of \eqref{eq:measure}.
The arithmetic function retains its argument in $\Lambda(n)$.
Consider a system $M$ of $h$ independent rows $Y_i$ at pairs $B_i$
and taps of nonzero linear forms, with trivial weight and label.
Write $U_j$ for the column of coefficients of a form and $C_j$ for
its affine weight. Include the row basis $J$ with weights $B_i$.
Index bases by subsets of the list, retaining repetitions in the list.
At a momentum $P$ put
\[
 b_I(P)=\sum_{j\in I} C_j(P),\qquad
 w(P)=\max_{I\ {\rm basis}} b_I(P).
\]
For a basis $I$ define
\[
 E_I(P)=\bigs_{j\in I}\tte{\exp C_j(P)},\qquad
 \mathcal B_M(P)=\prod_{I\ {\rm basis}} E_I(P).
\]
Use $E_\varnothing=\eunit$ for the empty basis. If $J$ is the
row basis, put $\mathcal V_M=\mathcal B_M\star E_J^{\star(-1)}$.
This normalization has a unit root from $J$. The $n$th ghost is
the sum of exponentials of $n$ times the excess weights of the bases
over $J$.

For a series $F$ with positive ghosts put
\[
  \mathfrak D F=\operatorname{Fr}_2(F)\star F^{\star(-1)},\qquad
  \g n(\mathfrak D F)=\frac{\g{2n}F}{\g n F}.
\]
Here the Witt Frobenius $\operatorname{Fr}_2$ squares the weights
in factors $\tte a$, or equivalently doubles the ghost index.
The quotient respects eñe products.

\begin{theorem}[Symmetric algebra pressure]\label{th:bosebasis}
For every tap assume $C_j(0)<B_i(0)$ whenever $U_{ij}\ne0$.
Then for a geometric evaluation $Q$ over any field,
\begin{align}
 R_Q(M)
 &=\int\left(w(P)-\sum_i B_i(P)\right)\dd\nu_t(P) \label{eq:boseint}\\
 &=\lim_{n\to\infty}\frac1n\int
      \big(\log\g n(\mathfrak D\mathcal V_M(P))\big)_+\dd\nu_t(P).
 \label{eq:boseghost}
\end{align}
The formulas hold also for an admissible local evaluation at $p$
when the columns are $p$-integral and every basis remains a basis
modulo $p$. In this case the two pressures agree.
The approximations in \eqref{eq:boseghost} increase to the limit
with error $O(n^{-2})$ uniformly in $t>0$ for fixed pairs.
\end{theorem}
\begin{proof}
Let $b_i$ be the affine excess weight of basis $i$, with one
entry per basis, and put $b=\max_i b_i\ge0$. On a ball about zero
the row basis is optimal, since a nonzero determinant term pairs
every tap with a higher row it replaces. Thus $b=0$ on this ball.
For fixed $P$ put $h(s)=\log\sum_i e^{s b_i}$. Convexity gives
\[
 d_n=\frac{\log\g n(\mathfrak D\mathcal V_M)}n
       =\frac{h(2n)-h(n)}n=\int_1^2 h'(ns)\dd s\ \uparrow\ b .
\]
Hence $(d_n)_+$ vanishes on the ball. Retaining one maximizing
term in the denominator of $b-h'(n)$ gives
\[
  0\le b-(d_n)_+\le b-d_n\le b-h'(n)
       \le\sum_{i<j}|b_i-b_j|e^{-n|b_i-b_j|}.
\]
Identical weights contribute zero. Outside the ball, constant nonzero
differences contribute exponentially little against $\nu_t\le\Lambda$.
For any nonconstant difference the pushforward of this restricted
$\Lambda$ has bounded density. Indeed on a line its density
$1/(2|P|^3)$ is bounded by $C(1+|s|)^{-3}$ in arclength $s$ from
the point nearest the origin. Now
$\int_\R |u|e^{-n|u|}\dd u=2/n^2$ gives the asserted uniform error.

\smallhead{Reduction to a field}
With $p$-integral columns, coefficient extraction commutes with
reduction. Each sector $T$ satisfies
$\mathsf J_p(\bar T)\le\cL(T)\le\cH(T)$ by Lemma~\ref{lem:reduction}.
The scores agree. If the bases survive, the basis series over
$\Q$ and over $\F_p$ coincide, so the two geometric formulas
imply the local one. Henceforth work over a field with geometric
evaluation.

The pressure is finite and continuous in the open region of strict
inequalities. A nonzero sector with total tap degree $d$ has equal
total row degree. Each monomial contributing to its coefficients
uses matrix entries with precisely these leg totals and an integer
combinatorial factor. Hence the score plus the evaluation at coincidence
is at most $-\epsilon d/t$ by strictness, uniformly in a neighborhood
of the given intercepts. Moving from coincidence costs at most
$O(N\log(2+d/N))$, since each dimension is at most $\binom{N+d}{N}$.
Thus $d/N$ is bounded near the supremum. The integral is continuous
by the uniform gap and the tail bound.

We can work at $t=1$ by replacing every affine form $C(P)$ by
$C(tP)/t$. Undoing this normalization via \eqref{eq:measure}
recovers $\nu_t$.

\smallhead{Adding a common translate}
For a pair $A$ of negative intercept give every form in the list,
rows included, an additional tap at its own pair plus $A$. With $h$
rows the new basis series is exactly
\[
       \mathcal B_M\star
                (\eunit\,\tte{\exp A(P)})^{\star h}.
\]
Indeed each basis admits both choices independently at every entry.
The optimal weight increases by $h A_+$. We show that the pressure
increases by $hF(A)$. By convexity and homogeneity the pressure is subadditive
in placements and scores. Split the new configuration into two.
In the first configuration the new taps coincide with the old pairs
and are free. In the geometric second configuration all old pairs
are zero, all new ones are $A$, and the linear combination rule
leaves just $h$ independent wires. This gives the upper bound.

For the converse let $R_j$ include the translated layers
$A,\ldots,jA$ of the original list. Lemma~\ref{lem:shear} gives
$R_j-R_{j-1}\le R_1-R_0$ by using layer $j-1$ as the old model,
its coordinate forms as rows, and layer $j$ as the addition.
Common translation changes neither the placement value nor the
score, by degree balance. Retaining only the last coordinate taps
gives $R_j\ge hF(jA)=jhF(A)$. Divide by $j$ and let $j$ increase.

\smallhead{One row}
For a geometric functional translate the row pair to zero and
remove nonzero scalar multiples by invertible diagonal maps. By Lemma~\ref{lem:taps} pressure
depends only on the maximum $H$ of zero and the tap functions,
and is monotone in $H$. It is sublinear. For addition take all
pairwise sums of the pieces, including zero. In either separate
configuration this list merely duplicates taps or taps the row.
The translate calculation gives
\[
 R(H+Z)=R(H)+R(Z),\qquad R(Z)=\sum_i F(A_i)
 \quad\text{for } Z=\sum_i(A_i)_+,\quad A_i(0)<0 .
\]

Here is a short uniqueness argument directly on the punctured plane.
On continuous functions $f$ vanishing near zero with at most linear
growth put
\[
       L(f)=\inf_{H-Z\ge f}\big(R(H)-R(Z)\big).
\]
Such $Z$ majorize any given $f$ after suitable choice of the pairs,
by using positive and negative coordinate directions with small
offsets. A majorant of $-f$ bounds the infimum below by monotonicity
and sublinearity. The functional is sublinear and agrees with $R$
on the profiles $H$ by the translate identity. Indeed if
$H'-Z\ge H$, then $R(H')\ge R(H+Z)=R(H)+R(Z)$, and choosing
$H'=H,Z=0$ attains the infimum. It takes $-Z$ to
$-R(Z)$ by the same identity. For any fixed $H$ take a supporting
linear functional by Hahn--Banach. It is positive by monotonicity,
and both signed bounds force agreement on every segment $(A_i)_+$.
On compactly supported functions it is integration against a positive
Radon measure. This extends to all the functions in question. Indeed
the tail beyond radius $3b$ is dominated in absolute value, for
$b\ge1$, by a constant times $\sum_{i=1,2;\,\pm}(\pm P_i-b)_+$
whose value tends to zero by \eqref{eq:bosewire}. Apply continuous
cutoffs and monotone convergence first to nonnegative functions.
Uniqueness of the measure from the segment integrals now gives
$R(H)=\int H\,d\nu$. This also proves the formula for a translated
row, since its linear weight was subtracted in \eqref{eq:boseint}.

\smallhead{Inserting a form}
Insert a nonzero form $u$ at $A$ into an old list with pairs $C_j$.
For each old basis $I$ write $u=\sum_{i\in I}a_{I,i}U_i$.
At every $P$ set
\[
 g(P)=\max_{I\ {\rm basis}}\min_{i:a_{I,i}\ne0} C_i(P).
\]
The increase of the largest basis weight is
\begin{equation}\label{eq:upperlength}
                    w_{\rm new}-w_{\rm old}=(A-g)_+.
\end{equation}
Indeed, in an old maximizing basis one may exchange the least
weight column occurring in the expansion of $u$ for $u$, gaining
at least $A-g$. Conversely in a new basis using $u$ expand $u$
in a basis realizing $g$. Some column in this expansion can
replace $u$, losing at most $A-g$. Retaining an old basis is always
possible.

Perturb the old intercepts by continuity so they are distinct.
Orient each pairwise difference of distinct pieces to have negative
intercept. Let $Z$ sum their positive parts. Then $Z$ plus the
minimum of any sublist is convex. Indeed discard the convex terms
outside the sublist and ignore an affine summand. In increasing order
$c_1,\ldots,c_d$ on the sublist the remaining function is
\[
 \min_i c_i+\sum_{i<j}\max(c_i,c_j)
      =c_1+\sum_{j=2}^d(j-1)c_j .
\]
This is the maximum over permutations by rearrangement.

Add the translates for $Z$ to both models, preserving the difference
of pressures. The old forms now have reads by taps on $Z+C_i$.
Every supporting piece of the convex function
$Z+\min_{i:a_{I,i}\ne0}C_i$ is an affine minorant of all the
corresponding profiles. Linear combination at that pair gives a
tap on $u$. Taking all bases gives taps on $Z+g$. Near zero the ordering
is fixed and this profile is affine, with intercept above $A(0)$
by the row representation and strictness. In Lemma~\ref{lem:shear} take this affine
piece as the single row pair for $u$, the other essential pieces
as old taps and the pieces of $Z+A$ as new taps. The one-row formula
bounds the pressure increase by $\int(A-g)_+\,d\nu$.

The difference between the integral and pressure therefore never
decreases under insertion. It starts at zero with rows only.
Once all desired taps are present, insert $Y_i$ at
$C_j$ for every nonzero tap entry $U_{ij}$. These taps are strict.
Every original tap is now redundant by linear combination, and
its basis weight cannot improve on the coordinate taps by
\eqref{eq:upperlength}. The final model consists of independent
one-row systems, so the difference ends at zero. This proves
\eqref{eq:boseint}.
\end{proof}

\subsection{Masks and a quotient of basis series}
A \emph{read by decomposition}, or actual read of $z$ on $g$, consists
of finitely many expressions $z=\sum_j x_{ij}$ with reads by taps
of $x_{ij}$ on $G_{ij}$ and $g\le\max_i\min_j G_{ij}$. These are
polynomial identities at every label, with nonempty lists.
Sums of reads take minima
by combining the expressions, and alternative reads take maxima.
A mask supplies one such expression. Choose convex clauses
$f_0,\ldots,f_r$ with $f_0(0)<f_j(0)$ and $f_j$ affine near zero
for $j>0$. Give a new private row $Y_j$ to each $j>0$ at the pair
of that affine piece. Put
\[
       Y_0=z-\sum_{j>0}Y_j,\qquad f=\min_{0\le j\le r} f_j .
\]
Tap $Y_j$ at the essential pieces of $f_j$, including $j=0$ and
omitting the free row taps. Lemma~\ref{lem:taps} and arbitrarily
small generic downward perturbations of intercepts realize uniform
approximations from below of any profile. The \emph{dummy} is the
isolated mask at $z=0$. Its pressure $R_d$ is finite and agrees
locally and geometrically by Theorem~\ref{th:bosebasis}. Its forms
are coordinate forms and their negative sum. A zero tap can be
dropped.

\begin{theorem}[Mask estimate]\label{th:mask}
In a finite-pressure system with an actual read of $z$ on $g$,
add a mask with $f(0)<g(0)$. For the original and new pressures
$R_0,R_1$ one has, also with a marker,
\[
                 0\le R_1-R_0-R_d\le\int(f-g)_+\dd\nu_t .
\]
\end{theorem}
\begin{proof}
For the lower bound select equal total degrees on the new rows and
new taps. Every occurrence of $z$ would break equality. Thus these
sectors include all nonzero sectors for the product of the original
system and the dummy.

For the upper bound model the old decompositions by formal linear
forms $X_{ij}$ with just the relations $\sum_j X_{ij}=Z$ for all $i$,
where $Z$ is one common form. Each $X_{ij}$ occurs once per affine
piece of $G_{ij}$. Modulo $Z$, a basis omits one index $j$ in
each list $i$ and chooses one piece per retained index. Indeed the
lists are independent of one another in this quotient, with the
single relation of sum zero in each. In the full space a basis must
therefore retain one list in full and omit one index from each other
list. Conversely these choices recover $Z$ and give a basis over
every field. This includes lists of length one.

Lower old intercepts by small generic amounts for distinctness,
keeping $g_*(0)>f(0)$ for the resulting maximum $g_*$ of list minima.
Choose the top piece of each form at zero. Retain the winning list
in full and omit the weakest form of every other list. Use the
retained forms as rows. Each omitted form is the sum of the winning
list less the retained terms of its own list, all strictly higher at
zero. Add the new mask as one more list, omitting its index zero.
This extends the rows by precisely the private rows. Both models
meet Theorem~\ref{th:bosebasis}. Substitution $X_{ij}=x_{ij}$,
$Z=z$ respects the relations, so Lemma~\ref{lem:shear} bounds
the actual increase by the model increase.

\smallhead{Isolating the input by an eñe quotient}
For a list $i$ with pieces $A_{ij\ell}$ put
\[
 U_{ij}=\prod_\ell\tte{\exp A_{ij\ell}(P)},\qquad
 B_i=\bigs_j U_{ij},\qquad
 D_i=\prod_j\bigs_{k\ne j}U_{ik}.
\]
An empty eñe product is $\eunit$. Over any family of lists the
basis series before and after setting $Z=0$ are respectively
$\mathcal B=\prod_i(B_i\star\bigs_{k\ne i}D_k)$ and
$\mathcal F=\bigs_i D_i$. Hence by distributivity
\begin{equation}\label{eq:parallel}
 \mathcal B\star\mathcal F^{\star(-1)}
  =\prod_i(B_i\star D_i^{\star(-1)})
  =\prod_i\left(\prod_j U_{ij}^{\star(-1)}\right)^{\star(-1)} .
\end{equation}
All nonzero basis determinants are units since the displayed
bases work over every field. Thus no valuation factors were omitted.
All inverses exist by positivity of the ghosts. Write
$c_{n,i}=(\sum_j1/\sum_\ell\exp(n A_{ij\ell}(P)))^{-1}$
for the $n$th ghost of the $i$th factor. Its normalized logarithm
tends to the list minimum $m_i=\min_j G_{ij}(P)$, with the
perturbed pieces understood for the old lists. Denote the new list by $d$.
As $D_d$ is exactly the dummy series, at every ghost we obtain
\begin{equation}\label{eq:conductance}
 \frac{\g n\mathcal B_{\rm joined}}
      {(\g n\mathcal B_{\rm old})(\g n D_d)}
       =1+\frac{c_{n,d}}{\sum_{i\ {\rm old}}c_{n,i}} .
\end{equation}
The row factors cancel. Taking the logarithm, dividing by $n$
and passing to the limit at each $P$ gives exactly $(f-g_*)_+$.
By \eqref{eq:boseint} applied to the three systems, the normalized
increment of the model is therefore $\int(f-g_*)_+\,d\nu_t$.
Here the limit was used to identify the integrand pointwise,
so no exchange of limit and integral is needed. Finally $g_*$ converges uniformly
to a profile at least $g$. The positive parts vanish near zero
uniformly and have at most linear growth. Dominated convergence
proves the bound.
\end{proof}

\begin{lemma}[Envelopes]\label{lem:envelope}
On a fixed input with a read on $g$, let two families of masks
have profiles strictly below $g$ at zero. For family $i$ let
$E_i$ be the maximum of its profiles and $g$, and $C_i$ its
pressure increment less all its dummy pressures. Then
\[
                 C_1-C_2\le\int(E_1-E_2)_+\dd\nu_t .
\]
For several signals sum these bounds. In particular equal envelopes
give equal normalized increments.
\end{lemma}
\begin{proof}
Adjoin both families on separate rows. The normalized joint cost
dominates $C_1$ by the lower bound. Starting with family two, the current envelope is an available
read. The next mask costs at most the integral of the positive
increase of the corresponding line threshold, by
Theorem~\ref{th:mask}. These lengths add along the increasing
chain from $E_2$ to $\max(E_1,E_2)$, proving the bound.
\end{proof}

\begin{lemma}[A prime-field read]\label{lem:frobread}
Over $\F_\ell$ let a label signal $z$ have a tap at $(O,0)$.
Let $s$ be continuous positively homogeneous, and $S\subset(0,\infty)$
compact with $\ell^\Z S=(0,\infty)$. Suppose $z$ has a read reaching
$V\cdot P$ on $s(P)\in S$. This may hold up to arbitrary uniform
loss using auxiliary masks of zero normalized cost that remain free
after further taps on $z$. If $C>0$ bounds $V\cdot P$ on
$s(P)\le\max S$, adding the label at $V$ costs at most
$(\ell-1)C/t$ in finite geometric pressure.
\end{lemma}
\begin{proof}
For $h=\ell^j$, $j\ge0$, one has $\tte z^{\star h}=\tte z$.
Raising each decomposition to the $h$th power preserves sums,
and equal powers at a common point multiply the intercept by $h$.
Thus a read $F$ gives $hF(P/h)$. For $\max S<s(P)\le L$ the sets
$hS$ with $h\le L/\min S$ cover the range. Starting with loss
less than $C\min S/L$, these powers and the zero read reach
$V\cdot P-C$ everywhere on $s(P)\le L$. Thus a tap at $(V,-C)$
costs at most $\int_{s>L}(V\cdot P-C)_+\,d\nu_t$ by
Theorem~\ref{th:mask}, cancelling any auxiliary dummies on both
sides. Let $L\to\infty$ at fixed $t$ to make the tap free.
Take powers $0,\ldots,\ell-1$ and invert the Vandermonde matrix
to obtain the label. In $N$ copies the $1+N(\ell-1)$ possible extra
totals lose at most $N(\ell-1)C/t$ in score. Apply Lemma~\ref{lem:tensorsector}.
\end{proof}

\section{Divisibility and local pressure}\label{sec:localpressure}
\subsection{Certificates}
All the following derivations are finite. The initial label functions, the mask data and
the polynomial certificates have coefficients in
$\Z_{(p)}=\{a/b\in\Q:p\nmid b\}$.
The phase transformations below use only rational coefficients.
Take $1\le n\le m<p$. A \emph{certificate} of tag $n$ on $x$ is
a profile $L$ derived by the following rules of \cite[Definition 9.1]{OAI}.
\begin{enumerate}
\item An actual read certifies its profile at every tag. A multiple
of $p$ has every profile at every tag.
\item If $x^p\equiv z\bmod p$ and $z$ has an actual read on $M$,
then $M(pP)/p$ is certified at tag one on $x$.
\item At a fixed tag, sums take minima. For one signal we may take
finite maxima or decrease the profile. Lists of summands and
alternatives are finite and nonempty.
\item A tag-$a$ profile $L_x$ on $x$ and a tap read $K_y$ of $y$
give $L_x\square K_y$ on $xy$ at tag $a$. Given also a tag-$b$
profile $L_y$ and a tap read $K_x$, use at tag $a+b\le m$
\begin{equation}\label{eq:twoside}
 \min\{(L_x\square K_y)(P),(K_x\square L_y)(P),K_x(0)+K_y(P)\}.
\end{equation}
All indicated convolutions must be finite.
\end{enumerate}
The last entry of \eqref{eq:twoside} retains the condition
at the origin when two individual certificates are combined.
The Frobenius rule requires an actual read of the lift $z$.

A tag can be decreased by induction, using the one-sided product
when one factor suffices. Integral scalar multiplication costs
nothing, since a scalar is held everywhere and convolution with
$C\|P\|_\infty$ fixes a profile when $C$ exceeds its Lipschitz constant
in that norm. Reduction is modulo $p$ itself.

\subsection{The marked Frobenius calculation}\label{sec:phase}
Use the rational vertical divisor $\Delta_p=[p]/p$ of
\eqref{eq:primeweight}. For $c>0$ put $\lambda=c/t$ and
\begin{equation}\label{charge}
 \beta_p=c\deg\Delta_p=c\lambda_p,\qquad
 \alpha_p=\frac{\log p}{p-1}.
\end{equation}
The local tensor parameter $\lambda$ is common to the test primes,
whereas $\lambda_p$ is the degree of their individual contributions.
Use two formal markers, extracting $[S^k\varpi^\ell]$ once across
all copies. Charge $\beta_p/t$ for $S$ and $-\lambda\alpha_p$ for
$\varpi$ locally, both zero geometrically. For any rational sector
$A$ the comparison \eqref{loc:dom} becomes
\begin{equation}\label{eq:markdom}
 \cL(A)+\frac{k\beta_p}t-\lambda\ell\alpha_p
 \le\cH(A)+\lambda\log p\left(\frac{k}{p}
                      -v_*(\varpi^\ell A)\right),
\end{equation}
where $v_*$ takes the minimum over entries. On formal series in
the rows and $\varpi$ the lower bounds on $v_*$ are understood
coefficientwise with the same weights. Thus the slope $1/p$ pays
for the entire marker charge.

More explicitly, on the coefficient of $S^k\varpi^\ell$ use the
lattice of rational numbers at $p$ of valuation at least
$\lceil k/p-\ell/(p-1)\rceil$. Its defining rational
divisor before rounding is
\[
      k\Delta_p-\frac{\ell}{p-1}[p].
\]
The marker charge is $\lambda$ times its degree. These lattices
are multiplicative under addition of bidegrees since the sum of
ceilings dominates the ceiling of a sum. On a finite rectangular
truncation in the markers, a weight with constant term one and
coefficients in these lattices therefore acts by an automorphism
of their direct sum. Its inverse satisfies the same bounds by
coefficient recursion. We use this calculation coefficientwise
in all row variables.

\begin{theorem}[Pressure at the full slope]\label{th:marked}
Start with an unmarked system over $\Z_{(p)}$ of finite geometric pressure
and add masks having one affine piece per clause. Each input has a
tap at $(O,0)$ and is placed in the unique clause of smallest
intercept, which is negative. Assume the profile $f$ of each mask
satisfies $\inf(L-f)>0$ for a tag-$n$ certificate $L$ on its input
in the starting system. Let $+$ denote the enlargement and $-$
the version with every intercept in each added mask lowered by
its own $n\beta_p$. Uniformly for the local evaluations above,
\[
 R_{\cL}(+)\le R_{\cH}(-)+O(t^{-1}\log(2+t)).
\]
\end{theorem}
\begin{proof}
The signals tested and their testers are polynomials over $\Z_{(p)}$
independent of both markers. In the lowered masks replace each
input $x$ by $S^n x$. For the
tap of $S^n x-\sum_iY_i$ at degree $d$ and private row degrees
$r_i$ the exponent of $S$ is $n(d-\sum_i r_i)$. Thus the local
charge exactly restores the scores of $+$, while the geometric
scores are those of $-$. We move the marker into the weight via
\begin{equation}\label{eq:phase}
 \Psi_n(x,\eta)=V_n(\phase\star\tte x\star\tte\eta)(S)
               =\exp(\varpi S^n x\eta).
\end{equation}
Here $V_n$ substitutes $S^n$ for $Z$ in the series. On the
$S$-coordinate it is pullback by the power map. In particular
one occurrence of $S^n$ contributes $n\Delta_p$ to the marker
divisor. The following calculation proves the required valuation
bound on the final weight.

\smallhead{One row exchange}
Write $j=d-\sum_i r_i$. For any signal $X$ independent of
the displayed rows and $j\ge0$,
\begin{equation}\label{eq:rowexchange}
 [U^d]\,\phase(XU)(-U)^{\sum_i r_i}
 =\varpi^j\frac{\prod_i r_i!}{d!}
               [Y^{\mathbf r}](X-\textstyle\sum_iY_i)^d .
\end{equation}
Both coefficient extractions vanish for $j<0$. Reversing row
and tap roles at the same points with opposite intercepts keeps
all leg scores. Over $N$ copies the shift in $\ell$ is fixed by
the leg totals. The factorials act by invertible rational diagonal
maps on the separate legs, so geometric pressure is unchanged.
For $X=S^n x$ the new row $U$ tests $x$ by \eqref{eq:phase}.
Its own row tap and the taps of $-U$ from the other legs give
$\eta=U$ the profile $G(P)=-f(-P)+n\beta_p$. The condition we
preserve is
\begin{equation}\label{eq:dualgap}
             \inf_P\{L(P)+G(-P)\}>n\beta_p .
\end{equation}

Locally the shift in $\ell$ cancels the linear part of each
factorial valuation. Indeed
\[
 v_p\left(\frac{\prod_i r_i!}{d!}\right)+\frac j{p-1}
         =\frac{s_p(d)-\sum_i s_p(r_i)}{p-1}.
\]
For a leg of total $D$, the change in either direction per copy
is at most $O_p(\lambda\log(1+D/N))$ after charging its share of
the shift. Factor out an entry of largest norm from each diagonal
map or its inverse, then use $s_p(a)=O_p(\log(1+a))$ and concavity.
On sectors within one unit of the initial local optimum each mask
tap total satisfies $D/N=O(t\log(2+t))$. Indeed, raise the tap
intercepts in $+$ by a fixed small $\epsilon$ preserving strictness.
The pressure increase is $O(\log(2+t))$ by the mask estimate with
the zero read, the dummy formula and \eqref{eq:measure}. Its lower
bound is $\epsilon D/(Nt)-1$ since every unmarked sector rate is
bounded by pressure. Row totals are no larger. Approaching the
optimum and repeating these sectors therefore bounds the original
local pressure by the transformed one plus $O(t^{-1}\log(2+t))$.
The transformed pressure is finite by \eqref{eq:markdom} with
$v_*\ge0$ and the geometric computation with the $S$ charge
restored, which gives $R_{\cH}(+)$.

\smallhead{Paired rows}
We shall add independent rows $u,v$ with weight $\phase(-uv)$,
at the unique top pairs at zero of convex profiles $A,B'$.
Tap each row at the other pieces of its profile and assume
$A(0)+B'(0)>0$. Their pressure adds to that of any marked system,
since the exponent of $\varpi$ is the $v$ row total minus its
tap totals. Apply \eqref{eq:rowexchange} with $X=-u$, $U=v$,
changing signs of taps freely. Before exchange we have the row
$u$, private rows at the reversed $v$-tap pairs and a tap of
$-u-\sum_i Y_i$ at the reversed $v$-row pair. Its intercept
$-B'(0)$ is below those of all rows used. This linear system
preserves all bases modulo $p$, so its two pressures agree by
Theorem~\ref{th:bosebasis}. Raising all tap intercepts slightly
as above bounds the near-optimal tap totals, hence also the row
totals by degree balance. The same exchange error applies. In
the other direction \eqref{eq:markdom} gives local pressure at
most geometric, since $k=0$ and $v_*\ge0$ for the pair.

\smallhead{One splitting rule}
Suppose $\theta$ has taps on $H$ and
$\inf_P(\max_i M_i(P)+H(-P))>h\beta_p$. Choose $2\delta>0$
below the margin. Express each $h\beta_p-M_i(-P)+2\delta$ as a
minimum of convex clauses by Lemma~\ref{lem:taps}. Lower their
intercepts generically by less than $\delta$, calling the clauses
$H_\alpha$ with parent $i(\alpha)$. Their overall minimum is
strictly below $H$ everywhere. A mask therefore gives
$\theta=\sum_\alpha\theta_\alpha$ at exactly the dummy pressure
in both evaluations, with taps on $H_\alpha$ satisfying
\[
 M_{i(\alpha)}(P)+H_\alpha(-P)\ge h\beta_p+\delta .
\]
This handles a maximum of certificates by taking
$\theta=\eta$, $H=G$, $h=n$ and splitting the phase by ordinary
multiplication. A sum of signals uses the same tester on each
summand, since the certificate takes the minimum.

For an actual read of $z$ with $z=\sum_j z_{ij}$ and tap profiles
$M_{ij}$ take $M_i=\min_j M_{ij}$. By \eqref{eq:matching} at zero,
\[
 z\theta=\sum_{\alpha,j}z_{i(\alpha)j}\theta_\alpha
             =\sum_a u_a
\]
where each product $u_a$ has a tap of intercept above $h\beta_p$.
We may insert at that tap any series
\[
 F(S^h u_a),\qquad F(T)=\sum_{j\ge0}f_j\varpi^{bj}T^j,\quad
 f_0=1,\quad v_p(f_j)+bj/(p-1)\ge0
\]
with $b$ a nonnegative integer and $f_j\in\Q$. Indeed, at tap
total $j$ the source markers are $(k-hj,\ell-bj)$, both
nonnegative, leaving only polynomially many choices for $h\ge1$.
Contract the tap by $\prod_i f_{r_i}$ for $\sum_i r_i=j$.
The tap score covers $hj\beta_p/t$, and the $\varpi$ charge covers
the norm of this rational map. Lemma~\ref{lem:tensorsector} applies,
and $F^{-1}$ has the same bounds by coefficient recursion. The
tap is available on either side by Lemma~\ref{lem:taps}.

\smallhead{Two uses of the same rule}
For an actual read of $x$ use $z=x$, $\theta=\eta$, $h=n$.
Inserting $F(T)=\phase(-T)$ with $b=1$ cancels the phase exactly.
For a Frobenius certificate $x^p\equiv z\bmod p$ with a read on $M$,
take $\theta=\eta^p$, $H(P)=pG(P/p)$ and $h=p$. Indeed the tester
powers have these taps and \eqref{eq:dualgap} gives
$\inf_P(M(P)+pG(-P/p))>p\beta_p$. Now use $F=C_p$ with $b=p$.
Since $(x\eta)^p\equiv\sum_a u_a\bmod p$, Theorem~\ref{th:local}
gives
\begin{equation}\label{eq:Dphase}
 v_*\left([S^k]\Psi_1(x,\eta)\prod_a C_p(S^p u_a)\right)\ge k/p.
\end{equation}
Thus \eqref{eq:local-prime-cost} controls every coefficient
even when the individual $u_a$ are read at separate sites. This splits
the read before inserting the correction, as required because
$C_p$ need not turn sums into products. For an integer
label signal one may take $z=x$ by Fermat's congruence. Finally
$\Psi_n(px,\eta)$ alone satisfies the bound since $n\le m<p$.

\smallhead{Why the product rule has an exception}
A phase for $xy$ at tag $a+b$ is $V_{a+b}(\phase\star\tte x\star\tte y
\star\tte\eta)$. Multiplying the two separate marked phases by $\star$
would select ghost indices in a different way. To separate them one
uses two fresh rows $u,v$ and the identity
\[
 -(u-S^a x)(v-S^b y\eta)+S^{a+b}xy\eta
       =-uv+S^a xv+S^b y\eta u.
\]
With the notation of \eqref{eq:twoside}, its third entry ensures
$K_x(0)+(K_y\square G)(0)>(a+b)\beta_p$
in the dual test. Take $A,B'$ to be small downward perturbations
of the intercepts of $K_x-a\beta_p$ and $(K_y\square G)-b\beta_p$,
respectively. They have unique top pieces at zero and the required
positive sum. Finiteness of the new convolutions follows by regrouping
the infima in \eqref{eq:dualgap}, as below. Choose the perturbations so that twice their maximum size
$\delta$ is strictly smaller than all three available margins. Using
$B'\ge K_y\square G-b\beta_p-\delta$ gives
\[
 \inf_P\{L_x(P)+B'(-P)\}
 \ge \inf_P\{(L_x\square K_y)(P)+G(-P)\}-b\beta_p-\delta
 > a\beta_p .
\]
Similarly $A\ge K_x-a\beta_p-\delta$ gives
\[
 \inf_P\{L_y(P)+(G\square A)(-P)\}
 \ge \inf_P\{(K_x\square L_y)(P)+G(-P)\}-a\beta_p-\delta
 > b\beta_p .
\]
These inequalities first hold with extended infima, by regrouping
the three momenta with sum zero. The finite lower bounds rule out
$-\infty$ in the new convolutions. Thus the phases on $x$ tested by
$v$ and on $y$ tested by $\eta u$ meet \eqref{eq:dualgap}, with tap
profiles $B'$ and $G\square A$.

Here is why substituting in the weight alone is free. Translate
$u$ by $-S^a x$ everywhere and then translate back just in the taps.
At each pair of $u$ there is an $x$-tap with intercept at least
$a\beta_p$ larger. At a row a target coefficient of degree $d$
uses source degree $d+j$ with factor
$\binom{d+j}{j}(-x)^j S^{aj}$. The extra tap pays for the row loss
and at least $ja\beta_p/t$ more. At a tap the two source degrees are
$d-j,j$, giving the same surplus. Grouping by total extra power
$J$ uses source marker degree $k-aJ\ge0$, so only polynomially many
totals enter. All local binomial maps are integral. The inverse
substitutions use the opposite signs, giving equality by
Lemma~\ref{lem:tensorsector}. The argument for $v$ uses $b$ and $y\eta$.
Thus the identity separates the phases while leaving
$\phase(-uv)$ independent of $S$ with $v_*\ge0$.

If just $x$ is certified, test it against $y\eta$. The equality
\[
 \inf_P((L_x\square K_y)(P)+G(-P))
 =\inf_P(L_x(P)+(K_y\square G)(-P))
\]
follows by minimizing over three momenta with sum zero. This proves
the one-sided step under the same finiteness conditions.

Induction terminates because each phase is removed, satisfies
the slope bound or is replaced by phases on proper subderivations.
All auxiliary systems are fixed before $t$ varies. Each substitution
uses fresh rows and leaves earlier corrected factors unchanged.
The marker $S$ occurs only in corrected factors, and all other
factors have $v_*\ge0$. By multiplicativity of the coefficient lattices, products and
tensor powers preserve \eqref{eq:Dphase}, and extracting row
coefficients preserves membership. Thus every final sector has
$v_*(\varpi^\ell A)\ge k/p$. Applying
\eqref{eq:markdom} and taking pressures now removes both charges.
Writing $A_{\cL}$ and $A_{\cH}$ for the sums of auxiliary dummy
and paired-row pressures, the final sector inequality gives
\[
 R_{\cL}(+)+A_{\cL}
 \ \le\ R_{\cH}(-)+A_{\cH}+O(t^{-1}\log(2+t)).
\]
The displayed error comes from the initial row exchange. The dummy
pressures agree exactly, and there are only finitely many pairs
of rows, so $A_{\cH}-A_{\cL}=O(t^{-1}\log(2+t))$ as well.
None of these error bounds depends on the admissible local evaluation.
This proves the theorem.
\end{proof}

\subsection{Envelopes of arbitrary masks}
Compare two families of arbitrary masks on the same initial integral
system of finite geometric pressure. Suppose their profiles are
negative at zero and the signals have taps at $(O,0)$. Write $E_z^\pm$
for their two envelopes on $z$ including zero, and $L_{z,j}$ for
the maximum of a given finite list of initial certificates at tag
$j$, omitting absent tags. Denote by $\mathcal N_Q$ the full pressure
less the dummy pressures of the added masks. Uniformly for fixed data,
\begin{align}
 \mathcal N_{\cL}(+)-\mathcal N_{\cH}(-)
 &\le \sum_z\int(E_z^+-B_z)_+\,d\nu_t+o_t(1),\label{eq:envelope}\\
 B_z&=\max\{E_z^-,\max_j\min(L_{z,j},E_z^-+j\beta_p)\}.\notag
\end{align}
Indeed let $f_z^+$ be the plus envelope before adjoining zero. For
each present tag form the profile
$\min(f_z^+,L_{z,j},E_z^-+j\beta_p)$, negative at zero. Write it
as a maximum of minima of affine functions by Lemma~\ref{lem:taps}.
In each minimum lower one piece attaining the minimum at zero by
$\epsilon$ and all others by $\epsilon/2$. Add these simple masks
to the minus family. Their combined envelope with that family
reaches $\min(E_z^+,B_z)-\epsilon$. More precisely, if $E_z^{\rm aug}$ is the resulting envelope,
\[
 (E_z^+-E_z^{\rm aug})_+
 \le (E_z^+-B_z)_+ +\epsilon\ind_{\{E_z^+>0\}} .
\]
Thus comparing the plus family
to the augmented one locally by Lemma~\ref{lem:envelope} costs at
most the integral in \eqref{eq:envelope} plus $O(\epsilon)$, since
positive support stays away from zero. On the augmented system use
Theorem~\ref{th:marked} with the minus family already present.
The lowered auxiliary profiles lie below $E_z^-$, hence cost only
their dummies geometrically. Lowering all the intercepts of a
simple dummy changes no score because its degrees balance.
Let $t\to\infty$ first and $\epsilon\downarrow0$ second.

\section{From spectral cuts to certificates}\label{sec:transfer}

The test quantifies over algebras with cuts. The pressure argument needs
a finite list of masks. We prove the transfer of \cite[Theorem 10.1]{OAI},
by splitting monomials on one arrangement of lines. The first-ghost
product identifies a pair of cells witnessing each failed tag.
Taking limits gives all the cuts and the product rule at once.

Work over $R=\Z_{(p)}$ with $m<p$.
In a fixed integral system with the label in $I$ held at $O$, permit
successive auxiliary masks on signals having a tap at $(O,0)$.
It suffices to use profiles $f_i$ negative at zero and charge
\[
             \sup_{t>0}\sum_i\int(f_i)_+\,d\nu_t .
\]
This bounds the normalized increase by Theorem~\ref{th:mask} with
the zero read. All profiles extend continuously to $\cM$ with values in
the extended line by finite maxima and minima of affine functions.
Compute convolutions on the plane before extending them.

\begin{theorem}[Transfer]\label{th:transfer}
Let $D_0\subset\cM$ be compact, $g:D_0\to(0,\infty)$ continuous,
$z\in R^I$ and $1\le n\le m$. At each $P\in D_0$ consider the algebras
of Section~\ref{sec:test} with just the spectral axioms and label
map. Replace the special initial conditions there by the following.
For every $x\in R^I$ and every initial certificate $L$ on $x$ at tag
$j$, the image of $\bar x$ passes tag $j$ at every $Q$ with $L(Q)>g(P)$.
Suppose these conditions force $\bar z$ to pass tag $n$ at $P$.
Then for every $\varepsilon>0$ finitely many auxiliary masks of total
charge at most $\varepsilon$ give $z$ one tag-$n$ certificate $L_z$
with $L_z>g$ on $D_0$.
\end{theorem}

\subsection{One splitting for all cuts}

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
Suppose transfer fails at charge $\varepsilon$. Then $D_0\ne\varnothing$.
Fix $C>\max g$. Index finite constructions by
$\alpha=(\mathcal D,N)$, ordered by inclusion of nonempty finite
lists of affine cuts and increase of the positive integer $N$.
At index $\alpha$ move the intercept of each cut through $O$ by
$1/N$. Write the resulting forms as $L_i=u_i\cdot P+b_i$, $b_i\ne0$.

\smallhead{The finite splitting}
For each open cell $\sigma$ of this arrangement use its signs
$\sigma_i=\pm1$ on \emph{all} the forms. Write
\[
  f_\sigma=\max_i (C-M_i\sigma_i L_i),\qquad
  K_\sigma=\max(0,f_\sigma).
\]
Choose $M_i\in[M,2M]$ with $M_i|b_i|$ distinct and $>C$.
The mask has clause $f_\sigma$ for the central cell containing
$O$ and clause $K_\sigma$ for every other cell. At zero its
central clause is negative and each other clause has a unique
positive highest piece. The mask profile $f$ satisfies
\[
 f_+(P)\le\sum_i(C-M|L_i(P)|)_+,\qquad
 \int f_+\,d\nu_t\le\frac{4C^2}{M}\sum_i\frac{\|u_i\|}{b_i^2}.
\]
Indeed each finite $P$ lies in the closure of a cell agreeing with
all its nonzero signs. By \eqref{eq:measure} the projection to
$u_i\cdot P$ has density at most $\|u_i\|/x^2$ off zero, and each
triangle has area $C^2/M$ in $|x|\ge|b_i|/2$ for large $M$.

Start with the ring $R^I$ of label functions. In $N$ rounds form
a polynomial ring over it in the new private rows. In each round
split by this mask every label indicator times a monomial of degree
$\le N$ in the rows of earlier rounds, skipping those already split.
Each input has a tap at $(O,0)$ by induction, since every new row
has the zero piece among its available taps. The central remainder
also has this tap by subtraction. The number of masks is finite
and independent of $M$, so choose $M$ large enough that their
total charge is at most $\varepsilon$.

Choose $P_\alpha\in D_0$ where no tag-$n$ certificate on $z$ exceeds
$G_\alpha=g(P_\alpha)$. Otherwise a finite subcover and the maximum
rule would suffice. For $X=\iota(x)$ in the first-ghost summand of
the resulting polynomial ring define
\[
 S_{j,\alpha}(X)=\bigcap_{L}\{Q\in\cM:L(Q)\le G_\alpha\},
\]
over all tag-$j$ certificates on $x$. We use \eqref{eq:iota} over
$R$ since $m!$ is a unit. The failure sets are closed and nested.
Ordinary multiplication of series takes failure sets into the union,
and reciprocation preserves them. An empty failure set is equivalent
to a constant certificate $>G_\alpha$, by compactness, finite maxima
and lowering.

On the span of the split monomials extend the splitting linearly.
In series notation $X=\prod_\sigma X_\sigma$, with each cell signal
read by taps on $K_\sigma$. The sets $\{K_\sigma\le G_\alpha\}$ are
disjoint even at infinity, since every signed form is strictly
positive there with its cell sign. Thus
\begin{equation}\label{eq:strictcells}
 S_{j,\alpha}(X)=\coprod_\sigma S_{j,\alpha}(X_\sigma),\qquad
 S_{j,\alpha}(X_\sigma)\subseteq\{K_\sigma\le G_\alpha\}.
\end{equation}
For the reverse inclusion in the equality, divide $X$ by the
product of the other pieces. Any subproduct therefore selects
exactly its own cells.

\smallhead{Passing to the limit}
Take an ultrafilter $\mathcal U$ containing all tails and put
$P=\lim_{\mathcal U}P_\alpha\in D_0$. Use families $X=(X_\alpha)$
whose underlying polynomials have bounded degree and involve only
rows from a bounded number of initial rounds, the bounds depending
on $X$. They form an algebra with ordinary product as addition and
$\star$ as multiplication. Each such family is in the split span
eventually. Define the two maps for a fixed cut on each basis
monomial. Use its two subproducts on the two sides if the cut
and splitting are available, and identity and zero otherwise.
Extend linearly. This increases the required round bound by at most one.

Define the closed sets
\[
 S_j(X)=\bigcap_{A\in\mathcal U}\overline{
                \bigcup_{\alpha\in A} S_{j,\alpha}(X_\alpha)} .
\]
Equivalently $Q\in S_j(X)$ if for every neighborhood $V$ of
$Q$ one has $\{\alpha:S_{j,\alpha}(X_\alpha)\cap V\ne\varnothing\}
\in\mathcal U$. Hence nesting, the
union bound for sums and invariance under negation persist. By
\eqref{eq:strictcells} the cut maps shrink every set to the
corresponding closed side, since the translations tend to zero.
For an initial certificate $L$ one has $S_j(\iota(x))\subseteq
\{L\le g(P)\}$ by continuity, while $P\in S_n(\iota(z))$.

\smallhead{The product witnesses}
Fix $Q\in S_r(X\star Y)$. Approach $Q$ by points
$Q_\alpha\in S_{r,\alpha}(X_\alpha\star Y_\alpha)$ along a net
eventually in every member of $\mathcal U$. To construct it direct
pairs of a member of $\mathcal U$ and a neighborhood of $Q$ by
reverse inclusion and choose one incidence in each pair.
In each sufficiently late system omit the index $\alpha$ on
the factors. Distributivity gives
\[
           X\star Y=\prod_{\sigma,\tau}(X_\sigma\star Y_\tau).
\]
Some pair fails tag $r$ at $Q_\alpha$. Let $a,b$ be the highest
tags with empty failure set for the two pieces, starting at zero.
Both are $<r$, by the one-sided product rule with the other
piece's zero read. Unless both cells are central, $a+b<r$.
Indeed if $a+b\ge r$ choose positive tags at most $a,b$ summing to
$r$ and constant certificates above $G_\alpha$. Put the noncentral
piece first in \eqref{eq:twoside}. All three terms exceed $G_\alpha$
since the reads are nonnegative and the first exceeds $G_\alpha$
at zero.

The pair has an actual read on $K_\sigma\square K_\tau$. Its
failure yields a splitting $Q_\alpha=U_\alpha+V_\alpha$ with
$K_\sigma(U_\alpha),K_\tau(V_\alpha)\le G_\alpha$. Indeed minimize
the convolution at finite points approaching $Q_\alpha$ and take
a convergent subnet of minimizers in $\cM^2$. Both costs are
nonnegative. By \eqref{eq:strictcells} the same two cells contain
points of $S_{a+1,\alpha}(X)$ and $S_{b+1,\alpha}(Y)$ respectively.

Pass to a subnet where $a,b$ are fixed and either both cells are
always central or at least one is always noncentral. By compactness
we may assume both summands and both failure points converge. The limits
of points in the same cell coincide. Otherwise some linear
coordinate at a finite nonzero threshold separates them strictly,
and this cut is present unchanged eventually. For the same reason
points in the central cells can converge only to $O$. Thus $Q=U+V$ in the closed
relation with
\[
   U\in S_{a+1}(X),\qquad V\in S_{b+1}(Y),\qquad
   a+b<r\quad\text{or}\quad U=V=O .
\]
In the latter case $\max(a,b)<r$. If $a+b<r$, use $i=a+1$ and nestedness in the product rule
of Section~\ref{sec:test}. Otherwise $U=V=O$ gives its exceptional
term. Thus the product rule holds.

\smallhead{The quotient}
It follows that $\{X:S_m(X)=\varnothing\}$ is an eñe ideal stable
under all cuts. Nestedness and the union bound in both directions
make every set well defined on the quotient. Multiples of $p$ have
all certificates, so this is an $\F_p$-algebra with its map from
$\F_p^I$. Nonzero scalars preserve the sets by repeated addition
and inversion. The unit has last spectrum contained in $\{O\}$
since constants have taps everywhere with intercept zero. Thus
all test axioms and initial conditions hold at $P$, contradicting
the failure of $z$ there.
\end{proof}
For several requests divide the charge among them and concatenate
the masks using fresh rows. All supporting taps persist.

\section{The arithmetic upper bound}\label{sec:upper}
We apply \eqref{eq:wittadelic} to one integer sector. The point
is to cancel the log width of each output against the corresponding
part of its prime sum. At fixed $X$ all families are finite and
fixed before $t\to\infty$. We can therefore take a separate
$\limsup$ for each increment of pressure, after subtracting its
dummy pressures.

\subsection{The logarithmic direction and its degree}
On the half-plane $s>0$ write $P=(s,r)$, $z=\log s$, $u=r/s$.
The change of variables in \eqref{eq:measure} gives
\[
  \dd\Lambda=\frac{\dd s\dd u}{2s^2(1+u^2)^{3/2}},\qquad
  s\dd\Lambda=\dd z\dd\eta(u),\qquad
  \dd\eta(u)=\frac{\dd u}{2(1+u^2)^{3/2}},\qquad
  \eta(\R)=1 .
\]
For a profile $F(P)=s\,a(z,u)$ the backward Frobenius read
$F(pP)/p$ translates $a$ by $\log p$. The prime contribution on a horizontal band $L$ at $z$ is
therefore the degree of a translated family of vertical divisors,
\[
     \deg\Big(\sum_{p:\ z+\log p\in\log L}\Delta_p\Big)
            =S(X,Xe^z;L).
\]
The dual operation $pF(P/p)$ translates by $-\log p$. At the
digit prime this gives a circle of circumference $\log q$.
For example the width budget of a low copy is
\[
 (\log q)\int (v_i s-h_{K_i})_+\dd\mu
  =\int_{\R/\log q\,\Z}\int_\R
        (v_i-h_{K_i}(1,u))_+\dd\eta(u)\dd z .
\]
Here the angular identity follows from $s(\theta)\dd\mu(\theta)
=\dd\eta(u)$ on the positive semicircle. The left side is that
copy's term in $B_{\rm low}$.

\subsection{Activation of an eñe coefficient}
A sensor on an integer label $z$ is a mask with profile $W=\min(f,g)$
of positive peak. The convex piecewise affine clauses $f,g$ have
strictly positive and strictly negative slopes respectively,
$f(0)<0<g(0)$, and $g$ has a unique highest piece $g_0$ at zero.
Use a row $Y$ at $g_0$, taps of $z+Y$ on $f$ and taps of $Y$ on
the other pieces of $g$. Its dummy pressure is
$\int(\max(f,g)-g_0)\,d\nu_t$.

Choose a nonzero sector $A_t$ in $N_t$ copies within $o_t(1)$ of
the geometric pressure. For each sensor let $k$ be its total tap
degree less its row degree and $D_f$ its degree on $f$, both divided
by $tN_t$. In a single copy
\[
 [Y^e](z+Y)^aY^b=\binom{a}{a+b-e}z^{a+b-e}
\]
when $0\le a+b-e\le a$, and is zero otherwise. Thus $0\le k\le D_f$.
Write bars for subsequential limits of all scaled degrees. They
are bounded independently of the other sensors. Indeed, raising
$f$ by $\epsilon>0$ gains $\epsilon D_f$ on the sector. By
Lemma~\ref{lem:envelope} and the dummy formula the full pressure
gains at most the integral of the change in
$\max(0,\min(f,g))+\max(f,g)$. This change is at most $\epsilon$
and vanishes on $s\le b$ if $b>0$ and $f(b)+\epsilon<\min(0,g(b))$.
Hence $\bar D_f\le 1/b$ by \eqref{eq:measure}. Raising the non-row
pieces of $g$ likewise gives a bound since $g_0$ is strictly highest
near zero. The row degree is at most the total tap degree.

\smallhead{One dilation at infinity}
Give each sensor its own $R\ge0$. For $A=tN_tD_f$, $K=tN_tk$,
the absolute value contributed to an entry is at most the
coefficient of $Z^K$ in $F=(1+e^{h_z}Z)^A$, by multiplication
over the copies. The eñe dilation cancels the log width exactly,
\[
 \tte{e^{-h_z-R}}\star F=(1+e^{-R}Z)^A .
\]
The left coefficient is $e^{-(h_z+R)K}[Z^K]F$. All coefficients
on the right are nonnegative, so evaluation at $Z=1$ gives
\begin{equation}\label{eq:activation}
 \limsup\frac{\log\|A_t\|_{\rm E}}{tN_t}
 \le \sum_{\rm all}\left((h_z+R)\bar k+\bar D_f\log(1+e^{-R})\right)
\end{equation}
along the chosen subsequence. Indeed an entry has a single label
and degree list in each copy. Each degree leg of total $d=O(tN_t)$
has at most $\binom{N_t+d}{N_t}\le[e(1+d/N_t)]^{N_t}$ indices.
The finite label legs contribute $\exp(O(N_t))$ choices. Thus
passing to the Euclidean norm costs $o(tN_t)$ in the logarithm.

\begin{proposition}[Activation on an interval]\label{prop:act}
Add a finite group of sensors on outputs of common log width $h$.
Each new sensor is a tent
\[
 W(s)=a s-C|s-S|,\qquad C>a>0,
\]
with $\{W\ge0\}$ in the interior of a closed interval
$J_W\subset(S/2,2S)$. Suppose every point of $J_W$ has a closed
neighborhood on which the earlier system supplies certificates on
that output, one tag $n(p)\le m$ per prime in a finite list of
$p>m$, with
\[
 \deg\Big(\sum_p n(p)\Delta_p\Big)=
    \sum_p n(p)\lambda_p\ge h+r,\qquad r>0 .
\]
The profiles must exceed $W$ by a fixed positive margin over the
neighborhood in $\cM$. Auxiliary masks may have arbitrarily small
total charge as in Theorem~\ref{th:transfer}.

Let $U$ bound the earlier sensors' contribution to \eqref{eq:activation}
even in the presence of further sensors. If $B$ is the upper limit
of the normalized geometric increment and $P_*=\max_{\rm new} aS$, then
\begin{equation}\label{eq:activation2}
             B\le \frac{2P_*}{r}
                   \left(U+e^{-r/2}\sum_{\rm new}\frac2S\right).
\end{equation}
\end{proposition}

\begin{proof}
\smallhead{Localizing the certificates}
On each $J_W$ take a finite mesh so fine that the one or two
intervals meeting any node $s_i$ lie in a single certificate
neighborhood. This is possible by compactness. Use the continuous
piecewise linear functions $\phi_i$ equal to one at their own node
and zero at the other nodes, extended constantly beyond the endpoints.
They are nonnegative and sum to one on the line. Attach the chosen
tags $n_i(p)$ to each node, using zeros off its list.

Add to \emph{both} affine clauses of each tent the same function
\[
        \tau\sum_i |s-s_i|+\sum_i x_i\phi_i(s) .
\]
Take $\tau>0$ small, then $x$ in a sufficiently small ball about zero
for the whole group. The positive slope jumps $2\tau$ ensure that
both clauses remain convex. The slope signs, strict margins,
$f(S/2)<0$ and confinement of the nonnegative locus to $J_W$
persist. Thus these are sensors and $\bar D_f\le 2/S$.
Write $B(x)$ for their upper limit of normalized increments.
Lemma~\ref{lem:envelope} makes it nondecreasing and locally Lipschitz
in $x$, since the positive supports stay in fixed compact intervals
away from zero. The same estimate gives $B(x)\to B$ as $\tau,x\to0$.

\smallhead{The active degree on the mesh}
Maximize $B(x)-L\|x\|^2$ on the closed ball, with $L$ large enough
to place the maximum in its interior. All $x_i\ge0$ by monotonicity.
Use an index $i$ for a node together with its sensor, writing
$i\in W$ when it belongs to that sensor. Put mass $m_i=2Lx_i$
at each node and write $\mu_W=\sum_{i\in W}m_i\delta_{s_i}$.
For any nodal vector $v$ and sufficiently small signed $u$,
\begin{equation}\label{eq:uppernodal}
 B(x+uv)-B(x)\le u\sum_i m_i v_i+Lu^2\|v\|^2 .
\end{equation}
At this $x$ take a subsequence realizing $B(x)$ and near-optimal
sectors with convergent scaled degrees as above. Translating one
sensor by $u$ preserves its dummy pressure by degree balance and
adds $uk$ to the sector rate. Use the same sectors for comparison
at the translated parameters. In \eqref{eq:uppernodal} put $v_i=1$
on this sensor and zero elsewhere. The left side is at least
$u\bar k$ by the choice of subsequence. Both signs of $u$ give
\[
                  \bar k_W=\mu_W(J_W).
\]
Thus the masses count precisely the powers left after removing
private row degrees. For $k_*=\sum_{\rm new}\bar k_W$ and $P_x$
the largest perturbed peak we get
\begin{equation}\label{eq:Bpeak}
       B(x)\le P_x k_*,\qquad k_*=2L\sum_i x_i .
\end{equation}
Indeed lower each new sensor by its own peak. The zero read makes
the increment zero by Theorem~\ref{th:mask}. The order of the
clauses at zero is unchanged. The same sectors lose at most
$P_x k_*$ in the limit.

These masses also have a geometric bound. For sensors on one
output let $v_W$ interpolate nonnegative nodal values $v_i$.
Decrease their parameters simultaneously by $\epsilon v$ and
use \eqref{eq:uppernodal} with $u=-\epsilon$. The lost line length
in Lemma~\ref{lem:envelope} is at most $\epsilon$ times the largest
interpolant among sensors whose intervals contain $s$. Indeed only
a positive winning profile can cause a loss. The projection in
\eqref{eq:measure} and $\epsilon\downarrow0$ give
\[
 \sum_W\int v_W\,d\mu_W
     \le\int_{\cup J_W}\max_{W:s\in J_W} v_W(s)\frac{\dd s}{s^2}.
\]
In particular, on refining the meshes and shrinking the
perturbations, any weak limits have sum bounded by $\dd s/s^2$
on a common output. Test the interpolants of one continuous
nonnegative function on the intervals to see this. We use the
finite measures themselves, since the permissible tags can already
be chosen at their nodes.

\smallhead{Summing the savings}
At node $i$ put $D_i=\sum_p n_i(p)\Delta_p$. For a prime
on the combined list let $d_i(p)=n_i(p)\lambda_p$.
The degree paired with the active powers is
\begin{equation}\label{eq:activeincidence}
 \sum_i m_i\deg D_i
 =\sum_p\lambda_p\sum_i m_i n_i(p)
 \ge (h+r)k_* .
\end{equation}
We show that this pairing is bounded by the height of the chosen
integer sector. The local cost identity \eqref{eq:local-prime-cost} and
$\beta_p=c\lambda_p$ in \eqref{charge} allow exactly these
displacements.
Compare the original parameters $x$ with $x-cd(p)$ for small $c>0$.
At any point where an envelope drops, take an original winning
sensor $W$. The drop is at most
\[
       c\sum_{i\in W} d_i(p)\phi_i(s)
       \le c\max_{i\in W:\,\phi_i(s)>0}d_i(p)
\]
on this sensor. A maximizing node supplies a certificate there,
above its perturbed profile. Thus the integral in \eqref{eq:envelope}
is zero for $\lambda=c/t$.

Write $B_t(x)$ for the normalized geometric increment before the
upper limit. Uniformly in the admissible local evaluations,
\[
 \frac{\cH(A_t)-\cL(A_t)}{N_t}
 \ge R_{\cH}(x)-R_{\cL}(x)-o_t(1)
 \ge B_t(x)-B_t(x-cd(p))-\epsilon-o_t(1).
\]
The first inequality uses the identical sector scores. For the
second, put auxiliary masks of charge at most $\epsilon$ on the
earlier system before comparing. Their normalized cost on the
local side is nonnegative, and on the displaced geometric side it
is at most $\epsilon$, since their zero reads persist. The dummies
at $x$ agree locally and geometrically and the earlier geometric
pressure cancels. No auxiliary row enters $A_t$. In particular the sector on the
left is the integer sector chosen at the undisplaced geometric
parameters, common to all primes. Only the comparison of
pressures uses the prime-dependent certificates.

Take the infimum of the savings at each prime and sum. The first
ghost of \eqref{eq:wittadelic} bounds this sum by
$c\log\|A_t\|_{\rm E}/(tN_t)$. Use $R=r/2$ for the new sensors in
\eqref{eq:activation}. Pass along the chosen subsequence and let
$\epsilon\downarrow0$. At the displaced parameters the full
$\limsup$ dominates the subsequential one, so
\[
 \sum_p\frac{B(x)-B(x-cd(p))}{c}
 \le U+(h+r/2)k_*+e^{-r/2}\sum_{\rm new}\frac2S .
\]
By \eqref{eq:uppernodal} the left side is at least
$\sum_i m_i\deg D_i-cL\sum_p\|d(p)\|^2$. Send $c\downarrow0$ at
this fixed mesh. Substituting \eqref{eq:activeincidence} cancels
$hk_*$, leaving
\[
              \frac r2 k_*\le U+e^{-r/2}\sum_{\rm new}\frac2S .
\]
Use the first bound of \eqref{eq:Bpeak}. Let the ball shrink and $\tau\downarrow0$.
Since $P_x\to P_*$, this proves \eqref{eq:activation2}.
\end{proof}

\begin{corollary}[Different margins on different sensors]\label{cor:hetero}
Allow a log width $h_W$ and a positive margin $r_W$ for each
new sensor $W$ in Proposition~\ref{prop:act}. Use the same
certificate hypotheses separately with $h_W+r_W$.
For $P_W=a_WS_W$ and any $\gamma\ge\max_W P_W/r_W$,
\[
 B\le\gamma\left(U+\sum_W\frac{2}{S_W}
                   \log(1+\exp(-r_W+P_W/\gamma))\right).
\]
\end{corollary}
\begin{proof}
At the perturbed parameters retain the individual peaks in the
proof of \eqref{eq:Bpeak}. Lowering each sensor by its own peak gives
$B(x)\le\sum_W P_{W,x}\bar k_W$. In \eqref{eq:activeincidence}
retain $\sum_W(h_W+r_W)\bar k_W$. Take $R_W=r_W-P_W/\gamma\ge0$
in \eqref{eq:activation}. After the same displacement limit at
fixed mesh the width terms cancel and
\[
  \sum_W(P_W/\gamma)\bar k_W
    \le U+\sum_W(2/S_W)\log(1+e^{-R_W}).
\]
The total mass stays bounded as the perturbations shrink, by
the geometric bound with constant interpolants. The change
from $P_{W,x}$ to $P_W$ therefore costs $o(1)$. This proves the
claim. Taking a common $r$ and $\gamma=2P_*/r$ recovers
\eqref{eq:activation2}.
\end{proof}

\subsection{From the prime surplus to exact copies}
We give the scale argument because a local surplus alone does not give a
bound for \eqref{eq:excess}.

\smallhead{Low signals}
Set $\eta=\exp(-(\log m)^{C_0})$ with $C_0$ larger than all the exponents
in the size bounds and larger than one. Cover $S_i$ by logarithmic balls
of radius $\rho=\eta^3$ centered in $S_i$. Subdividing each
logarithmic interval gives $O(J_i+\rho^{-1}\log q)$ centers if
$J_i$ is the number of intervals. At each center $a$ use
\[
 W_a(s)=(1+\eta)v_i s-(v_i/\eta)|s-a|.
\]
Their maximum dominates $v_i s$ within log distance $\rho$ of $S_i$,
is positive only within $O(\eta)$ of it, and is bounded above there by
$(1+\eta)v_i s$. Indeed $|1-a/s|\le e^{2\rho}-1<\eta^2$ in the first
claim for some $a$, whereas positivity implies
$|1-a/s|<\eta(1+\eta)$. The existing read is $h_{K_i}$ since each
vertex holds the integer value and supplies a tap of intercept zero. For a nonnegative
homogeneous integrand $U_0$ of degree one vanishing on $s\le0$, polar
coordinates give
\[
 \int_{\{s\in S_i\}} U_0\,d\Lambda
       =|S_i|_{\log}\int U_0\,d\mu .
\]
Consequently the normalized increment is bounded by
\[
 \sum_i\int\left(\max_a W_a(s)-h_{K_i}(P)\right)_+\dd\Lambda(P)
       \le B_{\rm low}+o(n).
\]
Here we used Lemma~\ref{lem:envelope} relative to $h_{K_i}$ and
$\nu_t\le\Lambda$. The slope increase and thickening of $S_i$
cost $O(\eta v_i(\log q+J_i))$ per signal since $\int s_+\dd\mu=1$.
These errors sum to $o(n)$ by the size conditions and choice of $C_0$.

Raise all intercepts for $x_i$ together. Their total activation satisfies
\[
 \sum_{W\ {\rm on}\ x_i}\bar k_W\le
 \frac{2}{s_i}\int_{\{s>0,\,2v_i s\ge h_{K_i}\}}s\,d\mu .
\]
Indeed a sufficiently small common increase $\epsilon>0$ leaves
the dummies unchanged. It increases the envelope over $h_{K_i}$ by
at most $\epsilon$ and only where $s\ge s_i/2$ and $2v_i s\ge h_{K_i}$.
The bound follows by comparing the chosen sector, integrating
the indicator against $\Lambda$ and dividing by $\epsilon$.
On a ray with $s(\theta)>0$ the radial integral is
$\int_{s_i/(2s(\theta))}^\infty \dd r/r^2=2s(\theta)/s_i$. With \eqref{eq:angular} the sum of $(1+h_i)\bar k$ is at
most $2nm^{2+50\xi}$. In \eqref{eq:activation} take $R$ a sufficiently
large fixed power of $\log m$ and use $\log(1+e^{-R})\le e^{-R}$.
The sum of $\bar D_f$ is at most $n$ times a quasi-polynomial
by the number of centers and $\bar D_f\le2/s_i$. Thus one can take
\begin{equation}\label{eq:Ulow}
 U_{\rm low}\le nm^{2+60\xi},
\end{equation}
also in the presence of later sensors.

\smallhead{Transferring the test}
Fix $p\ge X/m^{5\xi}$. Call $\sigma>0$ eligible if $p\sigma$ is within logarithmic distance
$\rho$ of $L^\circ$. On a compact set of such coordinates the tag test
implies a certificate on $y$ of tag $m$ strictly above $3s/4$.
More precisely, for a closed eligible interval $J$ take
$D_0=s^{-1}(J)$ in the full compactification, including the
transverse points at infinity, and $g(P)=3s(P)/4$ in
Theorem~\ref{th:transfer}. At a target $\sigma=s(P)$
rescale every momentum by $1/\sigma$ and
choose $l\in L^\circ$ with $|\log(p\sigma/l)|\le\rho$. This rescaling preserves cuts and the closed addition
relation. A held residue function lifts to an integer function
held on the same vertices, by taking a fixed representative for
each value. Its support-function read supplies all tags, and scales
homogeneously. Fermat's congruence $x_i^p\equiv x_i\bmod p$ and
the Frobenius certificate rule give $x_i$ the first-tag profile
$\max_a W_a(ps)/p$. Where $ls/\sigma\in S_i$ we have
$ps=(p\sigma/l)(ls/\sigma)$, so this profile is at least $v_i s$.
Thus the initial implications at gap $3\sigma/4$ give \eqref{eq:target}.
Theorem~\ref{th:transfer} supplies simultaneous finite certificates with
arbitrarily small cost. This is \cite[Lemma 12.2]{OAI}.

\smallhead{Three groups of tents}
Fix $0<r_0<\log 2$ below one quarter of the uniform lower bound
on logarithmic lengths of components of $H$. A batch at scale $S$
uses one tent on each $y$,
\[
 W(s)=a s-C|s-S|,\qquad J_W=[Se^{-r_0},Se^{r_0}].
\]
Choose $C$ large enough that for every $1/16\le a\le1/2$ the
set $\{W\ge0\}$ lies in the interior of $J_W$. Fix
$0<c<\min(r_0/2,1/(32C))$. The three successive values of $a$
will be
\[
 a_0=1/2,\qquad a_1=1/4,\qquad a_2=1/16 .
\]
For $i=0,1$ a tent with $a=a_i$ on its core
$|\log(s/S)|\le c$ satisfies $W(s)/s\ge a_i-2Cc>a_{i+1}$,
since $|1-S/s|\le2c$. The first two groups have respectively
$B_0=b_{\rm init}$ and $B_1=\lceil(\log m)^2\rceil$ batches.
We keep the intervals disjoint within each group.

\smallhead{The first group}
Use the logarithmic centers of $b_{\rm init}$ consecutive components
of $X^{-1}H$. There are enough since $b_{\rm init}=o(\log m)$. Their largest
to smallest ratio is at most $\exp(O(b_{\rm init}))$, by the upper
bounds on lengths and gaps. Add these batches as one group. For
$s\in J_W$, the primes with $ps\in L^\circ$ satisfy
$p\ge X/m^{2\xi}$ and remain eligible on a closed neighborhood.
The transferred profile exceeds $3s/4$ whereas $W(s)\le s/2$.
Thus the prime divisor of certificates has degree at least
\[
 mS(X,Xs;L^\circ)\ \ge\ m\log q+\mathfrak b .
\]
By \eqref{eq:heights} we can take $r=\mathfrak b/2$
in Proposition~\ref{prop:act}. We have
\[
 P_*\le m^\xi/X,\qquad
 P_*\sum_{\rm new}S^{-1}\le nb_{\rm init}\exp(O(b_{\rm init})).
\]
Equations \eqref{eq:activation2} and \eqref{eq:Ulow} give a joint increment
\[
 O\left(\frac{n}{\mathfrak b}
    \left(\frac{m^{2+61\xi}}{X}
     +b_{\rm init}\exp\big(O(b_{\rm init})-\mathfrak b/4\big)\right)
     \right)=o(n).
\]
Here $(2+61\xi)(1/2-\delta)<1$. This is where the square-root
scale enters the arithmetic argument.

\smallhead{The two transitions}
For $i=0,1$, suppose the $B_i$ disjoint cores have been fixed.
Put $r_i'=c B_i/4$. For each batch in the next group take $S$
sufficiently small, with $X$ and all earlier data fixed.
Two sets of primes supply certificates throughout $J_W$.
\begin{itemize}
\item For $ps\in L^\circ$ the test gives $m$ tags, with limiting
sum $m|L^\circ|_{\log}\ge m\log q-m^{-2}$.
\item For $ps$ in one of the $B_i$ cores of half radius, the earlier
read and $y^p\equiv y\bmod p$ give tag one on $W_{\rm old}(ps)/p$.
It exceeds $W(s)$ by the strict bound on the old core. The half-radius
cores have total logarithmic length $cB_i$.
\end{itemize}
All earlier cores lie below $\min L^\circ$, so the ranges are disjoint.
The first certificate persists on a closed neighborhood by eligibility.
The second does so by the spare half radius. Both have a strictly
positive margin at fixed scale. By \eqref{eq:fixedscale} all sufficiently
small $s$ give at least half the second limiting sum and at least
$m\log q-1$ from the first range. Take $S$ small enough also to put
all primes above the test cutoff. The bounds hold simultaneously for
$s\in J_W$. Thus $r=r_i'$ is admissible in Proposition~\ref{prop:act}
by \eqref{eq:heights}, as $r_i'\ge c b_{\rm init}/4$.

The bound $U$ for the earlier contribution is independent of the new
scale by the degree estimates with $R=0$ on previous output sensors
and by \eqref{eq:Ulow} on low sensors. We may therefore make the
new interval disjoint from all earlier ones and impose
$SU\le ne^{-r_i'/2}$. The increment for this batch is
$O(ne^{-r_i'/2}/r_i')$ by \eqref{eq:activation2}. In particular
the entire intermediate group costs
\[
 O\left(n\lceil(\log m)^2\rceil\exp(-c b_{\rm init}/8)\right)=o(n).
\]
This uses $b_{\rm init}/\log\log m\to\infty$. Now
$r_1'=c B_1/4\ge 100\log m$ for all large $m$. Only finitely
many scales are chosen at each $X$. Uniformity of the prime
limit over those scales is unnecessary.

\smallhead{The final group}
For the last tents with $a=1/16$ choose a fixed $r_1>0$ so small
that on $|\log(s/S)|\le r_1$ one has $W(s)>0.8s/16$.
Choose an auxiliary prime $\ell$ so that
\begin{equation}\label{eq:ell}
                  3q^{6m}<\ell<6q^{6m}.
\end{equation}
Its existence for large $m$ follows from \eqref{eq:fixedscale}
with $s=q^{-6m}$ and the fixed open interval $(3,6)$.
Cover the circle of length $\log\ell$ by $O_q(m)$ of these last cores.
Shift each logarithmic center arbitrarily far left by an integer
multiple of $\log\ell$ to meet all preceding bounds on its scale.
The total increment is $O_q(nm\,m^{-50})=o(n)$. Only these last
batches enter the interpolation below.

\smallhead{Recovering exact integers}
In $\F_\ell$ the identity $\tte z^{\star\ell}=\tte z$ dilates a read $f$
to $\ell f(P/\ell)$. A read reaching $vs$ on a compact set of positive
horizontal coordinates covering modulo $\ell^\Z$ consequently allows a
copy at $vD$ with pressure cost $O(1/t)$ by Lemma~\ref{lem:frobread}. The last
step uses powers $0,\ldots,\ell-1$ and interpolation.

For $V=D/100$ put
\[
 \mathcal Z=[-q^{6m},q^{6m}]\cap\Z,\qquad
 \mathcal Z'=[-q^{6m}-q^{5m},q^{6m}+q^{5m}]\cap\Z .
\]
Give a fresh independent label $z\in\mathcal Z$ the masks from the final group
with the additional clause $V\cdot P$. On each core the first
two clauses both exceed $0.8s/16>s/100$, so the resulting profile
is exactly $V\cdot P$ there.
Reduction modulo $\ell$ is injective on $\mathcal Z$ by \eqref{eq:ell}.
For the comparison, take the three clauses $f,g,V\cdot P$
with the input in $f$ and private rows in the other two clauses.
The unique lowest clause at zero is $f$. After reducing, the
extra copy at $V$ costs $O(1/t)$ by Lemma~\ref{lem:frobread}.
In its presence the normalized increment of all masks is nonnegative,
by Theorem~\ref{th:mask}. The copy by itself costs
$|V|\log|\mathcal Z|$. Apply Lemma~\ref{lem:reduction} sectorwise
and cancel the identical dummy pressures, whose coordinate and sum
forms preserve all bases. Thus the original normalized geometric
pressure is at least $|V|\log|\mathcal Z|-o_t(1)$.

By \eqref{eq:heights}, $|y|\le q^{2m}$ for large $m$. Fix one output $y$
with $M\le2q^{2m}+1$ possible values. Take $B_*=m^3$ copies
and share one index $c=1,\ldots,B_*M+1$ at $O,V$ and all relevant
row and tap points. They lie on a bounded segment, so this costs $O_q(m)$
once. Give each copy an independent wire $z'\in\mathcal Z'$. Since
$(B_*M+1)q^{2m}\le q^{5m}$ for large $m$, every $z+cy$ belongs to
$\mathcal Z'$. The three-clause masks on $z'-cy$ cost only their dummy
pressures by the identity
\[
                   z'-cy=-c(y+Y)+cY+z'.
\]
Here $Y$ is the private row of the corresponding existing sensor
on $y$. Its two signals $y+Y$ and $Y$ have taps on $f,g$.
The classical index $c$ is held at every such tap point and at
the row, so multiplication by $c$ preserves these tap profiles.
The wire supplies the third read $V\cdot P$ on $z'$.
Use the maximum of this decomposition read with the zero read
of $z'-cy$ at $O$. The mask has negative value
at zero.

At $O$ restrict to $z'=z+cy$ and relabel by $z$. This map is
local since $O$ has $c$ and the full original label. Send every
index $c$ outside $V$ to the scalar $1$ only after this restriction.
The new mask inputs now equal $z$ and the original taps and
weights are independent of $c$. At $V$ set $v(u)=(1,u,\ldots,u^{M-1})$. Choose the Lagrange
weights $a_c$ for evaluation at zero from the distinct nodes $1/c$,
$1\le c\le B_*M+1$. Use the single local map
\[
     (c,z'_1,\ldots,z'_{B_*})\longmapsto
           a_c\bigotimes_{j=1}^{B_*} v(z'_j/c)
\]
on basis labels. Summing over $c$ evaluates the vector polynomial
$\bigotimes_j v(y_j+r z_j)$ at $r=0$, since its degree is at most
$B_*(M-1)$. Its coordinates are first ghosts of the eñe products
$\bigs_j\tte{y_j+r z_j}^{\star e_j}$, $0\le e_j<M$.
Thus one set of weights recovers all powers together. Vandermonde
inversion on the possible values of each $y_j$ gives the exact label.
The independent system on $z$ has been recovered as well. Write $R,R'$
for the pressures without and with the output leg, and $C,C_{\rm dum}$
for the independent system and its dummies. Additivity gives
\[
 B_*(R'+C)\le B_*(R+|V|\log|\mathcal Z'|+C_{\rm dum})+O_q(m).
\]
Subtracting the lower bound for $C-C_{\rm dum}$ and dividing by $B_*$
bounds the limiting cost per output by
\[
 |V|\log(|\mathcal Z'|/|\mathcal Z|)+O_q(m/B_*)
       =O_q(q^{-m}+m^{-2}).
\]
This is the interpolation of \cite[Section 12.3]{OAI}, written in first ghosts.

All these local changes in the interpolation act in every sector
with unchanged degree indices. Thus the comparison is of pressures,
by Lemma~\ref{lem:tensorsector}, and remains valid after other exact
outputs have been appended. Summing over the $n$ outputs loses $o(n)$.

The interpolation maps just used are rational. Their denominators
need not be units at $q$. The resulting system with the exact
output basis labels is defined independently over the integers,
and the preceding comparison bounds its geometric pressure.
Only now reduce the coefficients of that system modulo $q$. At this point the new output
legs are exact. Extract the low residues with the prime-field read lemma
at $q$ using $S_i$, and delete all masks. Their normalized increments
are nonnegative. In detail let $R_t^{\rm ex}$ denote the
characteristic-zero pressure with sensors and exact outputs and
let $C_{t,{\rm dum}}$ be the sum of all sensor dummy pressures.
The reduction inequality on each sector, equality of the dummies
and the finite list of Frobenius reads give
\[
 \mathsf J(T^+)\ \le\ R_t^{\rm ex}-C_{t,{\rm dum}}+O_X(1/t).
\]
The constant may depend on all data at this $X$. Take the upper
limit as $t\to\infty$ and bound it by the sum of the finitely many
upper limits at this $X$. The low sensors, the three groups
and the exact output interpolation give for every
admissible family
\begin{equation}\label{eq:upper}
 \mathsf J(T^+)\le\cH(T)+B_{\rm low}+o(n),
 \qquad \limsup_{X\to\infty} e(T)\le0.
\end{equation}

\addtocontents{toc}{\protect\tocgroup{The digit construction and the lower bound}}
\section{Finite reads in the typical summand}\label{sec:finite}
We turn to the opposite estimate. It needs only the band geometry and
the large fixed prime $q$. Put $G_e=\Z/q^e\Z$. Throughout this section
the label at $O$ may also control arbitrary extra tensor factors.
A finite read of $x\in G_e$ with profile $F=\min_i h_{K_i}$, $O\in K_i$,
sums over all tuples of shares $\sum u_i=x$, recording the full tuple at
$O$ and $u_i$ on $K_i$. By Proposition~\ref{prop:digits} the exact
constraint is an ordinary series product
\[
             \prod_i\Phi_e(u_i)=\Phi_e(x).
\]
Changing to these series is a local permutation of basis labels. In
particular it preserves the value of the tensor functional. For a
vector of signals we make a separate choice of shares in each
lane, keeping every choice at the centre $O$. The signals themselves
may all depend on the same initial label.

\subsection{The geometry of a finite read}\label{sec:finitegeometry}
The labels just used are the points fixed by Frobenius in a tower
of smooth affine groups. Write $W_e$ for the additive group of
the typical summand $H_e$ of Proposition~\ref{prop:digits}. On
an $\F_q$-algebra $R$ its points have the form
\[
 W_e(R)=H_e(R),\qquad
 U=\prod_{i=0}^{e-1} E(x_i Z^{q^i})\pmod{Z^{q^e}} .
\]
Here $(x_0,\ldots,x_{e-1})$ are the typical Witt coordinates
(cf.\ \cite[Proposition~1.10]{Hess}). The coefficient coordinates
$c_i(U)=[Z^{q^i}]U$ also parametrize the underlying affine space.

Write $V U=U(Z^q)$ and let $\sigma$ raise coefficients to the
$q$th power. In the additive notation for ordinary product we have
$[q]=V\sigma$ with the appropriate truncations. The equations
$x_i^q=x_i$ define a finite étale constant subgroup, since each
polynomial splits into distinct linear factors over $\F_q$.
Proposition~\ref{prop:digits} identifies it with $G_e$.
A read of $x$ on $d$ sets is the fibre above $x$ of addition
$G_e^d\to G_e$, a torsor under $G_e^{d-1}$. A known decomposition
of $x$ supplies a section and translates the fibre to that of zero.

Dilation $\delta_s  U=U(sZ)$ has weight $q^i$ on $x_i$ and $c_i$.
Write $\mathbb G_a(d)$ for the additive line with weight $d$.
Truncation gives the equivariant extension
\[
 0\longrightarrow\mathbb G_a(q^j)
   \longrightarrow W_{j+1}\longrightarrow W_j\longrightarrow0
 \qquad(j\ge1)
\]
where the kernel coordinate $z$ represents $E(zZ^{q^j})$.
For the section $s_j$ adjoining a final zero coordinate the
defect $s_j(u)+s_j(v)-s_j(u+v)$ lies in this kernel. Associativity makes the defect a symmetric
polynomial cocycle of weight $q^j$. On the line $V^{j-1}W_1$ it is
\[
             \frac{u^q+v^q-(u+v)^q}{q}\pmod q ,
\]
where the division is in $\Z[u,v]$. This follows by comparing
ghosts $1,q$ before reduction and applying the additive map
$V^{j-1}$. The extension cannot split as groups. On $\F_q$-points
a splitting would give a section of $\Z/q^{j+1}\to\Z/q^j$, whereas
every lift of $1$ has order $q^{j+1}$. A choice of ordinary digit
representatives gives another section on the fixed points. Its
carry differs from the Witt cocycle by the coboundary of the
difference of the sections. This explains why one can change
coordinates while the carry itself must still be accounted for.

\subsection{The cost of sharing a residue}
A profile here is a nonnegative continuous positively homogeneous
piecewise linear function with finitely many pieces. It is the
minimum of a list of supports of polytopes containing $O$.
Indeed take directional derivatives at $O$ in the minimum of
convex profiles from Lemma~\ref{lem:taps}, retaining only clauses
vanishing at $O$. Their derivatives are nonnegative maxima of
linear forms, so one can include zero.

Write $B(K_1,\ldots,K_d)$ for the value of the independent
zero-input read, its \emph{baseline}. Subtract it when reporting
the normalized increment of a read. Set $h_i=h_{K_i}$ and
$F=\min_i h_i$. We prove the cyclic case of the abelian code formula
\cite[Theorem A.1]{ATG} for these shares. The argument works
in both characteristics without dividing by the order of the group.

\begin{lemma}[Sharing formula]\label{lem:baseline}
For $\cH$ or $\mathsf J$ and a finite cyclic group of order $M$,
\begin{equation}\label{eq:base}
 B(K_1,\ldots,K_d)=(\log M)\int\left(\sum_i h_i-F\right)d\mu.
\end{equation}
The normalized increment depends only on $F$, is nonnegative, and
increases by at most $(\log M)\int(G-F)_+\,d\mu$ when $F$ changes
to $G$. Joint increments are convex under independent nonnegative
dilations of the profiles. For a fresh uniform label held on $K$
the increment is $(\log M)\int(F-h_K)_+\,d\mu$.
\end{lemma}
\begin{proof}
Whenever the input is already a sum of signals held on the respective
$K_i$, division of each share by its known factor in the series
representation separates out the baseline. Equivalently subtract
the known summands in the group. This works also for an arbitrary
cyclic group. Dilation of any lists about $O$ gives joint convexity
by Lemma~\ref{lem:motion}, since the subtracted values are linear in
their scales. If the input is held on a neighborhood of $O$, its
increment is zero at all small scales and thus nonnegative. For an
arbitrary input first put copies at the vertices of a small square
about $O$ and let it shrink, using \eqref{eq:move}. Enlarging the
polytopes can only increase the normalized cost. Append both reads
in either order. The smaller is free after the larger, and the larger
has nonnegative increment after the smaller.

\smallhead{One induction for both bounds}
The case $d=1$ is immediate. Write $g=\min_{i<d}h_i$. Let $D$ be
the normalized increment for reading a fresh last share, held on
$K_d$, by the first $d-1$ holdings (negate the share). Thus
\[
 D=B(K_1,\ldots,K_d)-B(K_1,\ldots,K_{d-1})-(\log M)W(K_d).
\]
We claim $D=(\log M)\int(g-h_d)_+\,d\mu$, which gives
\eqref{eq:base} by induction.

For the upper bound enlarge each earlier holding to
$\conv(K_i\cup K_d)$. The first $d-1$ shares now form independent
diagonals, since their sum supplies the last one on $K_d$.
By induction the baseline subtracted for these enlarged holdings
cancels their total width except for the minimum of their supports,
$\max(g,h_d)$. This gives the claimed upper bound by monotonicity.

For the lower bound, if $g$ is convex shrink every earlier holding
to the polytope with support $g$. Their sum is then held there, and
all but one summand separate as independent diagonals by a change
of coordinates. The normalized increment is exactly the claimed
integral by the diagonal rule. In general the eñe product over
bases gives the required convex correction. With
$D_j=\tte{\exp h_j(P)}$ take $Z_0$ with support
\[
 h_{Z_0}=\lim_{n\to\infty}\frac1n\log\g n
 \left(\prod_{i<d}\bigs_{\substack{j<d\\j\ne i}}D_j\right)
 =\max_{i<d}\sum_{\substack{j<d\\j\ne i}}h_j=\sum_{j<d}h_j-g.
\]
Adding $Z_0$ to all holdings makes the minimum of the first $d-1$
supports convex. It leaves $g-h_d$ unchanged
and cannot increase $D$. Indeed the two subtracted terms together
gain $(d-1)(\log M)W(Z_0)$ by induction, whereas the first gains
at most this much. Place copies at all sums of vertices and use
subadditivity of placements from convexity and homogeneity.
The $Z_0$ placement alone carries $d-1$ independent labels.
This proves the claim and, taking $K_d=K$, the fresh-label formula.

Finally duplicating an entry in a list adds just an independent
diagonal, by taking the sum and one summand as new coordinates.
For lists $K_i,L_j$ realizing $F,G$ repeat to index both by $(i,j)$
and enlarge either to $\conv(K_i\cup L_j)$. The resulting profile
is $\max(F,G)$. Starting with the $K_i$, Lemma~\ref{lem:reveal}
charges at most the sum of the individual width increases times
$\log M$. Subtract the baseline change to get precisely the stated
upper bound on the increase. This proves independence of the list.
\end{proof}

\subsection{Free operations}
A value is \emph{known on $F$} if the following rules certify zero
normalized increment in $\mathsf J$ for its read on $F$, even in every
extension retaining the indicated copies and identities. On the
image of $\Phi_e$ these rules have the form

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Operation on known values & Guaranteed profile\\
\midrule
Ordinary product $UV$ & $\min(f,g)$\\
Eñe product $U\star V$ & $f\square g$\\
Ordinary integer power or fixed eñe multiplier & $f$\\
Two reads of the same $U$ & $\max(f,g)$\\
\bottomrule
\end{tabular}
\end{center}
Here $U,V$ have profiles $f,g$. Holdings give the corresponding
support, constants are known everywhere, and any additive group
homomorphism may be applied sharewise. Profiles can be decreased
by Lemma~\ref{lem:baseline}. These rules are proved by first
adjoining the input reads for free and using the shares as copies.
If the conclusion is then free, reversing the order and using
nonnegativity proves it was free in the original context. This argument
applies after every permitted extension. For ordinary products
concatenate the share lists. For the
product rule distribute over the two lists of shares. The pairwise
products are held on the intersections, and
$h_K\square h_L=h_{K\cap L}$ by \eqref{eq:matching} at zero
intercepts. Finite minima commute with the infimum. The maximum
rule follows from the next comparison.

\subsection{Interpolation along one eñe dilation}
We give a one-variable proof of the comparison in
\cite[Lemma~6.5]{OAI}.
For $k=\F_{q^m}$ put $E=\overline{\cP_q}$,
$\delta_s U=\tte s\star U=U(sZ)$ and $c_i(U)=[Z^{q^i}]U$. Given an
$\F_q$-basis $b_1,\ldots,b_m$ of $k$, encode $r\le m$ copies by
\begin{equation}\label{additive}
 G_e^r\longrightarrow
 H_e(k),
 \qquad a\longmapsto\prod_{j=1}^r \delta_{b_j} E^{a_j}.
\end{equation}

\begin{lemma}\label{coeff}
The encoding is additive and for $r=m$ is onto. On the $r$-copy
image the monomials in $c_0,\ldots,c_{e-1}$ of individual exponents
below $q^r$ form a basis of all $k$-valued functions.
\end{lemma}
\begin{proof}
Idempotence and \eqref{eq:lead} give additivity into $H_e(k)$.
After the lower digits are fixed, varying the $i$th digits $d_j$
translates $c_i$ by $-(\sum_j d_j b_j)^{q^i}$, with no change to
earlier coefficients. Thus each successive coordinate takes $q^r$
distinct values. Ordinary Vandermonde inversion, last coordinate
first, proves the basis assertion and the encoding is injective.
By Proposition~\ref{prop:digits},
$|H_e(k)|=|k|^e=q^{me}$. Thus the encoding is onto for $r=m$.
\end{proof}

\begin{proposition}\label{marginal}
For a tuple over $G_e$ available at $O$, appending a new list of
integer linear forms to an old list increases $\mathsf J$ by at most
the increase for a fresh unrestricted tuple. Count the nonzero
forms $L$ in both lists with their prescribed repetitions.
For $r$ copies under comparison it suffices to add
\[
 c=\left\lceil\log_q\sum_L\frac{|\operatorname{im} L|-1}{q-1}\right\rceil
\]
extra fresh copies, with $c=0$ for empty lists. Images here are
taken on the unrestricted tuple.
\end{proposition}
\begin{proof}
Write $A_0,A_1$ for the original context with the old list and
then both lists, $F_0,F_1$ for their fresh counterparts. Work over
the algebraic closure as in Lemma~\ref{lem:reveal}.
Use \eqref{additive} with $m=r+c$ to encode the $r$ given copies
by $X$ and the $m$ fresh copies by $Y$. For $|\operatorname{im}L|=q^a$
divide the output and coefficients by $q^{e-a}$, a bijective
relabeling of the output in $G_a$. Thus $L(X)$ denotes the product
of the corresponding ordinary powers at precision $Z^{q^a}$.

Use the moment basis of Lemma~\ref{coeff} at precision $a$ on
$L(Y)/\delta_\lambda  L(X)$ at each old form and on $\delta_{\lambda^{-1}} L(Y)$
at each new form. At $O$ retain $X$ and
send $Y$ to each output tuple $U$ in the $r$-copy image with matrix entry
\[
             \sum_{\substack{s\in k\\Y=U \delta_s  X}}
                    \bigl(1-(\lambda-s)^{|k|-1}\bigr).
\]
Every such $Y$ occurs by surjectivity and stability under dilation.
Geometrically, $s\mapsto U \delta_s X$ is a translate of the dilation
curve in $W_e$ from Section~\ref{sec:finitegeometry}. The functions
$c_i$ have the weights computed there. On $k$ the weight in
parentheses is the indicator of $\lambda=s$.
For a polynomial $P$ of degree less than $|k|$ in $s$, we have
\[
  \sum_{s\in k}\bigl(1-(\lambda-s)^{|k|-1}\bigr)P(s)=P(\lambda).
\]
For coefficients in $k$ this follows by evaluating both sides
at every $\lambda\in k$. The identity on monomials then extends
linearly to coefficients in $k(\lambda)$. Thus poles at $\lambda=0$
in the moment maps cause no difficulty, and repeated points on the
curve are counted with their individual interpolation weights. Along the curve $L(Y)=L(U)\delta_s L(X)$, so an output
coefficient $c_i$ has degree at most $q^i$ in $s$. Every product
of moments has degree at most
$(q^r-1)\sum_L( |\operatorname{im}L|-1)/(q-1)<|k|$.
Interpolation therefore leaves the moments of $L(U)$ at old forms
and of $L(X)\delta_{\lambda^{-1}} L(U)$ at new ones.
The output is now regular at $\lambda^{-1}=0$. Specialize there by
Lemma~\ref{sp:field} and invert the moment bases to get
\[
 A_0^{\otimes r}\otimes F_1^{\otimes(r+c)}
       \ \rightsquigarrow\ A_1^{\otimes r}\otimes F_0^{\otimes r}.
\]
Monotonicity, division by $r$ and passage to the limit prove the result.
\end{proof}

\smallhead{Combining two profiles}
Let the lists be $K_i$ and $L_j$ and let $M_{ij}=\conv(K_i\cup L_j)$.
All shares in different reads are independent conditional on their
common sum $x$. For fresh unrestricted $x$ the two lists, after
negating the second, form one zero-sum list. Subtract their separate
baselines in \eqref{eq:base} to obtain
$(\log|G_e|)\int\max(f,g)\dd\mu$. A single read on the $M_{ij}$
has exactly this normalized cost. If made first, its matrix of
shares has row sums held on $K_i$ and column sums held on $L_j$.
Thus both original reads are free after normalization. Indeed
subtracting these known sums translates each independent list
bijectively to its own zero-sum list. It follows by subtraction
that adding the matrix read last costs just its baseline.

For general $x$ apply Proposition~\ref{marginal} to $x$ and all
but one share of each of the three lists, recovering each last
share as the difference from $x$. Use the first two lists as old
forms and the matrix as new forms. The extra independent central
variables for the matrix can be adjoined at $O$ before the
comparison. Their unrestricted sum has a left inverse by projection
to one assignment, so this costs zero. For the fresh tuple these
variables parametrize exactly the three independent reads just
analyzed. The baseline subtracted on both sides is the same, proving
the maximum rule in all contexts.

\smallhead{Equivalent reads}
Suppose two vectors $x,x'$ over $G_e$ have difference known on
$F$, in the sense above. Then their joint lane costs for reading
$x$ or $x'$ on $F$ agree. Indeed put both lists of shares on the
same holding sets, using fresh choices for the second list. Once
$x$ has been read, the sum of its shares makes it known on $F$.
The known difference persists, so the second read costs exactly
its baseline. The reverse order yields the same joint tensor and
the same baseline for the last read. Subtracting proves equality.
This is the comparison used in Section~\ref{sec:assemble}. It does
not require a local identification of the two separate tensors.

\section{Probes and Frobenius on a shell}\label{sec:probes}

A probe may reach its best depth at a different radius in each
direction. A telescoping argument for eñe powers gives both comparisons
of \cite[Section 8]{OAI}, with the full orbit of radii on each side.

\subsection{Polynomial signals in the first truncation}
Let $T$ be a centered label tensor over $\F_q$ with label set $I$.
Call the elements of $\F_q^I$ genuine signals. We also use polynomial
rings over this algebra. In any such ring $A$ put $E=\overline{\cP_q}$.
The following single map handles both polynomial operations and
recovery of finite labels,
\begin{equation}\label{eq:qjet}
 \Psi(x)= E\star\tte x = E(xZ)
      =\sum_{d=0}^{q-1}\frac{(-xZ)^d}{d!}\pmod{Z^q}.
\end{equation}
Indeed, only the linear term in the exponent of \eqref{eq:AH} contributes
below degree $q$. Thus $\Psi(x+y)=\Psi(x)\Psi(y)$.
Idempotence of $E$ gives $\Psi(xy)=\Psi(x)\star\Psi(y)$, and
$-[Z]\Psi(x)=x$. This extends $\Phi_1$ to the polynomial algebra.
For $h=q^j$, $j\ge0$, the operation
$\Psi(x)^{\star h}=\Psi(x^h)$ is additive there. It fixes every genuine
signal. In particular it fixes $x=u+(x-u)$ for genuine $x$ and formal
$u$, even though it need not fix either part.

A \emph{probe} $(x,f)$ requests a genuine signal with a bounded
nonnegative continuous piecewise affine profile $f$ vanishing on a
neighborhood of $O$. All subdivisions are finite. A \emph{depth} for
a signal after a list $\mathcal L$ of probes is a nonnegative continuous
piecewise affine lower bound derived in finitely many steps as follows.
Depths can grow at infinity and can be positive at $O$.
\begin{itemize}
\item Holding $x$ on $K\ni O$ supplies $h_K$, a probe supplies its
profile, and zero has arbitrary depth. One may decrease a bound or
take the maximum of several bounds for the same signal.
\item With depths $f,g$ for $x,y$, a linear combination has depth
$\min(f,g)$, the product has depth $f\square g$, and $x^h$ has depth
$hf(P/h)$ for $h=q^j$. Here the last two operations are eñe
multiplication and eñe powering in \eqref{eq:qjet}.
\item From depth $f$ for $x$ and $\min(f_1,f_2)\le f$ one may pass
to $A[u]$, assigning $u,x-u$ the depths $f_1,f_2$. Each such split
uses a new indeterminate. All identities are in the resulting ring.
\end{itemize}

Choose a continuous positively homogeneous piecewise linear
$\rho$ positive off $O$. Write $\mathcal D=\{1\le\rho(P)\le q\}$
and for $P\ne O$ put
\[
                  f^*(P)=\sup_{j\in\Z}q^{-j}f(q^jP).
\]
For a homogeneous $H$, $H^*=H$. As $d\Lambda(qP)=q^{-1}d\Lambda(P)$,
an integral over $\mathcal D$ of a function $u$ satisfying
$u(qP)=qu(P)$ is independent of the choice of $\rho$.

\begin{theorem}[Probe comparisons]\label{th:probe}
There is a finite cost $C(\mathcal L)$ invariant under reordering,
zero for the empty list and jointly convex under independent positive
scalings of the probe profiles. If a genuine $x$ has depth $g$ after
$\mathcal L$, then
\begin{equation}\label{eq:probe-cost}
 0\le C(\mathcal L,(x,f))-C(\mathcal L)
                    \le \int(f-g)_+\,d\Lambda .
\end{equation}
When $f=0$ on $\rho\le1$, another upper bound is
$\int_{\mathcal D}(f^*-g)_+\,d\Lambda$.

Write $J_x((F_i))$ for the joint normalized increment in $\mathsf J$ of
finite reads of $x_i$ on homogeneous profiles $F_i$ over $\F_q$.
Then
\begin{equation}\label{eq:probe-finite}
 C((x_i,f_i)_i)\le J_x((F_i))+\sum_i\int_{\mathcal D}(f_i^*-F_i)_+\,d\Lambda.
\end{equation}
Conversely, suppose $x_i$ have depths $g_i$ after $\mathcal L$.
Let $T'$ add copies of $x_i$ on finite sets $S_i$, and put
$H_i=h_{S_i\cup\{O\}}$. Then
\begin{equation}\label{eq:probe-shell}
 \mathsf J(T')-\mathsf J(T)\le C(\mathcal L)+
 \sum_i\int_{\mathcal D}(H_i-g_i^*)_+\,d\Lambda .
\end{equation}
\end{theorem}

\subsection{Exact masks and derived depths}
\begin{proof}[Proof of Theorem~\ref{th:probe}]
\emph{Exact realization.}
Write $f=\max_a\min_b L_{ab}$ with affine $L_{ab}$ by
Lemma~\ref{lem:taps}. Append to each minimum the convex clause
\[
                 U(P)=B\|P\|_\infty-A.
\]
Choose $A>0$ with $-A$ strictly below every $L_{ab}(O)$ and then
$B$ so large that $U\ge f$ wherever $f>0$. This is possible by
boundedness and the gap around $O$. In each minimum $U$ is the
distinguished lowest clause at zero and the remaining clauses are
affine. Thus each minimum gives a legal mask. Their maximum together
with the zero read is exactly $f$.

At scale $t$ let $C_t(\mathcal L)$ be the $\mathsf J$ pressure with these
masks, less all dummy pressures and $\mathsf J(T)$. The envelope comparison
of Section~\ref{sec:press} makes it independent of the chosen realization
and places it between zero and $\sum_{(x,f)\in\mathcal L}\int f\,d\Lambda$,
finite by \eqref{eq:measure}. Put $C=\limsup_{t\to\infty} C_t$.
For each probe scale all its mask placements and scores together.
The sector degrees and coefficients are unchanged. Sector rates
are convex by joint convexity of placement, and hence so is their
supremum in this unmarked system. Each dummy pressure scales linearly
by homogeneity. The convexity inequality survives the upper limit.

\smallhead{Realizing a depth proof}
Fix $t$ and a finite derivation. We can obtain simultaneous reads
within any prescribed uniform loss by adjoining masks of zero
normalized cost. The initial reads are exact. Linear combinations,
alternative expressions and decreases of bounds preserve a common
error. Suppose now the available read is at least $f-\epsilon$.
For a split, write $f_1,f_2$ as minima of convex clauses. Make a
single mask from both lists, decreasing the affine intercepts by
generic amounts in $(2\epsilon,3\epsilon)$ to avoid ties at zero.
Its profile is below the available read by at least $\epsilon$,
so Theorem~\ref{th:mask} gives zero normalized cost. Summing the
shares in each list realizes the two requested reads within
$3\epsilon$. Substitution for $u$ preserves all polynomial identities.

The same procedure with just $f$ decomposes the signal into summands
read by taps on convex clauses of minimum at least $f-3\epsilon$.
Apply this to both operands. Multiplying all pairs of summands gives
a read on $f\square g-6\epsilon$ or better by Lemma~\ref{lem:taps},
since finite minima commute with the infimum over splittings and all
clauses are bounded below. For an $h$th power, additivity of the
Frobenius operation in \eqref{eq:qjet} leaves just the individual
$h$th powers. A tap at $(V,b)$ then gives $(V,hb)$, with the same
rescaled convention as in Section~\ref{sec:press}. This proves the
dilation rule with error at most $3h\epsilon$. Only finitely many
error multipliers occur, so the final loss can be made arbitrarily small.

These auxiliary masks remain free in the presence of further probes
of genuine signals, since their prerequisite reads persist. They can
therefore be used on both sides when computing a marginal cost.
For a final loss $\delta$ the available envelope for $x$ dominates
$\max(0,g-\delta)$. The mask inequality, summed over the exact
realization of $f$, bounds the increase by
$\int(f-\max(0,g-\delta))_+\,d\nu_t$. The integrand is bounded by $f$.
First let $\delta$ tend to zero and use $\nu_t\le\Lambda$, then take
upper limits to obtain \eqref{eq:probe-cost}.

\smallhead{Telescoping the eñe powers}
Assume $f=0$ for $\rho\le1$. Request in succession the profiles
\[
        f_n=\min(f,a_n),\qquad a_n=(q^n-\rho)_+,\qquad n=1,2,\ldots
\]
with $f_0=0$. Fix $P\in\mathcal D$ and put $b_j=q^{-j}f(q^jP)$,
$M_j=\max(g(P),b_0,\ldots,b_{j-1})$ for $j\ge0$.
At $q^jP$ the $n$th request matters only if $0\le j<n$.
There $g$ supplies $q^jg(P)$, and for $0\le k<j$ the
$q^{j-k}$th eñe power of the earlier $f_{n-j+k}$ supplies
$\min(q^jb_k,a_n(q^jP))$ by the exact scaling of the cutoffs.
Thus at this point the integrand charged in \eqref{eq:probe-cost}
is bounded by
\[
 (f_n-q^j M_j)_+-(f_{n-1}-q^j M_j)_+ ,
\]
since $f_{n-1}$ too is available. Only finitely many powers are
needed at each step. Sum first in $n$ and then over shells.
The first sum gives $q^j(M_{j+1}-M_j)$, whose factor $q^j$
cancels the measure change. The second gives $(f^*-g)_+$ on
$\mathcal D$. This bounds the cost of $f$ itself, since after
$N$ requests the residual charge is at most
$\int(f-f_N)\,d\Lambda\to0$, and dropping requests cannot raise cost.

\smallhead{Adding the finite shares}
Compare the system containing both finite reads and probe masks in
two orders, subtracting both sets of baselines. If the finite reads
come first, the shares provide depth $F_i$ by their holding sets
and the sum identity. Apply the preceding bound, rescaling $\rho$
so that all $f_i$ vanish on $\rho\le1$. This gives the integral in
\eqref{eq:probe-finite} for any choice of shell by invariance.
In the other order fix any nonzero sector in $N$ copies of the masked
tensor. Its center retains the full label sequence. Add the finite
shares one copy at a time, keeping their indices separate from the
degree indices. Lemma~\ref{lem:baseline} applies even with the remaining
tensor conditioned on the central label. Thus the increase is at least
$N$ times the sum of the baselines, with unchanged scores. Taking the
pressure and upper limit proves \eqref{eq:probe-finite}.

\subsection*{Recovering copies from a shell}
First suppose $g_i\ge H_i$ on $\mathcal D$. With the probe masks
in place, apply Lemma~\ref{lem:frobread} at each destination with
$s=\rho$, $S=[1,q]$. The depth construction gives the required
uniform approximations, and its auxiliary masks stay free after
genuine taps or copies. Thus the copies cost $O(1/t)$ at scale $t$.
If made first, they leave the probe masks with nonnegative
normalized increment by Theorem~\ref{th:mask}. Consequently
$\mathsf J(T')-\mathsf J(T)\le C_t(\mathcal L)+O(1/t)$. Take upper limits.

For the general case put $u=q^{-J}\rho$, $J\ge0$, and request
\[
               f_i=\min\{H_i, B(u-1)_+, B(q^3-u)_+\}.
\]
Choose $B$ so $f_i=H_i$ throughout $q\le u\le q^2$. The case just
proved on this shell supplies all copies. To price the requests
use the preceding telescoping bound on $1\le u\le q$.
We have $f_i^*=H_i$ and, at $q^JP$ for $P\in\mathcal D$, forward
eñe powers supply $q^J\max_{|j|\le J} q^{-j}g_i(q^jP)$.
The change of scale cancels in the integral. Letting $J\to\infty$
by domination by $H_i$ proves \eqref{eq:probe-shell}.
\end{proof}

\section{Reflection and the cost of a permutation}\label{sec:mirror}

We prove the estimate of \cite[Theorem 16.1]{OAI}, for the fixed geometric
functional $\mathsf J$ over $\F_q$. There are two reductions in the proof.
The first ghost and the large-index limit in \eqref{eq:mtest} control equal
distances and preservation of old values. In the permutation argument an explicit bijection of
symmetric matrices supplies the required pairs of maps.

\begin{theorem}[Mirror bound]\label{th:mirror}
Let $T\ge1$ and let $K_0\subseteq K_1$ and $S$ be finite sets in
the plane. Assume the following conditions.
\begin{enumerate}
\item $O\in K_0$ and $K_0$ is in the closed upper half-plane.
For $s>0$ and $r\le-s$ we have $h_{K_0}(s,r)=0$.
\item For $s>0$ and $r\ge-Ts$ we have $h_{K_1}(s,r)=h_{K_0}(s,r)$.
\item $O\in S$ and $S$ is in the closed lower half-plane. The interval
$I$ spanned by its points on the horizontal axis contains $[-T,T]$
and the horizontal projection of $K_0$.
\end{enumerate}
Place independent diagonals $Y\in\F_q^n$ on $K_1$ and $\pi\in\mathfrak S_n$
on $S$. Write $C_n$ for the increase in $\mathsf J$ on copying $\pi Y$ at
$V=(-1,1)$, with $(\pi Y)_{\pi(i)}=Y_i$. Then the limit exists and
\begin{equation}\label{eq:mirror}
 \lim_{n\to\infty}\frac{C_n}{n\log q}
 \ \ge\ \int_{\{s>0,\ s<r\le Ts\}}(r-s)\,d\mu
 =\frac12\left(\sqrt2-\frac{T+1}{\sqrt{T^2+1}}\right).
\end{equation}
The same holds for polytopes by using their vertices and adding $O$
where required.
\end{theorem}

The geometric objective is to put $K_1$ and $V$ in two copies of
the plane sharing $S$. If the points $a=(0,1)$ in the two copies are
distance two apart, the upper strips over $I$ will lie on opposite
sides of a single Euclidean strip. We first give a way to impose
this distance while controlling one other tensor.

\subsection{The geometric input from SHTUKA I}

We recall exactly which metric facts enter the argument. They
hold over the coefficient field of the chosen evaluation. Let
$W(Z\mid B)=W(B\cup Z)-W(B)$ for $B\ne\varnothing$,
with commas denoting union. By the reveal inequality of
Lemma~\ref{lem:reveal} this increment decreases when $B$ grows.
For a pair of sites the width is their distance. In particular
$W(o\mid S)=0$ allows a copy of a label held on $S$ to
be adjoined at $o$ without cost.

By \cite[Lemma D.1]{I}, every spectral space admits a complete
geodesic spectral extension preserving all its tensor values.
Write $[x,y]_s$ for the point at fraction $s$ on the unique
geodesic. Values of a nonzero tensor are convex when all its
sites move on geodesics with constant speeds. In particular
distance is jointly convex. The stronger inequality we need is
\begin{equation}\label{gm:cn}
 d(z,[x,y]_s)^2\le
 (1-s)d(z,x)^2+s d(z,y)^2-s(1-s)d(x,y)^2,\quad 0\le s\le1 .
\end{equation}
By \cite[Lemma D.4]{I} this holds in the extension and the
rays obtained by rescaling any two segments at their common
initial point span a Euclidean sector in the pointed limit.
The sector may degenerate to a line or a point. By
\cite[Lemma D.5]{I}, on a convex Euclidean region the width
of a finite set is half the perimeter of its convex hull,
with the segment counted twice. This is the support-function
formula used in the original plane.

We use these results twice. We first interpret the cost of a
controlled vector as a distance. We then compare two copies of
the plane with a common set of control sites. In the second
step we must preserve an upper bound on one specified tensor
in addition to the distances. This is the role of the selection
lemma in Section~\ref{sec:tensor}.

\subsection{The cost of a vector chosen on the lower half-plane}
Place $v_1,\ldots,v_m\in\F_q^d$ at $a=(0,1)$, controlled by a label
on $S$. We claim that
\begin{equation}\label{eq:mcontrol}
 X=\sum_{c=1}^m\bigotimes_{z\in S}e_c\otimes v_c,\qquad
 M=\sup_{m\ge1,\ d\ge2,\ X\ne0}
       \frac{\mathsf J(X)-W(S)\log m}{\log d}=1 .
\end{equation}
The supremum includes all choices of vectors. It is at least zero
by a constant choice. Sending the selected vector from $O$ to $a$ on
a wire gives $M\le1$.

\smallhead{Realizing an upper bound for a distance}
On a finite plane set $B$ containing $S,a$, prescribe all values on
$B$ exactly as $\mathsf J$. Add one party $o$ and the upper bounds
\[
  W(S)\log2\ \text{ on }\ \Delta_{S\cup\{o\}}(2),
       \qquad M\log2\ \text{ on }\ E_{oa}(2).
\]
To check Lemma~\ref{lem:mselect}, a lower product $L$ is entirely on
$B$. An upper product is a tensor on $B$ times a diagonal and a wire
of the indicated forms, say of dimensions $m,d$. In a restriction
at exponent $j$, the map at $o$ is a linear form. On each direct
summand it pairs the $m^j$ labels with the $d^j$ wire indices,
giving exactly a family as in \eqref{eq:mcontrol}. For $d=1$ the
scalars can be applied on $S$. Thus if $u_*$ is the upper sum, the
ordinary sum bound gives
\[
             j\mathsf J(L)\le j u_*+W(B)\log C .
\]
Let $j$ grow. This verifies the product condition. The prescribed
value of the binary wire $E_{Oa}(2)$ supplies a positive lower bound.

Require \eqref{eq:mscale} on $B$ and use the nonnegative test
$L_F(\Delta_{S\cup\{o\}}(2))-L_F(\Delta_S(2))$. For the last test use
$D=L_F(E_{oa}(2))-M L_F(E_{Oa}(2))$. Each meets the prescribed
zero condition. The selected $F$ has $w_F(B)>0$, since otherwise
$D\le0$ forces the connecting wire to have width zero too.
Rescale by $W(B)/w_F(B)$. This preserves the planar values exactly
and gives
\[
                      W(o\mid S)=0,\qquad d(o,a)\le M.
\]
Take a pointed ultralimit based at $a$ along the finite sets $B$
ordered by inclusion, with an ultrafilter containing every tail.
The old points eventually occur and the added point remains bounded.
Apply \cite[Lemma~D.1]{I} to obtain a geodesic extension.

\smallhead{The direction of the added point}
Suppose $d(a,o)<1$. Choose $A=ha$ with $0<h<1-d(a,o)$ and put
$R=d(A,o)\ge 1-h-d(a,o)>0$. Take a pointed limit at $A$ at scale $1/\delta$ as
$\delta\downarrow0$. Write $u$ for the point represented by $A+\delta u$
in the old plane and $z_t$ for the point represented by
$[A,o]_{\delta t/R}$, $t\ge0$. Put
\[
             \gamma(u)=\tfrac12\bigl(|u|^2+1-d_\infty(u,z_1)^2\bigr).
\]
This is concave by \eqref{gm:cn}, since the Euclidean squared norm
has equality in that inequality. By the flat sectors of
\cite[Lemma~D.4]{I}, $\gamma$ is positively homogeneous and
\[
             d_\infty(u,z_t)^2=|u|^2+t^2-2t\gamma(u).
\]
Joint convexity of distance along the segments from $A$ to $a,o$
gives $d_\infty((1-h)a,z_R)\le d(a,o)<1-h$, hence $\gamma(a)>0$.
With $b=(1,0)$ and $c=b/2+\epsilon a$ we obtain
\[
 \gamma(c)\ge\tfrac12\gamma(b)+\epsilon\gamma(a)>|c|\gamma(b)
\]
for small enough $\epsilon>0$, since $|c|=1/2+O(\epsilon^2)$.

In the original space put $B=A+\delta b$, $C=A+\delta c$ and
$Z=[A,o]_{\delta t/R}$ for fixed $t>0$. The directions in which $C$
exceeds both $A$ and $B$ satisfy $r>0$, $|s|<2\epsilon r$.
For sufficiently small $\epsilon$ the support of $A$ there exceeds
that of $S$. Thus $W(C\mid A,B)=W(C\mid A,B,S)$ by the planar
formula. With $A,S$ present we can adjoin $o$ and hence $Z$ for
free. Submodularity now gives
\[
 W(C\mid A,B)=W(C\mid A,B,S,Z)
       \le W(C\mid A,B,Z)\le W(C\mid A,B).
\]
Computing the joint increment of $C,Z$ in both orders yields
$W(Z\mid A,B)=W(Z\mid A,B,C)\le W(Z\mid A,C)$.
Divide by $\delta$ and take the pointed limit. Each limiting triangle
lies in a flat sector, where its width is half its perimeter by
\cite[Lemma~D.5]{I}. Cancelling the common side gives
\[
 \sqrt{1+t^2-2t\gamma(b)}-1
 \le \sqrt{|c|^2+t^2-2t\gamma(c)}-|c|.
\]
Both sides vanish at zero. Their right derivatives give
$\gamma(c)\le |c|\gamma(b)$, a contradiction. Thus $1\le d(a,o)\le M$,
proving \eqref{eq:mcontrol}.

\subsection{A permuted wire and an explicit matching}

Take two copies of the plane identified on $S$ only, called pages.
To a tensor $U$ on their union associate $\mathcal T_n(U)$ in the
original plane. In $U^{\otimes n}$ permute the copies by the same
$\pi$ at every unshared point on the second page. Sum over $\pi$,
recording its label everywhere on $S$, and put the factors over
coincident coordinates at the same party, keeping separate slots.
Set
\[
 t_n(U)=\mathsf J(\mathcal T_n(U))-W(S)\log(n!).
\]
We give the properties of $t_n$ used below.

Local maps applied identically in all copies commute with permutation,
so $t_n$ is monotone. A tensor factor on one page alone contributes
exactly $n$ times its $\mathsf J$ value. For the second page use the
permutation label on $S$ to extend the permutation to every slot
of that factor. Simultaneous permutation then fixes its tensor power.

One can use any list of $l$ permutations with repetitions, recording
the list index and subtracting $W(S)\log l$. The result is at most
$t_n(U)$. Indeed a sum of $h$ tensors of common value $p$, with the
summand label on $S$, has value at least $p+W(S)\log h$. Revealing
the label on the full support $R\supset S$ gives a full direct sum,
of value $p+W(R)\log h$, at cost at most $(W(R)-W(S))\log h$.
Concatenate all left translates of the list. Each translate has the
same value since it acts by a fixed permutation on designated slots.
By the sum estimate the normalized value can only increase. Each
permutation occurs $l$ times, so the extra factor is an independent
$l$-diagonal on $S$ and cancels in the normalization.

The list of permutations preserving two blocks proves
$t_{k+l}(U)\ge t_k(U)+t_l(U)$. In a product of two independent
$n$-lane constructions, group $(\pi_1,\pi_2)$ by $\pi_2\pi_1^{-1}$.
For fixed relative permutation, undo it on the twisted slots of the
second factor. Each group gives the common permutation construction
of $U_1\otimes U_2$. The sum estimate implies
\[
              t_n(U_1\otimes U_2)\le t_n(U_1)+t_n(U_2).
\]
Sending the indices from $O$ via single-page wires bounds $t_n(U)$
above linearly in $n$. Consequently
$t(U)=\lim_n t_n(U)/n=\sup_n t_n(U)/n$ exists for $U\ne0$ and inherits
monotonicity, subadditivity and additivity with single-page factors.

\smallhead{The wire between the copies of $a$}
Write $E(D)=E_{a_1a_2}(D)$. We prove $t(E(D))=2\log D$.
The upper bound follows by routing via $O$. Suppose $D\ge2$.
Choose $X$ in \eqref{eq:mcontrol} with
$\mathsf J(X)\ge W(S)\log m+(1-\epsilon)\log d$.
By taking tensor powers we can make $d$ arbitrarily large.
A block of $b=\lceil\log_D(2d)\rceil$ lanes gives a wire of
dimension $D^b\ge2d$.

For each label $c$ put $P_c=v_cv_c^{\mathsf T}$.
Let $\mathcal R$ be the linear span of the $P_c$ over $\F_q$,
with $h=|\mathcal R|$. For $R\in\mathcal R$ take the $d$-row
matrix $A_R=[I_d\ R\ 0]$ at the first end, and for $R'\in\mathcal R$
take $B_{R'}=[R'\ I_d\ 0]$ at the second, padding to $D^b$ columns.
The map $R\mapsto P_c-R$ is a permutation of $\mathcal R$ and
\begin{equation}\label{eq:mtranslate}
                 A_R B_{P_c-R}^{\mathsf T}=R+(P_c-R)=P_c .
\end{equation}
This works also for a zero vector. It gives the matching directly.

In $X^{\otimes l}$ group words by their multiplicities of the
$m$ letters. At most $(l+1)^m$ groups occur. The ordinary sum
bound gives a group $X_*$ with
$\mathsf J(X_*)\ge l\mathsf J(X)-O(\log l)$ for fixed $X$.
Give every matrix $l$ blocks at its own end. Choose independently
for each of the $2h$ matrices a word from this group, using its labels
on the blocks. Match blocks of $R$ bearing $c$ on the first side
with those of $P_c-R$ bearing $c$ on the other, in occurrence order.
The multiplicities agree, and \eqref{eq:mtranslate} ensures each
target block is used once. Preserve lane order within blocks.

Use the resulting list on $n=blh$ lanes. The fixed matrix maps turn
a matched wire into $v_c\otimes v_c$, with the two factors in their
respective chosen positions. On $S$ the list index retains all $2h$
independent words, even for repeated permutations. Relabeling thus
gives $X_*^{\otimes 2h}$. Since the list length is at most $m^{2hl}$,
\[
 t_n(E(D))\ge 2h\big(\mathsf J(X_*)-lW(S)\log m\big)
       \ge 2hl(1-\epsilon)\log d-O(h\log l).
\]
Divide by $blh$, let $l\to\infty$, then $d\to\infty$ and finally
$\epsilon\downarrow0$. This gives the asserted equality.

\subsection{Unfolding the strips}

Fix any nonzero $U$ on the two pages. On finite parts of both pages
large enough to contain $S,a_1,a_2$ and the support of $U$, prescribe
all single-page values exactly. Give $U$ the upper bound $t(U)$ and
$E(2)$ the lower bound $2\log2$. A lower product consists of
single-page factors and one wire $E(2^k)$, so $t$ takes it to the
sum of the lower bounds. For upper products use subadditivity.
Applying $t$ to a restriction in Lemma~\ref{lem:mselect} gives the
product hypothesis on division by $j$, since the full $C$-diagonal
contributes a bounded term.

Require \eqref{eq:mscale} on both finite pages. Add the
nonnegative triangle test
\[
 L_F(E_{Oa_1}(2))+L_F(E_{Oa_2}(2))-L_F(E(2))
\]
and take $D=L_F(U)-t(U)L_F(E_{Oa_1}(2))/\log2$. The selection lemma
applies with the positive lower bound on $E(2)$. The exact-value
scales coincide on the two pages by their common diagonal on $S$,
whose planar width is positive. They cannot both vanish, by
connectivity. Rescaling and passing to the pointed ultralimit as before
gives, by \cite[Lemma~D.1]{I}, a geodesic spectral extension retaining
both planar functionals, in which
\[
                     d(a_1,a_2)=2,\qquad J_{\rm ext}(U)\le t(U).
\]
The extension may depend on $U$.

Write $p_i(x,y)$ for the point on page $i$. The axis interval $I$ is
shared by uniqueness of geodesics. On $I\times[0,\infty)$ the function
$d(p_1(x,y),p_2(x,y))-2y$ is convex, is nonpositive by routing along
a vertical through the axis, and vanishes at the interior point
$(0,1)$. It is therefore zero everywhere. The two vertical rays at
each $x$ join to a geodesic line $z_x(u)$, using page one for $u\ge0$.
For $p=p_1(x_0,y_0)$ in the upper strip,
\[
           d(p,z_x(u))^2-(x-x_0)^2-(u-y_0)^2
\]
is convex in $u$ by the squared-distance inequality. It is zero on
$u\ge0$, hence nonnegative on $u<0$. The reverse inequality follows
from the straight path through the common axis in the reflected
coordinates. The joined strips therefore form a flat Euclidean strip.

\begin{proof}[Proof of Theorem~\ref{th:mirror}]
Apply the construction to the $q$-diagonal $U$ on $K_1$ on the first
page and $V$ on the second. Its permuted tensor gives precisely the
extra copy of $\pi Y$, so
\[
 \lim_n\frac{C_n}{n\log q}
     =\frac{t(U)}{\log q}-W(K_1)\ \ge\ W(V\mid K_1)
\]
in this extension. Only $K_0$ need lie in the upper strip.
With $D_*=(T-1,0)$ in $I$, monotonicity and submodularity imply
\[
 W(V\mid K_1)\ge W(D_*\mid K_1)-W(D_*\mid K_1,V)
              \ge W(D_*\mid K_1)-W(D_*\mid K_0,V).
\]
The first term uses the original plane. In the second term $V$ has
reflected coordinates $(-1,-1)$. Thus the difference is the integral
against $\mu$ of
\[
 ((T-1)s-h_{K_1})_+
       -((T-1)s-\max\{h_{K_0},-s-r\})_+.
\]
It vanishes for $s\le0$, and also for $s>0,\ r\ge-s$. For $s>0$
and $-Ts\le r<-s$ both support functions vanish, giving $-s-r$.
Below this arc the second positive part is zero. Reflecting the arc
gives \eqref{eq:mirror}, whose integral is
$\tfrac12\int_1^T(u-1)(1+u^2)^{-3/2}\,du$.
The omitted tail is at most $1/(2T)$. Finally, copies on the convex
hull of a holding set are free by the reveal inequality, proving the
polytope assertion.
\end{proof}

\section{The digit estimate and its inputs}\label{sec:digit}
The remaining construction uses only the regularity of the bands in
Section~\ref{sec:bands}.
Fix a sufficiently large prime $q\ge1000$. Recall that $m$ is a power
of $q$. Write $\mathcal L=\log m$ and set
\begin{equation}\label{precision}
 N=\lceil C_N m\mathcal L^4\rceil,\qquad
 r_0=\lceil C_r\mathcal L^3\rceil,\qquad
 \gamma=q^{r_0}.
\end{equation}
The constants will be chosen in Section~\ref{sec:bounds}, first $C_r$
and then $C_N$. With $P=(s,r)$ define
\[
 \Omega=\{s>0,\ 2\le r/s\le3\},\quad
 \Omega_+=\{s>0,\ 1.9\le r/s\le3.1\}.
\]
Use the standard representatives $0,\ldots,q^e-1$ of $G_e$ for digits.
Every shift of $j$ places is multiplication by $q^j$, or equivalently
$V_{q^j}$ on the reduced series. Fix a sufficiently large constant $R_*$ after $q$. For $m\le j<N$ put
\[
 R_j=R_*(N-j)^4,\qquad \tau_j=R_j^{-1/2}.
 \qquad\text{Then}\qquad
 \sum_{j=m}^{N-1}\tau_j\le 2R_*^{-1/2}.
\]
The accuracy at the last digit is fixed. This will give a bounded
alphabet for the exact carry.
Use a finite-read profile $F=\min_i h_{K_i}$ with $O\in K_i$, satisfying
$F\le s_+$, $F=s$ on $\Omega$ and $F=0$ off $\Omega_+$. Write
$\Delta=\int_\Omega s\,d\mu$ and $I_F=\int F\,d\mu$.

\begin{proposition}[Individual digit at reduced precision]\label{in:digit}
For $m$ sufficiently large, each $m\le j<N$ and each such $F$, there
exists a centered tensor $T_j$ with low signals, an auxiliary integer
vector $o_j$ and a tagged integer vector $z_j$. Write $T_j^*$ for
$T_j$ with the low residue copies, of total allowance $B_j$. We may
take any sufficiently large number $n$ of lanes, with the threshold
allowed to depend on the fixed geometry. The following bounds are
uniform in $j$, $n$ above this threshold and the profile $F$.
\begin{enumerate}
\item In every test, $z_j\bmod p$ passes tag $m$ on $\Omega_+$ at $s=1$.
The low data satisfy the size bounds and cost at most $nm^{1+10\xi}$
in \eqref{eq:angular}.
\item $\mathsf J(T_j^*)\ge\cH(T_j)+B_j-O(n/R_j)$. In $T_j^*$ the joint normalized
increment of reading the $n$ coordinates of $o_j\bmod q$ on $\tau_j F$ is at least
$n(\tau_j\Delta\log q-O(1/R_j))$.
\item In $T_j^*$ the ratio
$\Phi_N(z_j)(V_{q^j}\Phi_{N-j}(o_j))^{-1}$
is known on $F$ in every extension preserving the given copies and
identities. This is the series of
$z_j-q^jo_j$ reduced modulo $q^N$.
\item The log width of $z_j$ is at most $j\log q+O_q(m\mathcal L)$
for $j<N/2$, and $j\log q+O_q(\log R_j)$ otherwise. We use
$\mathrm{polylog}(x)$ below for a bound by a fixed power of
$1+\log x$ times a fixed constant.
\end{enumerate}
\end{proposition}

\subsection{Successive coefficients at the digit prime}\label{sec:digitcontact}
Use the same cyclic group $G_e$ and idempotent $E$ as in
Section~\ref{sec:finite}. At each precision, ordinary multiplication
of the series $\Phi_e(a)$ adds the signals, and eñe multiplication
multiplies them. We only need the coefficient criterion
\begin{equation}\label{eq:contactread}
      a\equiv b\pmod{q^e}
       \quad\Longleftrightarrow\quad
      \Phi_N(a)\equiv\Phi_N(b)\pmod{Z^{q^e}}
          \qquad(1\le e\le N).
\end{equation}
For $e<N$ and $U=\Phi_N(a)/\Phi_N(b)$ satisfying this congruence,
\begin{equation}\label{eq:contactsymbol}
     -[Z^{q^e}]U=\overline{(a-b)/q^e}.
\end{equation}
Indeed, Proposition~\ref{prop:digits} gives the first assertion by
truncation. The second reads the coefficient of the graph
$Y=1-U$ at order $q^e$ by \eqref{eq:graphcontact} and
\eqref{eq:lead}. It vanishes if the contact has higher order
or if $U=1$. The symbol adds
under ordinary multiplication of series congruent to $1$ at the
preceding level. This will give a triangular rule for the carries,
including those arising from negative terms.

\smallhead{Plan of the construction}
We work at precision $N$ in both ranges. The integer splits of
\cite[Sections 15 and 17]{OAI}, use successive quotients of partial
products. All cuts in a semicircle can then use one alphabet,
removing a factor $\log(b+1)$ from the increase of log width
for a fan with $b$ sectors. A filtered product of $m$ factors
gives the low digit. For a high digit we use only $q$ factors and
retain the geometry of the last product. Section~\ref{sec:filtered}
proves the residue estimate for both constructions.
Section~\ref{sec:high} completes the high digit. In
Section~\ref{sec:assemble} each lift of the product constraint
will impose one new residue read by \eqref{eq:contactsymbol}.

\subsection{Integer shares and successive quotients}\label{sec:split}
All holding polytopes and all auxiliary polytopes in the splits
contain $O$. The old central label is retained together with the
complete tuple of new choices. Copies at points lost as vertices
when taking a convex hull are free by Lemma~\ref{lem:reveal}.
For polytopes containing $O$ write $U\vee A=\conv(U\cup A)$.
We may put copies of a signal held on $U$ at any finite list of
points of $U$ at zero cost, by the reveal inequality. This includes
the vertices of intersections needed for a calculation on several
signals. We say an extension has \emph{increment error} at most
$\varepsilon$ if, for a fixed nominal increase $b_0$, the unnormalized
increases of both $\cH$ and $\mathsf J$ lie in
$[b_0,b_0+\varepsilon]$ in every centered context retaining the
specified inputs and copies. Each new label ranges over its entire
alphabet independently of the old indices, with no change to the
older legs.

Here is the precise change-of-order observation. Write $T^A$ for
adding such an extension and $T^R$ for a read of signals depending
only on the old center. The fresh parameters for the two operations
are independent. After permuting local basis coordinates,
$(T^A)^R=(T^R)^A$. For $Q=\cH,\mathsf J$, the difference of the two read
increments is therefore
\[
 \big(Q((T^R)^A)-Q(T^R)\big)-\big(Q(T^A)-Q(T)\big).
\]
Its absolute value is at most $\varepsilon$ because both terms in
parentheses belong to the same interval. Subtracting a read baseline
does not change the difference. Errors add over successive extensions.
This argument will only move reads that do not use the labels of the
extensions being crossed.

\begin{lemma}[Binary split]\label{lem:exactsplit}
Suppose $x$ is an integer signal of log width $h\ge0$ held on $U$.
Let $a\ge1$ and choose $L=q^\ell$ with $\ell=\lceil(h+a)/\log q\rceil$.
One can split $x=u+(x-u)$ exactly, with the two signals held on
$U\vee A$ and $U\vee B$, of log widths at most $h+a+O_q(1)$.
The nominal increase is $(\log L)W(U\vee A\vee B)$ with error
at most
\begin{equation}\label{eq:spliterr}
 (\log L)\int(\min(h_A,h_B)-h_U)_+\,d\mu
                  +O(e^{-a}\operatorname{rad}(B)),
 \qquad \operatorname{rad}(B)=\max_{v\in B}\|v\|.
\end{equation}
\end{lemma}
\begin{proof}
Adjoin a free integer $0\le u<L$ at the center and append the
indicated copies of $u$ and $x-u$. Both absolute values are bounded
by $L+e^h$. At the copied legs apply the basis map from an integer
to its residue modulo $L$, leaving all old data in place. At $O$
relabel the fresh index by the ordered pair
$(u\bmod L,(x-u)\bmod L)$. For fixed old label this enumerates all
factorizations of $\Phi_\ell(x)$ into two elements of
$H_\ell(\F_q)$ exactly once by Proposition~\ref{prop:digits}.
Hence the resulting tensor is a restriction of the integer one, with
no fiber multiplicities even in characteristic $q$. By
Lemma~\ref{lem:baseline} its increment is at least the integral of
the larger of the two holding supports times $\log L$. This is
the stated nominal increase. The auxiliary modulus $L$ belongs only to this
comparison and may exceed $q^N$.

Conversely, first place the independent diagonal $u$ on $U\vee A$.
Now $x-u$ is available on $U$ and its integer alphabet has size at
most $L+2e^h$. Since $e^h/L\le e^{-a}$, its reveal on $U\vee B$
adds at most
\[
  \big(\log L+O(e^{-a})\big)\big(W(U\vee B)-W(U)\big).
\]
The support difference on the circle is at most
$\operatorname{rad}(B)$. Subtracting the nominal contribution from
this upper bound plus $(\log L)W(U\vee A)$ gives
\eqref{eq:spliterr} by the maximum rule for support functions.
\end{proof}

\begin{lemma}[Simultaneous fan split]\label{lem:fan}
Partition the circle into $b\ge2$ arcs of positive lengths, with
an antipodal pair among the cuts. Take $D_0\ge1$, $0<\varepsilon\le1$
and put
\[
                      Q=(2+h)bD_0/\varepsilon .
\]
An integer signal $x$ of log width $h$ held on $U$ can be split into
$b$ summands with increment error at most $\varepsilon$. Each
summand has log width at most
\begin{equation}\label{eq:fanwidth}
                           h+O_q(\log Q)
\end{equation}
and is held on the convex hull of $U$ and $O(1)$ points of norm
$Q^{O_q(1)}$. Its support function is at least $D_0\|P\|$
outside the associated open sector, including the boundary.
The points can be common to all signals with the same bounds and fan.
\end{lemma}
\begin{proof}
Split first at the given antipodal pair. In orthonormal coordinates
$(s',r')$ with that boundary $s'=0$, use as supplementary vertices
$(-M',\pm20M)$ for the positive child and $(M',\pm20M)$ for the
negative child. Take $M'\ge20M$ and $M\ge2D_0$.
The new support on the wrong closed half-plane is at least $20M\|P\|$.
The smaller extra support is $(20M|r'|-M'|s'|)_+$, of integral
$O(M^2/M')$ on the circle. We describe the one remaining stage in
each open semicircle, turning coordinates so it is $s'>0$. Its
input $x'$ is held on $U'$ with $h_{U'}\ge20M\|P\|$ outside.
For a single sector keep $x'$.

For $d\ge2$ sectors let the interior cuts have angles
$-\pi/2<\theta_1<\cdots<\theta_{d-1}<\pi/2$ from the positive
$s'$-axis. As $\theta$ runs from $-\pi/2$ to $\pi/2$ the vector
\[
 n(\theta)=\frac{(-\sin\theta,\cos\theta)}
                  {\max(|\sin\theta|,|\cos\theta|)}
\]
traces three sides of the unit square $[-1,1]^2$. Let $B=[-D_0,D_0]^2$
and use the nested polytopes
\[
 \begin{split}
 R_i&=\conv\left(\{O\}\cup
          \bigcup_{\theta\ge\theta_i}(Mn(\theta)+B)\right),\\
 L_{i+1}&=\conv\left(\{O\}\cup
          \bigcup_{\theta\le\theta_i}(-Mn(\theta)+B)\right).
 \end{split}
\]
Only the endpoints and intervening corners of the square are needed,
so each uses $O(1)$ vertices. Put $L_1=R_d=\{O\}$ and
$U_i=U'\vee L_i\vee R_i$. At the cut itself $n(\theta_i)$ is
normal to the ray, pointing to increasing angles. Thus the walls
supply $D_0\|P\|$ on the wrong side, and $U'$ covers the exterior.

Give the interior boundaries independent integer labels
$0\le u_i<L$ of the same size as in Lemma~\ref{lem:exactsplit},
using a current common upper bound on the log width of the inputs
to this stage and a single value of $a$. Put $u_0=0$ and $u_d=x'$.
The outputs are
\[
  x_i=u_i-u_{i-1}\quad\text{on }U_i,\qquad
  \Phi_\ell(x_i)=\frac{\Phi_\ell(u_i)}{\Phi_\ell(u_{i-1})}.
\]
Thus $\sum_i x_i=x'$ in $\Z$. Modulo $L$, the inverse map at
the center takes the first $i$ shares, $1\le i<d$, to their partial
product $\Phi_\ell(u_i)$. By Proposition~\ref{prop:digits} this
determines the unique representative in $[0,L)$. Every
factorization of $\Phi_\ell(x')$ into $d$ factors occurs once.
Reduce the output legs modulo $L$ and use this bijection
at the center. Lemma~\ref{lem:baseline} gives the lower bound
\begin{equation}\label{eq:fanbase}
       (\log L)\int\left(\sum_{i=1}^d h_{U_i}
                                 -\min_i h_{U_i}\right)d\mu.
\end{equation}

For an upper bound realize the outputs using $d-1$ binary splits
of the \emph{same} input $x'$. At boundary $i$ the binary split
supplies $u_i$ on $U'\vee R_i$ and $x'-u_i$ on $U'\vee L_{i+1}$.
By nesting, these copies cover $R_{i+1}$ and $L_i$, respectively. These are exactly the independent
parameters of the required output, with the original label retained.
On $R_i$ compute $u_i-u_{i-1}$, and on $L_i$ compute
$(x'-u_{i-1})-(x'-u_i)$. At the endpoints use $u_0=0$ and
$x'-u_d=0$. On $U'$ both formulas are available. Each vertex of
$U_i$ belongs to at least one of these sets. Add the indicated
basis labels locally and delete the extra copies, retaining the
central tuple. This gives the prescribed integer tensor by restriction.
The increase from the binary splits before deleting any copies has
nominal part
\[
                  (\log L)\int\sum_{i=1}^{d-1}
                     \max(h_{U_i},h_{U_{i+1}})\,d\mu .
\]
This equals \eqref{eq:fanbase}. Indeed $L_i$ increases by inclusion and
$R_i$ decreases, so the sequence $h_{U_i}(P)$ decreases to a minimum
and then increases. Its adjacent maxima sum to its total less one minimum.

For the error at boundary $i$, work on the unit circle in the open
semicircle. If the angle $\phi$ of $P$ satisfies $\phi\le\theta_i$,
then for $\theta_i\le\theta\le\pi/2$
\[
 n(\theta)\cdot P\le-\sin(\theta-\phi)
        \le-\min\{\sin(\theta_i-\phi),s'\}
\]
by concavity. Thus $h_{R_i}$ is $O(D_0)$ and is zero unless $s'$ or
$|\sin(\theta_i-\phi)|$ is $O(D_0/M)$. On the other side the same
estimate holds for $h_{L_{i+1}}$ by reflection. Outside the semicircle
$U'$ absorbs both walls. The overlap integral in \eqref{eq:spliterr}
is therefore $O(D_0^2/M)$ independently of the angles.

Finally take $M=Q^A$, $M'=Q^{4A}$, $a=8A\log Q$ at every split,
for a sufficiently large constant $A$ depending only on $q$.
Every path crosses a bounded number of stages, so
$\log L\le h+O_q(A\log Q)$ throughout. The combined error is at most
\[
 O_q\left((h+A\log Q)
   (M^2/M'+bD_0^2/M)+(M'+bM)e^{-a}\right)\le\varepsilon
\]
by increasing $A$, since $Q\ge4$ and $h,b,D_0,\varepsilon^{-1}\le Q$.
Each route has one initial cut and at most one simultaneous
stage, using $O(1)$ added points per output. In the simultaneous stage
$|u_i-u_{i-1}|\le L+|x'|$, with all $u_i$ chosen at once. In
particular, implementing the upper comparison with $d-1$ binary
splits does not iterate the width increase $d-1$ times. This proves
\eqref{eq:fanwidth} and the stated size bounds.
\end{proof}

\subsection{The factors and their directions}\label{sec:seedgates}
We use the angular restriction of \cite[Section 17]{OAI}. Write $R=R_j$,
$\tau=\tau_j$, and choose
\[
  k=\begin{cases}
       m,&j<N/2,\\
       q,&j\ge N/2,
     \end{cases}
   \qquad B=R^{C_{\rm f}} .
\]
For all sufficiently large $m$ one has $R_*\le R\le m^8$. In the
low range $R\ge(N/2)^4\ge m^4$, so $k\le R$ in both ranges.
Take a fixed $C_{\rm f}\ge1$ large enough that in the low range
$\max L\le B$ and $\operatorname{dist}(L^\circ,\R\setminus L)
\ge B^{-1}$. This is possible by the polynomial bounds of
Section~\ref{sec:bands}. All estimates for the filtered power through
Section~\ref{sec:filtered} are for large $B$, uniformly for $k\le B$.
In the high range $k=q$ is fixed, so $R_*$ can ensure every required
threshold. In the low range $B$ tends to infinity with $m$. In both
ranges $B$ is bounded by a fixed power of $m$ independently of the
eventual choices of $C_r,C_N$. The later angular estimates use
$u=mM_0\to\infty$ even at the last digit.
Our geometric scales are
\[
\begin{array}{lll}
 \chi=B^{-12},& T_0=B^{120}, & U=B^{130},\\
 g=B^{-200},& w_f=B^{-250},& W_0=B^{5000}.
\end{array}
\]
Here $g$ separates the input slopes and $w_f/g=o(\chi)$ makes
the choice of representatives inside a bin immaterial.

For a positive integer $n$ use a free vector label
$Y\in\{0,\ldots,q-1\}^n$ and an independent free permutation $\pi$
of its lanes, with $(\pi Y)_{\pi(i)}=Y_i$.
For low digits take a second independent such vector $A_0$. Place the input
diagonals on $K_{\rm in}$ and the permutation diagonal on $S$,
where
\begin{align*}
 K_{\rm com}&=\conv\{O,W_0(-1,0),W_0(-T_0,-1)\},\\
 K_0&=\conv\{O,W_0(-1,0),W_0(1,1)\},\qquad
 K_{\rm in}=K_0\vee K_{\rm com},\\
 S&=[-B^{6000},B^{6000}]\times[-B^{6000},0].
\end{align*}
Every node is held at least on $K_{\rm com}$. For $s>0$,
$h_{K_{\rm in}}=W_0\max(0,s+r,-T_0s-r)$, so the small-support
directions of $Y$ are near negative slopes. Let $b=\pi Y$.

\smallhead{Two exact decompositions}
The first is a fan as in Lemma~\ref{lem:fan} with $D_0=W_0$.
Use the vertical antipodal pair and divide the slope interval
$[-U,U]$ in $s>0$ into $\lceil 2U/w_f\rceil$ equal closed bins,
called regular bins. The remaining arcs give two unbounded bins
in $s>0$ and the opposite semicircle. The name \emph{packet}
refers to a summand together with its prescribed sector and
holding polytope. The support estimate applies off the open sector.

The second decomposition creates a gap about slope zero. Apply
Lemma~\ref{lem:exactsplit} with the two segments from $O$ to
$B^{210}(3g,-1)$ and $B^{210}(3g,1)$, respectively. Call the two
summands up and down. Their additional supports are
$B^{210}(3gs-r)_+$ and $B^{210}(3gs+r)_+$. Thus on $s>0$ the up
support is at least $B^{10}s$ for $r/s\le 2g$, and the down support
has this bound for $r/s\ge-2g$.

\smallhead{Coefficients and their products}
For high digits run the gates below on the integer input $Y$.
For low digits start with $A_0+\lambda Y\in\Z[\lambda]^n$ of
assigned degree one. Addition requires equal assigned degrees,
multiplication adds them, and all other gates preserve them.
At assigned degree $i$ split the $i+1$ coefficients separately,
using common walls and fresh labels. The actual degree may be
smaller. Call the coefficient of $\lambda^i$ the leading signal
even when it is zero.

In the $q$-typical summand a product of two such arrays
$X_a=\Phi_N(x_a)$, $Y_b'=\Phi_N(y_b)$ has array
\[
                 Z_e=\prod_{a+b=e}(X_a\star Y_b').
\]
Thus the top coefficient uses one eñe product, every lower one
contains a lower input in each factor of the ordinary product, and
a split at any index is just an ordinary factorization there.
These three properties will be used separately. All integer
coefficients of the computed polynomials are retained
for the tests at primes $p\ne q$. The fresh label ranges at a split
are specified by upper bounds, independent of the actual older
labels. Thus a zero coefficient may itself have nonzero shares.

\smallhead{The two branches}
We describe the leading signals. The same operations are performed
on the entire polynomial when present. More explicitly, $Y$ then
denotes the leading coefficient of $A_0+\lambda Y$, and $b$ the
leading coefficient of $\pi(A_0+\lambda Y)$. Use the same walls for
every lane and coefficient of a vector. Gap split $b=u+a$ with $u$
up and $a$ down, and start with $v_1=u$. To multiply by $u$ use
\[
           uv=\pi\big(Y(\pi^{-1}v)\big)-av .
\]
Products are coordinatewise. Both products on the right now have
separate input slope ranges. At step $2\le i\le k$ take as the two
pairs, of assigned degrees $1,i-1$,
\[
                 (Y,\pi^{-1}v_{i-1}),\qquad (a,v_{i-1}).
\]
Fan split both factors of each pair. Use first packets $x$ with a
regular bin $I_x\subset[-U,-g]$ and second packets $y$ with a regular
bin $I_y\subset[g,U]$. For every accepted pair in the same branch
fan split $xy$. Keep an output packet $w$ exactly when its bin
$I_w$ is regular and some triple of slopes $a_z\in I_z$ satisfies
\begin{equation}\label{eq:retain}
              \left|\frac{a_y-a_w}{a_y-a_x}-\frac1i\right|
                 \le\chi .
\end{equation}
At $P_w=P_x+P_y$ with positive horizontal coordinates, the ratio
on the left before subtraction is $s(P_x)/s(P_w)$. The final sum
at this stage is
\begin{equation}\label{eq:seedstep}
          R_i=\pi\left(\sum_{\rm first\ branch} w\right)
                    -\sum_{\rm second\ branch}w ,
\end{equation}
summing the retained packets only, with an empty sum interpreted
as zero. Discarding a packet from this sum never deletes its
holding copies from the tensor. When $i<k$, gap split $R_i$
and take its up packet for $v_i$. Set $v_k=R_k$.
The stage symbol $R_i$ in \eqref{eq:seedstep} is local to this
recursion. The accuracy parameter remains $R=R_j$.

Before a gap split or splitting $xy$ we need only $K_{\rm com}$.
The factor fans inherit $K_{\rm in}$ for $Y$ and the gap extensions
of $K_{\rm com}$ for $a,v_{i-1}$. The latter up extension is
contained in $S$, since even its extra tip $(3B^{10},-B^{210})$
lies in $S$. This gives the same holding for $\pi^{-1}v_{i-1}$.
The outer permutation uses $K_{\rm com}\subset S$. These holdings
justify each gate by local computation. At a required vertex we
may first supply the input copies for free from existing holdings,
then use a basis map that leaves the old indices in place and appends
the computed value. We retain all these copies. In particular every
use of a holding in the tag test is witnessed in the original tensor.
All lane counts can be chosen after fixing the geometry.

\subsection{Cost, initial comparison and mirror estimate}
Write $o_j=v_k$. In the low range let $\sum_{e=0}^k C_e\lambda^e$
be the full output, so that $C_k=o_j$. Set
\begin{equation}\label{eq:lowz}
 z_j=q^{j-k}\sum_{e=0}^k C_e q^e,\qquad
 \Phi_N(z_j)=\prod_{e=0}^k V_{q^{j-k+e}}\Phi_{N-j+k-e}(C_e).
\end{equation}
All shifts are nonnegative since $j\ge k$. Take as low signals the
coordinates of $A_0+qY$, held explicitly on $K_{\rm in}$, with
band $L/k$, lower endpoint bound $m^{-\xi}/k$ and destination
$10kD$. They have bounded log width for fixed $q$. The band is
still a fundamental domain up to endpoints and
\eqref{eq:angular} costs $O_q(nm^{1+\xi})$ since
$\int s_+\,d\mu=1$. In the high range at this stage there are no
low signals, and $z_j$ will be constructed later.

\smallhead{Width and errors}
There are $b_f=O(B^{380})$ bins. At a stage there are four factor
fans and at most $2b_f^2$ product fans. Including coefficients and
all stages gives $O(k^2b_f^2)=O(B^{762})$ scalar fan splits per lane.
Use error $B^{-900}$ for each. Under the provisional bound $h\le B^4$,
the $Q$ of Lemma~\ref{lem:fan} is $O(B^{6284})$, so every fan adds
$O_q(\log B)$ to log width. In gap splits use $a=500\log B$ in
Lemma~\ref{lem:exactsplit}, with the same width cost. At a split
choose the bound $h$ for its particular input vector, uniformly over
its coefficients and lanes. Each fresh fan
of $Y$ or $a$ starts with its original width bound. Hence each
degree-one factor entering a multiplication has log width $O_q(\log B)$.
Each product coefficient has at most two terms and the stage sum
has at most $2b_f^3$ terms. No stage
adds a number of terms depending on $n$, since each permutation
only reindexes the lanes. With $H_i$ a common upper bound through
stage $i$, the split estimates and these sums give
$H_1\le C_q\log B$ and $H_i\le H_{i-1}+C_q\log B$ as long as
the provisional bound holds, increasing $C_q$ if necessary. Running
the same argument up to a first violating operation rules one out,
since $C_q k\log B<B^4$ for large $B$. Thus the log width is
$O_q(i\log B)$ at degree $i$.
All the specified polytopes have polynomial size in $B$. In
particular \eqref{eq:lowz} gives
\[
                      h_{z_j}\le j\log q+O_q(m\log m).
\]
The two gap segments have simultaneous positive support only when
$s>0$ and $|r|<3gs$. The smaller support is then at most $3B^{10}$
on the unit circle. Formula \eqref{eq:spliterr} bounds a gap error by
$O_q(B^{4+10}g+B^{210-500})=O_q(B^{-186})$. There are $O(k^2)$
such splits. Including fan errors, the total per lane is
$O_q(B^{-120})$.

\smallhead{Two changes of order}
Write $T_j$ for the current tensor, $T_j^*$ for the tensor after
the prescribed low copies, and $B_j$ for their allowance.
In the low case these copies give $A_0$ exactly. We may supply them
before all splits, when $A_0$ is an independent diagonal. The cost
is then
\[
                B_j=n(\log q)\int (10ks-h_{K_{\rm in}})_+\,d\mu .
\]
Indeed $A_0+qY\equiv A_0\bmod q$ and each of the $n$
independent coordinates of $A_0$ contributes the width increase of a
$q$-term diagonal. The initial diagonals have identical values under
both functionals. Use the same choices of bounds and fresh alphabets
in both orders. The nominal split increments are then the same with
or without the copies, whence
\[
        \mathsf J(T_j^*)-\cH(T_j)= B_j+O_q(nB^{-120}).
\]
This holds also for the high seed, with $B_j=0$.

Next let $C_b$ denote the increment in $\mathsf J$ for copying
$b=\pi Y$ at $V=(-1,1)$ in $T_j^*$. Move this copy ahead of all
splits. The independent $A_0$ and its copies cancel if present.
Apply Theorem~\ref{th:mirror} at $T_0$ to finite generating sets
of $K_0,K_{\rm in},S$ containing $O$, with the first two nested.
Indeed, when $s>0$, $h_{K_0}=W_0(s+r)_+$ and $h_{K_{\rm in}}$
agrees with it for $r\ge -T_0s$. The top edge of $S$ covers the
horizontal projection of $K_0$ and $[-T_0,T_0]$. The omitted integral
over $r>T_0s$, $s>0$ is bounded by
$\tfrac12\int_{T_0}^\infty t^{-2}\dd t=1/(2T_0)$.
Choose $n$ large enough for
a further loss at most $B^{-120}$ per lane and return the copy to
its final position. This gives
\begin{equation}\label{eq:seedmirror}
 \frac{C_b}{n}\ge(\log q)\int_{\{s>0,\ r>s\}}(r-s)\,d\mu
                                  -O_q(B^{-120}).
\end{equation}
No rate in the mirror theorem is needed.

\subsection{Stability and the high seed}\label{sec:seed}
At every retained product let $d_{xy}=\min I_y-\max I_x\ge2g$.
The witness in \eqref{eq:retain} has its ratio in $[0,1]$,
since $2\le i\le B$ and $\chi=B^{-12}$. Write $a/b$ for its
ratio and $a'/b'$ for that of any other triple. Then
\[
 \left|\frac{a'}{b'}-\frac{a}{b}\right|
 \le\frac{|a'-a|+|a/b|\,|b-b'|}{b'}
 \le\frac{4w_f}{d_{xy}}=O(B^{-50}).
\] Thus
\eqref{eq:retain} holds with $2\chi$ for every triple, including
endpoints.

For $j\ge N/2$ take $M_0=B^{210}$. The final step has $i=k=q$.
By \eqref{eq:seedstep}, $o_j$ is a signed sum of at most
$2b_f^3=\mathrm{poly}(R_j)$ packets $w$, with only the first branch
permuted. The permutation is held on $S\supset\{\pm1000D\}$.
For every triple of slopes in each packet we have
\[
      a_x<a_w<a_y,\qquad
      \frac1{2q}\le\frac{a_y-a_w}{a_y-a_x}\le\frac2q .
\]
The intervals have positive lengths at most $w_f\le d_{xy}/q^2$.
All endpoints in absolute value and $1/d_{xy}$ are bounded by
$M_0$, with $1000q\le M_0\le\mathrm{poly}(R_j)$.
The log widths of $x,y,w,o_j$ are $O_q(\log R_j)$.
The supports of $x,y$ off their open sectors are at least
$W_0\|P\|\ge M_0^{10}\|P\|$. On $1/2\le s\le2$, the support of
$w$ off its open sector exceeds $100$. Throughout the closed sector
of $w$ in this strip, the other outputs in the split of $xy$ have
the same lower bound and sum to $xy-w$.

Finally all first factors come from just two fans, those of $Y$
and $a$. Counting each vector packet once regardless of reuse, we
obtain
\[
          \sum_x\int_{\{s>0,\ r/s\in I_x\}}s\,d\mu
             \ \le\ 2\int s_+\,d\mu=2 .
\]
This uses disjoint interiors within each fan. It permits reuse
of the low signals in Section~\ref{sec:high}. The next section
establishes the residue increment of $o_j$ and completes the low
case of Proposition~\ref{in:digit}.

\section{The residue of the filtered power}\label{sec:filtered}

We complete the low digits and establish the residue estimate for the
high seeds in Proposition~\ref{in:digit}. Following \cite[Section 18]{OAI},
we compare the filtered power $o=v_k$ with $b=\pi Y$.
First we put a compact support on the localized classes in a graded
quotient of the eñe ring. Multiplication adds supports up to inclusion,
and Frobenius preserves their location after normalization by degree.
The two slope ranges give subalgebras intersecting in zero in
positive degree. This recovers the power by projection.
For the increment we restrict the output probe from the start to
the profile $F$ of the actual read. Only the input probe needs to
account for a full cone of directions.

\subsection{Propagation in a horizontal band}
Fix the digit $j$ and abbreviate $o=o_j$ and, for low digits, $z=z_j$.
Write $h_x$ for the support function of the polytope holding $x$. We first record the effect of
\eqref{eq:retain} on a splitting of a momentum $P=(s,r)$.
For a retained output $w$ of the product $xy$ at stage $i$, suppose
$s\ge B^{-2}$ is finite and $r/s\in I_w$. Then
\begin{equation}\label{eq:fraction-bound}
 \left.
 \begin{aligned}
 P&=P_x+P_y,\\
 h_x(P_x),\,h_y(P_y)&\le B^4
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad
 \left|\frac{s(P_x)}s-\frac1i\right|\le 3\chi .
\end{equation}
Indeed, either a factor momentum is in the open sector of its bin
or its norm is at most $B^4/W_0$. Use its slope in the first case,
any slope in the bin in the second. Put $s_x=s(P_x)$, $s_y=s(P_y)$.
In either case $|r(P_x)-a_xs_x|\le(1+U)B^4/W_0$ and likewise for $y$,
so
\[
 \left|\frac{s_x}{s}-\frac{a_y-r/s}{a_y-a_x}\right|
 \le\frac{2(1+U)B^4}{W_0s(a_y-a_x)}
 \le \frac{(1+U)B^6}{W_0g}=o(\chi).
\]
Combine this with the $2\chi$ tolerance for arbitrary choices in
the three closed bins.

In the compact space $\cM$ of the tag test, $h_w(P)\le B^4$ and
$s\ge B^{-2}$ finite already force $P$ into the finite plane in
the closed sector of $w$. For a splitting as above take a net of
finite triples tending to it, with both supports at most $2B^4$.
Each summand's horizontal coordinate is bounded below by
$-2B^4/W_0$. Their sum stays bounded, so both coordinates stay
bounded. The regular bins have bounded slopes, and outside them
the norm is bounded. This proves finiteness of both summands and
justifies \eqref{eq:fraction-bound} for the closed addition relation.

Follow the circuit from its input, counting sums, permutations and
splits as single operations, and each product with its output split
and retention as one operation. Keep all intermediate nodes except
the unsplit products and the discarded outputs of these products.
The height $d$ is the longest number of operations to a node,
so $d=O(k)$. Given a closed interval $I\subset[B^{-2},q]$, a node
of degree $i$ and height $d$ is tested where $s/i$ belongs to $I$
trimmed by $dB^{-8}$ at each end. Call this the node's band.

\begin{lemma}\label{lem:filter-propagation}
For each of the following assertions separately, if the input
satisfies it for all $s\in I$, then every node satisfies it on its
own band. In part~1 the band includes every point of $\cM$ with
the specified horizontal coordinate. Parts~2 and~3 use the
ordinary plane.
\begin{enumerate}
\item For low digits, the value at $\lambda=q$ passes tag $i$
after reduction at the test prime $p$.
\item For low digits, every coefficient below degree $i$ is known
modulo $q^N$ on a homogeneous profile at least one on the band.
\item For either construction, the degree-$i$ coefficient modulo
$q$ has depth at least $ci\psi(s/i)$ after the prescribed probes,
where $0<c\le1$ and $\psi:I\to[0,q]$ is convex, piecewise affine
and $2$-Lipschitz.
\end{enumerate}
Part~1 uses only the copies in $T_j$. For the last two properties
the ambient tensor includes the low residue copies. For each
coordinate and coefficient concerned, a single derived profile
suffices throughout the indicated band.
\end{lemma}
\begin{proof}
Use induction on height. The tag argument invokes only the
axioms of Section~\ref{sec:test}. In the other two arguments,
take the maximum of each profile with its holding bound, using
Lemma~\ref{lem:baseline} and Proposition~\ref{marginal} for finite
reads, and the depth rules of Section~\ref{sec:probes} for probes.
The required profile levels are at most $\max(1,kq)<B^3$. Sums and
signs preserve each assertion by the union rule for spectra and by
minima of profiles. For a zero signal an arbitrarily large multiple
of $s_+$ suffices on the band.
At a fan or gap split at most one output has support below $B^4$,
by disjointness of the open sectors and the gap bound $B^{10}s$.
For the tag assertion this remains true at the compactified
points. Indeed it holds with threshold $2B^4$ on approximating
finite points when $s\ge B^{-2}/2$, so two limiting supports
below $B^4$ would give a contradiction. All but the possible
exception therefore pass tag $m$. The exception is recovered by
subtracting the others from the input. In the two profile
calculations an output $w$ has the single bound
\[
 \max\{h_w,\min(f,\min_{w'\ne w}h_{w'})\}
\]
when the input has bound $f$. This also explains why the assertion
is uniform if the exceptional output changes with the momentum.

For a permutation, multiply by its matrix entries and sum. In a
splitting $P=P_0+P_1$ with $h_S(P_0)\le B^4$, the controller contributes
$|s(P_0)|\le B^{-5996}$, so $P_1$ is in the preceding band. This
horizontal bound applies in $\cM$ as well, since $h_S$ dominates
$B^{6000}|s|$. Thus both horizontal coordinates in a contributing
splitting are finite, even if a vertical coordinate is infinite.
The operand's tags suffice without any positive contribution from
the controller. Each lower coefficient still supplies one unit of
the known profile. In part~3, if $i$ is the operand degree, then
\[
 ci\psi(s(P_1)/i)\ge ci\psi(s/i)-2c|s(P_0)|.
\]
The controller support covers this loss. If it is larger than $B^4$
it supplies both profile inequalities on its own and excludes the
controller from the last spectrum.

Finally consider one retained output $w$ of the split of $xy$.
It suffices to bound the unsplit product at $h_w(P)\le B^3$.
All the other outputs, including discarded ones, then have
support at least $B^4$. Subtraction as above will give the claim.
When both operand supports are at most $B^4$, \eqref{eq:fraction-bound}
and $s\le kq$ give
\[
 |s_x-s/i|\le3\chi s<B^{-8},\qquad
 |s_y/(i-1)-s/i|=\frac{|s_x-s/i|}{i-1}<B^{-8}.
\]
Thus both arguments lie in the preceding bands. Both are positive,
so tags $1$ and $i-1$ add without the exception at the origin.
Evaluation at $\lambda=q$ commutes with the product and every
integer sum, hence these are the tag bounds for the tested values.

For the known coefficients, the term of degree $e<i$ is a sum
over $a+b=e$, $a\le1$, $b\le i-1$. Either $a<1$ or $b<i-1$.
For each such pair at least one operand therefore has known profile
at least one at its respective argument. The other profile is
nonnegative. The eñe product rule gives their infimal convolution,
and the sum uses the minimum over the finitely many pairs.
For the leading coefficients the same convolution gives
\[
 c\psi(s_x)+c(i-1)\psi(s_y/(i-1))\ge ci\psi(s/i).
\]
If an operand support exceeds $B^4$, that splitting is absent from
the last spectra and satisfies both profile inequalities by the
holding bound. This covers all splittings, as needed before
taking the infimum. The maxima and minima in this induction
select a single profile for each requested signal, with no choice
of read depending on a particular momentum.
\end{proof}

For the low digit take $I=[1/k-B^{-4},1/k+B^{-4}]$.
For $l\in L^\circ$ and $s\in I$ we have
$|ksl-l|\le k l B^{-4}\le B^{-2}$.
The buffer $B^{-1}$ gives $ls\in\operatorname{int}(L/k)$, and
$10ks>3/4$. Thus $A_0+qY$ has tag one there. In the residue context
the new copy determines $A_0$ itself, with profile $10ks_+\ge1$.
The total trimming is $O(kB^{-8})=o(B^{-4})$. At $s=1$, the lemma
gives tag $m$ for the evaluated output and hence for $z$ in
\eqref{eq:lowz}, since $p\ne q$. Each coefficient $C_e$, $e<k$,
has a homogeneous known profile $f_e$ with $f_e(1,r)\ge1$ for
every real $r$. For $s>0$ this gives
$f_e(s,r)=sf_e(1,r/s)\ge s$. On $s\le0$ nonnegativity suffices.
Consequently \eqref{eq:lowz} gives the following identity for the
correction, whose factors on the right are all known on $s_+$.
\[
 \frac{\Phi_N(z)}{V_{q^j}\Phi_{N-j}(o)}
   =\prod_{e<k}\Phi_N(C_e)^{q^{j-k+e}} .
\]
It is the quotient that is known on $F\le s_+$.
We need no separate assertion for its numerator or denominator.
All the displayed powers are
ordinary, and the derivation persists in extensions.

\subsection{Localizing the leading coefficients}
For both types of digit reduce the leading signals modulo $q$.
Use the depths of Section~\ref{sec:probes} and put
\[
 c=B^{-60},\qquad \sigma=B^{-45},\qquad
 \eta=B^{-2},\qquad \varepsilon=B^{-40}.
\]
On a uniform partition of $[1,q]$ of mesh at most $B^{-50}$, let
$\psi$ interpolate $(1-3q\eta)t+\eta t^2$ linearly. It meets the
hypotheses of Lemma~\ref{lem:filter-propagation} and
$(1-3q\eta)t\le\psi(t)\le t$. Probe each lane of $Y$ at
$X_0(P)=c\psi(s)$ on $1\le s\le q$, tapering linearly to zero
over an additional length $c$ on either side. Denote this list by $X$.
As $O(kB^{-8})=o(\eta)$, part~3 of
Lemma~\ref{lem:filter-propagation} for $I=[1,q]$ gives every node
leading depth at least $ci\psi(s/i)$ on
\begin{equation}\label{eq:filter-band}
             1+\eta/2\le s/i\le q-\eta/2.
\end{equation}

The next bound says that a small increase of depth at the output
can be transferred back to the permuted input $b$.
\begin{lemma}\label{lem:filter-tangent}
After $X$, the signal $o-b$ has depth at least
\[
       c(1+\sigma)k\psi(s/k)
       \quad\text{for}\quad
       P\in\Omega,\qquad 1+2\eta\le s/k\le q-2\eta .
\]
\end{lemma}
\begin{proof}
We measure depth in units of $c$ until the end of the proof.
A copy with support $h$ still gives at least $h$ in these units.
Choose one mesh cell meeting $[1+2\eta,q-2\eta]$, a point $t_0$
in the intersection and the affine extension $\ell(t)=\alpha t+\beta$
of $\psi$ on the cell. We have $|\alpha|\le2$, $\beta=O_q(\eta)$ and
\begin{equation}\label{eq:affinegap}
 \psi(t)-\ell(t)>\varepsilon
 \quad(1\le t\le q,\ |t-t_0|\ge w_0=B^{-15}).
\end{equation}
Indeed the quadratic minus its secant is $\eta(t-a)(t-b')$
for cell endpoints $a,b'$, giving a lower bound
$\eta(w_0-B^{-50})^2$ there. Use the tilted affine functions
\[
 L_i(P)=\alpha s+i\beta-\kappa(2T_0s+r),\qquad
 \kappa=\sigma/T_0 .
\]
Their essential feature is $L_i(P)+L_j(Q)=L_{i+j}(P+Q)$.

\smallhead{The filtration and its supports}
We work in the polynomial algebra over $\F_q^I$ of
Section~\ref{sec:probes}, where $I$ here denotes the center label
set. Use a separate indeterminate for each actual invocation of
the symbolic split rule below. All the indicated splits are made in
one common extension of that algebra. In particular the same
occurrence of a node in different products can always use the
same representative. Fix each new indeterminate with its
two assigned depth profiles when making the split, and retain
these assignments when combining witnesses. The number of nodes,
lanes and mesh cells is
finite for the fixed construction.

Use the eñe summand $\Psi$ of \eqref{eq:qjet}. In degree $i\ge0$
and for $a\ge0$ let $\mathcal D_{i,a}$ consist of the $\Psi(x)$
for which $x$ has a derived depth $cf$ with $f\ge L_i+a$
everywhere. Call $f$ a witness. Although $L_i$ can be negative,
the witness is always nonnegative. Put
\[
 \mathcal D_i=\mathcal D_{i,0},\quad
 \mathcal N_i=\mathcal D_{i,\varepsilon},\quad
 \mathcal G_\varepsilon=\bigoplus_{i\ge0}\mathcal D_i/\mathcal N_i .
\]
The minimum rule gives additive subgroups. The convolution and
power rules with the affine identity give
\[
 \mathcal D_{i,a}\star\mathcal D_{j,b}\subseteq
 \mathcal D_{i+j,a+b},\qquad
 (\mathcal D_{i,a})^{\star q}\subseteq\mathcal D_{qi,qa}.
\]
The sum is external, so each degree keeps its own copy. We obtain
a graded algebra and a Frobenius map
$\mathcal G_\varepsilon\to\mathcal G_{q\varepsilon}$ multiplying
degrees by $q$. Composing with reduction to $\mathcal G_\varepsilon$
gives ordinary Frobenius in that algebra.
The controller entries belong to $\mathcal D_0$, since
\[
 h_S(P)-L_0(P)
 \ge (B^{6000}-3)|s|+(B^{6000}-\kappa)(-r)_+ .
\]
Their row sum provides the unit in degree zero.

For a witness $f\ge L_i$ write
$A(f)=\{P:f(P)<L_i(P)+\varepsilon\}$ for its exceptional set.
For a class $\zeta$ of degree $i$ define
\[
  \mathcal S_{i,\varepsilon}(\zeta)=\bigcap_f\overline{A(f)}
\]
using all such witnesses for a fixed representative. This is
independent of the representative. Indeed adding an element of
$\mathcal N_i$ permits a witness given by a minimum with one
which reaches the threshold everywhere. Its exceptional set is
unchanged. The reverse change gives the converse inclusion.

Restrict for the moment to classes admitting some $f$ with
$\overline{A(f)}$ compact. Given any open neighborhood of the
intersection, the part of this compact set outside the neighborhood
is covered by finitely many complements of $\overline{A(f')}$.
Taking the maximum with these finitely many witnesses gives a
compact closed exceptional set inside the neighborhood. In particular
$\mathcal S_{i,\varepsilon}(\zeta)$ is empty exactly for the zero class.
Suppressing subscripts for the first two rules gives
\begin{align*}
 \mathcal S(\zeta+\zeta')&\subseteq\mathcal S(\zeta)\cup\mathcal S(\zeta'),\\
 \mathcal S(\zeta\star\zeta')&\subseteq\mathcal S(\zeta)+\mathcal S(\zeta'),\\
 \mathcal S_{qi,q\varepsilon}(\zeta^{\star q})&\subseteq q\mathcal S_{i,\varepsilon}(\zeta).
\end{align*}
In the first inclusion the degrees agree. For chosen witnesses the
minimum gives the union, and convolution gives a subset of the
Minkowski sum of the exceptional sets. Indeed an infimum of sums
of nonnegative excesses below $\varepsilon$ supplies a decomposition
with both excesses below $\varepsilon$. Sums of compact sets are
compact, so one can pass to closures and shrink the neighborhoods
of the two supports. The power rule dilates both the exceptional set
and the threshold. In particular all these operations preserve the
compactness hypothesis.

Divide the support in degree $i>0$ by $i$. Products now take
degree-weighted barycenters and Frobenius sends each normalized
support into itself. Thus the classes admitting compact closed
exceptional sets and normalized supports in $s>0,\ r/s\ge2g$ form, in direct
sum over positive degrees, a possibly nonunital subalgebra over
$\F_q$. The same holds for $s>0,\ r/s\le-2g$. Their intersection
is zero by the empty-support criterion. We will apply this
directness to the intermediate down packets.

For calculations we retain individual witnesses. To prove two
representatives equal it suffices to attain the threshold for their
difference on the union of their exceptional sets. Elsewhere the
original profiles suffice, and one takes the maximum.

\smallhead{Representatives}
For a genuine leading signal $x$ of degree $i$ at any of the nodes,
choose a profile $f_x$ above $h_x$ everywhere and above $i\psi(s/i)$
on \eqref{eq:filter-band}. Write $x=x^\sharp+x^\flat$ using one
symbolic split with profiles
\begin{align*}
 f_x^\sharp&=f_x+B^{20}(|s/i-t_0|-B^{-3})_+,\\
 f_x^\flat&=f_x+B^{20}(B^{-3}-|s/i-t_0|)_+ .
\end{align*}
Their minimum is $f_x$. The second profile is at least $B^4$ when
$|s/i-t_0|\le B^{-3}/2$. Write $[x]$ for the class of $\Psi(x^\sharp)$
in degree $i$, leaving the assigned degree implicit. To justify this notation we check that
$f_x^\sharp\ge L_i$ everywhere, with exceptional set contained in
\begin{equation}\label{eq:tangent-exception}
 |s/i-t_0|<w_0,\qquad s\ge i,\qquad
 |r/s|<U,\qquad h_x(P)< L_i(P)+\varepsilon<B^2 .
\end{equation}
Outside $|s/i-t_0|\le 2B^{-3}$, use
$L_i+\varepsilon\le O_q(|s|+i)+\kappa(-T_0s-r)_+$.
The first term is covered by the added penalty since $i\le B$,
the second by $h_{K_{\rm com}}$. Inside the window we have
\eqref{eq:filter-band} and $s\ge i$. For $r/s<-2T_0$ the common
wall $W_0(-T_0s-r)_+$ suffices by itself. Otherwise
$L_i\le i\ell(s/i)\le i\psi(s/i)\le f_x^\sharp$.
At an exceptional point \eqref{eq:affinegap} forces
$|s/i-t_0|<w_0$, and also
$\kappa(2T_0s+r)<\varepsilon$. Thus
$-2T_0\le r/s<\varepsilon/\kappa=B^{125}<U$,
and $L_i+\varepsilon\le iq+\varepsilon<B^2$.
In particular \eqref{eq:tangent-exception} bounds the closure of
the exceptional set in a compact subset of $s>0$.

\smallhead{Linear identities and permutations}
In formulas for classes use $+$ for Witt addition and $\star$
for multiplication. Every $\F_q$-linear relation between nodes of
equal degree holds for their classes. On the union in
\eqref{eq:tangent-exception}, the sum of the sharp terms with these
coefficients is the negative sum of the flat terms. The latter have
depth at least $B^4$ there. This proves the assertion, including equality of the classes
when a signal has two choices of these local representatives.
A product requires a separate check below.

If $y=Cx$ is either permutation, then $[y]=C[x]$, acting by
the degree-zero entries $\Psi(C_{ab})$. Indeed the exceptional set
of $h_S$ has $|s|\le B^{-5000}$ and $L_0\le1$, because
$h_S<L_0+\varepsilon$ implies
$|s|\le \varepsilon/(B^{6000}-3)$ and
$(-r)_+\le \varepsilon/(B^{6000}-\kappa)$.
It follows by addition of exceptional sets that the two sides can
only be exceptional at
$|s/i-t_0|<2w_0$ and $L_i+\varepsilon<2B^2$. There the difference
of the underlying signals is $Cx^\flat-y^\flat$, of depth at least
$B^4$. In the convolution for the first term, a controller support
at most $B^4$ allows a change of $s$ by at most $B^{-5996}$ and
so leaves the operand in its flat window. A larger support suffices
on its own.

It follows that each factor before a fan is the sum in the quotient
of its accepted packets. The omitted ones have empty exceptional
sets. In fact \eqref{eq:tangent-exception} forces an open regular
bin, since $s\ge1$ and an off-sector support is at least $W_0s$,
while the three nonregular sectors miss the localized region. The
gap walls inherited by the fan force slopes $<-2g$ for $a$ and
$>2g$ for $v_{i-1}$ and $\pi^{-1}v_{i-1}$. For $Y$, smallness of
$W_0(s+r)_+$ implies $r/s<-1+B^2/W_0<-2g$. Since $w_f<g$, every
bin meeting these restrictions is accepted in the appropriate list.

\smallhead{The product identity}
For each accepted pair the filter satisfies
\begin{equation}\label{eq:filter-star}
         \sum_{w\ {\rm retained}}[w]=[x]\star[y].
\end{equation}
The exceptional sets on either side lie where
$|s/i-t_0|<w_0$, $L_i+\varepsilon<2B^2$, and the slope belongs
to a closed retained bin. For the left side use
\eqref{eq:tangent-exception}. On the right choose a splitting with
both factors exceptional and put $t_x=s_x$, $t_y=s_y/(i-1)$,
$\bar t=s/i$. Then $\bar t$ is the weighted mean of $t_x,t_y$ and
\[
  \left|\frac{s_x}{s}-\frac1i\right|
   =\frac{(i-1)|t_x-t_y|}{i^2\bar t}\le w_0/2<\chi .
\]
The output slope lies between the two bin slopes and satisfies
\eqref{eq:retain} in every closed regular bin containing it.

On this union of exceptional sets we return to the exact integer
identities reduced modulo $q$. The discrepancy is
\[
 \sum_{\rm retained}w^\sharp-x^\sharp y^\sharp
 =-\sum_{\rm retained}w^\flat-\sum_{\rm discarded}w
     +x^\flat y+x^\sharp y^\flat .
\]
The first sum has depth $B^4$ there. The second has the same bound
from the fan walls, including on boundary rays. In the two products every factor profile, including both
profiles of a symbolic split, dominates its bin support. If both supports
are at most $B^4$, \eqref{eq:fraction-bound} places each horizontal
coordinate per degree within $w_0+3\chi s<B^{-3}/2$ of $t_0$.
Thus in each product the flat term contributes at least $B^4$. The same total bound
holds when either support is larger. This proves \eqref{eq:filter-star}.

\smallhead{Recovery by Frobenius}
Summing \eqref{eq:filter-star} over pairs in \eqref{eq:seedstep}
gives
\[
 [R_i]=\pi\big([Y]\star(\pi^{-1}[v_{i-1}])\big)
           -[a]\star[v_{i-1}]=[u]\star[v_{i-1}].
\]
The genuine matrix entries are orthogonal idempotents in each row,
so the permutation respects coordinatewise products even on formal
signals. The right side belongs to the positive-slope subalgebra
by the up walls, and $[v_i]$ also belongs to it when $i<k$. For $i<k$, the down class $[R_i]-[v_i]$
therefore belongs to both slope subalgebras and vanishes.
Starting with $v_1=u$ gives $[o]=[u]^{\star k}$. In the original
polynomial algebra this last equality means that
$o^\sharp-(u^\sharp)^k$ has a profile dominating
$L_k+\varepsilon$ in the scaled units. The equality was proved
using the filtered product identity for each accepted pair and
does not require a bound on the full product off its retained bins.

Now $k$ is a power of $q$. In the unquotiented eñe summand we have
\[
 \Psi(u)=\Psi(u)^{\star k}
 =\Psi(u^\sharp)^{\star k}\,\Psi(u^\flat)^{\star k}.
\]
The first equality uses the genuine residue $u$. The second uses
additivity of Frobenius in the polynomial algebra. The formal signal
$u^\sharp$ need not be fixed. Passing back to the coefficient
at $Z$ with its minus sign gives
\[
 o-b=\big(o^\sharp-(u^\sharp)^k\big)+o^\flat-(u^\flat)^k-a .
\]
For $s/k$ in the chosen cell and $P\in\Omega$ the first term
has depth at least
\[
 L_k(P)+\varepsilon
   =k\psi(s/k)-\kappa(2T_0s+r)+\varepsilon
   \ \ge\ (1+\sigma)k\psi(s/k)
\]
because $4qk\sigma=o(\varepsilon)$. The flat terms have depth
at least $B^4$, using the power bound $k f_u^\flat(P/k)$ for
the second. The down wall of $a$ supplies $B^{10}s$.
Take separate symbolic variables for the finitely many cells and
combine the bounds by a maximum on the same genuine signal $o-b$.
Multiplication by $c$ restores the original units.
\end{proof}

\subsection{Taking the secant on the required aperture}
Put $\Gamma_+=\{s>0,\ r>s\}$, and write
\[
  D_0=\left(\int_{\Gamma_+} s\,d\mu\right)\int_1^q\psi(t)\,\frac{dt}{t^2}.
\]
An integral against $\mu$ over a cone always refers to its unit
directions. For the input probes, even if other probes are present,
the marginal cost per lane is bounded by
\begin{equation}\label{eq:tangent-cost}
  \int(X_0-h_{K_{\rm in}})_+\,d\Lambda
       \le cD_0+O_q(c^2).
\end{equation}
Indeed, on $s>0,\ r<-s$ use the whole profile $X_0$ and send
$(s,r)$ to $(s,-r)$. With $P=t\theta/s(\theta)$ the radial factor is
$s(\theta)\,dt/t^2$, and the two tapers cost $O_q(c^2)$.
Outside that cone, $h_{K_{\rm in}}\ge W_0(s+r)$ leaves only a
slope interval of length $O_q(c/W_0)$ on the support of $X_0$.
This proves the bound by Theorem~\ref{th:probe}.

Extend $\psi$ constantly outside its interval and take the single
output profile
\begin{equation}\label{eq:tangent-output}
 \Phi(P)=\min\left\{ F(P),\ k\psi(s/k),\
 \frac q\eta(s-k(1+\eta))_+,\
 \frac q\eta(k(q-\eta)-s)_+ \right\}.
\end{equation}
It is bounded, vanishes near $O$ and agrees with $k\psi(s/k)$
on $\Omega$ for $1+2\eta\le s/k\le q-2\eta$.
Let $\mathcal O_\lambda$ denote the list of probes of $o$ at
$\lambda\Phi$ in every lane, and set
$E(\lambda)=C(X,\mathcal O_\lambda)/n$.
By \eqref{eq:filter-band} the output probes at $c$ cost zero
after $X$, so
\begin{equation}\label{eq:filter-upper}
 E(c)\le cD_0+O_q(B^{-120}).
\end{equation}

For $\lambda=c(1+\sigma)$ we bound $E(\lambda)$ from below using
the cost of completing the copy of $b$ at $V=(-1,1)$.
The probe $X$ alone gives $b$ depth $X_0$. Indeed $X_0$ is
$O_q(1)$-Lipschitz in $s$, so $h_S\square X_0=X_0$.
Since $b^k=b$, the power rule now gives depth $ck\psi(s/k)$
for $1\le s/k\le q$ on every ray with $s>0$.
On $\Omega$ and $1+2\eta\le s/k\le q-2\eta$ we can increase
this by $c\sigma k\psi(s/k)$. This follows from
Lemma~\ref{lem:filter-tangent}, the output probes and
$b=o-(o-b)$. Taking the maximum with the holding bound for $b$ gives
one derived depth at least as large as all three bounds where they
are used.

Apply the shell estimate \eqref{eq:probe-shell} with
\[
       \rho(P)=k^{-1}\max\{s,\|P\|_\infty/T_0\}.
\]
For $s\le0$ a positive completion cost requires $r>(W_0-1)|s|$,
since the common holding gives at least $W_0(-s)_+$.
The angular measure here is $O(W_0^{-1})$. On each ray the
integral of $(r-s)_+$ over the shell is $O_q(1)$, by the radial
ratio $q$. For $s>0$ the cost with depth zero is exactly
$(\log q)\int_{\Gamma_+}(r-s)\,d\mu$, the main term of
\eqref{eq:seedmirror} from Theorem~\ref{th:mirror}.

On $1+2c\le r/s\le T_0$, the shell is $1\le t=s/k\le q$,
and $r-s\ge 2cs$ covers even the increased depth. The radial
factor is now $s(\theta)\,dt/(kt^2)$. Thus the saving from the
input alone is at least $cD_0-O_q(c^2+c/T_0)$, since the omitted
angles have measure $O(c+1/T_0)$. The additional saving on
$\Omega$ is at least
\[
 c\sigma\Delta\int_{1+2\eta}^{q-2\eta}\psi(t)\frac{dt}{t^2}
 \ \ge\ c\sigma(\Delta\log q-O_q(\eta)).
\]
Explicitly, put $M_+=(\log q)\int_{\Gamma_+}(r-s)\,\dd\mu$.
Since $b$ is $q$-ary, a copy of the residue and a copy of $b$
are the same basis label. The shell comparison therefore gives
\begin{align*}
 \frac{C_b}{n}
 &\le E(c(1+\sigma))+M_+-cD_0\\
 &\hspace{12mm}{}-c\sigma\big(\Delta\log q-O_q(\eta)\big)
    +O_q(c^2+c/T_0+W_0^{-1}).
\end{align*}
Combine this with \eqref{eq:seedmirror}. We obtain
\[
 E(c(1+\sigma))\ge cD_0+
      c\sigma(\Delta\log q-O_q(\eta))-O_q(B^{-120}).
\]
The term $cD_0$ in \eqref{eq:filter-upper} cancels exactly,
including the contributions outside $\Omega$. Since
$c\sigma=B^{-105}$ the secant slope is at least
$\Delta\log q-O_q(B^{-2})$.

Finally $\tau_j\ge c(1+\sigma)$ for large $B$.
Convexity and $E(c)\ge0$ give
\[
 E(\tau_j)\ge(\tau_j-c)(\Delta\log q-O_q(B^{-2})).
\]
Taking $X$ last and using \eqref{eq:tangent-cost} again shows
\[
 \frac1n C(\mathcal O_{\tau_j})
 \ \ge\ \tau_j\Delta\log q-O_q(\tau_j B^{-2}+c).
\]
Because $\Phi\le F$, inequality~\eqref{eq:probe-finite} has
zero integral error for these probes and the finite reads at
$\tau_jF$. The factor $c=B^{-60}$ is at most $R_j^{-60}$ and
$\tau_j B^{-2}\le R_j^{-5/2}$, so the loss is $O_q(1/R_j)$.
This establishes the residue estimate directly for each chosen
$F$, completing Proposition~\ref{in:digit} for low digits. For high
digits it proves the same estimate before the integer correction.

\section{The high digits}\label{sec:high}
At a high position the short filtered power has already obtained the
residue increment. It remains to supply $m$ tags and preserve that
increment. For this purpose we modify $q^jo_j$ by a small integer
correction. Its construction will use only the splits needed to
evaluate the correction itself. The calculation has three settings.
Over $\Z$ the circuit must give bounded integers and every split
must preserve the sum exactly. Modulo a test prime $p$ it will be
compared with a circuit of commuting endomorphisms. Modulo $q^N$
we will prove that its correction is known on $F$. Division by
$\gamma$ occurs only in the comparison at $p$.

The angular clock and the ordered factorization come from
\cite[Sections 19--20]{OAI}. We give the arguments here because we
use one divided-power coefficient across all windows. A single
variable counts revealed pads. The exponential law will make every
positive power of this variable disappear from the fast factors in
the residue calculation.

\subsection{Angular cells and bit signals}
Let $D_c$ count the consecutive dyadic intervals $[d,2d]$ covering
$[m^{-\xi},m^\xi]$, starting at $m^{-\xi}$ and stopping at the first
upper endpoint at least $m^\xi$. From now on $k$ denotes the slot
parameter for the bit identity. Put
\begin{equation}\label{slot}
 k=2mD_c=O(m\mathcal L),\qquad v_0=\frac1{100qk},\qquad
 u=mM_0,\qquad V=u^{40},\qquad Z_0=u^{60}.
\end{equation}
In particular $kr_0<N/2$ for $C_N$ large enough relative to $C_r$.

For a fixed packet let $a=\max I_x$ and put
$\ell(P)=(r-as)/d_{xy}$, with $d_{xy}=\min I_y-\max I_x$ as
in Section~\ref{sec:seed}.
A sector with slope interval $I$ here means $s>0$ and $r/s\in I$.
On the letter sector
$I_x$ one has $-s/q^2\le\ell(P)\le0$, and on the anchor sector $I_y$
one has $1\le\ell(P)/s\le1+q^{-2}$. On $I_w$ the corresponding
interval is $[1-2/q,1-1/(2q)]$, by taking the extreme slopes $\max I_x$
and $\min I_y$ in the ratio of Section~\ref{sec:seed}.
Use the bounded function of direction
\[
 t(P)=\operatorname{clip}_{[-10,10]}
 \left(\frac{s}{\max(\ell(P),\|P\|/(100M_0))}\right)
 \qquad(P\ne0).
\]
Here clipping means projection to the indicated interval. The
denominator on the unit circle is at least $1/(100M_0)$ and is
$2M_0^2$-Lipschitz, since $\|\ell\|\le 2M_0^2$. The quotient has
Lipschitz constant at most $100M_0+20000M_0^4\le M_0^7$.
Start with $2\lceil\pi u^{30}\rceil$ equal arcs and refine at the
two boundary rays of $I_w$. A cell $C$ is the closed cone over one
resulting arc. Its interior excludes the origin. Choose the sampled
time $t_C$ at any unit vector of $C$. Then
\[
 |t_C-t(P)|\le M_0^7u^{-30}\le u^{-20}
                \qquad(0\ne P\in C).
\]
Call a cell an end cell if its arc lies in the closed sector of $I_w$.
All angular subdivisions in this section have an antipodal pair of
cuts, and their sizes are polynomial in $m$.

A fan split is an exact integer decomposition into a piece for each
cell. Its holding polytope gives support at least $Z_0\|P\|$ off the
open cell, including the boundary. We use Lemma~\ref{lem:fan} for all these splits. For each
first-factor list entry $x$ perform one split per lane, reused even
in packets having different clock grids. Split at the boundaries of
$I_x$ and their antipodes. Retain the original holding of
$x$ when making this split. Subsequent split inputs can use the
holding $\{O\}$ alone. Let $x_+$ denote its piece in that sector,
held on $U$, and write $x_+=\sum_b c_b b$ using the binary digits of
its positive and negative parts. The letter $b$ denotes a bit,
so $\Phi_N(b)\star\Phi_N(b)=\Phi_N(b)$. Each bit is held on $U$ by
local decoding. Use a common width bound in the lanes so that the
alphabet, positions and holding polytope can be fixed in advance.

For each bit in each lane, each fast window $[v,2v)$ with
$v=2^h v_0\le32$, $h\in\Z_{\ge0}$, and each $[d,2d]$, take a fresh
independent pad $A_{v,d}\in\{0,\ldots,q-1\}$ on $U$. The low signal
and destination are
\begin{equation}\label{eq:pad}
 L_{v,d}=\gamma b+A_{v,d},\qquad
 \Phi_N(L_{v,d})=(\Phi_N(\gamma)\star\Phi_N(b))\Phi_N(A_{v,d}),
 \qquad V D .
\end{equation}
Use the same pad whenever this entry, bit, lane and pair of intervals
recur. At each test prime $p\ne q$ the multiplier $\gamma$ is a unit.
The copy at $V D$ is of $L_{v,d}\bmod q$, so it recovers the pad
exactly because $q\mid\gamma$ and $0\le A_{v,d}<q$. Assign the band with
endpoints $s_{v,d}=dv/8$ and $qs_{v,d}$. Then
\begin{equation}\label{band-in}
 l[v/4,8v]\subset (s_{v,d},qs_{v,d})\qquad(l\in[d,2d]).
\end{equation}

\subsection{An ordered factorization}\label{sec:ordered}
In the test algebra $\cA$, first split the circle of directions
into two closed semicircles along an antipodal pair of cuts. Within each, recursively
apply the linear cuts of Section~\ref{sec:test} along the remaining
boundary lines, splitting one arc into two at a time. Since each arc
being divided has length at most $\pi$, each cut has the prescribed
effect there. The leaf maps $\mathcal D_C$ obey
\[
 \sum_C\mathcal D_C=1,\qquad
 \spec_j(\mathcal D_C x)\subseteq \spec_j(x)\cap C,\quad 1\le j\le m .
\]
Here and below the sector at an infinite point is interpreted by
limiting direction, as justified below. Put $\mathcal D x=(\mathcal
D_C x)_C$ and $\Sigma v=\sum_C v_C$. These maps give
$\Sigma\mathcal D=1$. For a series $U$ in the first ghost summand
write $M_x$ for multiplication by $x$ on $\cA$ and set
\[
 T_U=\mathcal D\,M_{\g1 U}\,\Sigma\in
                 \operatorname{End}\big(\textstyle\bigoplus_C\cA\big).
\]
Then $T_{UV}=T_U+T_V$ and $T_{U\star V}=T_UT_V$.
In particular all these operators commute and $M=T_{\iota(b)}$
is idempotent. The identity $I$ on the direct sum need not be
$T_{\iota(1)}$. Restricting the operators to particular displacements
need not preserve commutativity.

\smallhead{Weights of the cell blocks}
On a direct sum indexed by the cells give the block from $C$ to $D$
displacement $t_D-t_C$. Adjoin commuting central variables
$\lambda_i$ satisfying $\lambda_i^2=0$, one for each slot.
A nonzero block at the monomial $\lambda_B=\prod_{i\in B}\lambda_i$
of positive degree has slope $(t_D-t_C)/|B|$. For a threshold $v$
the corresponding weight is
\[
        \omega_v(D,C,B)=t_D-t_C-v|B|.
\]
The fast blocks have nonnegative weight and the slow blocks have
strictly negative weight. Weights add on composable blocks with
disjoint slots, and a repeated slot gives zero. This defines a
multiplicative filtration by requiring each block to have at least
a given weight.

On the finite set of blocks and thresholds used below, these cuts
can all be realized by diagonal actions. Replace the sampled times
and thresholds by rationals preserving the signs of the weights,
including zero. Indeed the equalities cut out a rational linear
subspace and all remaining inequalities are open in it. One can
also keep the relations between successive dyadic thresholds.
After a common scaling let the resulting integers be $n_C,b_v$.
Conjugation by the diagonal $z^{n_C}$ and substitution
$\lambda_i\mapsto z^{-b_v}\lambda_i$ give the weight
$n_D-n_C-b_v|B|$. A series with constant term $I$ has only fast
positive blocks exactly when its transform is regular at $z=0$.
It has only slow positive blocks exactly when the transform tends
to $I$ at infinity. Both conditions are coefficientwise and work
over every field. We keep the original real times for estimates.

\smallhead{Factorization by slope}
For any finite partition
of the real line into intervals, every series $\mathfrak E$ of constant
term $I$ has a unique factorization
\[
 \mathfrak E=\prod_{I'\ {\rm decreasing}}F_{I'}
\]
with each factor of constant term $I$ and its positive-degree blocks
supported at slopes in $I'$. Indeed work in increasing total degree.
Subtract all contributions using only smaller positive degrees.
Assign each remaining block to the unique interval of its slope.
This determines the series since any still unknown coefficient
multiplies only constant terms.

Consecutive blocks in a nonzero product add their displacements and
degrees, giving a degree-weighted average of slopes. Thus series
supported in one interval form a group, using the finite geometric
series to invert. Refinement merely factors the affected intervals
by uniqueness. In particular the inverse $W_{I'}=F_{I'}^{-1}$ is
independent of how the complement of $I'$ is partitioned. This
factorization is integral. With finite free matrix blocks the
multiplication map from the ordered product of the interval groups
is an isomorphism of the underlying affine schemes over $\Z$,
since the inverse recursion uses only integral polynomials. For
arbitrary block modules the very same recursion uses only sums,
differences, compositions and block projections.

For letter operators $M_i$ put
$\mathfrak E=\prod_i(I+\lambda_i M_i)$ in a fixed order.
The coefficient of $\lambda_B$ in any of these factors or inverses
is a sum with integer coefficients of paths of composable blocks
using every slot of $B$ exactly once. This follows by the recursion
above, since surviving monomials have disjoint slot sets. Hence
each coefficient is multilinear for the fixed order, even without
commutation. When the letters commute, simultaneous permutation of
slots and their letters leaves the coefficient unchanged. Unused
variables may be set to zero.

\smallhead{Cancellation in a specified slot}
For commuting letters and a window $I'=[v,2v)$, fix a slot of a
coefficient of $W_{I'}$. We may choose a path expression excluding
blocks of this slot with displacement below $v$. Alternatively we
may choose one excluding displacement at least $2v$. To prove the
first assertion, commute the chosen slot to the far right. With
this order fixed split its letter into the blocks below $v$ and
the remaining blocks, and use multilinearity. After factoring
the other slots for the three ranges above, in and below $I'$,
the below-$v$ part of the chosen slot is absorbed into the last
factor by the group property. It does not change $W_{I'}$, so its
contribution to the coefficient containing that slot vanishes.
The remaining part gives the required paths. For the other assertion
move the slot to the far left before splitting. No commutation of
the separated blocks is used. Only one slot and one excluded side
can be prescribed in this argument.

Use at least $2k-1$ slots and cut at $v_0$ to write the product
with identical letters $M$ as
$F_{\rm fast}S_{\rm slow}$, with the fast interval $[v_0,\infty)$.
Let $W=F_{\rm fast}^{-1}$ and let $W_i,S_i$
denote coefficients on $i$ distinct slots. Then
$S_n=\sum_{i=0}^n\binom ni W_iM^{n-i}$. For an integer $k\ge2$ set
\[
 P_k(X)=\sum_{u=k}^{2k-1}\binom{2k-1}{u}X^u(1-X)^{2k-1-u}
         =\sum a_n X^n .
\]
It is zero modulo $X^k$ and one modulo $(1-X)^k$. Therefore $P_k(M)=M$
and its Hasse derivatives of orders $1,\ldots,k-1$ vanish at $M$.
Since $P_k(1+Y)=1-P_k(-Y)$, summation of the coefficient identity gives
\begin{equation}\label{eq:bit}
 M=\sum_{n=1}^{2k-1}a_n S_n+
   \sum_{i=k}^{2k-1}W_i\big(-a_i I+(1+(-1)^i)a_i M\big).
\end{equation}
Indeed the multiplier on the right of $W_i$ in
$\sum_n a_n S_n$ is the coefficient of $Y^i$ in $P_k(M+Y)$.
On the two complementary idempotents $I-M$ and $M$ it is respectively
$a_i$ and $-(-1)^i a_i$ for $i>0$. Move this term to the other side.
Since $(1+(-1)^i)a_i=0$ at the top odd degree,
each term uses at most $2k-1$ letters, including a possible rightmost
bit. In a slow term the displacement is strictly below
$2kv_0=1/(50q)$. For the other terms we refine into fast
windows and take the inverse factors in increasing order.

\subsection{One coefficient across all windows}
Group interchangeable slots by color, with count vector $\eta$.
Use divided powers in variables $\mathbf T$, truncated above total
degree $2k-1$, with multiplication
\[
 \mathbf T^{[\rho]}\mathbf T^{[\sigma]}=
 \binom{\rho+\sigma}{\rho}\mathbf T^{[\rho+\sigma]},
 \qquad \binom{\eta}{\rho}=\prod_c\binom{\eta_c}{\rho_c}.
\]
Indeed $\mathbf T^{[\eta]}$ represents the sum of all square-free slot
monomials of counts $\eta$ in a sufficiently large supply of slots.
Each surviving split of the slots between two factors occurs once.
Thus the coefficient is the value on any one labelled set of these
counts. For commuting letters $\mathbf B$ put
\[
 \mathcal E_\Delta(\mathbf B)=\sum_\eta\mathbf B^\eta\mathbf T^{[\eta]},
 \qquad \mathbf B^\eta=\prod_c B_c^{\eta_c},\qquad
 \mathcal E_\Delta(\mathbf B+\mathbf C)=\mathcal E_\Delta(\mathbf B)\mathcal E_\Delta(\mathbf C)
\]
for mutually commuting families. This last assertion is the binomial
theorem and involves no division. In the linear model letters act by
$B\mapsto T_{\iota(B)}$, extended coefficientwise to polynomials.
The constant term in the divided powers acts by $I$.

Use color $0$ for the bit and one color for each dyadic scale $d$.
In window $[v,2v)$ use the letters
\[
 B_{v,0}=b,\qquad B_{v,d}=L_{v,d}-Y A_{v,d}
\]
with a single ordinary indeterminate $Y$. Let $W_v(\mathbf B_v)$ be
the inverse window factor of $\mathcal E_\Delta(\mathbf B_v)$ and set
\begin{equation}\label{eq:ordered}
 \mathcal W(Y)=\prod_{v\ {\rm increasing}}W_v(\mathbf B_v),\qquad
 \alpha_i=(i-k,(2m)_d),\qquad
 [\mathbf T^{[\alpha_i]}]\mathcal W(1)=\gamma^k W_i .
\end{equation}
Indeed at $Y=1$ the $k$ colored slots other than color $0$ all carry
$\gamma b$ in every window. Multilinearity extracts $\gamma^k$, and
refinement gives the inverse fast factor for identical bits.
Higher windows are empty since all times are in $[-10,10]$.

Write $H_i=-a_i I+(1+(-1)^i)a_i M$ and put
$\Theta_{i,r}=[Y^r\mathbf T^{[\alpha_i]}]\mathcal W(Y)H_i$.
Equation \eqref{eq:bit} now reads
\begin{equation}\label{hi:expanded}
 M=\sum_{n=1}^{2k-1}a_n S_n+
   \gamma^{-k}\sum_{i=k}^{2k-1}\sum_{r=0}^k\Theta_{i,r}.
\end{equation}
A monomial of degree $r$ in $Y$ uses exactly $r$ pads. If $r<m$,
each scale still has at least $m$ low letters. We correct only $r\ge m$.

Start with a fan split of $y$, apply $H_i$ and then the windows from
largest to smallest. All products use coefficient convolution, with
the integer implementation below in Section~\ref{sec:actual}.
Implement $M$ by multiplying the cell sum by $b$ and splitting
again. In a convolution we may sum several products before splitting. Let
$R_{b,i,r}$ be the sum over end cells of the resulting coefficient
at $(\alpha_i,r)$. Replace $q^jw$ by
\begin{equation}\label{packet}
 q^j w-q^{j-kr_0}\sum_b c_b
           \sum_{i=k}^{2k-1}\sum_{r=m}^k R_{b,i,r}.
\end{equation}
Restore the original signs and lane permutations afterwards to obtain
$z_j$. This integer program is independent of $p$ and $l$.

\subsection{Verification of the multiplicity}
Fix the test of Section~\ref{sec:test}. In this subsection only,
write $\spec=\spec_m$ and interpret each scalar signal in $\cA$
by reduction modulo $p$ and the label map. Two elements agree
on a region if the last spectrum of their difference misses the
region. Agreement is stable under linear combinations. For products
we will always apply the spectral product rule.

Two facts about $\cM$ will be useful. In its closed addition relation,
upper bounds on the same linear coordinate of both summands give
their sum as an upper bound on the result. Under those bounds, if the result has finite
coordinate then both summands have finite coordinate, adding exactly.
The same is true for lower bounds. This follows by taking nets of
ordinary sums. Moreover an infinite point of $\cM$ has a unique
limiting direction. Indeed a net converging to it escapes every
bounded set. Distinct cluster directions would be strictly separated
by a homogeneous linear form, which would then have both $+\infty$
and $-\infty$ as cluster values. Closed half-plane conditions through
the origin therefore impose the corresponding conditions on this
direction. A support function positive in the limiting direction
takes value $+\infty$. Consequently, a holding with support at least
$Z\|P\|$ off an open sector confines the last spectrum to the union
of that open sector and the finite ball of radius $Z^{-1}$.

Set
\[
 E_w=\{P\in\R^2: 0.9\le s\le1.1,\quad r/s\in I_w\}.
\]
By the holdings in Section~\ref{sec:seed}, $w$ agrees there with $xy$.
Every discarded piece of $x-x_+$ has support at least
$M_0^{10}\|P\|$ everywhere, by the inherited holding on its open
sector and the new walls off it. Hence $\spec(x-x_+)$ lies in the
ball of radius $M_0^{-10}$. For $P\in E_w$ and $Q$ in that ball,
the horizontal coordinate of $P-Q$ is at least $0.9-M_0^{-10}$.
Its slope differs from that of $P$ by at most
\[
 \frac{(1+M_0)M_0^{-10}}{0.9-M_0^{-10}}
       <\frac{d_{xy}}{2q}.
\]
The right side is a lower bound for the gap between $I_w$ and $I_y$.
Thus $P-Q$ is outside both the anchor sector and the small ball,
which excludes it from $\spec(y)$. The product rule proves agreement
on $E_w$ of
\[
              w,\qquad xy,\qquad x_+y=\sum_b c_b\,by .
\]

\smallhead{Comparison of the integral and linear calculations}
A fan output $v$ and its linear counterpart satisfy
\[
 v_C-\mathcal D_C\Sigma v
     =\sum_{B\ne C}(\mathcal D_B v_C-\mathcal D_C v_B).
\]
Outside the ball of radius $Z_0^{-1}$ the open cell of $v_C$ misses
every other closed cell. Thus the spectrum of the difference lies in
that ball. A general gate splits $\sum_\nu u_\nu\Sigma v_\nu$,
where $u_\nu$ are signed products of letters including integer
coefficients. In the linear model it applies
$\sum_\nu\mathcal D M_{u_\nu}\Sigma\widetilde v_\nu$ to the corresponding
inputs, since $\Sigma\mathcal D=1$. The difference is the fan error
just estimated plus
$\sum_\nu\mathcal D M_{u_\nu}\Sigma(v_\nu-\widetilde v_\nu)$.
Each letter satisfies $\ell\le\|\ell\|/Z_0$ on its spectrum.
Induction by the product rule bounds the difference after $h$
letters by $\ell\le(h+1)\|\ell\|/Z_0$ on its last spectrum.
The initial split gives $h=0$. Each product adds its number of letters,
and cellwise linear combinations take the largest bound.
This is $o(1)$ for $h\le 2k$, whereas $\ell>0.7$ on $E_w$.
Thus on $E_w$ we have agreement of
\begin{equation}\label{hi:normalize}
 R_{b,i,r}\qquad\text{and}\qquad
       \sum_{C\ {\rm end}}(\Theta_{i,r}\,\mathcal D y)_C .
\end{equation}

\smallhead{Displacements on contributing paths}
Consider a path of $h\le2k$ letter blocks on $\mathcal D y$, allowing
further cuts of the letters. If $P\in E_w$ belongs to its final
spectrum, backward application of the product and cut rules gives
\[
 P_h=P,\qquad P_i=P_{i-1}+Q_i,\qquad P_i\in C_i ,
\]
where $P_0\in\spec(\mathcal D_{C_0} y)$ and $Q_i$ belongs to the
$i$th letter spectrum. The addition relation is initially that of
$\cM$. The anchor and letter sectors and their small balls give
lower bounds on $s(P_0)$ and $s(Q_i)$, hence also on every $s(P_i)$.
Working backwards from $P$ shows that all horizontal coordinates
are finite. The bounded slopes then force $P_0$ and all $Q_i$ to
be finite, so every addition takes place in the plane.

Only small-ball steps can decrease $s$ or increase $\ell$. Each
total error is bounded by $\epsilon_0=2k(1+\|\ell\|)/Z_0=o(1)$.
In particular $\ell(P_0)\ge\ell(P)-\epsilon_0$ rules out the
anchor ball, on which $|\ell|\le 2M_0^{-8}$. Now use
\[
 \begin{split}
 s(P_0)-\epsilon_0&\le s(P_i)\le s(P)+\epsilon_0,\\
 \ell(P)-\epsilon_0&\le \ell(P_i)\le\ell(P_0)+\epsilon_0.
 \end{split}
\]
The anchor and target slope bounds give
$0.8\le s(P_i),\ell(P_i)\le1.2$. Also
$\|P_i\|\le6M_0$ by $r=as+d_{xy}\ell$, $|a|\le M_0$ and
$d_{xy}\le2M_0$. The clock reads $s/\ell$ without clipping
or regularization. The initial time is at most one and the final
time at least $(1-1/(2q))^{-1}$. Allowing the two sampling errors,
\[
                     t_{C_h}-t_{C_0}\ge1/(3q).
\]
Every path in a fixed block has the same total displacement.
Consequently no slow block in \eqref{eq:bit} can reach $E_w$.

For a letter in its sector,
\[
 t(P_i)-t(P_{i-1})
 =\frac{s(Q_i)}{\ell(P_i)}
   -\frac{s(P_{i-1})\ell(Q_i)}{\ell(P_i)\ell(P_{i-1})}
 \in [s(Q_i)/2,\,2s(Q_i)] ,
\]
using $-s(Q_i)/q^2\le\ell(Q_i)\le0$. A small-ball step has absolute
time change $O((1+\|\ell\|)/Z_0)$. Both this error and the errors of
sampling are $o(v_0)$ uniformly.

\smallhead{Terms with fewer than $m$ pads}
Expand the coefficient of $\mathcal W(Y)$ in labelled slots.
Choose $[d,2d]$ containing the test parameter $l$. In each summand
at least $m$ slots of color $d$ use low signals. Select $m$ of them. For each, with its own window $[v,2v)$, use two affine
cuts on $L_{v,d}$ to obtain three pieces with spectral bounds
\[
           s\le v/4,\qquad v/4\le s\le8v,\qquad s\ge8v .
\]
Each piece retains the original angular restriction. The middle one
passes tag one everywhere by \eqref{band-in} and $Vv_0/4>3/4$.
Its last spectrum omits the origin.

Expand all selected slots by multilinearity. The cut signals still
give commuting operators since they act through multiplication in
$\cA$. In any term using a side piece choose one such slot and use
the one-slot cancellation of Section~\ref{sec:ordered} in its window.
For the lower side we may require displacement at least $v$ but the
speed estimate gives at most $v/2+o(v_0)$. For the upper side we may
require displacement less than $2v$ but the estimate gives at least
$4v-o(v_0)$. The small ball is impossible on that side. Neither
case reaches $E_w$. When all selected slots are middle pieces,
Lemma~\ref{lem:tagpath} gives tag $m$ on each path and hence for
their sum. The choice of one side slot is made afresh in each
expanded term. This is why the selected slots can lie in different
windows.

\smallhead{Restoring the packet}
Apply \eqref{hi:expanded} to $\mathcal D y$ and sum the end
components. On the interior of the target sector only end cells
contribute to $M\mathcal D y=\mathcal D(by)$. Thus in that part
of $E_w$, the exclusions just proved and \eqref{hi:normalize}
give agreement of $by$ and
$\gamma^{-k}\sum_{i=k}^{2k-1}\sum_{r=m}^k R_{b,i,r}$.
Multiply by $q^jc_b$, sum over the bits and use the agreement
of $w$ with $x_+y$. This proves tag $m$ for \eqref{packet} there.

Elsewhere in $0.9\le s\le1.1$, including the two boundary rays,
$w$ and all end-cell components separately pass tag $m$ by
confinement. This includes infinite points in the strip, whose
directions are vertical. Each permutation entry has spectrum in
$|s|\le(3/4)/1000$. Thus for a product with such an entry at
$s=1$ the adjusted packet would have to contribute within the strip
just excluded. Summation gives the required tag for $z_j$.

\subsection{The residue calculation on the computed vectors}\label{sec:actual}
Work now in $G_N$. To show that the correction is known on $F$, we
use the finite-read rules from Section~\ref{sec:finite}. The key is
to prove a cancellation on the vectors already present, without
forming auxiliary splits for every possible sequence of letters.
Write $H_0(P)=10\max(\ell(P),0)$. Then $H_0\square H_0=H_0$ by
subadditivity and the decomposition $P=P+0$.

Fix the entire list of central labels of the integer construction,
including all split variables. Retain the old labels under every
extension. In the additive group of $G_N$-valued signals on this
list, those certified known on $H_0$ by Section~\ref{sec:finite}
form a subgroup by the minimum and negation rules. Let $\mathcal Q$
be the quotient and $[x]$ the class of $x$. A fixed letter $L$ known on $H_0$ acts by multiplication,
since $[x]=0$ implies $[Lx]=0$ by $H_0\square H_0=H_0$. In the series representation this
action is $\Phi_N(L)\star\Phi_N(x)$. We only multiply by fixed
letters, so only distributivity and associativity of $\star$ are
needed to define the action. Every integral letter in the correction is
known on $H_0$. Indeed
$\ell\le0$ on the sector of the bit, and off that sector the holding
polytope supplies a bound $Z_0\|P\|\ge H_0(P)$. The known subgroup
need not be an ideal of the entire signal ring. In particular a
letter can have zero class and still act nontrivially.

For each angular cell $C$ let $t_C$ be its sampled time. A component
$x_C$ is \emph{confined} if it is known on a profile dominating
$Z_0\|P\|$ outside the open cell, where $Z_0\|P\|\ge H_0(P)$ everywhere.
The fan outputs have this property. A linear combination within
one cell retains it by taking the minimum of the finitely many
available profiles. Thus every vector used by the circuit has confined
components. Put $\Sigma X=\sum_C x_C$.

\begin{lemma}[Local uniqueness]\label{direct}
If $\Sigma X$ is known on a profile dominating $H_0$ in the open cell
$C$, then $[x_C]=0$. In particular $[\Sigma X]=0$ implies componentwise
vanishing in $\mathcal Q$.
\end{lemma}
\begin{proof}
In $C$, subtracting the other components preserves a lower bound of $H_0$
on the available profile. Off $C$ the confinement profile of $x_C$
already dominates $H_0$. Taking the maximum proves the assertion.
\end{proof}

More generally a gate splits the sum $\sum_i L_i\Sigma X_i$,
where $L_i$ are signed products of letters with integer coefficients.
Its output $X'$ satisfies $[\Sigma X']=\sum_i L_i[\Sigma X_i]$.
By local uniqueness it sends componentwise zero inputs in the
quotient to componentwise zero outputs, even if the split uses fresh
labels. Cellwise linear combinations also have this property.

\smallhead{How far a revealed pad can move}
Let $A$ be one of the pad letters. The only displacement property
needed is the following local version of \cite[Lemma 20.4]{OAI}.
For $x_C$ confined to $C$,
\begin{equation}\label{pad}
 \left|t_D-t_C\right|\ge v_0
 \ \Longrightarrow\
 Ax_C\ \text{is known on a profile dominating $H_0$ in the open cell $D$}.
\end{equation}
In particular the product need not have been split into cells.

To check \eqref{pad}, use \eqref{slot}. The copy of
$L_{v,d}=\gamma b+A$ modulo $q$ at horizontal distance $u^{40}$
determines the whole pad since $q\mid\gamma$ and $0\le A<q$.
Here the local basis label is decoded to its integer representative
before reduction modulo $q^N$. No additive lifting of arbitrary
residue shares is required. The holding polytope
supplies $Z_0\|P\|$ off the bit sector, while within the sector
$s\ge\|P\|/\sqrt{1+M_0^2}$. The maximum profile $f_A$ therefore dominates
$u^{35}\|P\|$. Write $f_C$ for the confinement profile.
If $f_C\square f_A$ fell below $H_0$ at $P$ in $D$, there would be a
splitting $P=P'+Q$ with
\[
 \|Q\|/\|P\|<10\|\ell\|u^{-35}\le20M_0^2u^{-35}.
\]
For $P=0$ the proposed strict deficit is impossible. Otherwise
$\|P'\|\ge\|P\|-\|Q\|\ge\|P\|/2$, so the bound off the open cell
would give $f_C(P')\ge Z_0\|P\|/2>H_0(P)$. Thus $P'$ is in $C$. The time function has Lipschitz
constant at most $M_0^7$ on the unit circle and the sampling error is
at most $u^{-20}$, by the clock estimate above. The unit directions differ in norm by at most
$2\|Q\|/\|P\|$. Thus
\[
 |t_D-t_C|\le 2u^{-20}+40M_0^9u^{-35}<v_0,
\]
for the cutoff \eqref{slot}. Moreover \eqref{pad} holds for any
nonempty product of pads. Its finite profile still dominates
$u^{35}\|P\|$ by the convolution rule and the triangle inequality.

\subsection{Cancellation by the exponential law}
In one window write $\mathbf B=\mathbf L-Y\mathbf A$, with entries
$L_0=b$, $A_0=0$ at color zero. For a threshold $a\ge v_0$ let
$F^{(a)}$ be the fast factor of $\mathcal E_\Delta(\mathbf B)$. In the
linear model $\mathcal E_\Delta(-\mathbf B)F^{(a)}$ is the inverse slow
factor. We implement this relation on totals.

Start with a vector polynomial $x(Y)$ on one cell $C$, and sum
separate calls over starting cells for a general input. Write
$\Pi_{a,h}$ for projection onto $D$ with $t_D-t_C\ge ah$.
Set $F_0=R_0=x$, and in increasing positive degree use
\begin{equation}\label{rec}
 \begin{aligned}
 \Sigma X_\eta&=\sum_{0<|\rho|,\ \rho\le\eta}
      \binom\eta\rho(-\mathbf B)^\rho\,\Sigma F_{\eta-\rho},\\
 F_\eta&=-\Pi_{a,|\eta|}X_\eta,\qquad
 R_\eta=(1-\Pi_{a,|\eta|})X_\eta .
 \end{aligned}
\end{equation}
Make just one fan split for each $Y$-coefficient of the first line
to define $X_\eta$. In the linear model the fan is $\mathcal D$,
so the first line computes the nonconstant left-factor contributions
in $\mathcal E_\Delta(-\mathbf B)F^{(a)}$. The second line cancels their
fast part, as required by uniqueness. In the actual circuit the
identity on totals holds exactly. With $\Sigma F=\sum_\eta
(\Sigma F_\eta)\mathbf T^{[\eta]}$ and likewise for $R$ this says
\[
             \Sigma R=\mathcal E_\Delta(Y\mathbf A)
                         \mathcal E_\Delta(-\mathbf L)\,\Sigma F .
\]
This is also an eñe identity in $G_N$. Apply $\Phi_N$ to individual
coefficients of the series in $\mathbf T,Y$. Then addition is ordinary
multiplication of the images and letter multiplication is $\star$.
In particular $\Sigma F_\eta$ is represented coefficientwise by the
product of the images of its components. These identities precede
projection and use no division in $G_N$.

\smallhead{Separating the two ranges on actual signals}
Call a class locally zero on $D$ if a representative is known on
a profile dominating $H_0$ in the open cell $D$. This is independent
of the representative by the minimum rule. Fix the starting cell
$C$ and threshold $a$ of a call. At degree $h>0$ define
$\mathcal Q_h^+$ to be the sum of the subgroups of confined classes
in cells with $t_D-t_C\ge ah$. Let $\mathcal Q_h^-$ consist of
classes locally zero on each of these cells. By Lemma~\ref{direct},
\[
                \mathcal Q_h^+\cap\mathcal Q_h^-=0 .
\]
The weight cut therefore gives uniqueness even if there is no
projection of arbitrary classes onto the two ranges.

Indeed let $\mathfrak E$ be a divided-power series of additive
operators on $\mathcal Q[Y]$ with constant term the identity.
There is at most one vector series $f$ with prescribed constant
term such that in every positive degree $h=|\eta|$,
\begin{equation}\label{eq:actualranges}
 f_\eta\in\mathcal Q_h^+[Y],\qquad
 (\mathfrak E f)_\eta\in\mathcal Q_h^-[Y].
\end{equation}
In the first degree of disagreement multiplication by $\mathfrak E$
leaves each coefficient of the difference unchanged. It would then
belong to both subgroups. For
$\mathfrak E(Y)=\mathcal E_\Delta(Y\mathbf A)
                 \mathcal E_\Delta(-\mathbf L)$
the recursion \eqref{rec} provides a solution $f(Y)=[\Sigma F(Y)]$
with residual $[\Sigma R(Y)]$. Each residual in positive degree
is a sum of confined slow components, hence locally zero on the
fast cells.

\begin{theorem}[Cancellation without auxiliary splits]\label{cancel}
Suppose every positive $Y$-coefficient of the input has zero class
componentwise in $\mathcal Q$. Then this holds for every $F_\eta$
and for the output of each inverse window.
\end{theorem}
\begin{proof}
Regard $f(0)$ as a constant polynomial in $Y$. Its constant term in
the divided powers agrees with that of $f(Y)$ by the input hypothesis.
Its positive-degree coefficients already lie in the required fast
subgroups. The exponential law gives
\[
        \mathfrak E(Y) f(0)=\mathcal E_\Delta(Y\mathbf A)
                                      [\Sigma R(0)] .
\]
The constant term in $Y$ satisfies the residual condition. At $r>0$
we have
\begin{equation}\label{pascal}
 [Y^r](\mathfrak E(Y) f(0))_\eta=
 \sum_{\substack{\rho\le\eta\\|\rho|=r}}
       \binom\eta\rho\mathbf A^\rho
                         [\Sigma R_{\eta-\rho}(0)] .
\end{equation}
Fix a fast cell $D$ at degree $h=|\eta|$. Every contributing cell
$B$ of $R_{\eta-\rho}(0)$ satisfies $t_B-t_C\le a(h-r)$, since it is
slow or is the original input at $C$. Thus $t_D-t_B\ge ar\ge v_0$.
By \eqref{pad} each product in \eqref{pascal} is locally zero on $D$.
It follows that $f(0)$ also solves \eqref{eq:actualranges}. Uniqueness
gives $f(Y)=f(0)$, and Lemma~\ref{direct} gives the same equality
componentwise for the computed vectors.

For an inverse window $W_v$, refinement gives
$F^{(v)}W_v=F^{(2v)}$ in the linear model. Keep the input $x$ on
a single cell $C$ and set $W_0(x)=x$. Projecting this identity
below slope $2v$ in positive degree gives
\[
 W_\eta(x)=-(1-\Pi_{2v,|\eta|})
   \sum_{\substack{0<|\rho|\\\rho\le\eta}}\binom\eta\rho
        F^{(v)}_\rho\big(W_{\eta-\rho}(x)\big).
\]
Indeed the projection fixes the entire window coefficient and
kills the right side of the factorization identity. Only calls at
threshold $v$ are required. Implement the formula on the actual
vectors, summing calls over starting cells before the outer
projection relative to $C$. The assertion follows by induction
since cell projections preserve componentwise vanishing.
Combine the results for distinct input cells by addition and for
series inputs by divided-power convolution. This proves the
assertion through all windows.
\end{proof}

The input after $H_i$ is independent of $Y$. Hence every corrected
component is known on $H_0$. On an open end cell
$H_0\ge10(1-2/q)s\ge s_+$, and confinement gives the latter bound
elsewhere. The maximum rule makes $R_{b,i,r}$ known on $s_+$ for
$r\ge m$. The integer $q^{j-kr_0}$ acts directly in $G_N$. Each
permutation entry is known on a profile dominating $1000|s|$ and
$s_+\square s_+=s_+$. Thus $z_j-q^jo_j$ is known on $s_+$ and
hence on $F$ in every permitted extension.

\subsection{Counting the splits and choosing the precision}\label{sec:bounds}
There are $O(\mathcal L)$ windows and $D_c+1=O(\mathcal L)$
colors. For a given $\alpha_i$, including the marker $Y$, there
are at most
\[
      D=(k+1)(2k+1)^{D_c+1}=\exp(O(\mathcal L^2))
\]
coefficient positions. Only $Y$-degrees up to the number of scaled
slots are computed. With $J$ cells, \eqref{rec} has size polynomial
in $JD$ for each call. There are at most $D^2$ pairs of subcounts per
starting cell. Expand a product of the binomials $L_d-YA_d$ by
counts per color, with at most $D$ terms of at most $2k$ factors
for any such pair. The inverse recursion calls this table at most
$2D^2$ times on stored outputs. Convolution over a window adds
at most $D^2$ such calls. Reuse the resulting coefficient table at
the next window. Thus the whole circuit, including polynomially many
packets and bits, uses at most $\exp(C_{\rm s}\mathcal L^2)$
scalar fan splits per lane for fixed $C_{\rm s}$.

A jump of degree $h>0$ costs $O(h)$ edges and logarithmic coefficient
$O(h\log(2k))$ by the binomial bounds. The jumps sum to the output
degree in \eqref{rec}. In the inverse recursion each jump calls
\eqref{rec} at just that degree. Across windows the degrees again
add, with at most $O(\mathcal L)$ identity steps. The external
coefficients satisfy $\sum|a_i|\le3^{2k-1}$ by the formula for $P_k$.
Thus path length is $O(k)$ and the total logarithmic edge weight
per path is $O(k\log(2k))$.

We justify the parameters of \eqref{precision}. Choose $C_r$ large
and then $C_N$ large enough that $kr_0<N/2$ for all large $m$.
For the initial localization of $x$, take inverse-polynomial
tolerances with combined error at most $nm^{-200}$, as in \cite[Section 20.2]{OAI}. Since $N\le m^2$ eventually, $M_0$, every seed list length and
$Z_0$ are polynomially bounded in $m$. The initial split of each
entry therefore raises its log width by just $O_q(\log m)$.
Including the seed bound, this gives $O_q(\log m)$ binary positions
per entry and log width $O_q(\log m)$ for their coefficients $c_b$.

Give each main split error $\varepsilon=\exp(-(C_{\rm s}+1)\mathcal L^2)$.
The total is $O(m^{-200})$ per lane for large $m$. For a fan with $b'$
cells, support bound $Z_0$ and input log width $h\le m^4$ the
width increment of Lemma~\ref{lem:fan} is
\[
 O_q\left(\log\frac{(2+h)b' Z_0}{\varepsilon}\right)
                 =O_q(\mathcal L^2),
\]
since $b'$ and $Z_0$ have fixed polynomial bounds. At a linear
combination the log of the number of inputs costs $O(\mathcal L^2)$ in
addition to the edge weight. Thus each path has overhead $O(k\mathcal L^2)$
plus a fixed power of $\mathcal L$ from the seed. The provisional bound
$h\le m^4$ closes by induction since even $O(kr_0+k\mathcal L^2)+\mathrm{polylog}(m)$
is $o(m^4)$.
For the coefficient indexed by $(\eta,r)$ assign the weight
$\omega=\sum_{c\ne0}\eta_c-r$, the number of low letters
among the scaled slots. In computing the entry $\alpha_i$ keep the order ideal
$\eta\le\alpha_i$ componentwise. Powers
$r>\sum_{c\ne0}\eta_c$ are structurally absent and are omitted
before any fan is split. Inside the permitted range a vanishing
coefficient is still split with its assigned weight.
Only nonnegative weights are needed. Products add
weights and every summand at an index has the same assigned
weight. Use a separate bound for each index, common to the lanes.
Even a split of a zero signal retains that weight in the bound.
Thus inductively the log width minus $\omega r_0\log q$ is at most
the path overhead just estimated. Indeed only $L_{v,d}$ costs
$r_0\log q+O_q(1)$ per letter, while a bit or pad costs $O_q(1)$.
At $(\alpha_i,r)$ with $r\ge m$ the weight is $k-r\le k-m$.
Hence each $R_{b,i,r}$ has log width at most
$(k-m)r_0\log q+O_q(k\mathcal L^2)+\mathrm{polylog}(m)$.
Multiplying by $q^{j-kr_0}$ and summing therefore bounds the absolute
correction in each lane by
\[
 q^j\exp\big(-mr_0\log q+O(k\mathcal L^2)+\mathrm{polylog}(m)\big)=o(q^j).
\]
For this estimate there is no factor $n$ in a single lane. At
each label the restoring permutation picks one lane, and the number
of terms summed there has logarithm $O(\mathcal L^2)$. The constants
in the overhead can be fixed before $C_r,C_N$.
Indeed $N\le m^2$ eventually, so the polynomial bounds on cells,
packets and seed parameters can all be taken from this larger range.
In particular $k\le C_k m\mathcal L$ with $C_k$ independent of
$C_r,C_N$. If the path overhead above is bounded by
$C_* k\mathcal L^2+\mathrm{polylog}(m)$, take
$C_r\log q>C_* C_k+1$ and then $C_N>4 C_k(C_r+1)$. This justifies
both the negative exponent and the nonnegative shift in \eqref{packet}.
The seed has log width $O_q(\log R_j)$ by
Section~\ref{sec:seed}, and adding the correction $o(q^j)$ to
$q^jo_j$ preserves the asserted high-digit bound. The log width
of each low signal in this part is $O_q(\mathcal L^3)$, since
the initial bit localization adds only $O_q(\log m)$ to the input
log width and the pad is bounded.
For the angular charge, the two geometric sums give
\[
 \sum_{v,d}s_{v,d}^{-1}
       =8\sum_v v^{-1}\sum_d d^{-1}=O_q(km^\xi).
\]
The walls have $Z_0>2V$, so only the sector of a first-factor entry
contributes to its low signals in \eqref{eq:angular}. Those signals
are reused across packets. Multiplying by the number of bits
per entry, by the width bound and by the sum of the sector integrals
from Section~\ref{sec:seed} gives at most
$O_q(km^\xi(1+r_0)\log m)\le m^{1+10\xi}$ per lane.
The number of low signals, their holding radii and vertex counts,
and their band and destination parameters and reciprocals satisfy
the size bounds of Section~\ref{sec:test}. These counts involve
the initial bit splits only. All other splits are internal operations.

\smallhead{Preservation of both increments}
The total split error is $O(nm^{-200})=O(n/R_j)$. Indeed
$R_j\le m^8$ eventually, by \eqref{precision}. Each split contributes the same
nominal increment to $\cH$ and $\mathsf J$ up to its stated error, uniformly
in any context retaining its input. An independent pad on $U$ is
recovered exactly at $VD$ by the new residue copy. The resulting
difference of increments is
\[
       (\log q)\big(W(U\cup\{VD\})-W(U)\big)
       =(\log q)\int (Vs-h_U)_+\,d\mu .
\]
Summing supplies exactly $B_j$. Together with the initial seed
inequality this proves $\mathsf J(T_j^*)\ge\cH(T_j)+B_j-O(n/R_j)$.
For the residue increment of $o_j$ compare two orders, with and
without its read at $\tau_j F$ before the extension. The pad
increments agree exactly, the read baseline is unchanged, and the
split increments differ in total by $O(n/R_j)$. Hence the seed's
lower bound persists. This proves Proposition~\ref{in:digit} in
the high case. \hfill$\square$

\section{Assembly by successive Witt coefficients}\label{sec:assemble}
We use the three-share geometry of \cite[Section 14]{OAI}.
At a test prime the construction needs an exact integer equality,
so we place an integer carry at $D$. At the digit prime we will
factor the same sharing constraint through the successive
truncations of Section~\ref{sec:digitcontact}. Their symbols
are functions of earlier labels and need no added copies in $T$.

\subsection{The triangle and the exact carry}
Choose $L_0=m^{10}$ and set
\[
 a=L_0(2,-1),\qquad b=L_0(-3,1),\qquad K_y=\conv\{O,a,b\}.
\]
Hold the three shares on the segments from $O$ to $D,2D-a,2D-b$,
respectively. Their profile is
\begin{equation}\label{eq:F}
 F(P)=\min\{s_+,(2s-a\cdot P)_+,(2s-b\cdot P)_+\}.
\end{equation}
For $s>0$, $h_{K_y}/s=L_0\max(0,2-r/s,r/s-3)$ and
$F/s=\min(1,(2-h_{K_y}/s)_+)$. Thus $h_{K_y}=0$ and $F=s$ on
$\Omega$, while the two outside intervals of possible positivity have
slope length $2/L_0$ each. In the coordinate $t=r/s$ the density
of $s\dd\mu$ is $\dd t/(2(1+t^2)^{3/2})$. On either side of $[2,3]$
the ratio $F/s$ stays at one for length $1/L_0$ and decreases
linearly to zero over the next $1/L_0$. Consequently
\[
 I_F-\Delta=
 \frac{3}{4L_0}\left(5^{-3/2}+10^{-3/2}\right)+O(L_0^{-2}).
\]
We will use $N(I_F-\Delta)=o(1)$.

Take $A=\lfloor\sqrt{\log m}\rfloor$. This choice gives
$A\to\infty$ and $A=o(b_{\rm init})$ by \eqref{eq:surplus}.
Use every digit from $m$ through $N-1$
and take independent tensors from Proposition~\ref{in:digit} at this
profile for $m\le j<N$. Take a common multiple of the lane counts so that all have
$n$ lanes. Use this common multiple by taking independent tensor powers
of each constituent. Both values and the lower bounds for the
joint residue increments add, since the read of independently
concatenated vectors with separate tuples of shares is itself
a tensor product. For the tag test, pull functions back by the
projection of full central labels onto any constituent and compose
with the test's unital algebra map. This retains the required
holdings and low constraints, including after adjoining all
subsequent labels.
In each lane place independent integer labels $0\le Y_0<q^m$ and
$0\le Y_1<q^A$ on $K_y$. Set
\begin{equation}\label{eq:w}
 y=Y_0+q^mY_1,\qquad
 w=y-\sum_{m\le j<N} z_j .
\end{equation}
Read $w\bmod q^N$ in each lane by the three shares, summing over
all realizations. Lift their residues to centered
integers $|U_i|\le(q^N-1)/2$ and place at $D$ the exact carry
\begin{equation}\label{eq:C}
 C_{\rm int}=(w-U_1-U_2-U_3)/q^N\in\Z .
\end{equation}
This integer can be read from a framed graph before reduction.
Use the chosen integer lifts to form
\[
       F_{\rm int}=\cP_q^{w}\Big/\prod_{i=1}^3\cP_q^{U_i}.
\]
Its exponent is divisible by $q^N$. By the first part of
\eqref{eq:coefficientcomparison},
\begin{equation}\label{eq:integergraph}
       C_{\rm int}=q^{-N-1}[Z]R_q(F_{\rm int}).
\end{equation}
The value lies in $\Z$ and uses the actual lifts. Merely
knowing the graph modulo $(q,Z^{q^N})$ would lose this integer.

The entire share tuple remains part of the central label.
Thus the copy of the exact carry is deterministic. This completes
$T$. Its extension $T^+$ adds the low residues and exact output
$y$ as in Section~\ref{sec:test}.

\smallhead{The cost of the exact carry}
For the low digits we have
\[
 q^{-N}\bigg(|y|+\sum_{m\le j<N/2}|z_j|\bigg)
 \le q^{m+A-N}+N\exp\big(-N(\log q)/2+O_q(m\log m)\big)=o(1)
\]
since $N/m\asymp(\log m)^4$. For a high digit put $r=N-j\ge1$.
Since $R_j=R_*r^4$, Proposition~\ref{in:digit} gives
\[
 q^{-N}\sum_{N/2\le j<N}|z_j|
 \ll_q\sum_{r\ge1} q^{-r}r^{a_q}=O_q(1)
\]
for a fixed $a_q$. The three centered representatives add at most
$3/2$ to this bound. Thus $C_{\rm int}$ has a fixed finite
alphabet $\mathcal C$ depending on $q$ alone. Since the central label determines the
carry, Lemma~\ref{lem:reveal} bounds the cost of copying it to $D$
by $W(\{O,D\})\log|\mathcal C|=O_q(1)$ per lane.

\smallhead{Admissibility}
The log width of $y$ is at most $(m+A)\log q=m\log q+o(b_{\rm init})$.
The low lists are concatenated over fewer than $N$ positions,
preserving their size requirements since $N$ is polynomial in $m$.
The angular expenditure is at most
$nNm^{1+10\xi}=O(nm^{2+10\xi}(\log m)^4)\le nm^{2+50\xi}$ for large $m$.
For $s=1$ the holdings of $y$ suffice when $h_{K_y}>3/4$, including
infinite vertical coordinates. Otherwise $P\in\Omega_+$ and all the
share endpoints and $D$ pair to at least one with $P$. The equality
$w=U_1+U_2+U_3+q^N C_{\rm int}$ holds in $\Z$. Reducing it modulo the
test prime $p$ proves the tag claim for $w$. The individual tag claims
for $z_j$ give \eqref{eq:target} by the sum rule. This is where the
exact carry is needed, since the test prime differs from $q$.

\subsection{Reading the carries from one Witt product}
For the lower estimate on $\mathsf J$ forget the exact carry at $D$,
retain all low residue copies, and keep only
$Y_1=\lfloor y/q^m\rfloor$ from the final copy of $y$ at $D/100$.
These local maps preserve the central labels and can only decrease
$\mathsf J$. In basis coordinates the maps send $e_{C_{\rm int}}$
to $1$, leaving the first share at $D$ intact, and send $e_y$
to $e_{\lfloor y/q^m\rfloor}$. This second map needs the
integer label recovered in Section~\ref{sec:upper}.
Before any shares are introduced, the resulting context is
a product of the $T_j^*$ and the two independent diagonals, one of
which now also supplies $Y_1$ at $D/100$. We can put these copies
first because they do not depend on the share tuple. Retaining
the carry at $D$ would invalidate this independence argument.
Now replace the shared value by
\[
 w'=y-\sum_{m\le j<N}q^jo_j\pmod{q^N}.
\]
Its normalized read has exactly the same increment in this
context. Indeed the quotient
\[
 \frac{\Phi_N(w)}{\Phi_N(w')}
   =\prod_{m\le j<N}\Phi_N(z_j-q^jo_j)^{-1}
\]
is known on $F$ by Proposition~\ref{in:digit}. After either read
the shares themselves make the corresponding value known on $F$.
The free operations then give the other value there. Comparing
the joint increment in both orders proves equality. To record the
comparison explicitly, let $\mathcal R[z]$ denote the tensor
obtained by adjoining the three shares of $z$ to this common
context, with their full tuple at the centre. The two reads have
the same baseline, so
\[
  \mathsf J(T^+)\ \ge\ \mathsf J(\mathcal R[w])
                  \ =\ \mathsf J(\mathcal R[w']).
\]
The inequality comes from the two projections. The equality is
one of costs and requires no local bijection between the share
tuples for $w$ and $w'$.

Relabel each share of $w'$ by its nonnegative representative, a local
bijection. Write that representative as
\[
 U_i^{(0)}+\sum_{j=m}^{N-1}q^j a_{i,j},\qquad
 0\le U_i^{(0)}<q^m,\quad 0\le a_{i,j}<q .
\]
First read $Y_0$ modulo $q^m$ using the $U_i^{(0)}$. For $m\le j\le N$
put $U_i^{(<j)}=U_i^{(0)}+\sum_{m\le h<j}q^h a_{i,h}$. At this
stage form the ordinary quotient
\begin{equation}\label{eq:carryseries}
 \mathcal D_j=
 \frac{\Phi_N(y)}
 {\prod_i\Phi_N(U_i^{(<j)})\,
  \prod_{m\le h<j} V_{q^h}\Phi_{N-h}(o_h)} .
\end{equation}
By \eqref{eq:contactread} the prefix condition on the shares is
$\mathcal D_j\equiv1\pmod{Z^{q^j}}$. At $j=m$ this amounts to the
initial read of $Y_0$. To extend the prefix by one digit we divide
$\mathcal D_j$ by
\[
       E(Z^{q^j})^{o_j}\prod_i E(Z^{q^j})^{a_{i,j}} .
\]
This series is $1$ modulo $Z^{q^j}$. By \eqref{eq:contactsymbol}
the new quotient is $1$ modulo $Z^{q^{j+1}}$ exactly when
\begin{equation}\label{eq:carryformula}
 \boxed{\quad
 C_j=-[Z^{q^j}]\mathcal D_j,\qquad
 \sum_i\bar a_{i,j}=C_j-\bar o_j\quad\text{in }\F_q .
 \quad}
\end{equation}
For $m\le j<N$ choose any integer $b$ with
$\Phi_N(b)=\mathcal D_j$. The prefix condition says $q^j\mid b$.
For $F=\cP_q^b$ the second part of \eqref{eq:coefficientcomparison}
therefore gives
\[
 C_j=[Z^{q^j}](1-\bar F)
      =\overline{q^{-j-1}[Z]R_q(F)} .
\]
Changing $b$ by a multiple of $q^N$ leaves this residue fixed.
These are the successive carries for $w'$, distinct from the
exact integer carry for $w$ in \eqref{eq:integergraph}.

Here the fact that the quotient stays in $H_N(\F_q)$ matters.
Within this summand the indicated coefficient alone detects the
next congruence. At $j=N$ the condition says precisely that the
shares sum to $w'$ in $G_N$. It implies every earlier condition
by truncation.

Over each prefix the possible lifts form a torsor under the kernel
of summation on $\F_q^3$. Two digits are free and the third is
forced. Thus the successive reads enumerate the original tuples
once each, with a local change of basis at the center and at each share.
Before step $j$ we can write the actual tensor of the prefix as
\[
       W_j\otimes\bigotimes_{h=j}^{N-1} T_h^* .
\]
Here $W_j$ records the two $Y$-labels, the blocks of smaller
index and the earlier shares. To see the independence explicitly,
represent the exponent
of $\mathcal D_j$ by
\[
 b_j=y-\sum_{i=1}^3 U_i^{(<j)}
           -\sum_{m\le h<j}q^h o_h .
\]
The prefix is valid precisely when $q^j\mid b_j$.
Thus $C_j=\overline{b_j/q^j}$ depends only on $W_j$, also
when $b_j$ is negative. The new read joins $W_j$ to $T_j^*$,
giving exactly the displayed factorization at step $j+1$.
For fixed original labels the initial choices and the successive
lifts number
\[
              q^{2mn}(q^{2n})^{N-m}=q^{2Nn}.
\]
This is the size of the original sharing fibre. Each lift has
its own central index, so no sum cancels in characteristic $q$.
No independence of the lanes within a block is used.

\begin{lemma}[Cost of a perturbed digit]\label{lem:carry}
Let $o,u\in\F_q^n$ be signal vectors in two independent centered
contexts. If the normalized read of $o$ on $\tau F$ costs at least
$n(\tau\Delta\log q-\varepsilon)$ in its own context, the normalized
read of $u-o$ on $F$ in their product
costs at least
\[
 n\big(\Delta\log q-\varepsilon/\tau-\tau I_F\log q\big)
 \qquad(0<\tau\le1).
\]
\end{lemma}
\begin{proof}
Let $G(t)$ be the normalized joint cost of reading $u$ on $\tau F$
and $u-o$ on $tF$. At $t=\tau$ the second read is equivalent in
cost to reading $o$, since either makes the other free. Independence
gives $G(\tau)-G(0)\ge n(\tau\Delta\log q-\varepsilon)$. By convexity
and $G(0)\ge0$,
\[
 G(1)\ge G(0)+\frac{G(\tau)-G(0)}{\tau}
       \ge n(\Delta\log q-\varepsilon/\tau).
\]
Appending the $u$ read last costs at most $n\tau I_F\log q$ by
Lemma~\ref{lem:baseline}. Subtraction proves the claim.
\end{proof}

\subsection{Cancellation of the full sharing term}
Let $P_0=n(m+A)(\log q) W(K_y)$ be the shared-diagonal value of $Y_0,Y_1$,
and $\mathcal B$ the total baseline of the three-share reads.
With $H_i$ the supports of the three segments, Lemma~\ref{lem:baseline}
gives for both functionals
\[
 \mathcal B=nN(\log q)\int(H_1+H_2+H_3-F)\,d\mu .
\]
By comparison with the zero profile the normalized $\cH$ cost
of the $G_N$ read of $w$ is at most $nN I_F\log q$. Adding back
the baseline and the cost of the exact carry gives
\begin{equation}\label{eq:Htotal}
 \cH(T)\le\sum_j\cH(T_j)+P_0+\mathcal B+
             nN I_F\log q+O_q(n).
\end{equation}
On the residue side we may supply $Y_1$ at $D/100$ before sharing. The
increase for this independent diagonal is
\[
 nA(\log q)\int(s/100-h_{K_y})_+\,d\mu
        \ \ge\ nA\Delta(\log q)/100 .
\]
The initial shares sum to $Y_0\bmod q^m$. Their normalized cost is
$nm(\log q)\int(F-h_{K_y})_+\,d\mu\ge nm\Delta\log q$.
Here $Y_0$ is an independent diagonal even with the extra $Y_1$
copies, so the fresh-label formula of Lemma~\ref{lem:baseline} applies.
Now at each $m\le j<N$ apply Lemma~\ref{lem:carry} with $u=C_j$,
$o=o_j\bmod q$, $\tau=\tau_j$, and error $O_q(R_j^{-1})$
from Proposition~\ref{in:digit}. The required independence holds
in the prefix just proved. The initial group contributes $m\log q$
to the logarithm in the baseline formula, and the $N-m$ further
groups contribute $\log q$ each. Their baselines therefore sum
to $\mathcal B$ exactly. Since $I_F$ is bounded, using the initial
comparisons of Proposition~\ref{in:digit} and $B_{\rm low}=\sum_j B_j$
gives, with all sums over $m\le j<N$,
\begin{align}
 \mathsf J(T^+)\ \ge\ &
   \sum_j\cH(T_j)+B_{\rm low}+P_0+\mathcal B+nN\Delta\log q
       + nA\Delta(\log q)/100 \notag\\
 &-O_q\left(n\sum_j
       (R_j^{-1}+(R_j\tau_j)^{-1}+\tau_j)\right).
 \label{eq:Jtotal}
\end{align}
\smallhead{The finite inequality}
It is useful to record the subtraction before estimating the
errors. Let $\alpha_j,\varepsilon_j\ge0$ denote per-lane losses
in the two inequalities of Proposition~\ref{in:digit}(2), in
their stated order. The first is a loss in comparing the two
evaluations of the block. The second is a loss on the shorter
profile $\tau_j F$ and is divided by $\tau_j$ in
Lemma~\ref{lem:carry}. The cost at $D$ is at most
$n\log|\mathcal C|$. Cancelling $P_0,\mathcal B$ and $B_{\rm low}$
in the two computations gives
\begin{equation}\label{eq:finiteloss}
\begin{aligned}
 e(T)\ \ge{}& A\Delta(\log q)/100-N(I_F-\Delta)\log q
                    -\log|\mathcal C|\\
             &-\sum_{m\le j<N}
          \big(\alpha_j+\varepsilon_j/\tau_j+\tau_j I_F\log q\big).
\end{aligned}
\end{equation}
Only the second loss is amplified. Both are $O_q(1/R_j)$,
uniformly after the common lane count has been chosen. With
$\tau_j=R_j^{-1/2}$ we obtain

\begin{equation}\label{eq:assembled}
 e(T)\ge\frac{A\Delta\log q}{100}
   -N(I_F-\Delta)\log q
   -O_q\left(1+\sum_j\tau_j\right).
\end{equation}
The number of lanes is unrestricted, so we have used
Proposition~\ref{in:digit} separately at each active position. The errors satisfy
\[
 \sum_j\tau_j\le 2R_*^{-1/2},
 \qquad N(I_F-\Delta)=o(1).
\]
All the errors in \eqref{eq:assembled} are therefore bounded as
$m\to\infty$. The chosen block length gives
\begin{equation}\label{eq:lower}
 e(T)\ge \frac{\Delta\log q}{100}\lfloor\sqrt{\log m}\rfloor
          -O_q(1)\longrightarrow+\infty .
\end{equation}

\section{Completion of the two estimates}\label{sec:end}
\subsection{Common parameters and order of choices}

We collect the parameters because the estimate at a test prime
and the construction at the digit prime use different limits.
The tensor in the last two rows below is already fixed when
the auxiliary comparisons begin.

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.225\linewidth}p{.335\linewidth}p{.364\linewidth}@{}}
\toprule
Stage & Fixed data & Use\\
\midrule
Before $X$ &
$\delta,\ \xi=\delta/1000$, $q$, $\cH$, one $\cL_q$ and its reduction $\mathsf J$ &
The same $\mathsf J$ prices the permutation and evaluates $T^+$.\\
At $X$ &
$m$ of \eqref{eq:m}, $N$ of \eqref{precision},
$L_0=m^{10}$, $F$ of \eqref{eq:F} &
One profile is used for every digit and the final shares.\\
At position $j$ &
$R_j=R_*(N-j)^4$,
$\tau_j=R_j^{-1/2}$ &
The mirror limit is taken at this geometry. The errors are summable.\\
Assembly &
Common $n$, $Y_0,Y_1$, all the split labels and the exact carry &
Every test at $p$ starts with $T$. Only $T^+$ supplies the output copy.\\
Upper estimate &
Finite lists of sensors, test primes $p$, interpolation prime $\ell$ &
Choose a common integer sector at fixed parameters. Local witnesses may vary.\\
Limits &
$t\to\infty$ at fixed $X,n$, then remove auxiliary errors and displacements &
Only after these comparisons do we let $X\to\infty$.\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:pair}]
Fix $\delta$, then a prime $q$ sufficiently large for
Proposition~\ref{in:digit}. Take $\cH$ from
Theorem~\ref{in:adelic} and choose a single admissible local
functional at $q$, for example with parameter one. Fix its
reduction $\mathsf J$ by Lemma~\ref{lem:reduction}. Neither changes as
$X$ grows.

At each $X$ of any sequence of regular bands take the precision \eqref{precision},
the profile \eqref{eq:F} and the tensor of Section~\ref{sec:assemble}.
The width $(m+A)\log q$ satisfies \eqref{eq:heights} because
$A=o(b_{\rm init})$. The angular sum is at most $nNm^{1+10\xi}$,
which gives \eqref{eq:angular}. The exact carry \eqref{eq:integergraph} gives \eqref{eq:C}
over the integers and hence \eqref{eq:target} at every test
prime. There the Frobenius correction from \eqref{eq:graphvertical}
and Theorem~\ref{th:local} gives \eqref{eq:Dphase}. At $q$ the
lower estimate uses the successive contact coefficients
\eqref{eq:carryformula} after forgetting the exact carry. Thus the same
family is admissible for the upper bound, irrespective of how large
the common lane number $n=n(X)$ is. In taking independent
powers of a block we do not need a new uniform permutation on
$n$ letters. The limit in Theorem~\ref{th:mirror} was used
on the original block, before replication.

This proves admissibility without using \eqref{eq:surplus}.
Now suppose the surplus holds. The scales in Section~\ref{sec:upper} were chosen at fixed $X$.
For each such choice there are only finitely many prime comparisons.
Taking the auxiliary limits there first, using $m^{2+61\xi}=o(X)$,
and then letting $X$ tend to infinity along the sequence gives
$\limsup e(T)\le0$ by \eqref{eq:upper}. On the other hand
$\Delta=\tfrac12(3/\sqrt{10}-2/\sqrt5)>0$ by direct integration.
By \eqref{eq:lower} on this same sequence,
\[
   e(T)\ \ge\ \frac{\Delta\log q}{100}A-O_q(1)
                  \ \longrightarrow\ +\infty .
\]
These are the two estimates. Their incompatibility under
\eqref{eq:surplus} proves Proposition~\ref{prop:exclusion}.
\end{proof}

\subsection{A bounded scaled excess}\label{sec:iteration}

The preceding proof has a quantitative variant. We include
it to distinguish two features of the prime bands. The argument
uses the logarithmic length of $L^\circ$ at successively smaller
scales. It uses the geometry of the dilation set $H_0$ only
to start the process. The rate below is the one in
\cite[Theorem~1.5]{FS}. We derive it directly from the estimates
proved above and allow a smaller set of dilations.

\begin{theorem}[A finite number of intervals]\label{th:boundedexcess}
Fix $0<\delta<10^{-3}$, a sufficiently large prime $q$ and
the regularity constant $B$ of Section~\ref{sec:bands}.
Use $m,\eta$ as in \eqref{eq:m}. For any $0<r_0<\log 2$ and
$G>4r_0$ there exist $K\in\NN$, $C_*>0$ and $X_0$ with the
following property. Suppose $X\ge X_0$ and
$L^\circ\subset L\subset[m^{-\eta},m^\eta]$ satisfy conditions
(1) and (2) of Section~\ref{sec:bands} for these two sets.
Let $H_0\subset[m^{-\eta},m^\eta]$ be any set such that
$\log H_0$ contains $K$ closed intervals of radius $r_0$
with centres $x_1<\cdots<x_K$ satisfying
$4r_0\le x_{i+1}-x_i\le G$ for $1\le i<K$. Then
\begin{equation}\label{eq:finitebands}
   \inf_{u\in H_0}\sum_{up/X\in L^\circ}\frac{\log p}{p}
           \le \log q+\frac{C_*}{m}.
\end{equation}
In particular the bound holds for the regular data of
Section~\ref{sec:bands}. It also holds if $\log H_0$ contains
a single interval of sufficiently large fixed length.
\end{theorem}

\begin{proof}
Here $r_0$ denotes the fixed logarithmic radius used for the tents
in Section~\ref{sec:upper}. It is independent of the integer in
\eqref{precision}. If the statement fails, take counterexamples with
$K=C_*=k$ and $X\ge k$, where $k\to\infty$. Along this sequence put
\[
 b_*=\min\left\{\log m,\ m\Big(\inf_{u\in H_0}S(X,u)-\log q\Big)\right\},
 \quad B_0=\min\{k,\lfloor\sqrt{b_*}\rfloor\},
 \quad A=\lfloor\sqrt{B_0}\rfloor .
\]
Then $b_*,B_0,A\to\infty$, $B_0=o(b_*)$ and $A=o(B_0)$.
Use $B_0$ in place of $b_{\rm init}$ in \eqref{eq:heights}.
The construction of Proposition~\ref{in:digit} involves neither
$A$ nor $H_0$. Its tests use only $p,l$ with $p\ge X/m^{5\xi}$
and $l\in L^\circ$. In Section~\ref{sec:assemble} only the
alphabet of $Y_1$ changes. The carry bound uses
$q^{m+A-N}=o(1)$ and the width is $m\log q+o(B_0)$.
Thus \eqref{eq:assembled} still yields
$e(T)\ge A\Delta(\log q)/100-O_q(1)$.

\smallhead{Starting with a slowly growing surplus}
Use the first $B_0$ intervals in the hypothesis, translated by
$-\log X$ in the logarithmic coordinate. Choose the tent
constant $C$ large enough for all slopes between $1/16$ and $1/2$
as in Section~\ref{sec:upper}. The ratio of the largest centre
scale to the smallest is at most $e^{GB_0}$. On these intervals
the charge from the $m$ tags is at least $m\log q+b_*$.
Use the margin $b_*/2$ in \eqref{eq:activation2}. Together with
\eqref{eq:Ulow} this bounds the first increment per lane by
\[
 O\left(\frac{m^{2+61\xi}/X+B_0\exp(GB_0-b_*/4)}{b_*}\right)
   =o(1).
\]
Here and below the constants may depend on the fixed geometry.
All centre scales are below $\min L^\circ$ for large $X$.

\smallhead{Growing the margin}
Jumping immediately to $(\log m)^2$ batches would not give
a small error for arbitrarily slow growth of $B_0$. Instead fix
$0<c<r_0/2$ with $2Cc<1/8$ and put
\[
 B_j=4^j B_0,\qquad a_j=\tfrac14+2^{-j}/4,\qquad
 c_j=c2^{-j},\qquad r'_j=c_jB_j/4 .
\]
Here $B_j$ counts batches, independently of the earlier notation
for allowances. The $j$th group has slope $a_j$. On a core
$|\log(s/S)|\le c_j$ each old tent satisfies
\[
                 W(s)/s\ge a_j-2Cc_j>a_{j+1}.
\]
The disjoint cores of half this radius have combined log length
$c_jB_j$. For one new batch choose $S$ sufficiently small after
fixing all preceding batches. By \eqref{eq:fixedscale} the
primes with $ps\in L^\circ$ contribute at least $m\log q-1$
with their $m$ tags. Those with $ps$ in the preceding half-cores
give at least $c_j B_j/2$ with one tag, uniformly for
$|\log(s/S)|\le r_0$. The two ranges are disjoint. The margin
holds locally with the same prime lists by the thickening of
$L^\circ$ and by the unused half of each core, exactly as in
the two transitions of Section~\ref{sec:upper}. All primes can
be taken above the cutoff. Since $r'_j\ge cB_0/4$ and
$A\log q=o(B_0)$, we may use the margin $r'_j$.

The earlier contribution $U$ is bounded independently of this
new scale. Make the new interval disjoint from the previous
ones and require $SU\le ne^{-r'_j/2}$. The cost per lane for this
batch is $O(e^{-r'_j/2}/r'_j)$ by \eqref{eq:activation2}.
Repeating for $B_{j+1}$ batches, the cost of all intermediate
groups per lane is bounded by
\[
 O\left(\sum_{j\ge0}2^j\exp(-c2^j B_0/8)\right)=o(1).
\]
Indeed the ratio of successive terms is eventually at most $1/2$.
Stop at the first $j$ with $r'_j\ge100\log m$. This is finite
at fixed $X$. Use the $j$th cores for the final slope $1/16$,
which is also strictly below $a_j-2Cc_j$. The last $O_q(m)$
batches, the interpolation and the reduction of
Section~\ref{sec:upper} now apply without change. They cost
$o(1)$ per lane beyond the low allowance. This proves
$\limsup e(T)\le0$, a contradiction.

For regular data choose $r_0$ small enough using the lower
length bound and $G$ large enough using the upper bounds
for lengths and gaps. One long interval supplies the required
centres by spacing them $4r_0$ apart.
\end{proof}

\smallhead{From the modifications to the sign}
At a prime $p$, the primitive modification of the identity line
and the vertical intersection in the basic framed graph both
have degree $\log p$. Division by $p$ gives the weight in
Proposition~\ref{prop:exclusion}. The comparison just completed
excludes the excess produced by a single off-axis point in
Corollary~\ref{th:unitarity}. The trace identity then gives
Weil positivity and Theorem~\ref{th:matrices} gives the finite
sum of squares. The sharper bound \eqref{eq:finitebands} has
been proved without using any of these consequences.

\clearpage
\appendix
\addtocontents{toc}{\protect\tocgroup{Appendices}}
\secmark{Integral decompositions and the content of tensor powers}{Integral decompositions}\label{app:local}
The estimates in Section~\ref{sec:tensor} use one extremal value
for each prime and price. Here we recover their sum from integer
congruences. We keep the evaluation $\cH$ of
Theorem~\ref{ac:product}. First fix the placement, then allow
additional sites and independent diagonals. In the latter limit the
angle to the approximating line costs an explicit part of the height.
Juxtaposition and powers of arrays below denote tensor products.

\subsection{One modulus for the entire finite degree}
Keep $S$ fixed, write $w=W(S)$ and take the costs $P_{p,t}=P^S_{p,t}$
and rates $b_p(T)=b_p^S(T)$ of \eqref{loc:rate}. For a nonzero
integral tensor $T$ put $h=\cH(T)$.
For a nonzero integral array $E$ let $\operatorname{cont}(E)$
be the positive gcd of its entries. For $d>0$ define
\begin{equation}\label{loc:content}
 C_n(T,d)=
 \sup_{\substack{Y\ {\rm integral}\\\cH(Y)\le nh-d}}
     \operatorname{cont}(T^n-Y).
\end{equation}
We use the format of $T^n$ throughout. The zero tensor is allowed
for $Y$, and $T^n$ is excluded by the strict gap.

\begin{theorem}[Divisibility and the first ghost]\label{loc:exact}
For any positive sequence $d_n\to\infty$ with $d_n=o(n)$,
\begin{equation}\label{loc:contentlimit}
 \boxed{\quad
   \sum_p b_p(T)=\lim_{n\to\infty}\frac{\log C_n(T,d_n)}n,\qquad
   b_p(T)=\lim_{t\downarrow0}\frac{h-P_{p,t}(T)}t .
 \quad}
\end{equation}
These identities hold in the extended nonnegative reals before
any global height bound is applied.
\end{theorem}

\begin{proof}
\smallhead{From a ghost to a congruence}
Fix $0<\beta<b_p(T)$. Choose $t_0,\eta>0$ with
$P_{p,t_0}(T)+t_0\beta+2\eta<h$.
For all sufficiently large $n$ choose a list $T^n=\sum_i Y_i$
of cost at most $n(P_{p,t_0}(T)+\eta)$.
Let $Z_{p,n}$ be the sum over
$I=\{i:\log\|Y_i\|_p>-n\beta\}$ and put $E=T^n-Z_{p,n}$.
The ultrametric inequality gives $\log\|E\|_p\le-n\beta$,
so $Z_{p,n}$ is integral at $p$. For $i\in I$ the value
$a_i=\cH(Y_i)+t_0\log\|Y_i\|_p$ is at least
$\cH(Y_i)-nt_0\beta$. Folding and then adding back the
omitted terms of the positive first ghost gives
\[
 \cH(Z_{p,n})\le s_w((a_i)_{i\in I})+nt_0\beta
 \le n(P_{p,t_0}(T)+\eta+t_0\beta)< n(h-\eta).
\]
Use the maximum at width zero and value $-\infty$ for an
empty sum. In particular $\cH(E)\le nh+w\log 2$ by folding.
For every $0<t<\eta/\beta$ the two-term list $(Z_{p,n},E)$
at this new parameter gives
\[
 nP_{p,t}(T)\le
 \max\{n(h-\eta),nh+w\log2-nt\beta\}+w\log2 .
\]
Dividing by $n$ and passing to the limit proves
$(h-P_{p,t}(T))/t\ge\beta$ throughout this interval.
Taking the supremum over $\beta$ proves the second identity
of \eqref{loc:contentlimit}, including the zero case by
nonnegativity.

\smallhead{Combining primes without a height charge for the scalars}
Choose finitely many primes and rates $0<\beta_p<b_p(T)$.
For all large common $n$ the preceding construction gives
$Z_{p,n}$ with a common $\eta>0$. Put
$k_p=\lfloor n\beta_p/\log p\rfloor$.
Choose a positive integer $a_p$ prime to $p$ clearing the
denominators of $Z_{p,n}$. By the Chinese remainder theorem take
integers $c_p$ with
\[
 c_p a_p\equiv1\pmod{p^{k_p}},\qquad
 c_p\equiv0\pmod{\ell^{k_\ell}}\quad(\ell\ne p)
\]
for the other chosen primes. Then $Y=\sum_p c_p a_p Z_{p,n}$
is integral and $T^n-Y$ is divisible entrywise by
$\prod_p p^{k_p}$. Nonzero rational scalars leave $\cH$ unchanged.
For $l$ chosen primes, folding gives
$\cH(Y)\le n(h-\eta)+w\log l\le nh-d_n$ eventually.
Thus the lower limit in \eqref{loc:contentlimit} is at least
$\sum_p\beta_p$ on each finite set. Let the rates tend to
their suprema and exhaust the primes.

\smallhead{A uniform bound in the reverse direction}
Take any $Y$ in \eqref{loc:content}, let $E=T^n-Y$ and set
$u_p=v_p(\operatorname{cont}(E))\log p$.
Suppose $w>0$ and $u_p>0$. Put $a=e^{-d/w}$ and choose
$t=w/u_p$. The fold of $T^n$ and $-Y$ gives
$\exp((\cH(E)-nh)/w)\le 1+a$. The first ghost of the list
$(Y,E)$ at $t$, divided by $e^{nh/w}$, therefore gives
\[
 \exp((nP_{p,t}(T)-nh)/w)\le a+e^{-1}(1+a).
\]
Taking logarithms yields the finite estimate
\begin{equation}\label{loc:uniform}
 b_p(T)\ge \frac{u_p}{n}
 \left(1-\log\big(1+(1+e)e^{-d/w}\big)\right).
\end{equation}
For $u_p=0$ this is automatic. At width zero $\cH$ vanishes
on nonzero tensors, so $Y=0$ and the scalar and norm bounds give
$b_p(T)=u_p/n$. In particular the factor in parentheses can
then be taken to be one. For $d=d_n$ it tends to one uniformly
in $p$ and $Y$. Sum over the primes dividing the content, then
take the supremum over $Y$ for all sufficiently large $n$.
This proves the upper limit inequality even when the primes
in the modulus vary with $n$.
\end{proof}

\smallhead{The finite degree}
With $\deg[p]=\log p$ the effective sum
\begin{equation}\label{loc:divisor}
 \mathcal D_T=\sum_p\frac{b_p(T)}{\log p}[p],\qquad
 \deg\mathcal D_T=\sum_p b_p(T)
\end{equation}
belongs to the completion of the real divisors for the norm
$\|\sum_p a_p[p]\|=\sum_p |a_p|\log p$. For a positive integer $c$
the scalar law gives $b_p(cT)=b_p(T)+v_p(c)\log p$, so scalar
content contributes its usual divisor.

\subsection{One integral decomposition for all primes and all prices}

Fix the placement $S$ and write $r_{p,t}$ for the cost infimum
before taking powers in Lemma~\ref{loc:envelope}. For a list
$\mathcal D=(Y_i)$ of nonzero rational tensors put
\[
  A_{p,t}(\mathcal D)
     =s_w\bigl((\cH(Y_i)+t\log\|Y_i\|_p)_i\bigr),
      \qquad w=W(S).
\]
At positive width this is $w$ times the logarithm of the first
ghost of the list. We show that the full family of infima admits
a common integral approximation.

\begin{proposition}[Simultaneous integral approximation]\label{loc:allprices}
Let $T=T_0D$ be as in Theorem~\ref{ac:product} and put
$h=\cH(T)$. For every $n\ge1$ there is an integral decomposition
$\mathcal D_n$ of $T^n$ with at most $\lceil nh\rceil+2$ summands
such that for every prime $p$ and every $t>0$,
\[
 0\le A_{p,t}(\mathcal D_n)-r_{p,t}(T^n)
       \le 2+w\log\big(5B(\lceil nh\rceil+2)\big),
 \qquad B=1+\left\lfloor\frac{2n\log\|T_0\|_{\rm E}}{\log 2}\right\rfloor.
\]
In particular $P_{p,t}(T)=\lim_n A_{p,t}(\mathcal D_n)/n$ for every
$p,t$ with the same sequence of lists.
\end{proposition}
\begin{proof}
At zero width the one-term decomposition is optimal. Let $w>0$ and
put $L=\lfloor nh-w\log(4B)\rfloor$. For $L<0$ the one-term
decomposition suffices since $r_{p,t}(T^n)\ge t\log\|T^n\|_p$.
For integers $0\le k\le L$ define
\[
 R_p(k)=\inf_{t>0}
     \exp\big((r_{p,t}(T^n)+1-k)/t\big).
\]
For any $R_p(k)<b<1$ choose a price making the displayed
exponential less than $b$ and a decomposition of cost at most
$r_{p,t}(T^n)+1$. Retain the terms of $p$-adic norm greater than
$b$. The omitted sum has norm at most $b$. The retained sum $Z_p$
is integral at $p$ and
\[
 \cH(Z_p)\le r_{p,t}(T^n)+1-t\log b\le k
\]
by folding and positivity of the first ghost.

For any finite selection of these primes we can satisfy the chosen
precisions with one integral $Z$. Indeed write $Z_p=U_p/d_p$ with
$U_p$ integral and $p\nmid d_p$. For the requested precision
$p^{a_p}$, choose an integer multiplier of $U_p$ inverse to $d_p$
modulo $p^{a_p}$ and zero modulo all other requested prime powers.
Sum the resulting multiples. For $r\ge1$ selected primes this costs
at most $k+w\log r$ by \eqref{eq:fold}.

There are fewer than $B$ primes with $R_p(k)<1$. Otherwise use
$B$ of them, requesting just one power of each. The resulting
$Z$ has gap at least $nh-k-w\log B\ge w\log4$. Applying
\cite[Corollary G.5, (G.4)]{I} to $T^n=T_0^nD^n$ at $d=w\log4$
gives the binary entropy threshold $\rho=1/2$ and $B\log 2\le 2n\log\|T_0\|_{\rm E}$,
a contradiction. The same argument for one prime and arbitrarily
large $a_p$ excludes $R_p(k)=0$. Discreteness of the $p$-adic
norm now allows $b$ so close to $R_p(k)<1$ that an error of norm
at most $b$ has norm at most $R_p(k)$. Combining all these
precisions, or using zero if there are none, gives an integral
$Z_k$ with
\[
 \cH(Z_k)\le k+w\log B,\qquad
 \|T^n-Z_k\|_p\le R_p(k)\quad\text{for all }p .
\]
At the remaining primes integrality gives the assertion.

Put $Z_{-1}=0$, $Z_{L+1}=T^n$. Take the nonzero differences
$Y_k=Z_k-Z_{k-1}$ for $0\le k\le L+1$. For $k\le L$ we have
$\cH(Y_k)\le k+w\log(2B)$, and for $k=L+1$ it is at most
$nh+w\log(5/4)$, since $\cH(Z_L)\le nh-w\log4$. As the
thresholds decrease with $k$,
\[
 t\log\|Y_k\|_p\le r_{p,t}(T^n)+2-k\qquad (1\le k\le L+1).
\]
For $k=0$ the same inequality follows from
$t\log\|T^n\|_p\le r_{p,t}(T^n)$ and the bound at $Z_0$.
Adding the two estimates and using $nh-L<1+w\log(4B)$ gives
a bound $r_{p,t}(T^n)+2+w\log(5B)$ on every individual cost.
Taking the first ghost of the whole list adds at most
$w\log(\lceil nh\rceil+2)$, proving the assertion.
\end{proof}

\begin{corollary}[A common sequence in the eñe ring]\label{loc:uniformghost}
Keep the lists $\mathcal D_n$ of Proposition~\ref{loc:allprices}.
For all $p$ set $P_{p,0}(T)=h$. Then
\[
 \lim_{n\to\infty}
 \sup_{p,\ t\ge0}
 \frac{A_{p,t}(\mathcal D_n)/n-P_{p,t}(T)}{1+t}=0 .
\]
For $w>0$ and $\lambda>0$, put
\[
 F_{p,n}=\prod_{Y\in\mathcal D_n}
     \tte{\|Y\|_p^{\lambda/w}}^{\exp(\cH(Y)/w)}
          \in\W(\R).
\]
The exponents in the ordinary product are real binomial
powers. Taking the positive $n$th root of each ghost gives
\begin{equation}\label{loc:limitseries}
 F_{p,n}^{\star(1/n)}\longrightarrow\mathcal E_p^S(T),
 \qquad
 \g a\mathcal E_p^S(T)=\exp(P_{p,a\lambda}(T)/w).
\end{equation}
The convergence of each coefficient is uniform in $p$.
\end{corollary}
\begin{proof}
At price zero the folding rule and the one-term list give
$r_{p,0}(T^n)=nh$. Write $a_{p,n}(t)=A_{p,t}(\mathcal D_n)/n$.
The bound of Proposition~\ref{loc:allprices} extends to zero by
comparison with the one-term list and continuity of $a_{p,n}$.
It gives $a_{p,n}(t)\to P_{p,t}(T)$ pointwise. Each $a_{p,n}$
is a decreasing convex function of $t$ in the weak sense, by
integrality and the log of a sum of exponentials of affine
functions, or the maximum at zero width. The limit is finite
and convex. It is continuous at zero by \eqref{loc:total} and
\eqref{loc:rate}. On a bounded price interval convergence is
uniform for each $p$ by choosing a finite mesh on which the
oscillation of the limit between consecutive points is small
and using monotonicity.

Write $\epsilon_n$ for the upper error in
Proposition~\ref{loc:allprices} divided by $n$. We have
\[
 0\le a_{p,n}(t)-P_{p,t}(T)
 \le \epsilon_n+\min\{h,t b_p(T)\}.
\]
Indeed the one-term list gives $a_{p,n}(t)\le
h+t\log\|T\|_p+\epsilon_n$. Use the lower norm bound
for $P$ and then \eqref{loc:rate}. After division by $1+t$
the first bound controls large $t$, and the second controls
all but finitely many $p$ since the $b_p(T)$ are summable.
This proves the uniform limit.

Finally $w\log\g a F_{p,n}=A_{p,a\lambda}(\mathcal D_n)$.
For fixed $a$ the logarithms after taking roots are bounded
above uniformly in $p,n$. Exponentiation preserves uniform
convergence there. Each coefficient of a real Witt series is
a polynomial in finitely many ghosts, which proves
\eqref{loc:limitseries}.
\end{proof}

\subsection{A single divisibility limit for the optimal values}
Return to the global maxima $B_{p,t}(T)$ in
Proposition~\ref{loc:optimal}. Take $T=T_0D'$ on $S_0$ as in
Theorem~\ref{ac:product}.
The optimal summand has a description at price zero. Set
$B_{p,0}(T)=\cH(T)$. For $t>0$, rescaling placements as in
Section~\ref{sec:tensor} gives
\[
 B_{p,t}(T)=\sup_{\cL\ {\rm at\ price}\ 1}t\cL(T/t).
\]
Each function on the right is convex by Lemma~\ref{lem:motion}.
Indeed for $t=(1-u)t_1+ut_2$ use weights $(1-u)t_1/t,ut_2/t$
on the two dilated placements and multiply by $t$. The supremum
is therefore convex. Proposition~\ref{loc:optimal} gives continuity
at zero, so monotonicity of chord slopes yields
\[
 -\partial_{t+}B_{p,t}(T)\big|_{t=0}
 =\sup_{t>0}\frac{\cH(T)-B_{p,t}(T)}t .
\]

Allow any finite $S\supseteq S_0$ and any product $D$ of independent
binary diagonals on nonempty subsets of $S$, including the empty
product. In $C_n(TD,d_n(S))$ we use the enlarged placement.
Set
\[
 d_n(S)=\max\{1,W(S)\}\sqrt n,\qquad
 C_n^*(T)=\sup_{S,D} C_n(TD,d_n(S)).
\]

\begin{corollary}\label{loc:optimalcontent}
Each $C_n^*(T)$ is attained. With $b_p^*(T)=
\sup_{t>0}(\cH(T)-B_{p,t}(T))/t$ one has
\[
 \boxed{\quad
 \lim_{n\to\infty}\frac{\log C_n^*(T)}n
   =\sum_p b_p^*(T)\le \log\|T_0\|_{\rm E}.\quad}
\]
In fact $(v_p(C_n^*(T))\log p/n)_p$ converges in $\ell^1$ to
$(b_p^*(T))_p$. Thus the principal divisors divided by $n$
converge in the norm of \eqref{loc:divisor}.
\end{corollary}
\begin{proof}
For the lower limit fix $S,j$ and use $D=D_S^j$.
Theorem~\ref{loc:exact} gives a lower bound $\sum_p b_p^S(TD_S^j)$.
Now use the simultaneous approximation on each finite set of
primes following \eqref{loc:globalquot}.

Every global admissible evaluation $\cL$ at price $t$ satisfies
$\cL(D)=\cH(D)$ and $\cL(TD)\le P^S_{p,t}(TD)$. Thus
$b_p^S(TD)\le b_p^*(T)$. For any allowed $M=\cont((TD)^n-Y)$,
\eqref{loc:uniform} and its width-zero case give
\[
 c_n\,v_p(M)\log p/n\le b_p^*(T),\qquad
 c_n=1-\log\big(1+(1+e)e^{-\sqrt n}\big)>0 .
\]
Summing bounds $M$ by $\|T_0\|_{\rm E}^{n/c_n}$, so a largest
integer occurs. Since $c_n\to1$, this proves the formula.
For the maximizing integer the nonnegative differences in the
last display now sum to $o(1)$. Removing $c_n$ costs at most
$(1-c_n)\log C_n^*(T)/n=o(1)$ in $\ell^1$.
\end{proof}

\subsection{The angle when the placement varies}
\begin{proposition}[Congruences near the height bound]\label{loc:movingangle}
For fixed $T=T_0D'$ as above, choose $S,D$ as in
Corollary~\ref{loc:optimalcontent} and let $X=(TD)^n$.
For any integral $Y$ with $\cH(Y)\le\cH(X)-d_n(S)$ put
$M=\cont(X-Y)$. Write $\alpha$ for the Euclidean angle from
$X$ to $\R Y$, taking $\alpha=\pi/2$ for $Y=0$. Uniformly over
$S,D,Y$ one has
\[
  \frac{\log M-\log\sin\alpha}{n}
       \le\log\|T_0\|_{\rm E}+o(1).
\]
In particular $\sin\alpha=\exp(-o(n))$ whenever
$\log M=n\log\|T_0\|_{\rm E}+o(n)$.
\end{proposition}
\begin{proof}
Use \cite[Theorem G.3, (G.3)]{I} with base $T_0^n$, taking the
same approximant $Y$ at each $p\mid M$ with exponent $v_p(M)$.
If $M=1$ use one arbitrary prime with exponent zero. In either
case the common span is $\Q Y$, of spectral gap at least $d_n(S)$.
Write $w=W(S)$, $H=\log\|T_0\|_{\rm E}$ and
$\HB(x)=-x\log x-(1-x)\log(1-x)$, extended by continuity.
For $w>0$ the parameter $\rho\in(0,1)$ is determined by
$w\HB(\rho)=\rho d_n(S)$. At $w=0$ set $\rho=0$.
The bound, with the remainder from \cite[Theorem B.2]{I}, is
\[
 \log M-\log\sin\alpha\le nH+
       \frac{\rho nH+\tfrac12\HB(\min(\rho,1/2))}{1-\rho}.
\]
Since $\HB(x)/x\le 1-\log x$ for $0<x<1$ and
$d_n(S)/w\ge\sqrt n$ at positive width, $\rho\le e^{1-\sqrt n}$
uniformly. Division by $n$ proves the assertion. The conclusion
about the angle uses saturation of the height bound itself.
For a maximizing sequence in Corollary~\ref{loc:optimalcontent},
this hypothesis amounts to equality in its degree bound.
\end{proof}

\clearpage

\secmark{Smooth bases and commuting Frobenius lifts}{Frobenius lifts}\label{sec:abs}

The power maps of the Sen complexes have a second use. After adjoining
the de Rham complex of a smooth base, the kernel of a power map in
cohomology supplies the coefficients for a commutation obstruction.
Here the prime is fixed and the precision can be arbitrarily high.
The de Rham--Witt comparison interprets the coefficient sheaf.
The lifting criterion and the precision estimates below also
admit direct proofs with ordinary differentials and Cartier.
They are independent of the positivity argument.

\subsection{The coefficient diagram over a smooth base}

Let $Y$ be smooth over $\mathbb Z$, $Y_r=Y\bmod p^r$ and $X=Y_1$.
Assume $X$ is nonempty and write $F$ for its absolute Frobenius.
Write $A^\bullet$ for the
$p$-adically completed de Rham complex of $Y$ on $X$ and
$\Omega^\bullet=\Omega^\bullet_{X/\mathbb F_p}$. We use cohomology
sheaves throughout. Form the total complex
\[
  K_n=A^\bullet\otimes_{\mathbb Z}D_n,\qquad
  d_n(\omega,\eta)=(d\omega,d\eta+(-1)^i n\omega)
  \quad\text{on } A^i\oplus A^{i-1}.
\]
It is the completed weight $n$ complex on $Y\times\mathbb G_m$.
This is a de Rham construction with the coefficient $D_n$.
It requires no identification with a motivic graded piece for $Y$.

Modulo $p$ it is contractible if $p\nmid n$. Otherwise inverse
Cartier identifies $\mathcal H^i(F_*(K_n/p))$ with
$\Omega^i\oplus\Omega^{i-1}$, with the torus factors understood.
The Bockstein for reduction from $p^2$ to $p$ becomes
\begin{equation}\label{eq:abs-beta}
  (\omega,\eta)\longmapsto
  \left(d\omega,d\eta+(-1)^i(n/p)\omega\right).
\end{equation}
Indeed, inverse Cartier represents $x_0\,dx_1\wedge\cdots\wedge dx_i$
by $x_0^p\bigwedge_{j=1}^i x_j^{p-1}dx_j$
\cite[Théorème~1.2]{DIabs}. Lifting the functions and dividing
the differential by $p$ gives the representative for the exterior
differential. The vertical term gives the last summand.
In particular \eqref{eq:abs-beta} is a differential over
$\mathbb F_p$.

For $s\ge1$ put $P_s=K_{p^s}[1]$. In degree $i$ the map
$(\omega,\eta)\mapsto(-1)^i\eta\bmod p^s$ gives a quasi-isomorphism
\[
       P_s\simeq A^\bullet/p^s .
\]
This follows from termwise flatness. Use the right side for products
and the Bockstein $\beta_s$ of
$0\to A^\bullet/p^s\xrightarrow{p^s}A^\bullet/p^{2s}
\to A^\bullet/p^s\to0$.
The arrows $P_s\to P_{s+1}$ and $P_{s+1}\to P_s$ induced on the
two coefficient terms by $(1,p)$ and $(p,1)$ become multiplication
by $p$ and reduction, respectively.

\begin{proposition}\label{prop:abs-witt}
There are canonical isomorphisms of differential graded rings
\[
   (W_s\Omega_X^\bullet,d)\simeq
   (\mathcal H^\bullet(P_s),\beta_s).
\]
Here $W_s$ has $p$-typical length $s$. On graded groups the two
arrows above are Verschiebung $V$ and Witt Frobenius $F_W$.
On functions the isomorphism reads
\begin{equation}\label{eq:abs-ghost}
 (x_0,\ldots,x_{s-1})\longmapsto
       \sum_{j=0}^{s-1}p^j\widetilde x_j^{\,p^{s-j}}\pmod {p^s},
\end{equation}
with arbitrary local lifts indicated by tildes.
\end{proposition}
\begin{proof}
We spell out the normalization of the de Rham--Witt comparison.
Locally on a smooth affine choose a Frobenius lift on its completion
by formal smoothness. The resulting comparison
$\mu:A^\bullet\to M^\bullet=W\Omega_X^\bullet$ is a
quasi-isomorphism of $p$-torsion-free complexes by
\cite[Theorems~4.2.4 and 4.4.12]{BLMabs}, hence also after reduction
modulo $p^s$. By \cite[Proposition~2.7.1]{BLMabs},
$F_W^s$ induces a graded ring isomorphism
\[
    W_s\Omega_X^\bullet\longrightarrow
                   \mathcal H^\bullet(M^\bullet/p^s).
\]
The identities $dF_W^s=p^sF_W^s d$ and $F_WV=p$ give respectively
the Bockstein and the forward arrow. Reduction sends the class
of $F_W^{s+1}z$ to that of $F_W^s(F_W z)$.

For a function $x$, $\mu(\widetilde x)-[x]$ belongs to
$I=VW(\mathcal O_X)$, where brackets denote Teichmüller lifts.
Since $I^k\subset p^{k-1}I$ for $k\ge1$, the binomial theorem gives
$\mu(\widetilde x)^{p^i}\equiv[x]^{p^i}\bmod p^i$.
Applying $F_W^s$ to $\sum_j V^j[x_j]$ proves
\eqref{eq:abs-ghost}. This formula is independent of every lift.
The finite de Rham--Witt algebra is generated as a differential
graded algebra by its functions \cite[Remark~4.4.7]{BLMabs}.
Thus the comparisons agree on overlaps in every degree.
\end{proof}

\begin{corollary}\label{cor:abs-kernel}
Put $Q_a=(F^a)_*\mathcal O_X/\mathcal O_X$, with the inclusion
$x\mapsto x^{p^a}$. For $a\ge1$ there is an identification
\begin{equation}\label{eq:abs-kernel}
 Q_a\xrightarrow{\ \sim\ }
 \ker\bigl(V:W_a\Omega_X^1\to W_{a+1}\Omega_X^1\bigr),
 \qquad x\longmapsto dV^{a-1}x .
\end{equation}
A scalar $t$ acts on the right by $[t^p]$.
\end{corollary}
\begin{proof}
Use $0\to A^\bullet/p^a\xrightarrow{p} A^\bullet/p^{a+1}
\to A^\bullet/p\to0$. On degree-zero cohomology the last map
is $F_W^a$, with image $\mathcal O_X^{p^a}$.
The connecting map sends $x$ represented by $x^p$ to the class
of $\widetilde x^{p-1}d\widetilde x$ modulo $p^a$.
Equivalently, on $M^\bullet$ it sends $[x]^p$ to
$[x]^{p-1}d[x]=F_W^a dV^{a-1}[x]$ by $F_WdV=d$.
Replacing $x$ by $t^{p^a}x$ multiplies the de Rham representative
by $\widetilde t^{p^{a+1}}$ modulo $p^a$, giving the scalar rule.
\end{proof}

\subsection{A local obstruction with unique descent}

Fix an endomorphism $\Phi$ of the $p$-adic completion of $Y$ lifting
$F^a$, $a\ge1$. At any fixed stage only its reduction to that
precision is needed. Write $\phi$ for the map on functions.
The underlying topological map is the identity. Put
\[
  \mathcal D_e=\mathcal Hom_{\mathcal O_X}
                ((F^e)^*\Omega^1,\mathcal O_X).
\]
Its sections are derivations along $F^e$. The graph calculation in
\cite[\S\S31--32]{II} treats individual lifts modulo $p^2$.
Proposition~34.2 of \cite{II} gives the obstruction to commuting
with a fixed endomorphism at that precision. Here the fixed map
itself lifts a power of Frobenius. The derivative of its reduction
vanishes, and the remaining Frobenius on the correction term is
injective. This gives uniqueness at every precision and allows the
corrections to glue.

\begin{theorem}\label{th:abs-obstruction}
Suppose $H_r$ on $Y_r$ lifts $F^b$, $b\ge1$, and commutes with
$\Phi$ there. A canonical section
\[
       o_r(H_r)\in H^0(X,\mathcal D_b\otimes Q_a)
\]
vanishes exactly when $H_r$ extends to a commuting lift on $Y_{r+1}$.
Such a lift is unique. At each precision all attainable lifts of
Frobenius powers commuting with $\Phi$ commute with one another,
and $H_r^a=\Phi^b$ on $Y_r$.
\end{theorem}
\begin{proof}
Locally choose an arbitrary lift $h$ of the map on functions to
precision $r+1$. The two composites agree modulo $p^r$. By flatness
\[
         c_h=\frac{\phi h-h\phi}{p^r}\bmod p
\]
is well-defined on $\mathcal O_X$, and the product rule for the
difference gives $c_h\in\mathcal D_{a+b}$. This fixes our
order of the commutator. For $r=b=1$ and fixed map $u=\Phi$,
the order of the pullbacks in \cite[Proposition~34.2]{II}
gives $h\phi-\phi h$, the negative of our numerator.
All replacements are
$h+p^r u$ for $u\in\mathcal D_b$. They change $c_h(x)$ by
$u(x)^{p^a}-u(x^{p^a})=u(x)^{p^a}$. Since $X$ is reduced and
$\Omega^1$ locally free we have the exact sequence
\[
 0\longrightarrow\mathcal D_b\xrightarrow{u\mapsto u^{p^a}}
 (F^a)_*\mathcal D_{a+b}\longrightarrow
                 \mathcal D_b\otimes Q_a\longrightarrow0 .
\]
Thus the local classes glue, and vanishing gives a unique correction
on each open, hence a global lift. Starting at $F^b$ shows uniqueness
at every precision. Both orders of composition have the same
reduction and commute with $\Phi$. Uniqueness gives equality and
applies also to $H_r^a$ and $\Phi^b$.
\end{proof}

In étale coordinates $t_i$ the obstruction has entries
$dV^{a-1}c_h(t_i)$ by \eqref{eq:abs-kernel}. One can test each
entry using ordinary forms. Start with $z=c_h(t_i)$, test $dz=0$
and replace $z$ by its unique $p$th root on success. Repeat $a$
times. The degree-zero Cartier isomorphism proves the criterion.
A change of lift adds a $p^a$th power and leaves every test unchanged.
The coordinate matrices are raised to $p^{a+b}$ before the tests,
so the successive vanishing conditions are intrinsic.

\subsection{The precision of the commuting lifts}

Let $L(b)$ be the largest $r$ for which a commuting lift of $F^b$
exists on $Y_r$, allowing $\infty$. Uniqueness identifies infinite
precision with existence on the formal completion.

\begin{corollary}\label{cor:abs-generic}
For each generic point $\xi$ of $X$ define $L_\xi(b)$ by the
same question on the completed local ring
$\widehat{\mathcal O}_{Y,\xi}$ with residue field $\kappa(\xi)$.
Then $L(b)=\inf_\xi L_\xi(b)$.
\end{corollary}
\begin{proof}
The construction of $o_r$ commutes with localization at $\xi$
and reduction to finite precision. Its coefficient sheaf is
torsion-free. Indeed if a regular function is a $p^a$th power
in the function field of a component, its root is regular by
normality. Thus a section vanishes if it vanishes generically.
Start with $F^b$ and use uniqueness to identify each successive
generic restriction with the prescribed lift. The theorem then
extends the global lift by one digit at a time.
\end{proof}

\begin{theorem}\label{th:abs-precision}
Assume $X$ has positive dimension on each component and
$d\phi$ is divisible by $p^s$, $s\ge1$. Then $s\le a$ and
\[
                       L(b+a)\ge L(b)+s .
\]
If $J_s=(d\phi/p^s)\bmod p:(F^a)^*\Omega^1\to\Omega^1$
is invertible at the generic point of every component, equality
holds for all $b$. This generic hypothesis is automatic if $s=a$.

Under the generic hypothesis, the positive exponents admitting
formal commuting lifts are exactly the multiples of a divisor
$e$ of $a$. All these lifts are iterates of one lift $H$ of
$F^e$, with $\Phi=H^{a/e}$.
\end{theorem}
\begin{proof}
\smallhead{A criterion using ordinary Cartier}
The condition $df\in p^s A^1$ is equivalent locally to
\begin{equation}\label{eq:abs-power}
                f=\sum_{i=0}^s p^{s-i}u_i^{p^i}.
\end{equation}
Differentiation proves sufficiency. For necessity start at $s=0$,
when the assertion is immediate. Suppose $s\ge1$ and use the
preceding step to write $f=\sum_{i<s}p^{s-1-i}v_i^{p^i}$.
Dividing $df$ by $p^{s-1}$ and reducing gives
\[
          \sum_{i=0}^{s-1}\bar v_i^{\,p^i-1}d\bar v_i=0 .
\]
Each summand is closed. Cartier kills $d\bar v_0$ and lowers
every positive index by one, keeping its function fixed.
Applying Cartier $s-1$ times gives $d\bar v_{s-1}=0$. Its
summand in the original relation therefore vanishes. Descending
in the same way gives $d\bar v_i=0$ for every $i$. By the
degree-zero Cartier isomorphism, locally $\bar v_i=\bar u_{i+1}^p$.
Taking arbitrary lifts gives
$v_i^{p^i}\equiv u_{i+1}^{p^{i+1}}\bmod p^{i+1}$, since taking
a $p$th power gains at least one digit. Multiplication by
$p^{s-1-i}$ leaves an error in $p^s A^0$ which the term $p^su_0$
absorbs. This proves \eqref{eq:abs-power} directly.

\smallhead{The divided differential}
For $f=\phi(t)$ and
$t$ an étale coordinate this forces $\bar t^{p^a}=\bar u_s^{p^s}$,
so $s\le a$ since $d\bar t\ne0$. At $s=a$ the form
$J_s(dt)=\sum_{i=0}^s\bar u_i^{p^i-1}d\bar u_i$ is closed.
Each Cartier operation drops the $i=0$ term and lowers the
other indices by one. After $a$ operations it gives $d\bar t$.
By multiplicativity the top wedge gives the coordinate volume
form after the same operations, proving generic invertibility.

Let $B,C$ be local maps on completed functions reducing to
$F^{a+b}$ and agreeing modulo $p^r$, $r\ge1$. Write
$c=(B-C)/p^r\bmod p$. For $f$ as in \eqref{eq:abs-power},
\[
          B(f)-C(f)\equiv0\pmod {p^{r+s}},
\]
since each $p$th power gains at least one digit. The congruence
holds for any common reduction. Thus for an arbitrary local lift
$h$ of $H_r$ to the completion, the map $h\phi\bmod p^{r+s}$
is independent of the lift and glues. Applying the congruence to
$B=\phi h$, $C=h\phi$ shows that $h\phi$ commutes with $\phi$
to precision $r+s$. This proves the inequality.

To see sharpness, take $r=L(b)<\infty$ and these same $B,C$.
For $f=\phi(t_j)$, division by $p^{r+s}$ gives the next obstruction
representative for $h\phi$,
\begin{equation}\label{eq:abs-rem}
  \frac{B(f)-C(f)}{p^{r+s}}\bmod p
       =\sum_i J_{s,ij}^{\,p^{a+b}}c(t_i)+E_j ,
       \qquad J_s(dt_j)=\sum_i J_{s,ij}\,dt_i .
\end{equation}
Indeed the linear term in \eqref{eq:abs-power} is
$\sum_i(\bar u_i^{p^i-1})^{p^{a+b}}c(\bar u_i)$.
In one $p$th powering the normalized difference transforms by
$z\mapsto x^{p-1}z$, where $x$ is the common residue, except
for the first squaring at $p=2,r=1$, when it is $xz+z^2$.
Hence $E_j=0$ except in that case, when it is a linear combination
of the $c(t_i)^2$ with coefficients in $\mathcal O_X^{p^{a+b}}$.

Work over each generic field $k$. If all the expressions
in \eqref{eq:abs-rem} belong to $k^{p^a}$, invertibility forces
all $c(t_i)$ to belong to $k^{p^a}$. In the exceptional case
first deduce membership in $k^2$ since the error is a square.
Membership in $k^{2^j}$ then puts the error in $k^{2^{j+1}}$,
so the same argument applies through $j+1=a$. Thus vanishing
of the new class forces the old class to vanish generically,
hence everywhere. This contradicts $o_r(H_r)\ne0$, proving equality.

Finally the set of attainable formal exponents, with $0$ adjoined,
is additive. Equality makes membership periodic modulo $a$.
The resulting submonoid of $\mathbb Z/a$ is a subgroup, giving
the asserted divisor $e$. Uniqueness proves the assertions on
iterates.
\end{proof}

In particular, at precision $r$ all exponents
$b\ge 1+a(r-1)$ are attainable, since one can always use $s=1$
in the inequality. The generic hypothesis in the equality is
automatic on a smooth integral curve $X$ when $s$ is maximal.
On such a curve $a/e$ divides $s$. Indeed the valuation of the
derivative at the generic point adds under composition, since
all the maps preserve $p$ and induce injections on the residue
field. Apply this to $\Phi=H^{a/e}$.

\subsection{An obstruction from the determinant}

The following test also applies when the first nonzero divided
differential has deficient rank. It only uses the identity of
iterates in Theorem~\ref{th:abs-obstruction}.

\begin{proposition}\label{prop:abs-determinant}
At a generic point $\xi$ of $X$ suppose
$t=v_p(\det d\phi)<\infty$ in a local frame of relative
differentials. For $b\ge1$ one has
\[
       a\nmid bt\qquad\Longrightarrow\qquad
       L(b)\le L_\xi(b)\le bt .
\]
In particular a formal commuting lift of $F^b$ requires
$a/\gcd(a,t)\mid b$. If $\gcd(a,t)=1$ at even one such point,
the positive exponents admitting formal commuting lifts are
precisely the multiples of $a$.
\end{proposition}
\begin{proof}
The local ring at $\xi$ is a discrete valuation ring with
uniformizer $p$. Use the completed module of relative differentials
of $Y$ there, reducing it modulo $p^r$ at precision $r$.
Changing the frame multiplies the determinant by a unit.
Pullback by any of the lifts fixes $p$ and preserves units
because the induced map of residue fields is injective.
Consequently the chain rule adds determinant valuations under
composition, with the sum truncated at $r$.

If a commuting lift exists at $\xi$ to precision $r>bt$, write
$v$ for its determinant valuation, assigning $r$ to zero.
The identity $H_r^a=\Phi^b$ and the chain rule give
$\min(r,av)=\min(r,bt)=bt$. Hence $a\mid bt$.
This proves the bound and the necessary divisibility for
infinite precision. The powers of $\Phi$ supply all multiples
of $a$ globally.
\end{proof}

For example, on the affine plane take $a=3$ and
$\phi(x)=x^{p^3}+px$, $\phi(y)=y^{p^3}$. The first divided
differential has generic rank one, yet the determinant has
valuation $4$. Thus every formal commuting lift of a positive
Frobenius power is an iterate of $\Phi$.

\begin{example}\label{ex:abs-line}
On the affine line let $\phi(x)=x^{p^a}+p^s x$, with
$1\le s\le a$ and $a>1$. The divided derivative is $1$ if
$s<a$ and $1+x^{p^a-1}$ if $s=a$. For $0<d<a$ the lift
$h(x)=x^{p^d}$ commutes through precision $s$ and gives
$c_h(x)=-x^{p^d}$ there. The first $d$ differential tests pass
and the next one fails. Consequently
\[
        L(qa+d)=(q+1)s\quad(q\ge0,\ 0<d<a),\qquad
        L(qa)=\infty\quad(q\ge1).
\]
Even maximal divisibility of $d\phi$ thus permits failure of a
formal Frobenius root.
\end{example}

The generic hypothesis matters in higher dimension. For $a=4$
on the affine plane take the product of the second iterate of
$x\mapsto x^{p^2}+px$ and $y\mapsto y^{p^4}+p^4y$. Then
$J_2=\operatorname{diag}(1,0)$. For every even exponent the
first factor has a formal commuting lift. Any commuting lift on
the product gives one on the second factor by setting $x=0$ in
the image of $y$, since $\phi$ preserves $(x)$ and its second
coordinate depends only on $y$. Conversely one can take products.
The example therefore gives $L(2)=4$ and $L(6)=8>4+2$.
These results concern maps at a single prime. Algebraization
and compatibility at different primes require further input.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{\protect\numberline{}References}
\end{document}